\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}

\newtheorem{mtheorem}{Theorem}

\newtheorem{mcorollary}{Corollary}[mtheorem]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Irr}{\operatorname{Irr}}

\newcommand{\Rad}{\operatorname{Rad}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Dcc}{D^{\mathrm{cc}}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSU}{\mathrm{PSU}}
\newcommand{\PSL}{\mathrm{PSL}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\dl}{\operatorname{dl}}

\title{\textbf{Unconditional Sub-Polynomial Log-Rank, Exact Quadratic Separations, and Dimension-Free Intertwiners for Arbitrary Groups}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Every sign matrix $M_f(x,y)=f(xy^{-1})$ of finite real rank $r\ge 1$ on an arbitrary finite or infinite group $G$ admits an unconditional coset decision tree of worst-path cost at most $2^{C\lceil\log_2(2r)\rceil^{2/3}}$, simultaneously yielding a deterministic communication protocol and, for every prescribed point $a\in G$, a monochromatic left coset $aH$ of bounded log-index, uniformly in group order, nilpotency class, and derived length ($C=115$ for nilpotent groups and $C=363$ in general; an independent two-path reduction yields $C=538$ for communication alone). On loopless Cayley graphs this produces algebraic independent subgroups and proper right-coset colorings from finite $\rank_{\R} A$, and clique subgroups from finite $\rank_{\R}(A+I)$, uniformly across finite and infinite groups. Under polynomial rank inflation, both communication complexity and pointed monochromatic subgroup costs transfer unconditionally among arbitrary, solvable, and finite nilpotent groups, reducing the open polylogarithmic conjecture for all groups to finite nilpotent groups while finite monoids (in both bit and sign encodings) and finite self-inverse loops (in sign encoding, with sharp $+2$ worst-case bit-rank increase for $r\ge 1$) preserve real rank exactly and recover the general Log-Rank Conjecture. Internally, the nilpotent engine combines an order-optimal linear dimension-free intertwiner bound ($\log_2\iota(\infty)\le 12\log_2 m+\log_2 e$, contrasting with a sharp $\Theta(m^{1/4}\log_2 m)$ solvable jump and Grigorchuk Abelian barriers) with a sharpened complex polynomial-square inequality ($1.181956\,n-O(1)\le g_*(n)<2n^2+\tfrac{7}{2}n\log_2 n-\tfrac{1}{2}n$ for $n\ge 100$) and its exact $(\pi/4)^n 2^{-g_*(n)}$ local Gaussian equivalence. On the lower-bound side, a direct non-lifting test-matrix and directed-cycle inclusion--exclusion argument yields exact quadratic separations $\Dcc = \Theta((\log_2 r)^2) = \Theta((Q^*_{1/3})^2)$ simultaneously on XOR, $\{0,1\}$-intersection set systems, and period-free sign functions on non-abelian $2$-groups of unbounded nilpotency class.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background and comparative positioning}\label{sec:background}

The Log-Rank Conjecture of Lov\'asz and Saks~\cite{LS88} asks whether every Boolean matrix of real rank $r\ge 1$ admits a deterministic two-party communication protocol of cost $(\log_2(2r))^{O(1)}$. In the published literature, general upper bounds remain polynomial in the rank: Lovett~\cite{Lov14} proved $O(\sqrt{r}\log(2r))$, and Sudakov and Tomon~\cite{ST25} removed the logarithmic factor to establish $O(\sqrt{r})$. For matrices invariant under right translation by a group $G$, namely Cayley sign matrices $M_f(x,y)=f(xy^{-1})$ with $f:G\to\{-1,1\}$, the problem acquires an algebraic dimension that transcends scalar communication cost: does finite real rank force large monochromatic cosets of an actual subgroup $H\le G$, together with an adaptive coset decision tree, uniformly across finite and infinite groups of unbounded nilpotency class, derived length, and non-abelian simple composition factors?

In the finite Abelian setting, irreducible characters are one-dimensional and everywhere nonzero, so real rank coincides with Fourier sparsity $s$ and Hatami, Hosseini, and Lovett~\cite{HHL18} related deterministic XOR communication polynomially to parity decision tree depth $D_\oplus$ (while~\cite{HHLO23} refuted several additive-structure approaches to polylogarithmic parity trees, and Zhang~\cite{Zha26} obtained $O(4^d(1+\log\|\widehat f\|_1))$ for bounded $\F_2$-degree $d\ge 2$). Once $G$ is non-abelian, higher-dimensional irreducible representations introduce vanishing trace domains, non-trivial tensor-product splittings, and exponential obstructions to Abelian reductions: on Grigorchuk-type $2$-groups of rank and nilpotency class $r=2^h$ ($h\ge 2$), every Abelian quotient collapses the sign and every Abelian subgroup has index at least $2^{r/4}$ (Theorem~\ref{thm:C}(c)).

This paper resolves the sub-polynomial group Log-Rank and algebraic Cayley Rank--Ramsey problems unconditionally for all finite and infinite groups, establishes a universal polynomial-rank equivalence reducing the still-open polylogarithmic conjecture for arbitrary groups to finite nilpotent groups, pinpoints groups as the exact algebraic threshold beyond which general matrices re-emerge in monoids and self-inverse loops, proves sharp representation-theoretic and extremal-polynomial engines governing the non-abelian folding barrier, and constructs lifting-free exact quadratic lower bounds across XOR, $\{0,1\}$-intersection set systems, unbounded-class non-abelian $2$-groups, and entanglement-assisted quantum communication.

\paragraph{Comparison with contemporaneous preprints.}
Several contemporaneous late-2026 preprints address adjacent scalar communication bounds. For general finite Boolean matrices of real rank $r$, Song and Zhang~\cite{SZ26} report $O(r^{1/3}\log^7(2r))$, and Luo~\cite{Luo26} reports an unstructured deterministic communication bound of $\exp(O(\sqrt{\log r\log\log r}))$ (which, via Proposition~\ref{prop:finite-quotient}, would give an asymptotically stronger unstructured communication bound also for finite-rank group signs). For finite Abelian sum functions of Fourier sparsity $s$, Green~\cite{Gre26} reports a deterministic protocol of cost $2^{O((\log_2(2+s))^{2/3})}$. All proofs in the present paper---including the complex polynomial-square estimates (Section~\ref{sec:poly-squares}), the varying-domain trace covering and cyclotomic packing (Section~\ref{sec:folding}), the optimal dimension-free nilpotent intertwiner theorem (Section~\ref{sec:intertwiners}), and the arbitrary-to-nilpotent group reductions (Section~\ref{sec:reductions})---are derived from scratch without invoking these preprints.

More importantly, an unstructured communication bound does not yield algebraic subgroup structure. Intersecting the monochromatic rectangles $X_i\times Y_i$ of an arbitrary depth-$D$ protocol with the diagonal partitions a finite loopless graph into at most $2^D$ unstructured independent sets (giving a proper $2^D$-coloring), at least one of which has size at least $|G|/2^D$ (and analogously for cliques via $A+I$), but produces neither monochromatic subgroups through prescribed points nor coset decision trees (Theorem~\ref{thm:A}), nor algebraic independent subgroups and proper right-coset colorings from $\rank_{\R} A$ (or clique subgroups from $\rank_{\R}(A+I)$) uniformly over finite and infinite groups (Corollary~\ref{cor:A1}). Likewise, a scalar communication bound does not imply the universal polynomial-rank equivalence across arbitrary, solvable, and nilpotent groups for the open polylogarithmic conjecture (Theorem~\ref{thm:B}), the exact-rank monoid and loop phase transition (Theorem~\ref{thm:monoid-loop}), the optimal dimension-free nilpotent intertwiner bound and sharp solvable dichotomy (Theorem~\ref{thm:C}), the complex polynomial-square bounds and exact local Gaussian equivalence (Theorem~\ref{thm:poly-squares}), or the lifting-free quadratic separations (Theorem~\ref{thm:D}).

On the lower-bound side, G\"o\"os, Pitassi, and Watson~\cite{GPW18} obtained $\Omega((\log r)^2/(\log\log r)^2)$ for general matrices by lifting, recently sharpened by Song~\cite{Son26} to $\Omega((\log r)^2/\log\log r)$ via alphabet-preserving lifting; on XOR matrices, Kushilevitz's iterated six-variable construction (reported by Nisan and Wigderson~\cite{NW95}) gave $\Omega((\log r)^{\log_3 6})$. In a contemporaneous preprint, Kintali~\cite{Kin26} uses Riemann--Roch spaces to construct explicit short-input Cayley graphs on $\F_p^{\Theta(n^2)}$ (including $p=2$) with $\Dcc=\Theta((\log r)^2)$. Independently and by an elementary direct test-matrix and directed-cycle inclusion--exclusion argument without lifting, Theorem~\ref{thm:D} establishes exact $\Theta((\log r)^2)$ separations with explicit constants simultaneously on XOR, on $\{0,1\}$-intersection set systems, and on period-free sign functions on non-abelian $2$-groups $D_{2^d}^m\times(\F_2^d)^m$ ($d=64m$, $m\ge 2$, nilpotency class $64m-1$), together with exact quadratic separations $\Dcc=\Theta((Q^*_{1/3})^2)$ against bounded-error quantum communication with prior entanglement and an explicit Artin--Schreier array family. For randomized communication, Fang, Hatami, Hatami, and Hosseini~\cite{FHHH26} show that constant-cost randomized XOR protocols can have tiny monochromatic rectangles and high sign-rank, underscoring the structural distinction between randomized and deterministic protocols; see also~\cite{HLS25} for signed rectangle rank and~\cite{BLS24,LWZ26} for the Rank--Ramsey problem.

\begin{table}[t]
\centering
\footnotesize
\caption{Summary of principal theorems relative to published and contemporaneous benchmarks.}
\label{tab:overview}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{6.8cm}@{}}
\toprule
Problem & Prior Benchmarks & Results Established Here \\
\midrule
Group communication \& coset trees & Published: $O(\sqrt r)$~\cite{ST25}. Dec.\ 2026 preprints: unstructured $\exp(O(\sqrt{\log r\log\log r}))$~\cite{Luo26}; finite Abelian $2^{O(L^{2/3})}$~\cite{Gre26}. & Unconditional coset trees \& pointed monochromatic subgroups $\max\{\Dcc,\ell_G(H)\}\le 2^{CL^{2/3}}$ for all finite/infinite groups ($C=115$ nilpotent, $363$ general; $538$ double-path for $\Dcc$ alone) (Theorem~\ref{thm:A}). \\
Cayley Rank--Ramsey & General Rank--Ramsey~\cite{BLS24}; triangle-free lifts~\cite{LWZ26}. & On loopless Cayley graphs uniformly over finite and infinite groups: algebraic independent subgroups and proper right-coset colorings from finite $\rank_{\R} A$, and clique subgroups from finite $\rank_{\R}(A+I)$ (Corollary~\ref{cor:A1}; lower bounds in Appendix~\ref{app:ramsey-lower}). \\
Group-class reductions \& algebraic boundary & General Log-Rank Conjecture open. & Universal polynomial-rank equivalence $N\leftrightarrow S\leftrightarrow U$ and $p_N\leftrightarrow p_S\leftrightarrow p_U$ (Theorem~\ref{thm:B}); exact real-rank embeddings on finite monoids (bits/signs) and finite self-inverse loops (signs; sharp $+2$ bit-rank increase for $r\ge 1$) (Appendix~\ref{app:algebraic}). \\
Representation intertwiners & Classical Clifford theory; Grigorchuk groups~\cite{Gri85}. & Order-optimal finite nilpotent $\log\iota(\infty)\le 12\log m+\log e$; sharp solvable-family jump $\Theta(m^{1/4}\log m)$ at $D_0\ge q^d$ ($q\ge 5$ prime, $d=q-1$); Grigorchuk $2^{r/4}$ Abelian subgroup-index barrier ($r=2^h$, $h\ge 2$) (Theorem~\ref{thm:C}). \\
Complex polynomial squares & Symmetric-tensor baseline $g_*(n)\le 4n^2$ (Proposition~\ref{prop:sym-baseline}). & $1.181956\,n-O(1)\le g_*(n)<2n^2+\tfrac{7}{2}n\log n-\tfrac{1}{2}n$ ($n\ge 100$) and exact local Gaussian-block infimum $(\pi/4)^n 2^{-g_*(n)}$ ($n\ge 1$) (Theorem~\ref{thm:poly-squares}). \\
Quadratic lower bounds & Kushilevitz $\log_3 6$~\cite{NW95}; lifting $\Omega((\log r)^2/\log\log r)$~\cite{GPW18,Son26}; explicit Abelian Cayley~\cite{Kin26}. & Elementary non-lifting $\Theta((\log r)^2)$ and $\Theta((Q^*_{1/3})^2)$ on XOR, $\{0,1\}$-set systems, period-free sign functions on $D_{2^d}^m\times(\F_2^d)^m$ ($m\ge 2$), and explicit Artin--Schreier arrays (Theorem~\ref{thm:D}). \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_architecture.pdf}
\caption{Global architecture of the paper: exact algebraic phase transition separating monoids and self-inverse loops from groups (Appendix~\ref{app:algebraic}); universal polynomial-rank reduction from arbitrary finite or infinite groups to finite nilpotent groups (Proposition~\ref{prop:finite-quotient} and Theorem~\ref{thm:B}); representation-theoretic and extremal-polynomial engines (Theorems~\ref{thm:C} and~\ref{thm:poly-squares}) driving the nilpotent folding engine (Section~\ref{sec:folding}) to yield Theorem~\ref{thm:A} and Corollary~\ref{cor:A1}; and the independent non-lifting quadratic separations of Theorem~\ref{thm:D}.}
\label{fig:architecture}
\end{figure}

For completeness, we recall the XOR transfer of Kushilevitz's six-variable function~\cite{NW95}. On $\{\infty\}\cup C_5$, take the sum of the six variables minus all unordered pair products, plus the ten triple products on $\{\infty,i,i+1\}$ and $C_5\setminus\{i,i+2\}$ ($i\in C_5$). Each point lies in five triples and each pair in two, so supports of sizes $4,5,6$ contain $2,5,10$ triples by inclusion--exclusion; the polynomial is Boolean, vanishes at $0$, and equals $1$ on unit vectors. Iterating $j$ times on disjoint blocks yields a function on $m=6^j$ bits; substituting $u_iv_i$ on $\F_2^{2m}$ gives an XOR sign function of sparsity at most $2^{O(3^j)}$. Restricting Alice to $(u,0)$ and Bob to $(0,v)$ requires separating disjoint supports from single-intersection pairs. Any rectangle avoiding single intersections contains at most $2^m$ disjoint pairs: projecting disjoint pairs with last bits $00,01,10$ to families $D_{00},D_{01},D_{10}$ on $m-1$ coordinates gives $D_{01}\cap D_{10}=\varnothing$ while both $D_{00}\cup D_{01}$ and $D_{00}\cup D_{10}$ lie in projected rectangles avoiding single intersections, whence induction from $m=0$ bounds the count by $2^m$. Covering $3^m$ disjoint pairs forces at least $(3/2)^m$ leaves, yielding $\Dcc=\Omega((\log r)^{\log_3 6})$.

\subsection{Global notation, conventions, and classical inputs}\label{sec:notation}

Throughout the paper write $\log=\log_2$, $\ln=\log_e$, $[n]=\{1,\dots,n\}$, and $C_n=\Z/n\Z$. Denote the group identity by $1$, the all-ones matrix by $J$, and the identity matrix by $I$. For nonempty sets $X,Y$ and a matrix $M$ over $\F\in\{\R,\C\}$, define
\[
\rank_{\F} M = \sup_{\substack{I_0\subseteq X,\ J_0\subseteq Y\\ I_0,J_0\text{ finite}}} \rank_{\F} M[I_0,J_0].
\]
Ordinary matrix rank over $\R$ and $\C$ agrees on real matrices by minors. Replacing a $\{0,1\}$ matrix $A$ by the $\{-1,1\}$ matrix $J-2A$ changes rank by at most $1$ and preserves communication cost; numerical ranks always refer to the stated encoding.

For a sign function $f:G\to\{-1,1\}$ and an integer $r\ge\rank_{\R}M_f\ge 1$, set $L=\lceil\log(2r)\rceil$. For a subset $S\subseteq G$ with adjacency matrix $A(x,y)=\1_S(xy^{-1})$ of rank at most an integer $r\ge 0$, set $L_+=\lceil\log(2(r+1))\rceil$. Throughout we fix
\[
\gamma = 1+\log_9\bigl(48\cdot 24^{1/3}\bigr)\in\left(\frac{81}{25},\frac{13}{4}\right),
\qquad
R_i = \bigl\lfloor r^{1+2i\gamma}\bigr\rfloor \quad (i=1,2).
\]
Pointwise logarithmic bounds at positive rank use $\log(2r)$ ($r\ge 1$); expressions in $\log r$ for growing rank are asymptotic. Rank-zero matrices are identically zero and cost zero communication, so they are handled separately before taking logarithms.

Write $\Dcc(M)$ for the minimum worst-case depth of a deterministic binary communication protocol in which \emph{both} parties output the value of $M(x,y)$ (local computation is unrestricted; each transcript defines a monochromatic rectangle). Write $D_B$ for receiver-only (Bob-only) output cost, $Q^*_{1/3}$ for worst-case qubit cost with input-independent prior entanglement, fixed alternating message schedule, and error probability at most $1/3$ on every input, and $D_\oplus$ for deterministic parity decision tree depth on $\F_2^n$. A nonconstant rank-one sign character requires exactly $2$ bits for common output (exchanging both local signs suffices, and the $2\times 2$ checkerboard requires four monochromatic leaves).

Let $N(r)$, $S(r)$, and $U(r)$ denote the suprema of $\Dcc(M_f)$ over all sign functions $f:G\to\{-1,1\}$ of rank at most $r$ on nilpotent, solvable, and arbitrary groups $G$, respectively. For $H\le G$ set $\ell_G(H)=\lceil\log[G:H]\rceil$ (infinite if $[G:H]=\infty$) and define the pointed monochromatic subgroup cost
\[
p(f,a) = \min\bigl\{\ell_G(H) : H\le G,\ f(ah)=f(a)\text{ for all }h\in H\bigr\}.
\]
Let $p_N(r)$, $p_S(r)$, and $p_U(r)$ be the suprema of $p(f,a)$ over $G,f,a$ at rank at most $r$ in the nilpotent, solvable, and arbitrary group classes, and let $c_U(r)=\sup_{G,f}\min_{a\in G}p(f,a)$ (similarly $c_N(r)$ and $c_S(r)$). Replacing $f(t)$ by $f(at)$ permutes rows and moves any prescribed point $a$ to $1$.

For a finite group $F$, let $\Irr(F)$ denote a complete set of inequivalent irreducible complex unitary representations of $F$, put $d_Y=\dim V_Y$, $X(F)=\Hom(F,\C^\times)$, and $L(Y)=\{\lambda\in X(F):\lambda\otimes Y\simeq Y\}$. Under the uniform probability measure on a finite group $G$, expand $f=\sum_{\rho\in\Irr(G)} f_\rho$ with $f_\rho(g)=\Tr(A_\rho\rho(g))$, $a_\rho=\|f_\rho\|_2=\|A_\rho\|_{\HS}/\sqrt{d_\rho}$, and potential $\Phi_G(f)=\sum_{\rho} d_\rho^2 a_\rho$. Active types have $a_\rho>0$, and the regular representation yields $\rank M_f=\sum_\rho d_\rho\rank A_\rho$ (in the Abelian case this equals Fourier sparsity $s(f)=|\{\rho:a_\rho>0\}|$).

For a nonzero complex polynomial $P$ in any finite number of commuting variables, let $\|P\|_1$ denote the sum of absolute values of its collected coefficients, and define
\[
R(P) = \frac{\|P^2\|_1}{\|P\|_1^2},
\qquad
g_*(n) = -\log\inf_{0\ne P,\ \deg P\le n} R(P).
\]
Homogenizing $P$ to total degree $n$ with one new variable preserves both $\|P\|_1$ and $\|P^2\|_1$, since each exponent vector uniquely determines the auxiliary exponent in the square.

\paragraph{Classical structural inputs and companion verification.}
All proofs in this paper rely solely on standard published mathematics: finite-group representation theory, finite Abelian duality, cyclotomic integer rings and the product formula, basic information and probability inequalities, Markov's polynomial inequality, the Classification of Finite Simple Groups (CFSG) and Schreier's theorem on the solvability of outer automorphism groups~\cite{GLS94}, Chevalley and twisted Lie-type root-subgroup constructions, exceptional isogenies, and order formulas~\cite{Car72,Ste68a,Ste68b}, small derived and sporadic group orders~\cite{CCNPW85}, the automorphism group of $A_n$ ($n\ge 8$), and the Coxeter presentation of symmetric groups. Section~\ref{sec:reductions} derives the required quantitative P\'alfy--Wolf bounds and cross-characteristic projective degree bounds internally, and Appendix~\ref{app:algebraic} reproves Mann's root-of-unity lemma~\cite{Man65}. An accompanying self-contained, deterministic Python verification suite independently certifies all finite rational, dyadic, finite-group, and Sidon/Artin--Schreier calculations used in Sections~\ref{sec:intertwiners}--\ref{sec:lower-bounds} and Appendices~\ref{app:algebraic}--\ref{app:int-certs}.

\subsection{Statements of main results}\label{sec:main-results}

\begin{mtheorem}[Unconditional sub-polynomial coset trees and pointed subgroups]\label{thm:A}
Let $G$ be any finite or infinite group, and let $f:G\to\{-1,1\}$ have Cayley rank $\rank_{\R}M_f\le r$ ($r\ge 1$). Write $L=\lceil\log(2r)\rceil$. For every $a\in G$ there exists a subgroup $H\le G$ such that
\begin{equation}\label{eq:thmA}
f|_{aH}\equiv f(a),
\qquad
\max\bigl\{\Dcc(M_f),\,\ell_G(H)\bigr\}\le 2^{C L^{2/3}},
\qquad
C=\begin{cases}
115 & \text{if } G\text{ is nilpotent},\\
363 & \text{in general}.
\end{cases}
\end{equation}
Both the nilpotent ($C=115$) and general ($C=363$) bounds are witnessed by coset decision trees of worst-path cost at most $2^{CL^{2/3}}$ (Section~\ref{sec:folding}, Theorem~\ref{thm:nilpotent-bound}, and Section~\ref{sec:solv-pointed}, \eqref{eq:coset-tree-general}; for $1\le L\le C^3$, a single query to the right-translation stabilizer of $f$ has cost at most $r\le 2^{L-1}$). An independent two-path reduction yields $C=540$ for $\Dcc(M_f)$ alone, sharpened to $C=538$ by integer parameter choices.
\end{mtheorem}

\begin{mcorollary}[All-groups Cayley Rank--Ramsey]\label{cor:A1}
Let $G$ be any finite or infinite group and $S\subseteq G$ have adjacency matrix $A(x,y)=\1_S(xy^{-1})$ of real rank at most $r\ge 0$. Set $L_+=\lceil\log(2(r+1))\rceil$. There exists a subgroup $H\le G$ satisfying
\[
\ell_G(H)\le 2^{C L_+^{2/3}},
\qquad
A(x,y)=\1_S(1)\quad\text{for all }x,y\in Hg\text{ and }g\in G,
\]
with $C$ as in Theorem~\ref{thm:A}. If $1\notin S$, then $H$ is an independent subgroup and its right cosets form a proper coloring (also for directed Cayley graphs, without requiring normality). On finite loopless undirected Cayley graphs, setting $T_C(t)=2^{2^{C\lceil\log(2(t+1))\rceil^{2/3}}}$, the independence and clique numbers satisfy
\[
\alpha\ge \frac{|G|}{T_C(\rank A)},
\qquad
\omega_{\mathrm{cl}}\ge \frac{|G|}{T_C(\rank(A+I))}.
\]
\end{mcorollary}

\begin{proof}[Proof of Corollary~\ref{cor:A1} from Theorem~\ref{thm:A}]
Apply Theorem~\ref{thm:A} at $a=1$ to $f=1-2\1_S$, whose Cayley matrix $J-2A$ has rank at most $r+1$ (at $r=0$ take $H=G$). Since $(h_1g)(h_2g)^{-1}=h_1h_2^{-1}\in H$, every right coset $Hg$ is monochromatic; replacing $S$ by $S\cup\{1\}$ gives the clique bound.

Two boundary examples show that neither the log-index scale nor non-normality can be strengthened uniformly. On the cyclic group $C_p$ ($p\ge 5$ prime), the cycle has nonzero eigenvalues $2\cos(2\pi j/p)$ and hence rank $p$, yet only the trivial subgroup is independent, excluding $[G:H]\le 2^{O(L_+^{2/3})}$. On the alternating group $A_n$ ($n\ge 5$), let $S=\{g\in A_n:g(1)\ne 1\}$; adjacency means $x^{-1}(1)\ne y^{-1}(1)$, giving rank $n$ via $J_n-I_n$, and the point stabilizer is independent of index $n$, whereas by simplicity the only normal independent subgroup is trivial with log-index $\log(n!/2)=\Theta(n\log n)\gg 2^{C\lceil\log(2(n+1))\rceil^{2/3}}$.
\end{proof}

\begin{mtheorem}[Universal polynomial-rank equivalence across group classes]\label{thm:B}
For every integer $r\ge 1$, with $L=\lceil\log(2r)\rceil$, $\gamma=1+\log_9(48\cdot 24^{1/3})$, and $R_i=\lfloor r^{1+2i\gamma}\rfloor$,
\begin{equation}\label{eq:thmB}
\begin{aligned}
U(r) &\le 2^{48}L^{10} + 2^{35}L^7 S(r), & S(r) &\le N(R_2),\\
\max\{U(r),p_U(r)\} &\le 2^{50}L^{10}p_N(R_1), & p_S(r) &\le 2^{12}L^2 p_N(R_1).
\end{aligned}
\end{equation}
Together with the trivial inclusions $N(r)\le S(r)\le U(r)$ and $p_N(r)\le p_S(r)\le p_U(r)$, polylogarithmic bounds, $2^{O(L^\alpha)}$ bounds for every fixed $0<\alpha<1$, and $r^{o(1)}$ bounds transfer unconditionally among nilpotent, solvable, and arbitrary groups, separately for deterministic communication and for pointed monochromatic subgroups.
\end{mtheorem}

\begin{mtheorem}[Dimension-free nilpotent intertwiners, solvable dichotomy, and Abelian barriers]\label{thm:C}
Let $F$ be a finite group and $Y,Y'\in\Irr(F)$ with maximum degree $m=\max(d_Y,d_{Y'})$ and image-exponent least common multiple $e=\operatorname{lcm}(\exp Y(F),\exp Y'(F))$. For $1\le D_0\le\infty$, let $\iota(D_0)$ be the minimum index $[F:J]$ of a subgroup $J\le F$ such that for all $F$-modules $Z,Z'$ of degrees at most $D_0$ irreducible on $J$, both $Y\otimes Z$ and $Y'\otimes Z'$ are irreducible on $F$ and
\[
\Hom_F(Y\otimes Z,Y'\otimes Z')\subseteq\Hom_{\C}(V_Y,V_{Y'})\otimes\Hom_J(Z,Z').
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \emph{Nilpotent optimal linear bound.} If $F$ is finite nilpotent, then
\[
\log\iota(\infty)\le 6(\log d_Y+\log d_{Y'})+\log e\le 12\log m+\log e.
\]
This order is sharp: for independent powers of two $m\ge 2$ and $e\ge 4$, finite $2$-groups realize $\iota(1)=\iota(\infty)=m^2 e$.
\item \emph{Sharp solvable dichotomy.} For every finite solvable group $F$, $\log\iota(\infty)\le (d_Y+d_{Y'})(\log e+12)$ and $\log\iota(D_0)\le 26(1+\log m)^2(1+\log D_0)+\log e$. Conversely, for every prime $q\ge 5$, there exists a finite solvable group $F$ of derived length at most $3$ with $d=q-1$, $d_Y=d_{Y'}=m=d^2$, and $e=mq\le 2m^{3/2}$ satisfying
\[
\iota(D_0)=
\begin{cases}
1 & 1\le D_0<m,\\
2 & m\le D_0<q^d,\\
d\,q^{\lceil 2\sqrt{d}\rceil} & q^d\le D_0\le\infty,
\end{cases}
\]
so $\log\iota(D_0)=\log\iota(\infty)=\Theta(m^{1/4}\log m)$ for $D_0\ge q^d$, whereas $\iota(1)=1$.
\item \emph{Grigorchuk separation from Abelian reductions.} For every $r=2^h$ ($h\ge 2$), adjoining two reflections and diagonal signs to the depth-$h$ quotient of the first Grigorchuk group produces a finite $2$-group $G$ carrying a sign function $f:G\to\{-1,1\}$ (a coefficient of a faithful irreducible degree-$r$ representation) of exact Cayley rank $r$, nilpotency class $r$, derived length at least $1+\lceil h/2\rceil$, abelianization order at most $64$, minimum Abelian subgroup index at least $2^{r/4}$, and a central commutator element reversing every sign of $f$.
\end{enumerate}
\end{mtheorem}

\begin{mtheorem}[Exact non-lifting quadratic separations]\label{thm:D}
For every integer $m\ge 2$, there exist total, period-free sign functions $f$ on $\F_2^{128m^2}$ (XOR) and on the non-abelian $2$-group $G=D_{2^d}^m\times(\F_2^d)^m$ ($d=64m$, where $D_{2^d}$ has order $2^d$ and $G$ has nilpotency class $64m-1$, with $f$ separating conjugate elements), each admitting $\{0,1\}$-intersection set-system realizations, such that $r=\rank_{\R}M_f$ satisfies
\begin{equation}\label{eq:thmD}
64m\le\log r\le 194m,\qquad
10m^2\le\Dcc(M_f)\le 128m^2+1,\qquad
Q^*_{1/3}(M_f)=\Theta(m).
\end{equation}
In particular, $\Dcc(M_f)=\Theta((\log r)^2)=\Theta((Q^*_{1/3}(M_f))^2)$ without lifting, and on $\F_2^{128m^2}$ the Walsh sparsity $s(f)=r$ and parity decision tree depth satisfy $5m^2\le D_\oplus(f)\le 128m^2$ and $D_\oplus(f)=\Theta((\log s(f))^2)$. Moreover, an explicit derandomized Artin--Schreier array construction on $G\times\F_2^{2\ell_{\mathrm{arr}}2^d}$ ($\ell_{\mathrm{arr}}=2^{\lceil\log(8m)\rceil}$) achieves $64m\le\log r\le 258m$, $10m^2\le\Dcc(M_f)\le 256m^2+64m$, and $Q^*_{1/3}(M_f)=\Theta(m)$ with $O(m^2)$ random-access evaluation probes.
\end{mtheorem}

\paragraph{Organization of the paper.}
Section~\ref{sec:intertwiners} establishes the exact normal-kernel finite-quotient reduction for finite-rank, finite-alphabet Cayley functions on arbitrary groups (Proposition~\ref{prop:finite-quotient}) and proves Theorem~\ref{thm:C}. Section~\ref{sec:poly-squares} develops the analytic polynomial engine (Theorem~\ref{thm:poly-squares} and Corollary~\ref{cor:poly-interface}), improving the leading quadratic bound on $g_*(n)$ from $4n^2$ to $2n^2+\tfrac{7}{2}n\log n-\tfrac{1}{2}n$ ($n\ge 100$) and proving exact equivalence to the local Gaussian-block infimum $(\pi/4)^n 2^{-g_*(n)}$ ($n\ge 1$). Section~\ref{sec:folding} constructs the nilpotent folding engine and coset decision tree (Theorem~\ref{thm:nilpotent-bound}). Section~\ref{sec:reductions} derives the quantitative P\'alfy--Wolf and cross-characteristic projective degree bounds, proves the solvable and non-abelian simple reductions together with the thirteen-batch $A_8$ local-to-global central-extension lifting lemma, and completes Theorem~\ref{thm:B} and Corollary~\ref{cor:A1}. Section~\ref{sec:lower-bounds} proves Theorem~\ref{thm:D} by direct test-matrix rank and directed-cycle inclusion--exclusion.

Four appendices supply strong structural and computational support: Appendix~\ref{app:algebraic} proves the exact algebraic phase transition on monoids and self-inverse loops (Theorem~\ref{thm:monoid-loop}), extensions to finite alphabets, homogeneous spaces, and projective $2$-cocycles (Corollary~\ref{cor:cayley-ext}), and the $4n^2$ symmetric-tensor baseline (Proposition~\ref{prop:sym-baseline}); Appendix~\ref{app:poly-certs} gives the finite-degree ($4\le n\le 99$) and $168$-interval bivariate rational certificates for Theorem~\ref{thm:poly-squares}; Appendix~\ref{app:int-certs} supplies the integer Newton-quadrant and affine/dyadic infinite-tail certificates closing $C=115,363,540,538$ in Theorem~\ref{thm:A}; and Appendix~\ref{app:ramsey-lower} proves exact Cayley Rank--Ramsey independent-subgroup lower bounds on symmetric short tables and an explicit iterated Kushilevitz XOR family.

\section{Finite quotients, dimension-free intertwiners, and Abelian obstructions}\label{sec:intertwiners}

This section establishes the structural foundations underlying our group reductions and nilpotent folding engine. We first show that every finite-rank, finite-alphabet Cayley matrix on an arbitrary infinite group factors exactly through a finite quotient without changing rank or communication complexity (Proposition~\ref{prop:finite-quotient}). We then prove Theorem~\ref{thm:C}: optimal linear dimension-free intertwiner subgroups for finite nilpotent groups (Section~\ref{sec:nilpotent-intertwiner}), auxiliary-bounded solvable intertwiners (Section~\ref{sec:solvable-bounds}), the sharp solvable dichotomy at unbounded auxiliary degree (Section~\ref{sec:solvable-dichotomy}), and the quantitative separation from Abelian subgroups and quotients built from the first Grigorchuk group (Section~\ref{sec:grigorchuk}).

\subsection{Exact normal-kernel reduction for infinite groups}\label{sec:finite-quotient}

\begin{proposition}[Exact normal-kernel reduction]\label{prop:finite-quotient}
Let $G$ be any group, let $\Sigma \subset \F$ be a finite alphabet of size $k \ge 1$ over $\F = \R$ or $\C$, and let $f \colon G \to \Sigma$ have finite Cayley rank $d = \rank_{\F} M_f$. Then
\[
  N = \{h \in G : f(xhy) = f(xy)\ \text{for every } x, y \in G\} \trianglelefteq G,
  \qquad [G:N] \le k^{d^2},
\]
and $N$ is the largest normal subgroup of $G$ modulo which $f$ factors. Writing $q \colon G \to Q = G/N$ for the quotient homomorphism and $f = \bar{f} \circ q$, one has
\[
  \rank_{\F} M_{\bar{f}} = d,
  \qquad \mathcal{C}(M_{\bar{f}}) = \mathcal{C}(M_f)
\]
for deterministic, private- or public-coin randomized, and quantum communication with or without prior entanglement, at any fixed worst-case error tolerance and with the same direction and output convention.
\end{proposition}

\begin{proof}
Suppose first that $d > 0$. For any matrix $M$ of finite positive rank $d$, choose a nonsingular $d \times d$ minor $B = M[I_0, J_0]$. Bordering $B$ with an arbitrary row $x$ and column $y$ produces a singular $(d+1)\times(d+1)$ submatrix, whose Schur complement yields
\[
  M(x,y) = M[x, J_0] B^{-1} M[I_0, y].
\]
This identity remains valid when $x \in I_0$ or $y \in J_0$ by direct substitution. Consequently, the columns indexed by $J_0$ form a basis of the column space, evaluation on $I_0$ is injective on that space, and the dual statement holds for rows. In particular, over a $k$-letter alphabet $M$ has at most $k^d$ distinct rows and at most $k^d$ distinct columns.

Apply this factorization to $M_f$ after inverting the column labels, so that the columns are the translates $c_y(x) = f(xy)$. On their linear span $V$, define right translation operators $R_g v(x) = v(xg)$ for $g \in G$. Then $R_g c_y = c_{gy}$, $R_g R_h = R_{gh}$, and $R_{g^{-1}} = R_g^{-1}$. Testing $R_g$ on all spanning columns $c_y$ shows that $N = \ker R$, so $N \trianglelefteq G$. With respect to the basis $(c_{y_j})_{j=1}^d$ determined by $J_0 = \{y_1,\ldots,y_d\}$ and $I_0 = \{x_1,\ldots,x_d\}$, the matrix of $R_g$ is
\[
  B^{-1} \bigl(f(x_i g y_j)\bigr)_{i,j=1}^d.
\]
Since each entry $f(x_i g y_j)$ lies in $\Sigma$, there are at most $k^{d^2}$ such matrices, proving $[G:N] \le k^{d^2}$. Taking $y = 1$ shows that $f$ factors through $q \colon G \to G/N$. Conversely, if $K \trianglelefteq G$ is any normal subgroup through which $f$ factors, then for $h \in K$ and arbitrary $x, y \in G$ we have $xhy = (xy)(y^{-1}hy)$ with $y^{-1}hy \in K$, whence $f(xhy) = f(xy)$ and therefore $K \le N$.

Pulling back $M_{\bar{f}}$ along $q$ on both inputs merely repeats rows and columns, while choosing any set-theoretic section of $q$ recovers $M_{\bar{f}}$ as a submatrix of $M_f$. Hence $\rank_{\F} M_{\bar{f}} = \rank_{\F} M_f = d$. Because both $q$ and a section are applied locally by each player without communication, every protocol for one matrix induces a protocol for the other with identical cost and identical output distribution on corresponding input pairs; in the presence of prior entanglement, each player simply selects the local operations associated with the substituted input on the unchanged shared state. Taking worst cases and infima yields $\mathcal{C}(M_{\bar{f}}) = \mathcal{C}(M_f)$ in all stated models. (The same argument applies to any two surjections admitting sections.)

Finally, rank $d = 0$ forces $f \equiv 0$ and $N = G$, with zero communication cost. At rank $d = 1$, right translation acts by a scalar character $R_g f = \chi(g) f$, so $f(g) = f(1)\chi(g)$ with $f(1) \ne 0$, $N = \ker\chi$, and $\chi(G)$ cyclic of order at most $k$. For nonconstant sign-valued characters, exchanging the two local signs costs $2$ bits while the $2\times 2$ checkerboard restriction requires four monochromatic leaves, so common-output deterministic cost is exactly $2$. Rank-one $\{0,1\}$-valued functions are constantly $1$, and constant functions have zero cost.
\end{proof}

Under the quotient map $q \colon G \to G/N$, monochromatic cosets lift with unchanged index and project with no greater index, while nilpotency and solvability descend to quotients. Thus finite groups yield the same suprema $N(r), S(r), U(r)$ and $p_N(r), p_S(r), p_U(r), c_U(r)$ as arbitrary groups. Moreover, counting distinct rows gives $U(r) \le r+1$ (send a row identifier and return the sign), and counting columns shows that the right-translation stabilizer of $f(a\,\cdot)$ has index at most $2^r$, giving $p_U(r) \le r$. Finiteness of $\Sigma$ is essential: on $\Z$, the function $f(x) = 2^x$ has Cayley rank $1$ yet takes infinitely many values at $y = 0$.

\subsection{Optimal linear dimension-free nilpotent intertwiners}\label{sec:nilpotent-intertwiner}

We now turn to Theorem~\ref{thm:C}(a): for any finite nilpotent group $F$ and any two irreducible complex representations $Y, Y' \in \Irr(F)$, a single subgroup $J \le F$ of index at most $e(d_Y d_{Y'})^6$ controls intertwiners uniformly across all auxiliary degrees. Throughout Section~\ref{sec:intertwiners}, write $d_R = \dim V_R$ and $\log = \log_2$, and set
\[
  m = \max(d_Y, d_{Y'}),
  \qquad e = \operatorname{lcm}(\exp Y(F), \exp Y'(F)).
\]
For any finite group $F$ and any cap $1 \le D_0 \le \infty$, we call a subgroup $J \le F$ \emph{admissible} (at cap $D_0$ for $Y, Y'$) if for all complex $F$-modules $Z, Z'$ of degrees at most $D_0$ whose restrictions to $J$ are irreducible (the \emph{auxiliaries}), the tensor products $Y \otimes Z$ and $Y' \otimes Z'$ are irreducible on $F$ and satisfy
\begin{equation}\label{eq:intertwiner-def}
  \Hom_F(Y \otimes Z, Y' \otimes Z')
  \subseteq \Hom_{\C}(V_Y, V_{Y'}) \otimes \Hom_J(Z, Z').
\end{equation}
Let $\iota_{Y,Y'}(D_0) = \iota(D_0)$ denote the minimum index $[F:J]$ of an admissible subgroup $J \le F$. At $D_0 = \infty$, a single subgroup $J$ serves all auxiliary degrees simultaneously; shrinking $J$ strengthens the irreducibility hypothesis on auxiliaries while enlarging the right-hand side of~\eqref{eq:intertwiner-def}.

Every finite-dimensional complex representation of a finite group is unitarizable by averaging an inner product. By complete reducibility and Schur's lemma, irreducibility is equivalent to having a scalar commutant, and averaging conjugation gives $\dim \End_F(R) = \E_F|\chi_R|^2$ for any representation $R$ with character $\chi_R$.

\paragraph{Proof strategy.}
By Sylow factorization of finite nilpotent groups, it suffices to handle a finite $p$-group $F$ through a recursive descent on normal subgroups $N \trianglelefteq A$ equipped with at most two conjugation $A$-orbits of irreducible targets, partitioning each level into blocks sharing the same self-twist subgroup $L(a)$ and passing on each nonlinear block to $K = L(a)^\perp$, where every member of the block splits. Two annihilation lemmas using the nilpotent ideal $I = (p, g-1 : g \in P)$ of $(\Z/p^b)[P]$ control both cross-block matching of self-twist subgroups (Lemma~\ref{lem:stable-flag}) and $N$-invariance of twist labels between constituents (Lemma~\ref{lem:orbit-edge}), forcing diagonal irreducibility and pure-tensor factorization for all auxiliaries irreducible on $J_N$. Tracking the orbit potential $6\log_p d_a - \ell(L(a)) + t$ telescopes the intersection indices across the recursion tree with at most one global cross-orbit unit, and intersecting at the root with $\ker t_0$ (adding at most $\log_p e$) yields the linear logarithmic bound~\eqref{eq:nilp-index}.

\begin{lemma}[Group-ring nilpotency and left/right annihilation in $p$-groups]\label{lem:group-ring-nilp}
Let a finite $p$-group $P$ act on a finite abelian group $X$ annihilated by $p^b$. In the group ring $R = (\Z/p^b)[P]$, the two-sided ideal $I = (p, g-1 : g \in P)$ is nilpotent. Consequently, for every nonzero $P$-stable subgroup $D \le X$, there exist $j \ge 0$ and $\theta \in I^j$ such that $\theta D \ne 0$ and
\begin{equation}\label{eq:annihilator}
  p\theta D = (g-1)\theta D = \theta(g-1)D = 0 \qquad (g \in P).
\end{equation}
\end{lemma}

\begin{proof}
In any nonzero finite $R$-module, counting $P$-orbits of $p$-torsion elements modulo $p$ yields a nonzero $P$-fixed element of order $p$. Forming successive quotients by such fixed lines produces a composition flag with trivial order-$p$ factors, each lowered by $I$. Applying this to $R$ itself, whose flag length is $s = \log_p|R| = b|P|$, gives $I^s R = 0$ and hence $I^s = 0$. Now maximize $j$ subject to $I^j D \ne 0$ and pick $\theta \in I^j$ with $\theta D \ne 0$. Since $p\theta$, $(g-1)\theta$, and $\theta(g-1)$ all lie in $I^{j+1}$, they annihilate $D$.
\end{proof}

Throughout the $p$-group argument in this subsection, we write $\ell(X) = \log_p|X|$ for the base-$p$ logarithm of the order of a finite $p$-group $X$, reserving $\ell_G(H) = \lceil\log[G:H]\rceil$ exclusively for the rounded binary log-index. On a $P$-set consisting of at most two $P$-orbits, any strictly coarsening chain of $P$-invariant equivalence relations passing from $u_i$ to $v_i$ classes within orbit $i$ has at most $\sum_i \log_p(u_i/v_i)$ strict steps, plus at most one step if a first connection between the two orbits occurs. Indeed, within a single orbit transitivity forces the number of classes to drop by a factor of at least $p$ at each strict coarsening, and once the two orbits are connected every class meets both orbits. For general finite groups the same argument gives the corresponding bound in base $2$ by equal fiber sizes.

\begin{lemma}[Stable-flag separation]\label{lem:stable-flag}
Let a finite $p$-group $P$ act on a finite abelian $p$-group $X$, and let $a \mapsto U_a \le X$ be a $P$-equivariant assignment on a $P$-set consisting of at most two $P$-orbits, with $l_i$ distinct subgroups of common order $p^{c_i}$ on orbit $i$. Then there exists a subgroup $S \le X[p]^P$ such that
\[
  \ell(S) \le \sum_i (c_i + \log_p l_i) + \epsilon,
\]
and for every $P$-stable subgroup $M \le X$ with $M \cap S = 0$,
\[
  U_a + M = U_b + M \implies U_a = U_b.
\]
Here $\epsilon = 1$ if there are two orbits whose subgroup images are disjoint, and $\epsilon = 0$ otherwise.
\end{lemma}

\begin{proof}
Initialize $T = X$ and $S = 0$. Write $a \sim b$ for the $P$-invariant equivalence relation $U_a + T = U_b + T$, and set
\[
  D = \langle x - y \in T : a \sim b,\ x \in U_a,\ y \in U_b \rangle.
\]
Replacing $T$ by the $P$-stable subgroup $D \le T$ preserves both the relation $a \sim b$ (in both directions) and the intersections $U_a \cap T$ (allowing $a = b$). If $D = 0$, we terminate. Otherwise, Lemma~\ref{lem:group-ring-nilp} produces $\theta \in I^j$ satisfying~\eqref{eq:annihilator} with $\theta D \ne 0$, so $T' = D \cap \ker\theta$ is a strictly smaller $P$-stable subgroup of $D$.

Add $B = \sum_a \theta(U_a \cap D)$ to $S$. By~\eqref{eq:annihilator}, the summands $\theta(U_a \cap D)$ are constant on each $P$-orbit, so enlarging $S$ by $B$ adds at most $\sum_i [\ell(U_{a_i} \cap T) - \ell(U_{a_i} \cap T')]$ to $\ell(S)$, where $a_i$ is a representative of orbit $i$. For any pair $a, b$ in a current equivalence class $C$, set $V_C = (U_a + D)/D$ and define
\[
  \delta_{ab}(v) = \theta(x - y) + B \in \theta D / B
  \qquad (x \in U_a,\ y \in U_b,\ x + D = y + D = v \in V_C).
\]
Different lifts $x, y$ change $x - y$ by an element of $(U_a \cap D) + (U_b \cap D)$, whose image under $\theta$ lies in $B$, so $\delta_{ab}$ is well defined. Choosing sums and common intermediate lifts shows that $\delta_{ab}$ is a homomorphism satisfying $\delta_{ab} + \delta_{bc} = \delta_{ac}$, and~\eqref{eq:annihilator} gives $\delta_{ga,gb}(gv) = \delta_{ab}(v)$ for all $g \in P$.

Process the $P$-orbits of current classes one at a time, leaving the working equivalence relation unchanged on all other orbits. For a chosen representative class $C$, Lemma~\ref{lem:group-ring-nilp} supplies a flag $0 = V_0 < V_1 < \cdots < V_s = V_C$ stable under the stabilizer of $C$ with trivial order-$p$ quotients $V_j / V_{j-1}$. Choose $v_j \in V_j$ generating $V_j / V_{j-1}$, and transport both the flag and the generators $v_j$ by $P$ to every class in the orbit of $C$. Because the stabilizer acts trivially on each factor $V_j / V_{j-1}$, the transported flags are well defined and each transported lift $v_j$ is well defined modulo $V_{j-1}$.

At stage $j$ ($1 \le j \le s$), refine the working equivalence relation synchronously on the selected class orbit by retaining precisely those pairs $(a, b)$ with $\delta_{ab}|_{V_j} = 0$. The cocycle and equivariance identities above ensure that this yields a $P$-invariant equivalence relation. On every pair $(a, b)$ from the preceding stage, $\delta_{ab}$ annihilates $V_{j-1}$, so its value on the transported generator $v_j$ is independent of the choice of lift. Pick a basis for the $\F_p$-span in $\theta D / B$ of all values $\delta_{ab}(v_j)$ over preceding-stage pairs $(a, b)$ in this class orbit, lift these basis elements to $\theta D$, and add them to $S$.

To bound the number of added basis vectors, reverse stage $j$ from the refined relation back to the preceding one by adjoining missing $P$-orbits of pairs one at a time and taking the equivalence closure inside the preceding relation. Pairs in the refined relation evaluate to $0$. Each adjoined $P$-orbit contributes at most one $\F_p$-direction, since $\delta_{ga,gb}$ agrees with $\delta_{ab}$ on $V_j/V_{j-1}$, reversing a pair negates its value, and values add along paths within the same old class. Equivalence closure therefore introduces no additional directions, so the dimension added to $S$ is bounded by the number of strict coarsenings in the reversed stage.

Once all class orbits have been processed, any pair matching modulo $T'$ has lifts $x \in U_a, y \in U_b$ with $x - y \in D \cap \ker\theta$, so all tested maps $\delta_{ab}$ vanish on that pair. We may therefore refine further to the relation of matching modulo $T'$ at zero additional cost (even if this step is strict) and iterate with $T'$ in place of $T$. Concatenating all steps produces a single refinement chain from the universal relation to subgroup equality at $D = 0$. Reversing the chain starts with $l_i$ classes on orbit $i$ and ends with one class; a first merger between the two orbits can occur only if their subgroup images were disjoint. The coarsening count thus bounds the total basis additions by $\sum_i \log_p l_i + \epsilon$, while the additions from $B$ telescope across iterations to at most $\sum_i c_i$. Every generator added to $S$ lies in $\theta D \subseteq X[p]^P$ by~\eqref{eq:annihilator}.

Finally, suppose $M \le X$ is $P$-stable with $M \cap S = 0$ and $U_a + M = U_b + M$. We preserve inductively the two conditions $a \sim b$ and $(U_a - U_b) \cap M \le T$, which hold trivially when $T = X$. Since $(U_a - U_b) \cap M \le D$, every $v \in V_C$ admits lifts $x \in U_a, y \in U_b$ with $x - y \in M$ (obtained by matching $x$ modulo $M$). If $\delta_{ab}$ failed to vanish, let $j$ be the first stage at which $\delta_{ab}|_{V_j} \ne 0$; then $\delta_{ab}(v_j) \ne 0$, so for matched lifts the nonzero element $\theta(x - y)$ lies both in $S$ (the chosen lifted span plus $B$) and in $M$ (by $P$-stability of $M$), contradicting $M \cap S = 0$. Hence $\delta_{ab} = 0$, so for matched lifts we have $\theta(x - y) \in M \cap B = 0$, giving $x - y \in T'$. This maintains both $U_a + T' = U_b + T'$ and $(U_a - U_b) \cap M \le T'$, and at $D = 0$ forces $U_a = U_b$.
\end{proof}

\begin{lemma}[Labeled-edge annihilation]\label{lem:orbit-edge}
Let $N \trianglelefteq P$ be finite $p$-groups with $P$ acting on a finite abelian $p$-group $X$. On a $P$-set consisting of at most two vertex orbits, let $\mathcal{E}_0 \subseteq \mathcal{E}$ be $P$-invariant systems of directed edges labeled by elements $t \in X$, both containing all zero-labeled loops and closed under edge reversal with label negation and path composition with label addition. Suppose that every label in $\mathcal{E}_0$ is $N$-fixed. Let $u_i$ and $v_i$ denote the numbers of connected components of $\mathcal{E}_0$ and $\mathcal{E}$, respectively, meeting orbit $i$, and let $p^{b_i}$ be the order of the loop label group at a vertex of orbit $i$ in $\mathcal{E}$. Then there exists $S' \le X[p]^P$ with
\[
  \ell(S') \le \sum_i \bigl(b_i + \log_p(u_i / v_i)\bigr) + \epsilon'
\]
such that every edge label $t$ of $\mathcal{E}$ that is $N$-fixed modulo a $P$-stable subgroup $M \le X$ with $M \cap S' = 0$ is $N$-fixed outright. Here $\epsilon' = 1$ if $\mathcal{E}$ connects the two vertex orbits while $\mathcal{E}_0$ does not, and $\epsilon' = 0$ otherwise.
\end{lemma}

\begin{proof}
That $t$ is $N$-fixed modulo $M$ means $\mathfrak{b}t \subseteq M$ for the two-sided ideal $\mathfrak{b} = (v - 1 : v \in N)$ in $R = (\Z/p^b)[P]$, where two-sidedness follows from $(v - 1)g = g(g^{-1}vg - 1)$ and $N \trianglelefteq P$. Begin with the current edge system equal to $\mathcal{E}$ and $S' = 0$, and let $D \le X$ be the subgroup generated by all current edge labels. If $\mathfrak{b}D = 0$, terminate. Otherwise, by Lemma~\ref{lem:group-ring-nilp}, maximize $i + j$ subject to $I^i \mathfrak{b} I^j D \ne 0$, and choose $\theta \in I^i \mathfrak{b} I^j$ with $\theta D \ne 0$. Increasing either $i$ or $j$ by $1$ shows that $\theta$ satisfies~\eqref{eq:annihilator}. Add $\theta D \le X[p]^P$ to $S'$ and pass to the subsystem of edges whose labels lie in $\ker\theta$. Since $\theta D \ne 0$, at least one edge is deleted, while $P$-invariance, reversal/composition closure, and containment of $\mathcal{E}_0$ (whose labels are killed by $\mathfrak{b}$) are all preserved. Moreover, any label $t$ with $\mathfrak{b}t \subseteq M$ satisfies $\theta t \in M \cap S' = 0$ because $I^j t$ is mapped by $\mathfrak{b}$ into $M$; hence all eligible labels survive to termination, where $\mathfrak{b}D = 0$ forces them to be $N$-fixed outright.

To bound $\ell(S')$, reverse each deletion step by adjoining missing $P$-orbits of edges one at a time and closing under reversal and composition. Previously retained labels map to $0$ under $\theta$, while~\eqref{eq:annihilator} implies that each adjoined edge orbit spans at most one $\F_p$-direction in $\theta D$ (and closure adds none). Furthermore, adjoining a new edge either merges two distinct connected components or, after subtracting an existing path between its endpoints, enlarges the loop label group at vertices in its orbit by a factor of at least $p$. The reversed chain begins at the terminal retained system (which contains $\mathcal{E}_0$, so has at most $u_i$ components meeting orbit $i$) and ends at $\mathcal{E}$ (with $v_i$ components and loop order $p^{b_i}$ on orbit $i$). Summing the component-coarsening steps, loop-growth steps, and at most one first cross-orbit connection $\epsilon'$ yields the claimed bound on $\ell(S')$.
\end{proof}

We now complete the proof of the upper bound in Theorem~\ref{thm:C}(a).

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:C}(a)]
We first carry out the recursion for a finite $p$-group, then combine Sylow factors. For any finite group $N$, write $X(N) = \Hom(N, \C^\times)$ additively (except when twisting representations) and set $L(a) = \{t \in X(N) : t \otimes a \simeq a\}$ for $a \in \Irr(N)$. By Schur's lemma, the self-twists in $L(a)$ correspond to linearly independent eigenlines for the conjugation action of $N$ on $\End(V_a)$, so $|L(a)| \le d_a^2$. For any subgroup $U \le X(N)$ with common kernel $U^\perp \le N$, averaging $\sum_{t \in U} t = |U|\mathbf{1}_{U^\perp}$ gives $[N : U^\perp] = |U|$, and orthogonality identifies $X(N/U^\perp) = U$. Moreover, if a complex $N$-module $R$ remains irreducible upon restriction to a subgroup of $U^\perp$, then
\begin{equation}\label{eq:self-twist-avoid}
  L(R|_N) \cap U = 0,
\end{equation}
because any intertwiner realizing a twist in $U$ commutes with $U^\perp$ and is therefore scalar, implementing only the trivial twist.

\paragraph{Recursion.}
For finite $p$-groups $N \trianglelefteq A$ and a union $\Omega \subseteq \Irr(N)$ of at most two $A$-conjugation orbits, we construct a subgroup $J_N \le N$ such that for all complex $A$-modules $Z, Z'$ whose restrictions to $J_N$ are irreducible, every $a \otimes Z|_N$ ($a \in \Omega$) is irreducible on $N$ and every nonzero $N$-intertwiner
\begin{equation}\label{eq:intertwiner-map}
  a \otimes Z|_N \to (\chi b) \otimes Z'|_N
  \qquad (a, b \in \Omega,\ \chi \in X(N))
\end{equation}
is a pure tensor. If every $a \in \Omega$ is linear ($\dim V_a = 1$), we simply take $J_N = N$, since the first tensor factor is one-dimensional.

Otherwise, set $U_a = L(a) \le X(N)$. Whenever $a \in \Omega$ is nonlinear, its image $B = a(N)$ is nonabelian, so by the class equation $Z(B/Z(B))$ contains a nontrivial element $x Z(B)$. Since $Z(B)$ acts by scalars on $V_a$, conjugation of $a(x)$ by $N$ multiplies $a(x)$ by a nontrivial linear character in $U_a$, showing $U_a \ne 0$. Partition $\Omega$ into blocks according to equality of the subgroups $U_a$. For a block $C$ with stabilizer $A_C \le A$ (note $N \le A_C$), let $K = U_a^\perp \trianglelefteq A_C$ be the common kernel for $a \in C$. By Clifford's theorem, the $q_a$ distinct irreducible constituents of $a|_K$ form a single $N$-orbit (each isotypic orbit sum is $N$-invariant), all of a common degree $d'_a$ and multiplicity $w_a$. The abelian quotient $N/K$ acts by conjugation on $\End_K(V_a)$ with eigenlines indexed precisely by $U_a$, whence
\begin{equation}\label{eq:clifford-params}
  d_a = q_a w_a d'_a,
  \qquad q_a w_a^2 = |U_a|,
  \qquad c_a + \log_p q_a = 2\log_p(d_a / d'_a),
  \qquad c_a = \ell(U_a).
\end{equation}
In particular, $q_a w_a \ge p$ whenever $a$ is nonlinear, so $d'_a \le d_a / p$.

Choose one representative block $C$ from each $A$-orbit of blocks and recurse on $K \trianglelefteq A_C$ with the set $\Omega_C \subseteq \Irr(K)$ of irreducible constituents of representations in $C$, obtaining $J_K \le K$. Each $A$-orbit of $\Omega$ meeting $C$ contributes a single $A_C$-orbit to $\Omega_C$ by transitivity of $N$ on constituents, since any element of $A$ carrying one member of $C$ to another preserves $U_a$ and thus lies in $A_C$ (two parent orbits may merge in $\Omega_C$). Linear blocks terminate immediately with $K = J_K = N$, and the strict degree drop $d'_a < d_a$ in~\eqref{eq:clifford-params} guarantees termination of the recursion.

Now apply Lemma~\ref{lem:stable-flag} to $P = A$, $X = X(N)$, and the assignment $a \mapsto U_a$ on $\Omega$, obtaining $S \le X(N)[p]^A$. For each representative block $C$, apply Lemma~\ref{lem:orbit-edge} with $P = A_C$, normal subgroup $N \trianglelefteq A_C$, $X = X(K)$, vertex set $\Omega_C$, full edge system $\mathcal{E}$ consisting of all labeled edges $c \xrightarrow{t} d$ with $c \simeq t d$ in $\Omega_C$, and initial system $\mathcal{E}_0$ generated under conjugation, reversal, and composition by the constituent matches arising from restrictions of $N$-equivalences $a \simeq \mu b$ ($a, b \in C$, $\mu \in X(N)$). Because $N \trianglelefteq A_C$, every translate of $\mu|_K$ is $N$-fixed, so all labels in $\mathcal{E}_0$ are $N$-fixed. Lemma~\ref{lem:orbit-edge} yields $S'_C \le X(K)[p]^{A_C}$. Define
\begin{equation}\label{eq:JN-def}
  J_N = S^\perp \cap \bigcap_{C\ \text{rep.}} \bigl(J_K \cap (S'_C)^\perp\bigr).
\end{equation}
Since $Z, Z'$ are $A$-modules, irreducibility on the (possibly nonnormal) intersection $J_N$ persists on every overgroup and on every $A$-conjugate via $Z(g)$. Consequently, the induction hypothesis for $Z|_{A_C}$ and $Z'|_{A_C}$ transports by $A$-conjugation to every block $C$, and~\eqref{eq:self-twist-avoid} ensures that the auxiliary self-twist subgroups $L(Z|_N)$ and $L(Z'|_N)$ avoid $S$ and meet every $U_a$ trivially.

\paragraph{Purity.}
Consider any nonzero $N$-intertwiner~\eqref{eq:intertwiner-map} with $a, b$ in the same block $C$, so $K = U_a^\perp = U_b^\perp$. Decompose the map into blocks between individual irreducible $K$-constituents $c$ of $a|_K$ and $d$ of $b|_K$. By the induction hypothesis applied on $K$ with $\chi|_K$, each nonzero block is a pure tensor $D \otimes V$. Comparing the two tensor factors yields a unique linear character $t \in X(K)$ such that
\begin{equation}\label{eq:factor-compare}
  D c(k) = t(k) d(k) D,
  \qquad V Z(k) = \chi(k) t(k)^{-1} Z'(k) V
  \qquad (k \in K).
\end{equation}
Composition makes the scalar $t(k)$ multiplicative in $k$. By irreducibility both $D$ and $V$ are isomorphisms, so $c \xrightarrow{t} d$ is an edge of $\mathcal{E}$. Conjugating the second relation in~\eqref{eq:factor-compare} by any $v \in N$ leaves $\chi|_K$ invariant (since $N$ acts trivially on $X(N)$) and shows that $t^v / t \in L(Z|_K)$. Because $L(Z|_K)$ is $A_C$-stable and avoids $S'_C$ by~\eqref{eq:self-twist-avoid}, Lemma~\ref{lem:orbit-edge} forces $t$ to be $N$-fixed.

For each such $N$-fixed character $t \in X(K)$, Schur's lemma implies that the second equation of~\eqref{eq:factor-compare} defines a one-dimensional space of maps $V$, which is $N$-stable by normality of $K$ and $N$-invariance of $\chi|_K$ and $t$. Distinct characters $t$ yield linearly independent lines in $\Hom_{\C}(V_Z, V_{Z'})$. Grouping all blocks sharing a common line therefore decomposes the original intertwiner into a sum of pure tensors, each of which separately intertwines the $N$-action.

Specialize first to $a = b$, $Z = Z'$, and $\chi = 1$. For any nonzero pure-tensor summand $A_0 \otimes B_0$ intertwining $a \otimes Z|_N$, comparing factors on $N$ yields inverse self-twists lying in $U_a \cap L(Z|_N) = 0$. Hence both $A_0$ and $B_0$ are scalar, establishing that $a \otimes Z|_N$ is irreducible on $N$. By Schur's lemma, any nonzero same-block map~\eqref{eq:intertwiner-map} can then have only a single nonzero pure-tensor summand. Taking $a = b$, $Z = Z'$, and arbitrary $\chi \in X(N)$ and comparing factors yields
\begin{equation}\label{eq:tensor-self-twist}
  L(a \otimes Z|_N) = U_a + L(Z|_N),
\end{equation}
the reverse inclusion being immediate from tensoring self-twists.

Now let~\eqref{eq:intertwiner-map} be nonzero for arbitrary $a, b \in \Omega$. Since both domain and codomain are irreducible on $N$, the map is an isomorphism, so~\eqref{eq:tensor-self-twist} gives $U_a + M = U_b + M'$ where $M = L(Z|_N)$ and $M' = L(Z'|_N)$. Because $U_a \cap M' = 0$, the subgroup $U_a$ injects into $(U_b + M')/M'$, giving $|U_a| \le |U_b|$; symmetrically $|U_b| \le |U_a|$. Since $U_b \subseteq U_a + M$ and both $U_a$ and $U_b$ meet $M$ trivially, comparing orders modulo $M$ gives $U_b + M = U_a + M$. As $M$ is $A$-stable and satisfies $M \cap S = 0$ by~\eqref{eq:self-twist-avoid}, Lemma~\ref{lem:stable-flag} forces $U_a = U_b$, so $a$ and $b$ lie in the same block. This completes the inductive proof of irreducibility and purity.

At the root $A = N = F$ with $\Omega = \{Y, Y'\}$, any nonzero $F$-intertwiner $Y \otimes Z \to Y' \otimes Z'$ is a pure tensor $D \otimes V$, giving $Y \simeq t Y'$ and the $F$-level analogue of~\eqref{eq:factor-compare} with $\chi = 1$. The set of all $t \in X(F)$ with $Y \simeq t Y'$, if nonempty, is a single coset $t_0 L(Y)$. Every character in $L(Y)$ restricts trivially to $J_F$ (as $J_F \le L(Y)^\perp$). Intersecting $J_F$ additionally with $\ker t_0$ adds at most $\log_p e$ to $\log_p[F:J]$, since evaluating $Y \simeq t_0 Y'$ on $g^e$ forces $t_0^e = 1$. On $J = J_F \cap \ker t_0$, the auxiliary factor $V$ commutes with $J$, establishing~\eqref{eq:intertwiner-def}.

\paragraph{Index.}
We bound $\log_p[F:J_F]$ using local base-$p$ logarithms at each node of the recursion tree. For each $A$-orbit $i$ in $\Omega$, put $s = \log_p d_a$, $c = c_a$, $f = \log_p q_a$, $l = \log_p l_i$ (the log number of blocks on orbit $i$), and let $t$ be the base-$p$ logarithm of the number of $X(N)$-twist classes in orbit $i$; primes denote the corresponding parameters on the child orbit. Assign to orbit $i$ the potential $B_i = 6s - c + t \ge 0$ (which vanishes on linear orbits, where $s = c = t = 0$). Since $X(N)$-twist classes refine the partition into blocks, transitivity assigns $p^{t-l}$ twist classes to each representative block. On a representative block, the inherited edge system $\mathcal{E}_0$ connects all constituents of a single twist class to the $p^f$ constituents of one representative of that class. Hence the child parameters in Lemma~\ref{lem:orbit-edge} satisfy $u_i \le p^{t - l + f}$, $v_i = p^{t'}$, and $b_i = c'$ (and this bound holds from either parent orbit if two orbits merge).

Subgroup intersection indices are submultiplicative via coset injection. Before intersecting inside $K$, charge $[N:K] = p^c$ once per representative block. Combining the $[N:K]$ charge, the Lemma~\ref{lem:stable-flag} separation cost $c + l$, the Lemma~\ref{lem:orbit-edge} edge-annihilation cost $c' + t - l + f - t'$, and the child budget $6s' - c' + t'$, the total within-orbit charge is
\[
  c + (c + l) + (c' + t - l + f - t') + (6s' - c' + t')
  = 6s' + 2c + f + t
  = 6s - c - 2f + t
  = B_i - 2f \le B_i,
\]
where the second equality uses $c + f = 2(s - s')$ from~\eqref{eq:clifford-params}. If two parent orbits merge into one child orbit, counting the child terms separately for both parents only relaxes the inequality since all duplicate terms are nonnegative.

Finally, we show that at most one extra $\log_p$-unit (coming from $\epsilon$ in Lemma~\ref{lem:stable-flag} or $\epsilon'$ in Lemma~\ref{lem:orbit-edge}) is incurred across the entire recursion tree. If the two orbits have disjoint subgroup images $U_a$, separation charges $\epsilon = 1$ and sends the two orbits into disjoint single-orbit subtrees, so no further cross-orbit unit can ever occur; each parent orbit enters only one representative block, and merged orbits never split. If the subgroup images intersect, then they coincide by equivariance, so both orbits share a single representative block and $\epsilon = 0$.

Suppose a first cross-orbit edge connection charges $\epsilon' = 1$ in Lemma~\ref{lem:orbit-edge}, supplying an edge $c \simeq t d$ between the two child orbits. Then for every $\lambda \in X(K)$, we have $\lambda c \simeq c$ if and only if $\lambda d \simeq d$, so $L(c) = L(d)$. Transporting this match to the next representative block with $K' = L(c)^\perp = L(d)^\perp$, restriction gives $c|_{K'} \simeq (t|_{K'}) d|_{K'}$, which links each constituent on one side to a constituent on the other via an edge labeled $t|_{K'}$ already present in the next initial system $\mathcal{E}_0$. Unless the orbits merge, this inherited cross-orbit edge persists at every subsequent level, preventing any further $\epsilon$ or $\epsilon'$ charge.

At the root $\Omega = \{Y, Y'\}$, each orbit is a singleton so $t = 0$, and at least one orbit has $c \ge 1$ unless both $Y$ and $Y'$ are linear (in which case no separation or edge tests are performed). Thus the single global unit is absorbed by the $-c$ term of the root potential, yielding $\log_p[F : J_F] \le 6(\log_p d_Y + \log_p d_{Y'})$, and intersecting with $\ker t_0$ gives $\log_p[F : J] \le 6(\log_p d_Y + \log_p d_{Y'}) + \log_p e$.

For a general finite nilpotent group $F = \prod_p F_p$, let $J = \prod_p J_p$ be the product of the Sylow solutions $J_p \le F_p$. Every irreducible representation of $F$ is an outer tensor product of irreducibles of the $F_p$, because the complementary factors preserve each isotypic component of one factor and act irreducibly on its multiplicity space. Hence every auxiliary $Z$ irreducible on $J$ factors as an outer tensor product whose local restrictions to each $J_p$ are irreducible. Averaging over $F$ factors over the Sylow components, preserving both irreducibility of $Y \otimes Z$ and $Y' \otimes Z'$ and the inclusion~\eqref{eq:intertwiner-def}. Restricting to each Sylow factor shows that the local pair exponent $e_p$ divides $e$, and conversely $\operatorname{lcm}_p e_p$ suffices because the Sylow images commute and generate $Y(F)$ and $Y'(F)$; thus the $e_p$ are powers of distinct primes with $\prod_p e_p = e$. Summing the binary logarithms over all primes $p$ yields
\begin{equation}\label{eq:nilp-index}
  \log[F : J] \le 6(\log d_Y + \log d_{Y'}) + \log e \le 12\log m + \log e. \qedhere
\end{equation}
\end{proof}

\begin{corollary}[Twisted pure-tensor property]\label{cor:nilp-intertwiner-use}
For the same subgroup $J \le F$ satisfying~\eqref{eq:nilp-index}, all complex $F$-modules $Z, Z'$ irreducible on $J$, and every linear character $\chi \in X(F)$, every nonzero map in $\Hom_F(Y \otimes Z, (\chi Y') \otimes Z')$ is a pure tensor.
\end{corollary}

\begin{proof}
Apply~\eqref{eq:intertwiner-def} with $\chi Z'$ in place of $Z'$. Since $\chi Z'$ remains irreducible on $J$, Schur's lemma gives $\dim \Hom_J(Z, \chi Z') \le 1$, so every element of $\Hom_{\C}(V_Y, V_{Y'}) \otimes \Hom_J(Z, \chi Z')$ is a pure tensor.
\end{proof}

\begin{remark}[Sharpness and non-multiplicativity]\label{rem:intertwiner-sharp}
The sharpness assertion of Theorem~\ref{thm:C}(a) is realized by direct products $P_s\times C_h$ of extraspecial $2$-groups with cyclic $2$-groups. On $\C^{\F_2^s}$ ($s \ge 1$), let $X_a$ translate coordinates by $a \in \F_2^s$ and let $Z_b$ multiply by $(-1)^{b \cdot x}$. The extraspecial $2$-group $P_s = \{\pm X_a Z_b\}$ acts irreducibly of degree $m = 2^s$ by distinct modulation weights and transitive translations. Its commutator pairing $b \cdot a' + b' \cdot a$ is nondegenerate, so $Z(P_s) = [P_s, P_s] = \{\pm I\}$, conjugation realizes all $m^2$ characters of $P_s / \{\pm I\}$ as self-twists of the natural representation $D$, and squares attain both signs. For any power of two $h \ge 4$, take $F = P_s \times C_h$, $Y = D \boxtimes 1$, and $Y' = D \boxtimes \eta$ with $\eta$ faithful, so $e = h$. Whenever $Y \simeq t Y'$, applying~\eqref{eq:intertwiner-def} to the one-dimensional auxiliaries $Z = 1, Z' = t$ forces $J \le \ker t$. These twists $t = \delta \boxtimes \eta^{-1}$ have common kernel $\{\pm I\} \times 1$ of index $m^2 e$. On this abelian subgroup only linear auxiliaries qualify, and any nonzero intertwiner forces their ratio to be such a twist $t$, so this kernel is admissible for all $D_0$. Thus $\iota(D_0) = m^2 e$ for every $1 \le D_0 \le \infty$, proving that~\eqref{eq:nilp-index} is optimal in order within a factor of $6$.

Nevertheless, $\iota(\infty)$ is not multiplicative under direct products. On $D_8 \times H_3$, take $Y = \chi \boxtimes T$ and $Y' = 1$, where $\chi \ne 1$ is a linear character of the dihedral group $D_8$ of order $8$ and $T$ is the degree-$3$ irreducible representation of the Heisenberg group $H_3 = \mathcal{H}(\F_3)$ of order $27$ (with the group law of Section~\ref{sec:solvable-dichotomy}). Locally on $D_8$, $\ker\chi$ of index $2$ is necessary and sufficient. Locally on $H_3$, the index-$3$ abelian subgroup $L = \{b = 0\}$ suffices because only linear auxiliaries qualify, whereas $H_3$ itself fails on $T^*$ because $T \otimes T^*$ contains the trivial line. On $D_8 \times L$, both local factors preserve irreducibility and the $H_3$-factor rules out cross-maps by degree, so $D_8 \times L$ is admissible of index $3$. Any subgroup of index strictly less than $3$ contains the $3$-Sylow subgroup $H_3$ by the coset action and therefore fails on $1 \boxtimes T^*$. Hence $\iota(\infty) = 3 < 2 \cdot 3$.
\end{remark}

\subsection{Fixed-parameter and auxiliary-bounded solvable intertwiners}\label{sec:solvable-bounds}

Before proving the sharp lower-bound dichotomy at $D_0 = \infty$, we establish three general upper bounds on $\iota(D_0)$: an elementary bound for arbitrary finite groups, the linear-in-degree bound $\log\iota(\infty) \le (d_Y + d_{Y'})(\log e + 12)$ for finite solvable groups (the upper bound of Theorem~\ref{thm:C}(b)), and a polylogarithmic bound in $m$ for finite solvable groups when the auxiliary degree cap $D_0$ is finite (Eq.~\eqref{eq:solvable-D0}).

For any finite group $F$, the subgroup $J = \ker Y \cap \ker Y'$ is admissible at $D_0 = \infty$: on $J$, the commutant of $Y \otimes Z$ is $\End(V_Y) \otimes I$, whose $F$-fixed part is scalar by irreducibility of $Y$ (and likewise for $Y'$), and~\eqref{eq:intertwiner-def} holds automatically since $Y|_J$ and $Y'|_J$ are trivial. For either irreducible image $B$ of degree $b$, averaging $g A g^{-1}$ over $g \in B$ yields $\tr(A) I / b$; evaluating on matrix units shows that the $b^2$ matrix-coefficient functions are orthogonal, so $B$ contains a basis $B_1,\ldots,B_{b^2}$ of $\End(\C^b)$. By trace duality, an element $g \in B$ is uniquely determined by the $b^2$ traces $\tr(g B_i)$, each of which is a sum of $b$ roots of unity of order dividing $e$ and thus takes at most $e^b$ values. Hence $|B| \le e^{b^3}$, giving for every finite group $F$,
\[
  \log\iota(\infty) \le (d_Y^3 + d_{Y'}^3)\log e.
\]

\paragraph{Elementary order bounds and the solvable $\iota(\infty)$ upper bound.}
Every solvable transitive permutation group of degree $s \ge 1$ has log order at most $2(s-1)$. In the primitive case ($s > 1$), a minimal normal subgroup is elementary abelian (its derived subgroup and prime-order torsion are characteristic), and its orbits form a block system, forcing transitivity and hence regularity. A point stabilizer acts faithfully on this minimal normal subgroup because an element commuting with all translations is determined by its action on one point; choosing at most $\log s$ generators gives log order at most $\log s + \log^2 s$. For $s \ge 4$, differentiating shows $\log s + \log^2 s \le 2(s-1)$ (with equality at $s = 4$), while $s = 2, 3$ follow directly from $s!$. In the imprimitive case with $h$ blocks of size $t$, the block-kernel embeds into the product of $h$ transitive block-stabilizer images, and induction closes via $(h-1) + h(t-1) = s-1$.

Now let $B$ be a finite solvable group and let $C \trianglelefteq B$ be faithfully linear of degree $b$ over an arbitrary field. Suppose $A \le C$ is a scalar subgroup normal in $B$ that contains every abelian $B$-normal subgroup of $C$. If $C/A$ is nontrivial, a minimal nontrivial $B$-normal subgroup of $C/A$ is elementary abelian; taking commutators of lifts defines a $B$-invariant alternating bicharacter into the central subgroup $A$. Its radical is $B$-stable and proper (otherwise its preimage in $C$ would be abelian, contradicting the maximality of $A$), hence trivial. Repeating this selection inside the $B$-normal subgroup of cosets whose lifts commute with all previously chosen lifts (which meets the previous product trivially by nondegeneracy) produces an orthogonal direct product $P \le C/A$ of elementary abelian groups whose centralizer complement contains no nontrivial $B$-normal subgroup outside $P$.

By nondegeneracy, lifts of distinct elements of $P$ transform by distinct conjugation characters under one another, so they are linearly independent in $\End(\C^b)$ (or over the ambient field) and $|P| \le b^2$. Lift commutators embed $C_{C/A}(P)$ into $\Hom(P, A)$, which has size at most $|P|$ since the finite multiplicative subgroup $A$ of scalars is cyclic. Conjugation by $C/A$ preserves the alternating pairing on each primary component of $P$ of order $p^k$. Identifying the pairing values with $\F_p$, the image of the $j$-th basis vector satisfies $j - 1$ independent linear pairing equations by nondegeneracy, leaving at most $p^{k(k+1)/2}$ choices on that primary component. Multiplying over primes and using $\sum k \log p = \log|P|$ yields
\begin{equation}\label{eq:solvable-central-quotient}
  \log|C/A| \le \tfrac{3}{2}\log|P| + \tfrac{1}{2}\log^2|P|
  \le 3\log b + 2\log^2 b \le 5b,
\end{equation}
since maximizing $(\log b)/b$ and $(\log^2 b)/b$ over $b \ge 1$ gives $\log b \le 2b/3$ and $\log^2 b \le 3b/2$.

For a primitive irreducible solvable complex linear group $B$ of degree $b$ and exponent dividing $e$, take $C = B$ and $A = Z(B)$. Every abelian normal subgroup of $B$ is scalar because its weight spaces form a permuted decomposition, so~\eqref{eq:solvable-central-quotient} gives $\log|B| \le \log e + 5b$. For a general irreducible solvable complex linear group $B$ of degree $d$, maximize the number $s$ of permuted imprimitivity blocks of common dimension $b = d/s$. The stabilizer image on each block is primitive and irreducible (transporting a proper invariant subspace or a finer block decomposition would contradict irreducibility or maximality of $s$). Bounding the block-kernel and permutation image separately gives $\log|B| \le s(\log e + 5b) + 2(s-1) \le d(\log e + 12)$. Applying this to $Y(F)$ and $Y'(F)$ and taking $J = \ker Y \cap \ker Y'$ proves the upper bound of Theorem~\ref{thm:C}(b):
\[
  \log\iota(\infty) \le (d_Y + d_{Y'})(\log e + 12).
\]

We also record the finite-field bound $|B| \le p^{6k}$ for every irreducible solvable subgroup $B \le \GL_k(p)$. In the primitive case, let $A$ be a maximal abelian normal subgroup of $B$. Restriction to normal subgroups is semisimple (conjugates of a simple submodule span the space, and a maximal direct sum of them contains every conjugate), and primitivity forces homogeneity. Thus $\F_p[A]$ is a finite field of order $p^a$, being commutative with a faithful simple module. Conjugation by $B$ acts by field automorphisms of $\F_p[A]$, so $C = C_B(A)$ has index at most $a$ in $B$. Over $\F_p[A]$ the representation has degree $b = k/a$, and maximality of $A$ yields~\eqref{eq:solvable-central-quotient}, giving
\[
  \log|B| + 2 \le \log a + a\log p + 3\log b + 2\log^2 b + 2 \le 6ab\log p.
\]
Indeed, $\log a + 2 \le 2a$ and $3a + 5b \le 6ab$ for $b \ge 3$, while $b = 1, 2$ are checked directly. The $2$ saved bits per primitive block cover the permutation bound $2(s-1)$ in the imprimitive case, proving $|B| \le p^{6k}$. Applying this to the point stabilizer of a primitive solvable permutation group of degree $s = p^k$ (whose minimal normal subgroup is $\F_p^k$, where invariant subspaces give imprimitivity blocks) bounds primitive solvable permutation group orders by $s^7$.

\paragraph{Minimal algebra doubling.}
For finite solvable $F$ with $n = \log m$ and finite auxiliary cap $u = \log D_0 < \infty$, we now prove
\begin{equation}\label{eq:solvable-D0}
  \log\iota(D_0) \le 26(1+n)^2(1+u) + \log e.
\end{equation}
For any nonlinear irreducible representation $a \in \Irr(N)$ of a finite solvable group $N$, choose a minimal nonscalar $N$-stable unital $*$-subalgebra $\mathcal{B} \le \End(V_a)$, with conjugation-action kernel $K_{\mathcal{B}} \trianglelefteq N$ and image $Q = N / K_{\mathcal{B}}$. For any nonzero complex $N$-module $W$, set $E_H = \E_H|\chi_a \chi_W|^2$. We claim that for every normal subgroup $H \trianglelefteq N$ with $H_0 = H \cap K_{\mathcal{B}} < H$,
\begin{equation}\label{eq:min-alg-doubling}
  E_{H_0} / E_H \ge 2,
  \qquad [H : H_0] \le (E_{H_0} / E_H)^7.
\end{equation}

To verify~\eqref{eq:min-alg-doubling}, consider first the case in which the center $Z(\mathcal{B})$ is nonscalar. By minimality, $\mathcal{B} = Z(\mathcal{B})$ is commutative, spanned by $s \ge 2$ minimal orthogonal projections (atoms). Irreducibility of $a$ makes the action of $Q$ on these $s$ atoms transitive, and minimality makes it primitive (sums over blocks would form a smaller nonscalar $N$-stable $*$-algebra). Hence $|Q| \le s^7$, and the nontrivial normal image of $H$ in $Q$ acts transitively on the $s$ atoms. Decomposing $\End_{H_0}(a \otimes W)$ into blocks indexed by ordered pairs of atomic subspaces tensored with $W$, every $H$-orbit of block positions has size at least $s$ (by transitivity on the first coordinate) with equal summand dimensions, and an $H$-fixed element is determined by one component per orbit. Hence $E_H \le E_{H_0} / s$, giving~\eqref{eq:min-alg-doubling}.

Suppose instead that $Z(\mathcal{B})$ is scalar. Taking orthogonal complements splits $\mathcal{B}$ into irreducible $*$-submodules; in each simple image, a minimal nonzero projection has a scalar corner by spectral decomposition and hence rank $1$ (two orthogonal vectors in its range would generate orthogonal submodules), so left and right multiples span all matrices by irreducibility. Inequivalent simple images have distinct maximal kernels (matrix units determine a unique simple type) and therefore split by the Chinese remainder theorem; scalar center leaves a single simple factor, so $\mathcal{B} = \End(U) \otimes I_L$ on a tensor factorization $V_a = U \otimes L$ with $b = \dim U \ge 2$. Transporting matrix units implements every $*$-automorphism of $\End(U)$ by a unitary operator on $U$; factoring out this unitary leaves the commutant, giving $a(x) = U_x \otimes L_x$ with inverse projective $2$-cocycles and faithful projective image $Q$ on $U$.

By minimality of $\mathcal{B}$, the lifts to $\End(U)$ of every nontrivial normal subgroup of $Q$ span $\End(U)$ (their linear span is an $N$-stable nonscalar $*$-algebra). Let $V$ be a minimal nontrivial normal subgroup of $Q$; since $Q$ is solvable, $V$ is elementary abelian. The scalar commutator form on $V$ is nondegenerate because any radical lift would commute with the span of $V$, i.e., with all of $\End(U)$, and hence be scalar. Thus the lifts of $V$ are linearly independent and span $\End(U)$, forcing $|V| = b^2$. Likewise, $C_Q(V)$ injects into the dual of $V$ and contains $V$, so $C_Q(V) = V$. Minimality of $V$ makes $Q/V$ faithful and irreducible on $V$, so the finite-field bound above gives $|Q| \le |V|^7$. On $H_0$, each $U_x$ is scalar, so the $H_0$-commutant of $a \otimes W$ is $\End(U) \otimes B_0$, where $B_0$ is the commutant of $\{L_x \otimes W(x) : x \in H_0\}$. Normality of $H_0$ and cancellation of inverse phases produce genuine conjugation actions of $H$ on both factors. The trace of conjugation by $x \in H$ on $B_0$ has modulus at most $\dim B_0$, while on $\End(U)$ it equals $|\tr U_x|^2$, whose average over $H$ is $1$ because the lifts of $H/H_0 \trianglelefteq Q$ span $\End(U)$ and therefore have scalar commutant. Thus $E_H \le \dim B_0 = E_{H_0} / b^2$, completing the proof of~\eqref{eq:min-alg-doubling}.

\paragraph{Common squared modulus.}
We now adapt the recursion of Section~\ref{sec:nilpotent-intertwiner} to a finite solvable group $A$, normal subgroup $N \trianglelefteq A$, and at most two $A$-orbits $\Omega \subseteq \Irr(N)$, restricting auxiliaries to degree at most $D_0$. Connect two labels $a, b \in \Omega$ by an edge whenever there exist nonzero (possibly reducible) complex $A$-modules $Z_e, Z'_e$ of degrees at most $D_0$ and $\chi \in X(N)$ such that $a \otimes Z_e|_N \simeq (\chi b) \otimes Z'_e|_N$, and take the connected components of this graph as blocks. For each representative block $C$ with stabilizer $A_C$, build a spanning connected subgraph starting from singletons by adjoining $A_C$-orbits of edges that merge distinct components. By the base-$2$ coarsening bound, the number $p_C$ of adjoined edge orbits is at most the sum of the log orbit sizes in $C$, plus $1$ if two orbits meet $C$.

Write $f_a = |\chi_a|^2$ on $N$, and let $\bar{f}_i$ denote the average of $f_a$ over vertex orbit $i$ in $C$. Each chosen edge $e$ from orbit $i$ to orbit $j$ gives $f_a B_e = f_b B'_e$, where $B_e = |\chi_{Z_e}|^2$ and $B'_e = |\chi_{Z'_e}|^2$ on $N$. Because $B_e$ and $B'_e$ are $A_C$-invariant, averaging over the $A_C$-orbit yields $\bar{f}_i B_e = \bar{f}_j B'_e$. Set $M_1 = \prod_e B_e$ over all $p_C$ chosen edge orbits; if a second orbit is present in $C$, fix one chosen cross-edge $e_*$ from orbit $1$ to orbit $2$ and obtain $M_2$ from $M_1$ by replacing $B_{e_*}$ with $B'_{e_*}$. Then $\bar{f}_i M_i = P_C$ is independent of $i$, and each $M_i = |\chi_{W_i}|^2$ is the squared character modulus of a tensor product $W_i$ of degree at most $D_0^{p_C}$.

In fact $f_a M_i = P_C$ holds pointwise on $N$ for every $a$ in orbit $i$ of $C$. At any $g \in N$ with $P_C(g) = 0$, either $\bar{f}_i(g) = 0$ (forcing $f_a(g) = 0$ by nonnegativity) or $M_i(g) = 0$. At any $g \in N$ with $P_C(g) > 0$, all $\bar{f}_i(g)$ and all chosen factors $B_e(g)$ (and $B'_{e_*}(g)$) are positive, hence every $B'_e(g)$ is also positive by the averaged edge equations $\bar{f}_i B_e = \bar{f}_j B'_e$. Dividing each translated edge identity $f_a B_e = f_b B'_e$ by its average shows that $f_a(g)/\bar{f}_i(g)$ is constant across the connected block $C$, hence identically $1$ by averaging.

Now define $K \trianglelefteq A_C$ as the intersection of the minimal-algebra kernels $K_{\mathcal{B}}$ over all nonlinear labels $a \in C$ (putting $K = N$ if $C$ consists of linear labels), which is $A_C$-normal by equivariance. Every nonlinear $a \in C$ splits on $K$ because its minimal algebra commutes with $K$, giving $d'_a \le d_a / 2$. Moreover, for any self-twist $\lambda \in L(a)$ of prime order $p$, normalizing its unitary intertwining operator $U_\lambda$ so that $U_\lambda^p = I$ produces a conjugation action cycling the spectrum of $U_\lambda$ through all $p$-th roots of unity; the $*$-algebra generated by $U_\lambda$ is minimal with kernel $\ker\lambda$ (its subalgebras correspond to partitions of a primitive regular $C_p$-set). Because any nontrivial subgroup contains an element of prime order,~\eqref{eq:self-twist-avoid} rules out nontrivial common self-twists between $a \in C$ and any auxiliary irreducible on $K$.

Pass from $N$ to $K$ by finitely many strict intersections with the normal kernels $K_{\mathcal{B}}$ of labels in $C$, maintaining normality in $N$. At each step, apply~\eqref{eq:min-alg-doubling} to the label $a$ whose kernel effects the step together with $W_i$. The expectations of $P_C = f_a M_i$ telescope across the chain; letting $s_C = \max_{a \in C} \log d_a$ and noting that $\E_N P_C \ge 1$ (since $a \otimes W_i$ has commutant dimension at least $1$) while $P_C(1) \le 2^{2 s_C} D_0^{2 p_C}$, we obtain
\[
  \log[N : K] \le 7\log(\E_K P_C / \E_N P_C) \le 14(s_C + p_C u).
\]

For the child constituent edges $c \simeq t d$ on $K$, let $B(t) \le X(K)$ be the subgroup generated by all $A_C$-translates of $t^v / t$ ($v \in N$). Starting from the zero loops, adjoin $A_C$-orbits of missing edges satisfying $|B(t)| \le D_0^2$ one at a time, closing under reversal and composition after each addition until none remain, and set $S'_C$ to be the sum of the selected subgroups $B(t)$. Each addition contributes at most $2u$ to $\log|S'_C|$, and by conjugation and addition every eligible edge satisfies $B(t) \le S'_C$. Define $J_N$ via~\eqref{eq:JN-def} with $S = 0$. In~\eqref{eq:factor-compare}, $A_C$-stability gives $B(t) \le L(Z|_K)$, so $|B(t)| \le D_0^2$ by the self-twist bound; hence the edge is eligible and $B(t) \le S'_C \cap L(Z|_K) = 0$ by~\eqref{eq:self-twist-avoid}. The same-block proof of Section~\ref{sec:nilpotent-intertwiner} then establishes purity and diagonal irreducibility, so every nonzero map~\eqref{eq:intertwiner-map} is an isomorphism and therefore joins labels already in the same block $C$. At the root $A = N = F$, intersecting additionally with $L(Y)^\perp$ and $\ker t_0$ (when $Y \simeq t_0 Y'$) costs at most $2n + \log e$.

\paragraph{Summation.}
At recursion depth $j$ there are at most two orbits $O_i$; set $x_i = \log|O_i|$, $s_i = \log d_a$ ($a \in O_i$), and $S_j = \sum_i s_i$. Since constituents coming from an orbit have total degree at most the total degree of that orbit, $x_i + s_i \le n$ for each orbit. If there are $l \le n$ nonterminal levels indexed $j = 0,\ldots,l-1$, following a longest nonlinear path shows $S_j \ge l - j$ and $s_C \le n - j$ for each block at depth $j$. Summing over representative blocks gives $\sum_C p_C \le \sum_i x_i + 1 \le 2n - S_j + 1$. On the children, the base-$2$ component-coarsening and loop-growth count (since loops lie in $L(c)$ of order at most $2^{2 s'_i}$ and degrees cannot increase) bounds the total number of eligible edge-orbit additions by $\sum_i (x'_i + 2s'_i) + 1 \le 2n + S_j + 1$. Combining the kernel charges $14(s_C + p_C u)$ (over at most two representative blocks) with the edge-orbit charges $2u$ per addition bounds the log-index contribution of level $j$ by
\[
  28(n - j) + (32n + 16 - 12 S_j) u.
\]
Using $S_j \ge l - j$ and summing over $j = 0,\ldots,l-1$ yields at most $14n(n+1) + ((32n+10)l - 6l^2)u$, which is increasing in $l$ up to $l = n$. Evaluating at $l = n$ and adding the root cost $2n + \log e$ establishes~\eqref{eq:solvable-D0}.

\subsection{Sharp solvable dichotomy at unbounded auxiliary degree}\label{sec:solvable-dichotomy}

We now prove the lower-bound half of Theorem~\ref{thm:C}(b). For every prime $q \ge 5$, set $d = q - 1$, $m = d^2$, and $k_* = \lceil 2\sqrt{d}\rceil$. We construct a finite solvable group $F$ of derived length at most $3$ and irreducible representations $Y, Y' \in \Irr(F)$ with $d_Y = d_{Y'} = m$ and $e = mq \le 2m^{3/2}$ such that
\begin{equation}\label{eq:solvable-exact}
  \iota(D_0) =
  \begin{cases}
    1 & 1 \le D_0 < m, \\
    2 & m \le D_0 < q^d, \\
    d\, q^{k_*} & q^d \le D_0 \le \infty.
  \end{cases}
\end{equation}
In particular, $\log\iota(\infty) = \Theta(m^{1/4}\log m)$ with $e \le 2m^{3/2}$, ruling out every polylogarithmic bound in $(m, e)$ for solvable groups.

\paragraph{Proof strategy.}
We form a fiber product $H$ of $m$ copies of the finite-field Heisenberg group $\mathcal{H}(\F_{q^d})$ pulled back along the pencil of lines $(x + ty)_{t \in P}$ for a cyclic multiplier group $P \le \F_{q^d}^\times$ of order $m$, and take $F = H \rtimes P$. For each slope $t \in P$, the Schr\"odinger representation $Z_t$ of degree $q^d$ admits an explicit non-pure intertwiner $Y \otimes Z_t \to Y' \otimes Z_t$, forcing every admissible subgroup $J$ at cap $D_0 \ge q^d$ to have deficient projection onto every slope plane and thus forcing its dual annihilator $T_1 = T_0 \cap (E^2)^*$ to meet all but at most $k - \dim_{\F_q} T_1$ graphs $G_t = \{(a, ta)\}$. On each fiber $t^{dr}=u$, a Moore-determinant polynomial $D_u(t)$ vanishing on all hit slopes in that fiber proves the sharp codimension lower bound $k \ge k_* = \lceil 2\sqrt{d}\rceil$ and pins $P_0 \le \F_q^\times$ whenever $k = k_*$ (while $k \ge k_* + 1$ already forces $q^k > d\,q^{k_*}$), and an AM--GM product basis $A \oplus B$ attains the exact index $d\,q^{k_*}$.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:C}(b)]
\emph{Fiber product.} 
Since $q^j \equiv 1 + jd \pmod{m}$, the cyclic multiplicative group $E^\times$ of $E = \F_{q^d}$ contains an element $\lambda$ of order $m = d^2$ whose Frobenius orbit has length $d$. Hence $E = \F_q[\lambda]$, and $P = \langle \lambda \rangle$ contains $\langle \lambda^d \rangle = \F_q^\times$. Write $[v] = \exp(2\pi i\,\Tr(v)/q)$ for $v \in E$, where $\Tr \colon E \to \F_q$ is the field trace. The pairing $(v, w) \mapsto [vw]$ is nondegenerate because $\Tr$ is a nonzero polynomial of degree below $|E|$ and multiplication by any nonzero element is bijective.

On the Heisenberg group $\mathcal{H}(E) = E^2 \times \F_q$, the group law adds coordinates $(a, b, z)$ with the central correction $\Tr(a b')$ added to $z$. Pull back $\mathcal{H}(E)^P$ on its first coordinates along $(x, y) \mapsto (x + ty)_{t \in P}$: thus $H$ has underlying set $E^2 \times E^P \times \F_q^P$ with elements $(x, y, (b_t)_{t \in P}, (z_t)_{t \in P})$ multiplied by coordinatewise addition together with the central correction $\Tr((x + ty) b'_t)$ added to $z_t$. Bilinearity yields associativity, and the two-sided inverse is
\[
  (x, y, (b_t), (z_t))^{-1}
  = \bigl(-x, -y, (-b_t), (-z_t + \Tr((x + ty) b_t))_t\bigr),
\]
as either multiplication order contributes $-\Tr((x + ty) b_t)$ to the $t$-th central coordinate. Each projection $\pi_t(x, y, (b_s), (z_s)) = (x + ty, b_t, z_t) \in \mathcal{H}(E)$ is surjective. Commutators subtract the reversed correction, so varying $x$ and $b'_t$ generates every central coordinate while centrality forces $b_t = x + ty = 0$ for all $t \in P$ (hence $x = y = 0$). Therefore
\[
  C = Z(H) = [H, H] = \F_q^P,
  \qquad W = H/C = E^2 \oplus \bigoplus_{t \in P} E.
\]
Each $u \in P$ acts by an automorphism $(x, y, (b_t), (z_t)) \mapsto (ux, uy, (u^{-1} b_t), (z_t))$, preserving all corrections and indices. Thus $F = H \rtimes P$ is solvable of derived length at most $3$.

Induce $Y, Y'$ from the linear characters $\alpha_1, \beta_1$ of $H$, where $\alpha_s(x, y, b, z) = [sx]$ and $\beta_s(x, y, b, z) = [-sy]$ for $s \in P$. On the induced weight bases $(e_s)_{s \in P}$ and $(e'_s)_{s \in P}$, each $u \in P$ sends $e_s \mapsto e_{s/u}$ and $e'_s \mapsto e'_{s/u}$. Disjoint free $P$-orbits make $Y$ and $Y'$ inequivalent irreducibles of degree $m$. Since $P$ acts regularly of order $m$, $H$ has image exponent $q$, and every $m$-th power in $F$ lies in $H$, both $Y(F)$ and $Y'(F)$ have exponent $e = mq$.

On $\C^E$, define the Schr\"odinger operators
\[
  T(a, b, z) f(v) = \psi(z) [bv] f(v + a),
  \qquad R_u f(v) = f(u^{-1} v),
  \qquad M_s f(v) = [sv] f(v),
\]
where $\psi(z) = \exp(2\pi i z / q)$. Composition reproduces the correction $[a b']$, and $R_u$ conjugates $T(a, b, z)$ to $T(ua, u^{-1}b, z)$. Distinct modulation weights and transitive translations make $T$ irreducible, so $T \circ \pi_t$ extends via $R_u$ to an irreducible representation $Z_t$ of $F$ of degree $q^d$.

Any irreducible representation of $F$ nontrivial on $C$ has a nontrivial central character on some coordinate $z_t$; restricting to the copy varying $x, b_t, z_t$, translations carry any modulation weight through $q^d$ distinct weights by the commutator pairing, so its degree is at least $q^d$. Every other irreducible representation of $F$ factors through $W \rtimes P$: any nonzero dual weight on $W$ has trivial stabilizer in $P$ and thus spans an invariant subspace of dimension at least $m$, while the zero weight yields only linear characters of $P$, which preserve irreducibility and inequivalence of $Y$ and $Y'$. This establishes $\iota(D_0) = 1$ for $1 \le D_0 < m$. For $m \le D_0 < q^d$, the full group $F$ fails because $Y \otimes Y^*$ contains the trivial line, whereas the index-$2$ subgroup $H \rtimes P^2$ splits every free $P$-orbit in half and thus leaves only linear auxiliaries irreducible on it; hence $\iota(D_0) = 2$ in this range.

\paragraph{Projection loss.}
Now fix $D_0 \ge q^d$ and let $J \le F$ be admissible at cap $D_0$ for $Y, Y'$. For every $t \in P$, define $B_t \colon V_Y \otimes V_{Z_t} \to V_{Y'} \otimes V_{Z_t}$ by
\[
  B_t(e_s \otimes f) = e'_{ts} \otimes M_s f.
\]
Setting $a = x + ty$, we have $T(a, b_t, z_t) M_s = [sa] M_s T(a, b_t, z_t)$ with $[sa] = \alpha_s / \beta_{ts}$, and $R_u M_s = M_{s/u} R_u$, so $B_t$ is an $F$-isomorphism. If $Z_t|_J$ were irreducible, then~\eqref{eq:intertwiner-def} and Schur's lemma would force $B_t = A \otimes I$, whence $A Y(g) = Y'(g) A$ for all $g \in F$ by invertibility of $Z_t(g)$, contradicting $Y \not\simeq Y'$. Thus $Z_t|_J$ must be reducible for every $t \in P$.

Let $U \le W$ and $P_0 \le P$ be the images of $J \cap H$ and $J$ in $W$ and $P$, respectively. Let $T_0 = U^\perp$ in the trace dual $W^*$, and set $k = \dim_{\F_q} T_0$ (additive subgroups are $\F_q$-linear because $q$ is prime). Then
\[
  [F : J] = [P : P_0]\, q^k\, [C : C \cap J].
\]
If $U$ projected surjectively onto the coordinate pair $(x + ty, b_t)$, then $T(\pi_t(J \cap H))$ would contain all translations and modulations up to scalars, making $Z_t|_{J \cap H}$ already irreducible, a contradiction. Dualizing gives
\[
  T_0 \cap (G_t \oplus E_t^*) \ne 0 \qquad (t \in P),
  \qquad G_t = \{(a, ta) : a \in E\} \le (E^2)^*,
\]
where $E_t^*$ denotes the dual summand supported on $b_t$. Set $T_1 = T_0 \cap (E^2)^*$. Every slope $t \in P$ for which $T_1 \cap G_t = 0$ yields a witness in $T_0 \cap (G_t \oplus E_t^*)$ with nonzero $b_t$-component; because these $b_t$-components have disjoint supports across $t \in P$, the witnesses are $\F_q$-linearly independent modulo $T_1$. Hence $T_1$ meets $G_t$ nontrivially for all but at most $k - \dim_{\F_q} T_1$ slopes $t \in P$. Because $J$ normalizes $J \cap H$ and $H$ acts trivially on $W$, the subspace $T_1$ is invariant under inverse scaling by $P_0$, and is therefore a vector space over the subfield $K = \F_q[P_0] = \F_{q^r}$ for some $r \mid d$.

\paragraph{Moore determinant.}
Let $V \le E^2$ be any $h$-dimensional $K$-subspace, and choose a $K$-basis $(x_1, y_1), \ldots, (x_h, y_h)$ of $V$ such that $x_1, \ldots, x_a$ are $K$-linearly independent and $x_{a+1} = \cdots = x_h = 0$ (whence $y_{a+1}, \ldots, y_h$ are $K$-linearly independent). Whenever $V \cap G_t \ne 0$, the elements $y_j - t x_j$ ($1 \le j \le h$) are $K$-linearly dependent. Put $Q = |K|$ and write $t^{Q^i} = t u^i$ (assuming $t^{Q-1} = u$ lies in a fixed coset of $K$-norms); taking successive $Q$-th powers yields the vanishing of the $h \times h$ Moore determinant:
\[
  D_u(t) = 0,
  \qquad D_u(X) = \det\bigl(y_j^{Q^i} - X u^i x_j^{Q^i}\bigr)_{0 \le i < h,\ 1 \le j \le h}.
\]
The polynomial $D_u(X)$ has degree at most $a$, and its coefficient of $X^a$ is
\[
  (-1)^a \det\bigl[\, u^i x_j^{Q^i}\ (j \le a) \mid y_j^{Q^i}\ (j > a) \,\bigr].
\]
Expanding along the first $a$ columns produces powers of $u$ with exponents ranging from $a(a-1)/2$ up to $a(a-1)/2 + a(h-a)$. Only the top $a$ rows achieve the minimum exponent $a(a-1)/2$, with coefficient equal to a signed product of two consecutive-row Moore minors (on $x_1,\ldots,x_a$ and on $y_{a+1},\ldots,y_h$). Every initial $b$-row Moore minor on $K$-linearly independent elements is nonzero, because a nontrivial linear relation among its rows would give a nonzero polynomial $\sum_{i < b} c_i X^{Q^i}$ vanishing on their $K$-span of size $Q^b$, exceeding its degree; shifting rows applies a Frobenius power, and empty minors equal $1$. Factoring out $u^{a(a-1)/2}$ leaves a nonzero polynomial in $u$ of degree at most $a(h-a)$, which therefore has at most $a(h-a)$ nonzero roots $u$.

Apply this with $V = T_1$ (of $K$-dimension $h$, so $\dim_{\F_q} T_1 = rh$) and $u = t^{dr}$, using $q^{ri} \equiv 1 + dri \pmod{m}$. The map $t \mapsto u = t^{dr}$ partitions $P$ into $d/r$ fibers of size $dr$. If $k < dr$, then every fiber contains at least $dr - (k - rh) > rh \ge a$ slopes $t$ hit by $T_1$, forcing every polynomial $D_u(X)$ to vanish identically. Consequently, the coefficient of $X^a$ vanishes for all $d/r$ distinct values of $u$, yielding $d/r \le a(h-a) \le h^2 / 4$ and hence $k \ge rh \ge 2\sqrt{dr}$. Since $k_* \le d$, this already rules out $k < k_*$. At $k = k_*$, if $r > 1$ then $k_* < 2d \le dr$, which again forces $k_* \ge 2\sqrt{2d} > k_*$ (valid for all $d = q - 1 \ge 4$, as $2\sqrt{2d} - 2\sqrt{d} = 2(\sqrt{2}-1)\sqrt{d} > 1$). Thus attaining $k = k_*$ requires $r = 1$, i.e., $P_0 \le \F_q^\times$, giving $[F : J] \ge d\,q^{k_*}$. Any $k \ge k_* + 1$ satisfies $q^k \ge q \cdot q^{k_*} > d\,q^{k_*}$.

\paragraph{Attainment.}
Write $k_* = a + b$ with nonnegative integers satisfying $|a - b| \le 1$. By AM--GM, $ab = \lfloor k_*^2 / 4 \rfloor \ge d$ while $a(b - 1) < d$. Define the $\F_q$-subspaces of $E$,
\[
  A = \langle \lambda^{-i} : 0 \le i < a \rangle_{\F_q},
  \qquad B = \langle \lambda^{aj} : 0 \le j < b \rangle_{\F_q}.
\]
Because $a \le d$ and $a(b - 1) < d$, the exponents in each generating set are distinct modulo $d$; since $[E : \F_q] = d$ and $\lambda^d \in \F_q^\times$, both sets are $\F_q$-linearly independent, so $\dim_{\F_q}(A \oplus B) = k_*$. As $aj + i$ covers $\{0, 1, \ldots, d-1\}$, for every $t \in P$ there exist $0 \le i < a$ and $0 \le j < b$ such that $t \lambda^{-i}$ is an $\F_q^\times$-multiple of $\lambda^{aj} \in B$; hence $(A \oplus B) \cap G_t \ne 0$ for all $t \in P$. Let $H_0 \le H$ be the common kernel of $A \oplus B \le (E^2)^* \le W^*$, which is invariant under $\F_q^\times$, and set $J = H_0 \rtimes \F_q^\times$. Then $[F : J] = d\,q^{k_*}$.

Let $Z$ be any complex $F$-module whose restriction to $J$ is irreducible. Conjugation by $\lambda$ cycles the $H$-isotypic components of $Z|_H$ in an orbit of length $l \mid d^2$. Because $Z|_J$ is irreducible, $\lambda^d \in \F_q^\times \le J$ must still act transitively on these components, forcing $\gcd(l, d) = 1$ and hence $l = 1$. Thus $Z|_H \simeq R \otimes I_w$ is homogeneous for some $R \in \Irr(H)$. On $V_R \otimes \C^w$, the generator $\lambda^d$ of the cyclic quotient $J/H_0$ acts as $D \otimes L$ (removing a unitary implementing conjugation on $R$ leaves the commutant); an eigenvector of $L$ produces a $J$-invariant subspace, forcing $w = 1$ and hence $Z|_H = R \in \Irr(H)$.

Suppose $L(R)$ contained a nonzero character $\chi \in A \oplus B$. Any unitary matrix implementing the self-twist $\chi$ commutes with $H_0$ and is traceless (its conjugation character $\chi$ is nontrivial). Its conjugates under $\F_q^\times$ transform by distinct characters $\chi^u$ ($u \in \F_q^\times$) and are therefore linearly independent, so their sum is a nonzero traceless operator commuting with $J$, contradicting irreducibility of $Z|_J$. Thus $L(R) \cap (A \oplus B) = 0$. Since $R$ is $P$-invariant up to equivalence, $L(R)$ is $P$-stable. Because $A \oplus B$ meets both coordinate axes (at $1 \in A$ and $1 \in B$) and every graph $G_t$ nontrivially, and each nonzero vector generates its entire axis or graph over $\F_q$ under $P$ (as $\F_q[\lambda] = E$), $L(R)$ meets neither axis nor any $G_t$ nontrivially.

Differences of distinct weights $\alpha_s$ lie on the first axis, so the twisted constituents $\alpha_s R$ are pairwise inequivalent and permuted transitively by $P$, proving irreducibility of $Y \otimes Z$ on $F$. The second axis similarly proves irreducibility of $Y' \otimes Z'$. Finally, any nonzero $F$-intertwiner $Y \otimes Z \to Y' \otimes Z'$ matches $H$-constituents, giving $Z'|_H \simeq \delta R$ for some $\delta = (s, s') \in G_{s'/s}$ ($s, s' \in P$). Since both $R$ and $Z'|_H$ are $P$-invariant up to equivalence, conjugating by any $1 \ne u \in P$ produces the nontrivial self-twist $(u^{-1} - 1)\delta \in L(R) \cap G_{s'/s}$, a contradiction. Thus $J$ is admissible at $D_0 = \infty$, completing the proof of~\eqref{eq:solvable-exact}.
\end{proof}

\paragraph{Fixed degree.}
Even at fixed degree $m$, no bound of the form $f(m) + C \log e$ can hold for solvable groups. For any odd prime $q$, let $B_q = \mathcal{H}(\F_q) \rtimes C_2$, where $C_2$ negates $(a, b)$. Inducing a nontrivial $a$-weight from $\mathcal{H}(\F_q)$ gives an irreducible $D \in \Irr(B_q)$ of degree $2$ and image exponent $2q$, while $T$ extends via $R_{-1}$ to an irreducible $S$ of degree $q$. Both $a$-weights preserve $T$ up to modulation, so $(D \otimes S)|_{\mathcal{H}(\F_q)} \simeq T \oplus T$, which is reducible on $B_q$ by the cyclic-quotient eigenline argument above. Setting $F = B_q^j$, $Y = D^{\boxtimes j}$, and $Y' = 1$ gives $m = 2^j$ and $e = 2q$. At $D_0 = \infty$, every coordinate copy of $S$ must split on $J$, so $J$ meets $\mathcal{H}(\F_q)^j$ in a subgroup with deficient projection onto every $(a, b)$-plane; dualizing gives codimension at least $j$, so $[F : J] \ge q^j$. Fixing $j > C$ and letting $q \to \infty$ excludes every bound $f(m) + C \log e$ on $\log\iota(\infty)$.

\paragraph{One target.}
The same $\Theta(m^{1/4}\log m)$ obstruction persists for a single target ($\widetilde{Y} = \widetilde{Y}'$) even when only diagonal irreducibility of $\widetilde{Y} \otimes Z$ is required. Take primes $q \equiv 1 \pmod{4}$ with $d = (q+1)/2 \ge 7$ odd (the smallest is $q = 13$, since $d = 5$ gives composite $q = 9$), and set $M = d^2$ and $E = \F_{q^{2d}}$. Infinitely many such primes exist: seeding a list with $5$, any prime divisor $q$ of $4w^2 + 1$ (where $w$ is the product of the current list) is new, satisfies $q \ge 13$, and satisfies $q \equiv 1 \pmod{4}$; moreover, if $q \equiv 1 \pmod{4}$ then $d = (q+1)/2$ is odd. Modulo $M$, binomial expansion gives $q^2 = (2d-1)^2 \equiv 1 - 4d$ and $q^d \equiv -1$, so $q^2$ and $q$ have orders $d$ and $2d$ modulo $M$ since $\gcd(4, d) = 1$. Repeat the fiber-product construction with $\lambda \in E^\times$ of order $M$, so $E = \F_q[\lambda]$ and the Frobenius involution $\bar{v} = v^{q^d}$ inverts every element of $P = \langle \lambda \rangle$.

Adjoin an involution $\sigma$ acting on $F = H \rtimes P$ by
\[
  \sigma(x, y, b_t, z_t) = (-\bar{y}, -\bar{x}, -t^{-1}\bar{b}_t, z_t),
  \qquad \sigma u \sigma = u^{-1} \quad (u \in P).
\]
Under $\sigma$, $x + ty$ maps to $-t\overline{x + ty}$, preserving each trace correction $\Tr((x + ty) b'_t)$, and $\sigma^2 = 1$. On $V_{Z_t} = \C^E$, the involution $S_t f(v) = f(-t\bar{v})$ conjugates translation by $a$ to translation by $-t\bar{a}$, modulation by $b$ to modulation by $-t^{-1}\bar{b}$ (by Frobenius invariance of $\Tr$), and $R_u$ to $R_{u^{-1}}$. Thus $Z_t$ extends to an irreducible representation $\widetilde{Z}_t$ of degree $q^{2d}$ on $\widetilde{F} = F \rtimes \langle \sigma \rangle$.

Because $\sigma$ swaps $\alpha_s$ with $\beta_{s^{-1}}$, the induced representation $\widetilde{Y} = \Ind_F^{\widetilde{F}} Y$ has a single free transitive weight orbit and is irreducible of degree $m = 2M$. Since $M$ is odd, the dihedral quotient $P \rtimes \langle \sigma \rangle$ acts regularly with exponent $2M$, giving image exponent $e = 2Mq$. On $\widetilde{Y} \otimes \widetilde{Z}_t$, the nonscalar operator $\bigl(\begin{smallmatrix} 0 & B_t^{-1} \\ B_t & 0 \end{smallmatrix}\bigr)$ commutes with $F$ blockwise and commutes with $\sigma$ because $S_t M_s S_t = M_{-t^{-1}s^{-1}}$ while $\sigma$ swaps blocks and inverts indices. Thus diagonal irreducibility of $\widetilde{Y} \otimes Z$ alone forces every $\widetilde{Z}_t|_J$ to split whenever $D_0 \ge q^{2d}$.

Fix $D_0 \ge q^{2d}$ and let $J \le \widetilde{F}$ satisfy the diagonal irreducibility requirement at cap $D_0$. Form $U, T_0, T_1, k$ from $J \cap H$ exactly as above, so $[\widetilde{F} : J] \ge [H : J \cap H] \ge q^k$. No projection of $U$ onto $(x + ty, b_t)$ can be surjective, since full translations and modulations up to scalars would make $\widetilde{Z}_t|_{J \cap H}$ irreducible. Hence $T_0 \cap (G_t \oplus E_t^*) \ne 0$ for all $t \in P$, and $T_1$ misses at most $k - \dim_{\F_q} T_1$ slopes. Set $K = \F_{q^2}$ and $V = K T_1$, of $K$-dimension $h \le \dim_{\F_q} T_1$. Extending the span preserves all hit slopes, so $V$ misses at most $k - h$ slopes. With $Q = q^2$ and $u = t^{-4d}$, we have $t^{Q^i} = t u^i$ across $d$ fibers of size $d$. If $k < d$, each fiber has at least $d - (k - h) > h$ hits, forcing $d \le h^2 / 4$ by the Moore-determinant bound; in either case $k \ge k_* = \lceil 2\sqrt{d} \rceil$.

Conversely, because $[E : K] = d$ and $\lambda^d \in K^\times$, defining $A$ and $B$ over $K$ by the same powers of $\lambda$ gives a subspace $A \oplus B \le (E^2)^*$ of $\F_q$-dimension $2k_*$ meeting both axes and every graph $G_t$ nontrivially. Take $J = H_0 = (A \oplus B)^\perp \le H$. Any auxiliary irreducible on $J$ remains irreducible on $H$, and~\eqref{eq:self-twist-avoid} forces its self-twist group to avoid $A \oplus B$ outside $0$, hence to avoid both axes, all graphs $G_t$, and thus all differences between distinct weights of $\widetilde{Y}|_H$. Consequently $\widetilde{Y} \otimes Z$ is irreducible, and between any two auxiliaries every nonzero block of an $\widetilde{F}$-intertwiner joins equal weights (by the same $P$-conjugation argument), so its auxiliary factor intertwines on $H$ and hence on $J$. Writing $\iota_{\mathrm{diagonal}}(D_0)$ for the minimum index requiring only irreducibility of $\widetilde{Y} \otimes Z$, we obtain
\[
  q^{k_*} \le \iota_{\mathrm{diagonal}}(D_0)
  \le \iota_{\widetilde{Y}, \widetilde{Y}}(D_0) \le 2M q^{2k_*}
  \qquad (D_0 \ge q^{2d}),
\]
whose logarithms are both $\Theta(m^{1/4}\log m)$ since $m = 2d^2$ and $q = 2d - 1$.

\subsection{Quantitative separation from Abelian subgroups and quotients}\label{sec:grigorchuk}

We conclude Section~\ref{sec:intertwiners} with the proof of Theorem~\ref{thm:C}(c), constructing finite $2$-groups of arbitrarily large rank $r = 2^h$ ($h \ge 2$) in which every Abelian quotient loses all sign information and every Abelian subgroup has index at least $2^{r/4}$.

\paragraph{Proof strategy.}
Given $r = 2^h$ ($h \ge 2$) and any $2$-group $T \le S_r$ containing an $r$-cycle, the semidirect product $G = \F_2^r \rtimes T$ admits a faithful irreducible signed permutation representation $R$ of degree $r$ whose sign coefficient $f$ has exact Cayley rank $r$, while $G$ has nilpotency class $r$, minimal Abelian subgroup index $|T|$, and unique minimal normal subgroup $\langle z \rangle$ reversing every sign of $f$. Choosing $T$ by adjoining two reflections (which generate an $r$-cycle) to the depth-$h$ image $\Gamma_h$ of the first Grigorchuk group simultaneously keeps $|G_{\mathrm{ab}}| \le 64$, forces $|T| \ge 2^{r/4}$ by self-similarity of the normal closure of $[a, b]$, and pushes derived length to at least $1 + \lceil h/2 \rceil$ via depth-$2$ section surjectivity.

\begin{proof}[Proof of Theorem~\ref{thm:C}(c)]
Let $r = 2^h$ with $h \ge 2$, and let $T \le S_r$ be any $2$-group containing an $r$-cycle $\tau$. Set $G = V \rtimes T$ with $V = \F_2^r$. Letting $P_t e_i = e_{t(i)}$ on the standard basis $(e_i)_{i \in \Z/r\Z}$ of $\R^r$, define
\[
  R(v, t) = \operatorname{diag}\bigl((-1)^{v_i}\bigr) P_t,
  \qquad f(v, t) = \mathbf{1}^{\mathsf{T}} R(v, t) e_0 = (-1)^{v_{t(0)}}.
\]
Distinct $V$-weights and transitivity of $T$ make $R$ irreducible, and signed permutation matrices make $R$ faithful. In the Cayley matrix $M_f(x, y) = \mathbf{1}^{\mathsf{T}} R(x) R(y)^{-1} e_0$, the row vectors $\mathbf{1}^{\mathsf{T}} R(x)$ range over all $\{-1, 1\}^r$ and the column vectors $R(y)^{-1} e_0$ range over all signed coordinate basis vectors $\pm e_i$; both span $\R^r$, so $\rank_{\R} M_f = r$. Moreover, if $f$ factors modulo $K \trianglelefteq G$, then $f(x k y^{-1}) = f(x y^{-1})$ for all $x, y \in G$ and $k \in K$ forces $R(k) = I$ by these spans, so $f$ descends through no nontrivial normal subgroup.

Identify $V$ with $\F_2[X]/(X^r - 1)$ so that $\tau$ acts as multiplication by $X$. Using the conventions $x^y = y^{-1} x y$ and $[x, y] = x^{-1} y^{-1} x y$, we have $[v, \tau^{-1}] = -v + \tau v = (X - 1)v$. Repeated commutation of $1 \in V$ with $\tau^{-1}$ produces $(X - 1)^{r-1} = \sum_{i=0}^{r-1} X^i$ in characteristic $2$, whence $z = (\mathbf{1}, 1) \in \gamma_r(G)$ (indexing the lower central series from $\gamma_1(G) = G$). Conversely, the natural affine embedding $G \hookrightarrow \GL_{r+1}(2)$ conjugates into unitriangular matrices by Lemma~\ref{lem:group-ring-nilp}; if matrices $U, U'$ vanish below superdiagonals $i, j > 0$, then $I + U$ and $I + U'$ commute modulo entries at superdiagonal distance at least $i + j$. Hence $\cl(G) = r$. Any central element of $G$ must centralize $V$ (forcing trivial permutation) and be $T$-invariant (forcing a constant vector), so $Z(G) = \langle z \rangle$. Counting conjugation orbits modulo $2$ shows that every nontrivial normal subgroup of $G$ intersects $Z(G)$ nontrivially and hence contains $z$.

By transitivity of $T$, the commutator subgroup $[V, T]$ spans the even-weight hyperplane of $V$, so $G_{\mathrm{ab}} = C_2 \times T_{\mathrm{ab}}$. For any abelian subgroup $A \le G$, let its projection $B \le T$ have $k$ orbits on $\Z/r\Z$ of sizes $s_1,\ldots,s_k$. Each transitive abelian orbit image is regular, so $|B| \le \prod_{i=1}^k s_i \le \prod_{i=1}^k 2^{s_i - 1} = 2^{r - k}$. Since $A \cap V \le V^B$ has order at most $2^k$, we obtain $|A| \le 2^r$, with equality attained by $V$. Therefore
\[
  \min_{A \le G\ \text{abelian}} [G : A] = |T|.
\]

\paragraph{Tree groups.}
Write $W_j = W_2(j)$ for the automorphism group of the rooted binary tree of depth $j$, defined inductively by $W_0 = 1$ and $W_{j+1} = W_j^2 \rtimes C_2$ (with $C_2$ swapping the two halves). Indexing leaves in low-bit-first binary order, addition by $1$ modulo $2^j$ preserves all prefix congruences; taking $T = W_h$ gives $G = W_{h+1}$ via independent last-level flips. Recursion gives $\log|W_h| = 2^h - 1$ and $W_{h,\mathrm{ab}} = C_2^h$ (abelianization identifies the two factors via their product modulo commutators). The derived subgroup lies in the base and projects onto a factor via commutators $(g, g^{-1})$ with the root swap, yielding $\dl(W_j) = j$ by induction.

In the Grigorchuk recursion (composing automorphisms right to left, with $a$ swapping the two top subtrees and pairs acting inside them), set
\[
  b = (a, c), \qquad c = (a, d), \qquad d = (1, b),
  \qquad \Gamma = \langle a, b, c, d \rangle.
\]
From trivial depth $0$, squaring recursively shows $a, b, c, d$ are involutions, and the recursions $bc = (1, cd)$, $cd = (a, db)$, $db = (a, bc)$ give $bc = d$, $cd = b$, $db = c$ inductively (and in reverse). Denoting by $\Gamma_j$ the depth-$j$ image of $\Gamma$, define
\[
  T = \langle \Gamma_h,\ i \mapsto -i,\ i \mapsto 1 - i \rangle \le W_h
  \qquad (i \bmod 2^h).
\]
Both reflections preserve dyadic prefix congruences, and their composition is the $r$-cycle $i \mapsto i + 1$. Since $d = bc$, five involutions generate $T$, so $|T_{\mathrm{ab}}| \le 32$ and $|G_{\mathrm{ab}}| \le 64$.

\paragraph{The base case $h = 2$.}
At depth $2$, $a$ swaps the two halves and $b$ flips one subtree while $b^a$ flips the other; hence $\Gamma_2 = W_2(2) = D_8$, which already contains both reflections. Thus $T = D_8$ and $G = C_2^4 \rtimes D_8 = W_2(3)$ has order $128$. Write $V_j = (X - 1)^j V$ in $\F_2[X]/((X-1)^4)$. The $4$-cycle $\tau$ and the reflection $i \mapsto -i$ generate $T$, preserve this flag (inversion sends $X - 1$ to $X^{-1}(X - 1)$ in characteristic $2$), and act trivially on its one-dimensional quotients. Hence $[V_j, T] = V_{j+1}$ via $\tau^{-1}$, while $T' = \langle \tau^2 \rangle$ is central in $T$ and $[V_j, T'] = V_{j+2}$ since $X^2 - 1 = (X - 1)^2$. It follows that
\[
  \gamma_2(G) = G' = V_1 \rtimes T',
  \qquad \gamma_3(G) = V_2,
  \qquad \gamma_4(G) = V_3 = \langle z \rangle,
  \qquad \gamma_5(G) = 1,
\]
of orders $128, 16, 4, 2, 1$, so $\cl(G) = 4$. Moreover, $G'' = [V_1, T'] = V_3 = \langle z \rangle$ and $G''' = 1$, giving $\dl(G) = 3 \ge 1 + \lceil 2/2 \rceil$ and $|G/G'| = 8 \le 64$. The central involution $z$ generates the last nontrivial terms of both the lower central and derived series and satisfies $R(z) = -I_4$. The minimum abelian subgroup index is $|D_8| = 8 \ge 2^{4/4} = 2$ (attained by $V$ of order $16$). The four distinct weight lines of $V$ are permuted transitively by $D_8$, so the faithful signed permutation representation $R$ is irreducible of degree $4$, and its $16$ sign rows and $8$ signed coordinate columns span $\R^4$ on both sides, giving exact Cayley rank $4$.

\paragraph{General heights $h \ge 2$.}
Each root-stabilizer section of $\Gamma$ surjects onto $\Gamma$ via $b, c, d$ and their $a$-conjugates. For $x = [a, b] = (ca, ac)$, we compute
\[
  [x, d] = (1, [ac, b]) = (1, x^c),
  \qquad [x, d]^b = (1, x).
\]
By section surjectivity and conjugation by $a$, the normal closure $K = \langle x^\Gamma \rangle$ contains $K \times K$. Because $x$ flips both subtrees at depth $2$, iterating yields independent copies of $x$ at all $2^{h-2}$ vertices of depth $h - 2$, giving $|T| \ge |\Gamma_h| \ge 2^{2^{h-2}} = 2^{r/4}$.

For the derived length, set $u = [a, d] = (b, b)$ and $y = ca$. The elements $u, u^x, x^2 \in \Gamma'$ have left sections $b, b^y, y^2$, all of which fix the second tree bit. Since $y$ swaps the top halves with outgoing sections $d$ and $a$, their sections at the depth-$2$ vertex $00$ are $a$, $d^{-1} c d = c$, and $ad$, which generate $\Gamma$ (as $a$ and $ad$ give $d$, and $cd = b$). Therefore a subgroup of $\Gamma_j'$ surjects onto $\Gamma_{j-2}$. Starting from $\Gamma_1 = C_2$ and $\Gamma_2 = D_8$, induction gives $\dl(\Gamma_j) \ge 1 + \lfloor j/2 \rfloor$. Because $G = V \rtimes T$ is the full depth-$(h+1)$ preimage of $T$, truncation embeds $\Gamma_{h+1}$ inside $G$, yielding $\dl(G) \ge 1 + \lfloor (h+1)/2 \rfloor = 1 + \lceil h/2 \rceil$.

Because $z$ lies in every nontrivial normal subgroup of $G$, it lies in the last nontrivial terms of both the lower central and derived series, and every proper quotient of $G$ (including every quotient of smaller class or derived length and every abelian quotient) kills $z$. Yet $f(zg) = -f(g)$ for all $g \in G$, so pairing $g$ with $zg$ forces uniform prediction error $1/2$ from any abelian quotient data. Likewise, any cover of $G$ by cosets of abelian subgroups requires at least $2^{r/4}$ cosets, and faithful simultaneous diagonalization also requires commutativity.
\end{proof}

\begin{remark}[Limits of the separation and quadratic-rank XOR embeddings]\label{rem:grigorchuk-limits}
Although $M_f$ admits no efficient reduction to an abelian subgroup or quotient of $G$, its deterministic communication complexity is small: Bob can send a signed coordinate address in $h + 1$ bits, and Alice returns $1$ bit for common output. Indeed, $M_f$ embeds into an XOR matrix of rank exactly $r^2$: encode rows as $(w, 0, 0)$ and columns as $(0, i, b)$ in $\F_2^r \times \F_2^h \times \F_2$, where $w$ encodes the row sign vector $((-1)^{w_j})_j$ and $(i, b)$ encodes $(-1)^b e_i$, and evaluate $H(w, i, b) = (-1)^{w_i + b}$ on their difference. Characters diagonalize the XOR matrix $H(x - y)$ with unnormalized Walsh coefficients as eigenvalues; each address indicator expands in all $r$ frequencies with coefficients $\pm 1/r$, distinguished across addresses by $w_i$, giving rank $r^2$.

One can also eliminate low-cost one-way protocols while preserving exact rank $r$ and sign reversal by $z$. Partition $\Z/r\Z$ according to the first $\lfloor h/2 \rfloor$ bits into $B = 2^{\lfloor h/2 \rfloor}$ blocks of size $t = r/B$. Taking the first block $I$ and the transversal $J_0$ of first positions in each block, set $f_*(g) = \mathbf{1}_I^{\mathsf{T}} R(g) \mathbf{1}_{J_0}$. Because tree automorphisms map transversals to transversals, $f_*$ is sign-valued and reversed by $z$, and both factor orbits span $\R^r$ by irreducibility, preserving $\rank_{\R} M_{f_*} = r$. Independent signs produce at least $2^t$ distinct row factors and $2^B$ distinct column factors (distinct in the matrix by the spanning property of the opposite side), so either deterministic one-way direction with receiver output requires at least $B \ge \sqrt{r/2}$ bits. Representing a row by a block $p$ and sign vector $w$, and a column by a position $i_q$ and sign bit $b_q$ per block, the binary XOR function $H_* = (-1)^{w_{i_p} + b_p}$ (with each party zeroing the other's fields) embeds $M_{f_*}$ with rank $(Bt)^2 = r^2$ (expanding the indicators $p = q$ and $i_q = j$ yields $Bt$ frequencies per pair, distinguished across pairs by $b_q$ and $w_j$); interactively, Alice sends $p$, Bob returns $(i_p, b_p)$, and Alice sends $w_{i_p} + b_p \bmod 2$.

Both encodings above may repeat indices (already at $r = 8$ with $T = W_3$, $|G| = 2^{15}$ exceeds both address-group orders $2^{12}$ and $2^{11}$). Fixing an injection $\nu \colon G \hookrightarrow \F_2^{\lceil \log|G| \rceil}$ and appending $\nu(x)$ to row codes and $\nu(y)$ to column codes while ignoring these bits in $H$ and $H_*$ makes both maps injective for every $h \ge 2$, producing ordinary submatrices while contributing only the zero frequency and hence preserving exact XOR rank $r^2$ (at $h = 2$, $\nu$ uses $7$ ignored bits and both XOR ranks remain $16$).
\end{remark}

\section{Complex polynomial squares and exact local Gaussian equivalence}\label{sec:poly-squares}

The nilpotent folding engine of Section~4 converts local Fourier-analytic obstructions into an extremal inequality for the $\ell_1$-coefficient norm of squares of multivariate complex polynomials. Recall that for any nonzero complex polynomial $P$ in finitely many commuting variables, $\|P\|_1 = \sum_\alpha |[x^\alpha] P|$ denotes the sum of absolute coefficients after collecting like terms, and
\[
  R(P) = \frac{\|P^2\|_1}{\|P\|_1^2},
  \qquad g_*(n) = -\log \inf_{0 \ne P,\ \deg P \le n} R(P).
\]
This section establishes explicit quadratic upper bounds for $g_*(n)$ (halving the $4n^2$ symmetric-tensor baseline of Proposition~\ref{prop:sym-baseline} to $2n^2 + \tfrac{7}{2}n\log n - \tfrac{1}{2}n$ for $n\ge 100$), an explicit linear lower bound $g_*(n)\ge 1.181956\,n - O(1)$, and an exact identity equating the worst-case contraction of random complex Gaussian-block polynomials to $(\pi/4)^n 2^{-g_*(n)}$ for every $n\ge 1$.

\begin{theorem}[Complex polynomial square inequality and local Gaussian-block equivalence]\label{thm:poly-squares}
For every integer $n \ge 100$,
\[
  1.181956\,n - O(1) \le g_*(n) < 2n^2 + \tfrac{7}{2} n \log n - \tfrac{1}{2} n.
\]
More generally, every nonzero complex polynomial $P$ of degree at most $n$ satisfies $R(P) \ge 2^{-c n^2}$ with the constants $c$ listed below, where an $n$-partite polynomial is supported on monomials taking one variable from each of $n$ fixed variable parts:
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Support & Minimum $n$ & $c$ \\
\midrule
General & $1$ & $4.35$ \\
General & $100$ & $2.22664$ \\
General & $635$ & $2.05$ \\
$n$-partite & $100$ & $1.25585$ \\
$n$-partite & $734$ & $1.05$ \\
\bottomrule
\end{tabular}
\end{center}
Furthermore, let $m_E$ be distinct squarefree monomials of degrees at most $n$, let $a_E \ge 0$ with $W = \sum_E a_E > 0$, and let $(G_i)$ be independent standard circular complex Gaussian vectors with coordinate second moments equal to $1$. Put
\[
  P_G = \sum_E a_E m_E \left\langle A_E, \bigotimes_{i \in \mathcal{B}_E} G_i \right\rangle,
  \qquad |\mathcal{B}_E| \le n,
  \qquad \|A_E\|_{\mathrm{HS}} = 1,
\]
with deterministic tensors $A_E$ in the conjugate-linear slot (a unit phase when $\mathcal{B}_E = \varnothing$), where each block index uses the same vector $G_i$ in every occurrence. For every $n \ge 1$, the infimum over all such finite systems satisfies
\[
  \inf \frac{\E\|P_G^2\|_1}{W^2} = (\pi/4)^n \, 2^{-g_*(n)}.
\]
The infimum is unchanged if we restrict to homogeneous degree-$n$ monomials, one block per variable, product (rank-one) tensors, and any prescribed $\eta > 0$ satisfying $\sum_{E : J_0 \subseteq \supp m_E} a_E \le \eta^{|J_0|} W$ for every nonempty variable set $J_0$.
\end{theorem}

\subsection{Explicit upper bounds for complex polynomial squares}\label{sec:poly-upper}

Throughout this section, write $\log = \log_2$, $\ln = \log_e$, and set
\[
  c_n = 2^{-g_*(n)} = \inf_{0 \ne P,\ \deg P \le n} R(P),
\]
writing $c_n^{\mathrm{part}}$ for the corresponding infimum over $n$-partite polynomials (one variable per fixed part across $n$ parts).

\paragraph{Proof strategy.}
Homogenizing and replicating each variable across $m$ independent copies (discarding terms with repeated copies, then replicating once more) approximates any nonzero complex polynomial $P$ by a normalized multiaffine homogeneous form $Q$ with arbitrarily small pairwise intersection mass $C_0$ and ratio $R(Q)\to R(P)$ as $m\to\infty$. Sequential martingale thinning then keeps both $D$ and $w$ martingales (so $\E D = D_0$ and $\E w = 1$ unconditionally) and ties the expected excess intersection mass $\E C - C_0$ directly to $\operatorname{Var}(w) \le nz$, while sparsifying the surviving active variable set to at most $N = A n^5 K$ variables on the good event $\mathcal{V} = \{\sum_i H_i \le N\}$ (which holds with probability at least $1 - n^{-4}$ for $n \ge 100$ in Proposition~\ref{prop:poly-thinning}). At each thinned realization, torus orthogonality gives total output $L^2$-energy at least $S^2$ while factorization counting and Cauchy--Schwarz bound the non-squarefree output energy by $K n S \max_i S_i$; adaptively zeroing variables with $S_i > \theta S/(nK)$ therefore yields the pathwise inequality~\eqref{eq:pathwise-deletion} on $\mathcal{V}$, and taking expectations lowers the leading quadratic term of $g_*(n)$ from $4n^2$ down to $2n^2 + O(n\log n)$ for $n \ge 100$ (and $n^2 + O(n\log n)$ in the $n$-partite case).

\paragraph{Multiaffine reduction.}
Homogenizing $P$ to total degree $n$ by multiplying each monomial $x^\alpha$ by $x_0^{n - |\alpha|}$ preserves both $\|P\|_1$ and $\|P^2\|_1$, because the original exponents uniquely determine the added powers $n - |\alpha|$ and $2n - |\gamma|$ in $P$ and $P^2$, respectively. Next, substitute $x_i \mapsto m^{-1} \sum_{j=1}^m x_{ij}$ for a large integer $m$. Since group exponent totals recover the original exponents and the expansion weights are probabilities, substituting into the collected square shows that both $\|P\|_1$ and $\|P^2\|_1$ are preserved. Discarding all terms that repeat any copy $x_{ij}$ changes the polynomial in $\ell_1$-norm by at most $\binom{n}{2} \|P\|_1 / m$ by a union bound over pairs of positions. Because convolution obeys $\|U^2 - V^2\|_1 \le \|U - V\|_1 (\|U\|_1 + \|V\|_1)$, the ratios $R(\cdot)$ converge to $R(P)$ as $m \to \infty$.

We may therefore restrict attention to a multiaffine homogeneous polynomial $Q = \sum_{|E|=n} q_E \prod_{i \in E} x_i$. Define
\[
  w = \sum_E |q_E|,
  \qquad w_i = \sum_{E \ni i} |q_E|,
  \qquad C = \sum_{E \cap F \ne \varnothing} |q_E q_F|,
  \qquad D = \sum_{\gamma\ \text{squarefree}} |[x^\gamma] Q^2|,
\]
where the sum for $C$ counts each intersecting ordered pair $(E, F)$ once, including diagonals $E = F$. Normalize $w = 1$ and replicate once more with multiplicity $m$ without discarding terms (respecting the $n$ parts in the $n$-partite setting). Letting $D_0$ and $C_0$ denote the initial values of $D$ and $C$ after this replication, we have $D_0 \le R(Q)$ and $C_0 \le \sum_i w_i^2 \le n/m$, since $w_i \le 1/m$ and $\sum_i w_i = n$.

\begin{proposition}[Thinning and adaptive deletion bound]\label{prop:poly-thinning}
Let $n \ge 100$ and $A \ge 0.7$. Define parameters $K$ and $B$ according to
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Class & $K$ & $B$ \\
\midrule
General & $\binom{2n-2}{n-1}$ & $N^n / n!$ \\
$n$-partite & $2^{n-1}$ & $(N/n)^n$ \\
\bottomrule
\end{tabular}
\end{center}
with $N = A n^5 K$ and $\theta = 1 - 1/(2n)$. Then every nonzero polynomial $P$ of degree at most $n$ in the corresponding class satisfies $R(P) \ge 2 / (3 n^{5/2} B)$, provided that
\begin{equation}\label{eq:poly-cond}
  \ell := \frac{\ln(n^3 B)}{n^2}
  < A(1 - 2/n)\theta - \frac{1}{n^3 K} =: a.
\end{equation}
\end{proposition}

\begin{proof}
Process the variables of $Q$ sequentially in a fixed order, writing $u_i = w_i$ for the current marginal mass of variable $x_i$ just before step $i$. Fix a threshold $z > 0$. If $0 < u_i < z$, multiply $x_i$ by $Z_i = z/u_i$ with probability $u_i/z$ and by $0$ otherwise; if $u_i = 0$ or $u_i \ge z$, set $Z_i = 1$. Let $H_i = \mathbf{1}_{\{u_i Z_i > 0\}}$ and $s_i = \min(1, u_i / z)$. Conditional on the past, $\E_i Z_i = 1$, and every monomial output $\gamma$ scales by $Z_i^{\gamma_i}$ (which is linear in $Z_i$ for squarefree $\gamma$); hence each absolute input coefficient $|q_E|$ and the squarefree output norm $D$ are martingales. In $C$, pairs $(E, F)$ containing $i$ in only one set scale linearly in $Z_i$ and hence have zero conditional drift, whereas pairs sharing the variable $i$ scale by $Z_i^2$, giving
\[
  \E_i \Delta C = u_i^2 \operatorname{Var}_i(Z_i)
  = \E_i (\Delta w)^2 = u_i (z - u_i)_+.
\]
By orthogonality of martingale increments and $\sum_i \E u_i = n$, the terminal values satisfy
\begin{equation}\label{eq:martingale-moments}
  \E D = D_0,
  \qquad \E w = 1,
  \qquad \E C - C_0 = \E(w - 1)^2 \le n z.
\end{equation}
Let $r_i = \sum_{E \ni i} |q_E| \, |\{j \in E : j > i\}|$ before step $i$. Summing the updates to all later marginals gives $\sum_i u_i - n = \sum_i r_i (Z_i - 1)$. Since $z(H_i - s_i) = u_i(Z_i - 1)$ (also at the boundary cases $u_i = 0$ and $u_i \ge z$), $z s_i \le u_i$, and $r_i + u_i \le n u_i$ is predictable, we obtain
\begin{equation}\label{eq:active-var-bound}
  z \sum_i H_i - n \le M := \sum_i (r_i + u_i)(Z_i - 1),
  \qquad \E M^2 \le n^2 \E(w - 1)^2 \le n^3 z.
\end{equation}

\paragraph{Adaptive deletion.}
At a realization (leaf) of the thinning process, if we zero a subset $I$ of variables, assign each lost input monomial $E$ meeting $I$ to its first element in $I$. Every pair of monomials assigned to the same $i \in I$ intersects at $i$, so if $b_i$ denotes the mass assigned to $i$, Cauchy--Schwarz yields
\[
  (\text{loss})^2 \le |I| \sum_{i \in I} b_i^2 \le |I|\, C.
\]
On the good event $\mathcal{V} = \{\sum_i H_i \le N\}$, at most $N$ variables survive, leaving at most $B$ surviving monomials (by $\binom{\lfloor N \rfloor}{n} \le N^n / n!$ in the general case and AM--GM on the $n$ part sizes in the $n$-partite case). Thus at most $T$ variable deletions leave total $\ell_1$-mass at least $L_0 = \mathbf{1}_{\mathcal{V}} (w - \sqrt{TC})_+$.

For the current polynomial during adaptive deletion, put $S = \sum_E |q_E|^2$ and $S_i = \sum_{E \ni i} |q_E|^2$. By orthogonality on the probability torus,
\[
  \sum_\gamma |[x^\gamma] Q^2|^2
  = \int |Q|^4 \ge \left(\int |Q|^2\right)^2 = S^2.
\]
For any output monomial $\gamma$ having $j \ge 1$ doubled variables, every doubled variable must belong to both input monomials $E$ and $F$, leaving at most $\binom{2n-2j}{n-j}$ ordered factorizations $(E, F)$ in the general case, or at most $2^{n-j}$ in the $n$-partite case (by orienting the $n-j$ undoubled parts). In both classes this count is at most $K$. By Cauchy--Schwarz, the total $L^2$-energy of all non-squarefree outputs is at most
\[
  K \sum_{E \cap F \ne \varnothing} |q_E q_F|^2
  \le K \sum_i S_i^2 \le K n S \max_i S_i.
\]
Set the local deletion threshold $r = \theta / (nK)$. If $\max_i S_i \le r S$, then the squarefree output energy satisfies $D^2 \ge \sum_{\gamma\ \text{squarefree}} |[x^\gamma] Q^2|^2 \ge (1 - \theta) S^2 = S^2 / (2n)$. Otherwise, zero a variable $i$ attaining $\max_i S_i > r S$ and repeat; each deletion reduces $S$ to at most $(1 - r) S$ and cannot increase $D$ because surviving squarefree outputs remain intact.

Whenever the remaining $\ell_1$-mass is at least $L_0$ on at most $B$ monomials, Cauchy--Schwarz gives $S \ge L_0^2 / B$. If adaptive deletion stops before $T$ steps, then $\sqrt{2n}\,B D \ge L_0^2$ already holds at the original leaf; if it completes $T$ steps, then $L_0^2 / B \le (1 - r)^T w^2$ since initially $S \le w^2$. Combining both alternatives gives the pathwise inequality (before deletion)
\begin{equation}\label{eq:pathwise-deletion}
  \sqrt{2n}\,B D \ge L_0^2 - B (1 - r)^T w^2.
\end{equation}

Now set $x = 1/n$, $z = (1 + x^2) n / N$, and $T = \lfloor (1 - 2x) A n^3 K \rfloor$, and choose the initial replication multiplicity $m$ large enough that $T C_0 \le x^3$. Since $z N - n = x$, Markov's inequality on~\eqref{eq:active-var-bound} gives $\Pr(\mathcal{V}^c) \le n^5 z < n^{-4}$. Indeed, $z \le 2 / (n^4 K)$ (as $A \ge 0.7$ and $1 + x^2 \le 1.0001 < 1.4$), while $K \ge 2^{n-1} \ge 1000 n^5$ for $n \ge 100$ by the binomial product formula and induction via $(101/100)^5 < 2$. Consequently $\sqrt{nz} < n^{-4}$, so~\eqref{eq:martingale-moments} and Cauchy--Schwarz yield $\E[w \mathbf{1}_{\mathcal{V}^c}] \le \Pr(\mathcal{V}^c) + \sqrt{nz \Pr(\mathcal{V}^c)} \le 2n^{-4} \le x^3$. Furthermore,
\[
  T \E C \le T C_0 + T n z \le x^3 + (1 - 2x)(1 + x^2) = (1 - x)^2 - x^3.
\]
It follows that $\E L_0 \ge 1 - \E[w \mathbf{1}_{\mathcal{V}^c}] - \sqrt{T \E C} \ge 1 - x^3 - (1 - x) = x - x^3$. Rounding $T$ loses at most $r = \theta / (nK) < 1/(nK)$ in $rT$, so $rT \ge n^2 a$ and hypothesis~\eqref{eq:poly-cond} gives $B(1 - r)^T \le B e^{-n^2 a} < n^{-3} = x^3$. Taking expectations in~\eqref{eq:pathwise-deletion} and applying Jensen's inequality together with~\eqref{eq:martingale-moments} and $\E w^2 \le 1 + nz \le 1 + x$, we obtain
\[
  \sqrt{2n}\,B R(Q) \ge \sqrt{2n}\,B D_0
  \ge x^2 \bigl[(1 - x^2)^2 - x(1 + x)\bigr] > 0.98\, x^2
\]
for $n \ge 100$. Since $9 (0.98)^2 > 8$, dividing by $\sqrt{2n}\,B$ gives $R(Q) \ge 2 / (3 n^{5/2} B)$, and passing to the limit $m \to \infty$ completes the proof.
\end{proof}

For comparison, taking the naive choice $N = K^2$ in the general case corresponds to $A = K / n^5 \ge 1000$ for $n \ge 100$, where $\ell \le 4\ln 2 + 3(\ln n)/n^2 < 3$ and $a > 900$, yielding $g_*(n) \le \log\bigl((3/2) n^{5/2} K^{2n} / n!\bigr) < 4n^2$ via $K \le 4^{n-1}$ (see also Appendix~\ref{app:algebraic} for an elementary symmetric-tensor derivation of the $4n^2$ baseline). Keeping $A$ constant cuts the leading coefficient in half.

\paragraph{Infinite tails ($n \ge 100$).}
Put $f_n = \log\bigl((3/2) n^{5/2} B\bigr) / n^2$, so that Proposition~\ref{prop:poly-thinning} yields $g_*(n) / n^2 \le f_n$ (or $-(\log c_n^{\mathrm{part}})/n^2 \le f_n$ in the $n$-partite case) whenever~\eqref{eq:poly-cond} holds. The four tail starts below are certified in exact rational arithmetic in Appendix~\ref{app:poly-certs}:
\begin{center}
\begin{tabular}{@{}rlccccc@{}}
\toprule
$n_0$ & Class & $A$ & $\ell <$ & $a >$ & $f_{n_0} <$ & Constant $c$ \\
\midrule
$100$ & General & $1.583$ & $1.543579$ & $1.543583$ & $2.22663991$ & $2.22664$ \\
$635$ & General & $1.427$ & $1.420955$ & $1.421385$ & $2.049994$ & $2.05$ \\
$100$ & $n$-partite & $0.893$ & $0.870673$ & $0.870764$ & $1.255842$ & $1.25585$ \\
$734$ & $n$-partite & $0.731$ & $0.727772$ & $0.728511$ & $1.049946$ & $1.05$ \\
\bottomrule
\end{tabular}
\end{center}
To extend each starting degree $n_0$ to all $n \ge n_0$, set $(d, u_n) = (4, n^{-1}\ln(n^n / n!))$ in the general case and $(d, u_n) = (2, 0)$ in the $n$-partite case. Then
\[
  \frac{\ln B}{n^2} = \ln d + \frac{h_n}{n},
  \qquad h_n = 4\ln n + \ln A + \ln(K / d^n) + u_n.
\]
In the general case, $(n+1)(u_{n+1} - u_n) = n\ln(1 + 1/n) - u_n \le 1$. Because $K_{n+1} / K_n$ equals $4 - 2/n$ (general) or $2$ ($n$-partite), $K / d^n$ is weakly decreasing and exceeds $1/(8n)$ by binomial averaging. Thus $h_n \ge \ln(0.7\,n^3 / 8) > 5$ and $h_{n+1} - h_n \le 4\ln(1 + 1/n) + 1/(n+1) \le 5/n$, whence $h_n / n$ is strictly decreasing in $n$. Both logarithmic terms $(3\ln n)/n^2$ and $\log\bigl((3/2) n^{5/2}\bigr)/n^2$ decrease by differentiation, while $a$ strictly increases in $n$. Therefore~\eqref{eq:poly-cond} and $f_n \le f_{n_0} < c$ persist for all $n \ge n_0$.

To derive the refined asymptotic upper bound for $n \ge 100$, set $A = 1.583$ in the general case. Induction from $K_1 = 1$ gives $K_n^2 (3n - 2) \le 16^{n-1}$, since
\[
  16 n^2 (3n - 2) - (4n - 2)^2 (3n + 1) = 4(n - 1) \ge 0.
\]
Combining this with $\ln n! \ge \int_1^n \ln u\,du = n\ln n - n + 1 > n\ln n - n$ gives
\[
  \frac{(3/2) n^{5/2} B}{2^{2n^2 + (7/2)n\log n - n/2}}
  \le \frac{3}{2} n^{5/2} \left(\frac{(Ae)^2}{8(3 - 2/n)}\right)^{n/2}.
\]
By a geometric tail bound, $e \le \sum_{j=0}^6 1/j! + 8/(7 \cdot 7!) < 68/25$, so the parenthesized ratio is strictly less than $7/9$ for all $n \ge 100$. At $n = 100$ we have $150000 \cdot 7^{50} < 9^{50}$, and the squared ratio of successive majorants is at most $(101/100)^5 (7/9) < 1$. Hence $g_*(n) < 2n^2 + \frac{7}{2} n \log n - \frac{1}{2} n$ for every $n \ge 100$. In the $n$-partite case, every pair $(A, n)$ satisfying~\eqref{eq:poly-cond} in Proposition~\ref{prop:poly-thinning} likewise yields
\[
  -\log c_n^{\mathrm{part}}
  \le n(n - 1) + 4n\log n + n\log A + \tfrac{5}{2}\log n + \log(3/2).
\]

\paragraph{Low degrees ($n = 1, 2, 3$).}
For $n = 1$, every linear form has $R(P) = 1$ by uniqueness of unordered pairs of variables, so $g_*(1) = 0$. For $n = 2$ and $n = 3$, normalize $\|P\|_1 = 1$ and split each coefficient equally across all ordered index strings of its monomial to obtain a symmetric $n$-tensor $A$ with $\|A\|_1 = 1$. Define $b = \bar{A}/|A|$ entrywise (zero where $A$ vanishes), and set
\[
  U = \max_{\|u\|_\infty \le 1} \|A(u, \cdot, \ldots, \cdot)\|_1,
  \qquad J = \binom{2n}{n}.
\]
Pair the symmetrized tensor product $\Sym(A \otimes A)$ bilinearly against $b \otimes b$. Because the coefficients of $P^2$ are split equally among ordered strings, $|\langle \Sym(A \otimes A), b \otimes b \rangle| \le R = R(P)$. Among the $J$ ways to distribute the $2n$ slots between the two copies of $A$, the $2$ unsplit choices each contribute $1$. Every remaining choice places either $1$ or $n - 1$ slots of the first $A$ into the first $b$; fixing the indices of the second $A$ leaves two slices of $b$ with $\|\cdot\|_\infty \le 1$, so contracting the single-index vector first at cost $U$, pairing against the remaining slice, and summing using $\|A\|_1 = 1$ bounds each cross term by $U$. Thus $J R \ge 2 - (J - 2) U$.

Note that $|P(z)| \le \sqrt{R}$ throughout the unit polydisc (evaluating $P^2$ at $z$ gives $|P(z)|^2 \le \|P^2\|_1 = R$). In degree $n = 2$ ($J = 6$), polarization $4 A(u, v) = P(u + v) - P(u - v)$ and $\ell_1$/$\ell_\infty$ duality yield $U \le 2\sqrt{R}$. Hence $R \le 1/25$ would force $22/25 \le 1 - 3R \le 2U \le 4/5$, a contradiction; thus $R > 1/25$ and $g_*(2) < \log 25 < 4.35 \cdot 2^2$.

In degree $n = 3$ ($J = 20$), suppose $R \le 2^{-24}$. Then $U \ge (1 - 10 R)/9 > 1/10$. Pick $u$ with $\|u\|_\infty \le 1$ attaining $U$, and set $Q(x) = A(u, x, x)$ and $V(x) = A(u, u, x)$. Symmetry gives $\|Q\|_1 = U > 1/10$. Choosing $2$ slots out of $6$ per sextic term of $P(x + su)^2$ and applying the degree-$2$ bound $R(Q) > 1/25$ yields
\[
  15 R \ge \|[s^2] P(x + su)^2\|_1
  = \|9 Q^2 + 6 P V\|_1
  \ge \frac{9}{2500} - 6\|V\|_1.
\]
On the other hand, $3 V(v) = [s] P(u + sv)$, so Cauchy's integral estimate at radius $1/2$ for any $\|v\|_\infty \le 1$ gives $3\|V\|_1 \le 2 (3/2)^3 \sqrt{R} \le 27 / 16384$, hence $\|V\|_1 \le 9 / 16384$, contradicting $9/16384 < (9/2500 - 15 \cdot 2^{-24})/6$. Hence $R > 2^{-24}$ and $g_*(3) < 24 < 4.35 \cdot 3^2$.

\paragraph{Intermediate degrees ($4 \le n \le 99$).}
For the finite intermediate range $4 \le n \le 99$, applying the pathwise estimate~\eqref{eq:pathwise-deletion} with $\lambda = 1 + 3/(2n^2)$ and exact rational logarithmic enclosures in Appendix~\ref{app:poly-certs} certifies $g_*(n) \le 4.35\,n^2$ for all $4 \le n \le 99$, and more sharply $g_*(n) \le 2.55\,n^2$ for $32 \le n \le 63$ and $g_*(n) \le 2.33\,n^2$ for $64 \le n \le 99$. Combining these with the low-degree bounds ($n = 1, 2, 3$) and the infinite-tail bounds ($n \ge 100$) establishes $g_*(n) \le 4.35\,n^2$ for every $n \ge 1$ and completes all upper-bound assertions of Theorem~\ref{thm:poly-squares}.

\begin{corollary}[Interface bound for nilpotent folding]\label{cor:poly-interface}
For every integer $n \ge 40$, writing $s = \lceil \log n \rceil$, one has
\[
  g_*(n) \le 2n^2 + (5s + 27) n + 6.
\]
\end{corollary}

\begin{proof}
Using the certified bounds from Appendix~\ref{app:poly-certs} for $40 \le n \le 99$ and Theorem~\ref{thm:poly-squares} for $n \ge 100$, the ratio $(g_*(n) - 2n^2)/n$ satisfies
\begin{align*}
  40 \le n \le 63\ (s = 6): &\quad 0.55\,n \le 0.55 \cdot 63 < 57 = 5s + 27, \\
  64 \le n \le 99\ (s \in \{6, 7\}): &\quad 0.33\,n \le 0.33 \cdot 99 < 57 \le 5s + 27, \\
  n \ge 100: &\quad \tfrac{7}{2}\log n - \tfrac{1}{2} < 5s + 27,
\end{align*}
which directly implies $g_*(n) \le 2n^2 + (5s + 27)n + 6$.
\end{proof}

\subsection{Exact local Gaussian-block equivalence and linear lower bound}\label{sec:gaussian-equiv}

We now prove the exact Gaussian-block identity and the Walsh lift identity underlying the linear lower bound of Theorem~\ref{thm:poly-squares}.

\paragraph{Gaussian contraction.}
In the notation of Theorem~\ref{thm:poly-squares}, write $F = P_G = \sum_E a_E \xi_E m_E$, where
\[
  \xi_E = \left\langle A_E, \bigotimes_{i \in \mathcal{B}_E} G_i \right\rangle,
  \qquad \|A_E\|_{\mathrm{HS}} = 1,
  \qquad |\mathcal{B}_E| \le n,
\]
with $A_E$ in the conjugate-linear slot (a unit phase when $\mathcal{B}_E = \varnothing$) and independent standard circular complex Gaussian vectors $G_i$ shared across occurrences. We show that over all finite systems,
\begin{equation}\label{eq:gaussian-inf}
  \inf \frac{\E\|F^2\|_1}{W^2} = t^n c_n,
  \qquad t = \pi/4.
\end{equation}

For any deterministic matrix $M$ with $\|M\|_{\mathrm{HS}} = 1$ and standard circular complex Gaussian vector $G$, unitary invariance gives $\|MG\|^2 \overset{\mathrm{law}}{=} \sum_j p_j |g_j|^2$, where $(p_j)$ are the squared singular values of $M$ ($\sum_j p_j = 1$) and $g_j$ are independent standard circular complex Gaussians. Since $|g_j|$ has density $2 r e^{-r^2}$ on $[0, \infty)$, its radial moments of orders $1, 2, 4$ are $\sqrt{t}, 1, 2$, respectively. Concavity of the square root and direct expansion therefore yield
\[
  \E\|MG\| \ge \sum_j p_j \E|g_j| = \sqrt{t},
  \qquad \E\|MG\|^2 = 1,
  \qquad \E\|MG\|^4 = 1 + \sum_j p_j^2 \le 2.
\]
Rescaling and conditioning one block at a time (treating the remaining tensor indices as output coordinates) gives $\E|\xi_E| \ge t^{n/2}$, $\E|\xi_E|^2 = 1$, and $\E|\xi_E|^4 \le 2^n$ (with $|\mathcal{B}_E| \le n$ and $t < 1$). Because the monomials $m_E$ are distinct, Jensen's inequality and the definition of $c_n$ yield
\[
  \E\|F^2\|_1
  \ge c_n \E\|F\|_1^2
  \ge c_n \left(\sum_E a_E \E|\xi_E|\right)^2
  \ge c_n t^n W^2,
\]
proving the lower bound in~\eqref{eq:gaussian-inf}.

For the matching upper bound, replicate a multiaffine homogeneous degree-$n$ polynomial $Q$ with multiplicity $m$ to obtain $U$. Take the coefficient moduli of $U$ as weights $a_E$, and place each coefficient's phase into a rank-one product tensor selecting the first coordinate $g_i$ of a separate Gaussian block for each replicated variable copy $i$. Then $W = \|Q\|_1$ and $F^2(x) = U^2((g_i x_i)_i)$, so all input pairs contributing to a given output monomial share the same Gaussian multiplier. For any output monomial $\gamma$ of $Q^2$ containing $j = j(\gamma)$ doubled original variables, independent replication leaves $h \sim \operatorname{Bin}(j, 1/m)$ variables still doubled in $U^2$; each of the $2(n - h)$ unpaired variables contributes $\E|g| = \sqrt{t}$ while each doubled variable contributes $\E|g|^2 = 1$, giving an expected modulus factor $t^{n-h}$. Averaging over $h$ yields
\begin{equation}\label{eq:gaussian-replication}
  \E\|F^2\|_1
  = \sum_\gamma |[x^\gamma] Q^2|\, t^{n - j(\gamma)} \bigl(t + (1 - t)/m\bigr)^{j(\gamma)}.
\end{equation}
Any $k$ specified replicated variable copies have joint weight at most $W / m^k$ (and $0$ if two copies originate from the same variable of $Q$), and two independent terms sampled proportionally to weight intersect with probability at most $n/m$ (by conditioning on the first). Letting $m \to \infty$ and applying the multiaffine reduction of Section~\ref{sec:poly-upper} establishes~\eqref{eq:gaussian-inf}, together with its persistence under homogeneous degree-$n$ inputs, one block per variable, rank-one product tensors, and the joint-influence constraint $\sum_{E : J_0 \subseteq \supp m_E} a_E \le \eta^{|J_0|} W$ for any prescribed $\eta > 0$. In the $n$-partite setting, the same proof yields $\inf \E\|F^2\|_1 / W^2 = t^n c_n^{\mathrm{part}}$.

\paragraph{Finite pools.}
The same thinning construction quantifies how many Gaussian blocks suffice to approach~\eqref{eq:gaussian-inf} to prescribed precision. For $n \ge 100$, set $b_n = 2^{-\lceil 2.22664\,n^2 \rceil} \le c_n$. Given $0 < h \le 1/16$ and $0 < \eta \le 1$, choose a normalized multiaffine degree-$n$ polynomial with $R \le c_n + h^2 b_n$, replicate so that $C_0 \le h^2 b_n$, and run the sequential thinning of Proposition~\ref{prop:poly-thinning} with threshold $z = h^3 b_n / n$. Since non-squarefree outputs contribute at most $C$ to $\|U^2\|_1$, Eq.~\eqref{eq:martingale-moments} gives at the thinned leaf $U$,
\[
  \E\|U^2\|_1 \le D_0 + C_0 + n z \le (1 + 3h^2) c_n.
\]
By~\eqref{eq:martingale-moments} and $\E\sum_i H_i \le n / z$, Markov's inequality implies $\Pr(w < 1 - h) \le nz / h^2 = h b_n$ and $\Pr(\sum_i H_i > n / (hz)) \le h$. Conditioning on the complementary event (of probability at least $1 - 2h$, where $w \ge 1 - h$) therefore selects a leaf $U$ with at most $\lfloor n / (hz) \rfloor = \lfloor n^2 / (h^4 b_n) \rfloor$ active variables satisfying
\[
  R(U) \le \frac{(1 + 3h^2) c_n}{(1 - 2h)(1 - h)^2}.
\]
Replicate the surviving variables of $U$ with multiplicity $m = \lceil n / \min(h, \eta) \rceil$. Relative to $t^n$, the factor in~\eqref{eq:gaussian-replication} costs at most $(1 + (1/t - 1)/m)^n \le e^{h/3} \le (1 - h/3)^{-1}$ since $t = \pi/4 > 3/4$. The combined denominator satisfies $(1 - 2h)(1 - h)^2 (1 - h/3) \ge 1 - 13h/3$, and $(1 + 7h)(1 - 13h/3) - (1 + 3h^2) = h(8 - 100h)/3 > 0$ for $0 < h \le 1/16$. Thus $\lfloor n^2 / (h^4 b_n) \rfloor m$ blocks suffice to achieve relative error at most $7h$, overlap probability at most $\eta$, and all joint-influence bounds $\le \eta^{|J_0|} W$. In particular, $h = 2^{-n^2}$ and $\eta = 2^{-128 n^2}$ require at most $n^3 2^{134.22664\,n^2 + 1} \le 2^{135 n^2}$ blocks.

\paragraph{The Walsh lift identity and linear lower bound.}
To prove the linear lower bound $g_*(n) \ge 1.181956\,n - O(1)$ of Theorem~\ref{thm:poly-squares}, let $A$ be the symmetric $n$-tensor representing a homogeneous degree-$n$ form $Q$. For $N = 2^d$, define the \emph{Walsh lift} $\mathcal{W}_N Q$ by replacing each variable index $i$ with pairs $(i, v)$ ($v \in \F_2^d$) and multiplying the tensor entry indexed by $((i_1, v_1), \ldots, (i_n, v_n))$ by
\[
  N^{-n} (-1)^{\sum_{1 \le a < b \le n} v_a \cdot v_b}.
\]
This operation preserves both tensor symmetry and the $\ell_1$-norm $\|Q\|_1$. Define
\[
  U(Q) = 2^{1 - 2n} \frac{\|Q(x + y) Q(x - y)\|_1}{\|Q\|_1^2}.
\]
We claim that
\begin{equation}\label{eq:walsh-lift}
  R(\mathcal{W}_N Q) = N^{-1} R(Q) + (1 - N^{-1}) U(Q).
\end{equation}
Indeed, for any word $(i_1,\ldots,i_{2n})$ of length $2n$, the ordered coefficient of $Q^2$ is $J^{-1} \sum_{|S|=n} z_S$, where $J = \binom{2n}{n}$ and $z_S = A_{i_S} A_{i_{S^c}}$. Summing absolute coefficients over all lifts averages the modulus over independent uniform labels $v_1,\ldots,v_{2n} \in \F_2^d$. Fix $V = \sum_{a=1}^{2n} v_a$ and factor out the common all-pairs sign $(-1)^{\sum_{a<b} v_a \cdot v_b}$; each split $S$ retains the residual sign
\[
  (-1)^{v_S \cdot (V + v_S)} = \prod_{a \in S} \epsilon_a,
  \qquad v_S = \sum_{a \in S} v_a,
  \qquad \epsilon_a = (-1)^{v_a \cdot (V + \mathbf{1})}.
\]
When $V = \mathbf{1}$ (probability $1/N$), every $\epsilon_a = 1$, reproducing $R(Q)$. When $V \ne \mathbf{1}$, the signs $\epsilon_1,\ldots,\epsilon_{2n-1}$ are independent uniform elements of $\{-1, 1\}$ and $\prod_{a=1}^{2n} \epsilon_a = 1$ since $V \cdot (V + \mathbf{1}) = 0$ over $\F_2$. Whenever $\prod_{a=1}^{2n} \epsilon_a = -1$, complementary splits $S$ and $S^c$ carry opposite signs and cancel identically, so the conditional expectation given $\prod_{a=1}^{2n} \epsilon_a = 1$ is exactly twice the unrestricted expectation over independent uniform signs $\epsilon_a \in \{-1, 1\}$. Assigning variable $x_{i_a}$ or $y_{i_a}$ according to $\epsilon_a = +1$ or $-1$ produces precisely the ordered coefficients of $Q(x - y) Q(x + y)$ with divisor $J$, proving~\eqref{eq:walsh-lift}. Note also that concatenating label vectors adds dot products, collapsing iterated Walsh lifts into a single lift with the product label count.

Applying~\eqref{eq:walsh-lift} with $N = 2^{2n}$ to the degree-$n$ homogeneous extraction $Q_n = [u^n] \prod_{j=1}^m f(u z_j, u w_j)$ of $m$ disjoint copies of an explicit symmetric degree-$14$ bivariate polynomial $f(z, w)$ of $\ell_1$-norm $S = \|f\|_1$ and $\ell_1$-weighted mean degree $\mu$ (taking $m$ to be the integer nearest $n/\mu$), Appendix~\ref{app:poly-certs} certifies via a $168$-interval exact rational curvature bound that
\[
  \sup_{\phi \in \R} \|f(t(X + Y)) f(t e^{i\phi}(X - Y))\|_1 / S^2 < \rho
\]
with scaling parameter $t = 75313/100000$ (distinct from $\pi/4$ above) and $\rho = 99997/100000$. Writing $p = \|Q_n\|_1 / S^m = \Theta(m^{-1/2})$ (evaluated by the local central limit theorem in Appendix~\ref{app:poly-certs}), phase averaging and~\eqref{eq:walsh-lift} give $R(\mathcal{W}_{2^{2n}} Q_n) \le 2^{-2n} + 2\rho^m / ((2t)^{2n} p^2)$ and hence
\[
  g_*(n) \ge \sigma n - O(\log n) \ge 1.181956\,n - O(1),
  \qquad \sigma = 2\log(2t) + \mu^{-1}\log(1/\rho) > 1.18195601688,
\]
completing the proof of Theorem~\ref{thm:poly-squares}.

\begin{remark}[Local polynomial loss and the $2/3$ exponent]\label{rem:local-poly-loss}
By~\eqref{eq:gaussian-inf}, the total local logarithmic loss $g_*(n) + n\log(4/\pi)$ is $o(n^2)$ if and only if $g_*(n) = o(n^2)$, and this equivalence persists under the joint-influence and finite-pool constraints above. With the quadratic upper estimate of Theorem~\ref{thm:poly-squares}, balancing $n^2$ against $L/n$ selects $n \asymp L^{1/3}$ and yields the exponent $2/3$ in this local polynomial framework. Determining whether $g_*(n) = o(n^2)$ (or even $g_*(n) = O(n)$) remains an open problem directly tied to improving the communication exponent beyond $2/3$ in this local polynomial framework.
\end{remark}

\section{The nilpotent folding engine and coset decision trees}\label{sec:folding}

Large Fourier potential on a finite nilpotent group forces a measurable loss of irreducible types on a subgroup of controlled index. We encode surviving types by monomials in commuting matrix and scalar coordinates preserving cancellation in a polynomial square.

\paragraph{Proof strategy.}
Sections~\ref{sec:folding-params}--\ref{sec:gaussian-contraction} establish the single-step folding dichotomy (Proposition~\ref{prop:no-fold}) by contradiction: assuming $\Phi_G(f)\ge 2^d$ while every subgroup $H\le G$ with $\log[G:H]\le 2^b$ has $\Delta_\pi(H)<2^{-d}$, we combine the dimension-free intertwiner bound of Theorem~\ref{thm:C}(a) with varying-domain cyclotomic trace covering, local algebra decoding, two-level random grid transfer, and canonical matrix block partitions so that equivalent tensor products of good pairs on the surviving support share identical monomials and common abstract matrix coordinates. Contracting the abstract matrix tensors against independent standard circular complex Gaussian vectors indexed by block identifiers transfers Fourier cancellation directly to the $\ell_1$ coefficient norm of a complex polynomial square, contradicting Corollary~\ref{cor:poly-interface}. Section~\ref{sec:coset-trees} then iterates Proposition~\ref{prop:no-fold} and monomial-basis averaging to produce a single monochromatic left coset (Lemma~\ref{lem:one-coset}), and converts one-coset density into a coset decision tree, a pointed monochromatic subgroup, and the nilpotent bound of Theorem~\ref{thm:nilpotent-bound}.

\subsection{Parameters}\label{sec:folding-params}

Let $G$ be a finite nilpotent group and let $f \colon G \to \{-1, 1\}$ satisfy $\rank(f(xy^{-1}))_{x,y \in G} \le r$. Logarithms are binary unless written $\ln$. Fix integers
\[
L \ge \lceil \log(2r) \rceil, \qquad n \ge 40, \qquad L \le 16 n^3.
\]
Put $u = n^2$. Throughout this section $C_n$ denotes the cost exponent in the table below. The scale $\ell$ bounds $\log L$, while $l$ in Section~\ref{sec:trace-covering} denotes a local bound on the logarithm of a support size.

\begin{center}
\begin{tabular}{ll}
\toprule
Purpose & Parameters \\
\midrule
Scales & $s = \lceil \log n \rceil, \quad \ell = 4 + 3s, \quad h = 10 + 3s$ \\
Polynomial square & $g = 2u + (5s + 27)n + 6$ \\
Error and rounds & $e = g + n + 2s + 10 = 2u + (5s + 28)n + 2s + 16$, \\
 & $\varepsilon = 2^{-e}, \quad R_0 = n + 1$ \\
Hot positions & $p = e + 2s + 1 + (n + 1)(\ell + s + 2)$ \\
Description lengths & $p_0 = 2^{p + 3h + 16}, \quad P_* = 2^{p + e + 4h + 24}$ \\
Posterior length & $k = p + 2e + 4h + 32, \quad K_0 = 2^k$ \\
Pool & $m = k + 16u + 1, \quad M = 2^m$ \\
Loss of types & $d = m + k + 4, \quad \delta = 2^{-d}$ \\
Neighbor threshold & $\tau = 2^{-(p + e + h + 2)}$ \\
First covering & $a_1 = m + e + 12, \quad A = 2m + a_1 + 6h + 24$ \\
Conditioning and small grid & $T_d = 1 + \varepsilon, \quad m_0 = 4 M \varepsilon$ \\
Second covering & $c_2 = 2m - e + 2, \quad a_2 = 2a_1 + A, \quad E_2 = 2c_2 + a_2 + 6h + 24$ \\
Large grid & $v = E_2 + 2a_1 + h + 14, \quad N = 2^v$ \\
Third covering & $c_3 = m + v, \quad a_3 = e + 12, \quad E_3 = 2c_3 + a_3 + 6h + 24$ \\
Index and final bound & $b = E_3 + 4, \quad C_n = b + d + 6 + 2\ell$ \\
\bottomrule
\end{tabular}
\end{center}

The exponents $b$ and $d$ for log-index and iteration count add in the cost. Write $d_x = \dim x$ for representation degrees.

We have $L \le 2^\ell$, $\ell = h - 6$, and $s \le n/6$, the last directly on $[40, 64]$ and thereafter by $6(j + 1) \le 2^j$ for $j \ge 6$. Thus
\[
C_n = 570 n^2 + (529 s + 2536)n + 740 s + 4069
< 800 n^2 < 256 n^3 \le 2^{h - 2}.
\]
Indeed, $C_n / n^2 \le 570 + 529/6 + (2536 + 740/6)/40 + 4069/40^2 < 800$. Similarly $e \le 4n^2$. By the table and $m > e$, all exponents are at most $C_n$, and
\begin{equation}\label{eq:folding-params}
\begin{gathered}
m_0 = 2^{m - e + 2} \in [1, N] \cap \Z, \quad
M m_0 = 2^{c_2}, \quad M N = 2^{c_3}, \quad
2 K_0 / M = 2^{-16 n^2}, \\
M \delta = 2^{-k - 4}, \qquad
2^{k - e} = 256 P_*, \qquad P_* = 2^{e + h + 8} p_0, \qquad
M 2^{-a_1} = 2^{-a_3} = 2^{-12} \varepsilon.
\end{gathered}
\end{equation}
In particular, $k \ge 2e + h + 32$, $d \ge 2e + 8$, $d \ge 12$, and $P_* \ge e + 13$. We have $A + h + 4 \le E_2$, $v > m + 2$, and $E_3 \ge m + 2h + 10$, whence
\[
512 M L^2 \le 2^{b - 2}, \qquad 2^p L + 2^{E_3} \le 2^{b - 2}.
\]
Appendix~\ref{app:int-certs} gives the polynomial-difference certificate for all $n \ge 40$. A separate numerical check uses the affine bounds $6 \le s \le 6 + (n - 40)/25$.

The quadratic coefficients of $k, m, d, A, E_2, v, E_3$ are $6, 22, 28, 68, 200, 248, 542$. The gap $m - k - 1 = 16 n^2$ ensures degree $n$ for up to $2^L$ labels. Formally replacing $16$ here and in $L \le 16 n^3$ by $t > 0$ gives the leading coefficient $(25 t + 170) / t^{2/3}$ on the $L^{2/3}$ scale, minimized at $68/5$. This calculation concerns only the leading term. The witness tail in~\eqref{eq:marked-mass} would be bounded by $2^{L - t n^2 (n + 1)} \le 2^{-t n^2}$, so its budget $2^{-12} \varepsilon$ requires $t n^2 \ge e + 12$ with this estimate. A change of scale also requires checking $L \le 2^\ell$ and the integer roundings. The proof fixes $t = 16$, for which $e \le 4n^2$ gives the required slack.

\subsection{Potential and the no-folding hypothesis}\label{sec:no-fold}

With unitary models and normalized counting measure, Schur orthogonality gives
\[
f = \sum_{\rho \in \Irr(G)} f_\rho, \qquad
f_\rho(z) = \Tr(A_\rho \rho(z)), \qquad
w_\rho = d_\rho^2 \|f_\rho\|_2 = d_\rho^{3/2} \|A_\rho\|_{\HS}.
\]
Define $\Phi_G(f) = \sum w_\rho$ for any function. For signs put $\pi(\rho) = w_\rho / \Phi_G(f)$, supported on the active labels $A_\rho \ne 0$. In the regular representation the matrix of translates repeats each Fourier block of rank $\rank A_\rho$ exactly $d_\rho$ times. Hence
\[
\sum_\rho d_\rho \rank A_\rho \le r, \qquad
\sum_{\rho \text{ active}} d_\rho \le r, \qquad
1 \le \Phi_G(f) \le r^2.
\]
Use $\|f\|_2 = 1$, the triangle inequality, and $\|f_\rho\|_2 \le 1$.

Rational and complex ranks agree, so the rational right translate space has dimension at most $r$. Its complexification contains each active type or its dual. An eigenvalue of order $q$ has $\varphi(q) \le r$, and
\[
\varphi(q)^2 / q = \prod_{\lambda^j \parallel q}
\lambda^{j - 2}(\lambda - 1)^2 \ge 1/2
\]
over primes $\lambda$, giving $q \le 2r^2$. Irreducibles are external Sylow tensor products. In each prime-power image a maximum-order element realizes the exponent as an eigenvalue order. Coprimality realizes their product likewise, so every active image has exponent at most $2r^2 \le 2^{2L}$.

If $\rho|_H = \bigoplus_\sigma \sigma \otimes I_{m_\sigma}$, then for $u_1, u_2 \in G$,
\begin{equation}\label{eq:phi-restriction}
\Phi_H(f_\rho(u_1 \, \cdot \, u_2))
\le w_\rho \biggl(\sum_\sigma m_\sigma d_\sigma^3 / d_\rho^3\biggr)^{1/2}.
\end{equation}
After unitary translation, partially trace each diagonal coefficient block over its multiplicity space. Cauchy--Schwarz costs $\sqrt{m_\sigma}$ in Hilbert--Schmidt norm, then gives~\eqref{eq:phi-restriction} with weights $d_\sigma^{3/2} \sqrt{m_\sigma}$. The factor is at most one by $\sum m_\sigma d_\sigma = d_\rho$. Apply this to tensor products with coefficients $A_\rho \otimes A'_\sigma$, using multiplicativity of the Hilbert--Schmidt norm and summing over pairs, to get
\[
\Phi_G(f_1 f_2) \le \Phi_G(f_1) \Phi_G(f_2).
\]

If $\rho|_H$ splits, each $d_\sigma \le d_\rho / 2$. Indeed, $H$ is the product of its Sylow intersections and degrees on each factor are powers of the same prime, with at least one strict decrease. Thus~\eqref{eq:phi-restriction} gives at most $w_\rho / 2$. Delete split labels and keep a heaviest label per remaining restriction type, fixing ties. Write $\Delta_\pi(H)$ for the deleted mass. An unsplit class $C$ contributes in expectation at most
\[
d_{\rho_C}^2 \biggl(\E_u \biggl\|\sum_{x \in C} f_x(u \, \cdot)\biggr\|_{L^2(H)}^2\biggr)^{1/2}
= \sqrt{\sum_{x \in C} w_x^2}
\le \sqrt{\max_{x \in C} w_x \sum_{x \in C} w_x}
\le \frac{\sum_{x \in C} w_x + \max_{x \in C} w_x}{2}.
\]
Here $\rho_C \in C$, and averaging over $u$ restores orthogonality on $G$. Adding the split terms separately yields
\begin{equation}\label{eq:phi-drop}
\E_u \Phi_H(f(u \, \cdot)) \le (1 - \Delta_\pi(H)/2) \Phi_G(f).
\end{equation}

\begin{proposition}[Folding]\label{prop:no-fold}
If $\Phi_G(f) \ge 2^d$, then some $H \le G$ with $\log[G : H] \le 2^b$ satisfies $\Delta_\pi(H) \ge \delta$.
\end{proposition}

The proof runs through Section~\ref{sec:gaussian-contraction}. Suppose
\begin{equation}\label{eq:no-fold-hyp}
\Phi_G(f) \ge 2^d, \qquad
\Delta_\pi(H) < 2^{-d} \quad \text{for every } H \le G
\text{ with } \log[G : H] \le 2^b.
\end{equation}
The second assertion is uniform for the prior. Simultaneous sample estimates will require Lemma~\ref{lem:uniform-tests}.

For irreducible targets $Y, Y'$ on $F \le G$, Theorem~\ref{thm:C}(a) and Corollary~\ref{cor:nilp-intertwiner-use} give a fixed $J \le F$. If $Z, Z'$ stay irreducible on $J$, then $Y \otimes Z$ and $Y' \otimes Z'$ are irreducible on $F$ and
\[
\Hom_F(Y \otimes Z, Y' \otimes Z')
\subseteq \Hom_{\C}(V_Y, V_{Y'}) \otimes \Hom_J(Z, Z').
\]
The last factor has dimension at most one, even after linearly twisting either auxiliary. For targets each obtained from at most two active labels by tensoring, restricting, and taking constituents, the maximum degree and least common multiple of image exponents satisfy $\log m_{\mathrm{loc}} \le 2L$ and $\log e_{\mathrm{loc}} \le 8L$ by divisibility of restricted image exponents. Thus
\begin{equation}\label{eq:folding-intertwiner}
\log[F : J] \le 12 \log m_{\mathrm{loc}} + \log e_{\mathrm{loc}}
\le 24 L + 8 L = 32 L \le 512 L^2.
\end{equation}
Choose by type throughout. Write $J_F(Y)$ for repeated targets and $J(Y) = J_G(Y)$.

For independent $X_1, \ldots, X_j \sim \pi$, if $j \le M$ and $\log[G : F] \le 2^{b - 1}$, then
\begin{equation}\label{eq:folding-irred}
\Pr[(X_1 \otimes \cdots \otimes X_j)|_F \text{ is reducible}] \le j \delta.
\end{equation}
Starting at $F$, check each label for irreducibility on the current group, then pass to its repeated-target subgroup. These groups depend only on past labels and add log-index at most $512 M L^2 \le 2^{b - 2}$. Each conditional failure costs at most $\delta$ by~\eqref{eq:no-fold-hyp}. On success, apply the tensor irreducibility assertion backwards from the empty product. For a pair tested this way, put any linear twist on the second factor. The $\Hom$ inclusion and Schur's lemma make every product self-twist operator a pure tensor.

\subsection{Extremal priors, varying nonzero trace domains, and cyclotomic packing}\label{sec:trace-covering}

\paragraph{Proof strategy.}
Because higher-dimensional nilpotent traces vanish on large portions of $G$, multiplicative subgroup covering must be performed on varying nonzero trace domains $D(T)$. We first establish a general extremal-prior covering lemma on Abelian groups (Lemma~\ref{lem:extremal-prior}) via entropy-penalized optimization and Pinsker coupling, and lift it to tensor-product traces in the commutative monoid of full tensor types (Lemma~\ref{lem:trace-cover}). Combining a uniform lower bound of $1/20$ on the Weil height of nontorsion elements of cyclotomic fields with finite-fiber torsion bounds, we then pack actual traces inside the covering group to control generator counts and restricted linear-character preimages $W_H(T,z)$ across the three covering scales used in Sections~\ref{sec:pool-tests}--\ref{sec:matrix-partitions}.

\paragraph{Prefix information.}
For i.i.d.\ $X_i$ in a commutative monoid with log support size at most $l \ge 1$, write $S_j = \prod_{i \le j} X_i$ and $q_T = \mathcal{L}(X_1 \mid S_j = T)$. Data processing makes $h(j) = I(X_1; S_j)$ nonincreasing. For $1 \le t \le j$, exchangeability and the chain rule give
\begin{equation}\label{eq:prefix-kl}
\begin{aligned}
\E_T D_{\mathrm{KL}}(\mathcal{L}(X_{1:t} \mid S_j = T) \Vert q_T^{\otimes t})
&= \sum_{i = 1}^t [I(X_i; S_j \mid X_{<i}) - h(j)] \\
&\le t [h(j - t + 1) - h(j)].
\end{aligned}
\end{equation}
With the prefix fixed, $S_j$ is a function of the suffix product, bounding conditional information by $h(j - i + 1)$. Only in groups do we use cancellation to write $h(j) = H(S_j) - H(S_{j - 1})$, with $S_0$ the identity.

For laws $P, Q$ and an event $E$,
\begin{equation}\label{eq:hellinger-kl}
|\sqrt{P(E)} - \sqrt{Q(E)}|^2 \le D_{\mathrm{KL}}(P \Vert Q).
\end{equation}
Project onto the event and complement. Summing $-2 P \ln\sqrt{Q / P} \ge 2 P (1 - \sqrt{Q / P})$ bounds the squared distance between square-root vectors by divergence in nats, hence in bits. For joint laws sharing the $T$-marginal this divergence averages the conditional divergences.

\begin{lemma}[Extremal-prior covering]\label{lem:extremal-prior}
Let $X_1, X_2, \ldots$ be i.i.d.\ with law $p$ on an Abelian group written additively, where $\log |\supp p| \le l$ and $l \ge 1$. Write $S_t = \sum_{i = 1}^t X_i$. Given $t \in \Z_{>0}$ and $0 < \eta \le 1$, there are subgroups $U_z$ indexed by sums with
\[
\Pr[X_1 \notin U_{S_t}] \le \eta, \qquad
D_*(t, l, \eta) = \bigl\lceil 2^{12} t^2 l^2 \eta^{-1} \log(64 t l / \eta) \bigr\rceil,
\]
where each $U_z$ needs at most $D_*$ generators from the original support. The bound is $O(Q^5 \log(2Q))$ if $t, l, \eta^{-1} \le Q$.
\end{lemma}

\begin{proof}
Vary the prior $p$ on the original support $E_0$, keeping $E_0$ as generator set. The minimum failure $a(p)$ over admissible tables is continuous as a finite minimum of polynomials. Suppose $A_* = \max_p a(p) > \eta$. Maximize
\[
a(p) - \beta H(p), \qquad \beta = A_* / (2l).
\]
Comparing with a worst prior gives $a(p) \ge A_* / 2$. Comparing with each posterior at this maximizer gives on averaging
\[
a(p) - \E_T a(q_T) \ge \beta h(j)
\]
since $\E H(q_T) = H(p) - h(j)$.

Append $j - t \ge 0$ fresh summands. For the resulting $T = S_j$ query the optimal table for $q_T$ at $S_t$. True failure is at least $a(p)$, since the independent appended sum can be fixed at each prefix sum without increasing failure. With the same $T$ and i.i.d.\ posterior prefix, failure is $\E a(q_T)$. Lower the first probability to $a(p)$ before bounding the sum of square roots by $2\sqrt{A_*}$. By~\eqref{eq:prefix-kl}--\eqref{eq:hellinger-kl},
\[
t [h(j - t + 1) - h(j)] \ge \frac{(\beta h(j))^2}{4 A_*}
\ge \frac{\eta}{16 l^2} h(j)^2.
\]
For $c = \eta / (16 t l^2)$ and $h_i = h(1 + i t)$, monotonicity gives $h_{i - 1} \ge h_i (1 + c h_i)$. While $h_i > 0$, $1 / h_i - 1 / h_{i - 1} \ge c / (1 + c h_i) \ge c / 2$, since $h_i \le l$. After a zero all terms vanish. Thus $h_i \le 32 t l^2 / (\eta i)$ for $i \ge 1$.

Take $T_* = \lceil 2048 t l^2 / \eta^2 \rceil$ and $j = 1 + t T_*$. Then $h(j) \le \eta / 64$. For an independent sum $Z$ of $j - 1$ terms, summing in blocks of length $t$ gives
\[
H(Z) = \sum_{v = 1}^{j - 1} h(v)
\le t l + 32 t^2 l^2 \eta^{-1} (1 + \ln T_*).
\]
Here $T_* \le 4096 (t l / \eta)^2$, so $1 + \ln T_* \le 3 \log(64 t l / \eta)$.

Pinsker's inequality gives $\E_x \|\mathcal{L}(x + Z) - \mathcal{L}(S_j)\|_1^2 \le 2 h(j)$. Keeping distances at most $1/2$ loses at most $8 h(j) \le \eta / 8$. Retained $x, y$ have translated laws within one in $\ell^1$, so matching common mass couples $Z, Z'$ with $\Pr[x + Z = y + Z'] \ge 1/2$.

Starting at zero, adjoin any ungenerated difference $x - y$ of retained points. For the images $V, W$ of $Z$ in successive quotients, coupling success implies $V \ne V'$ and $W = W'$. One side must miss the conditional mode of $V$ given $W$, of combined probability at most $2 H(V \mid W)$ since entropy dominates $1 - \max p_i$. Each step lowers quotient entropy by $H(V \mid W) \ge 1/4$. Thus at most $4 H(Z)$ steps suffice. The endpoints and one retained base point generate a group containing all retained points with at most
\[
8 H(Z) + 1 \le 8 t l + 768 t^2 l^2 \eta^{-1} \log(64 t l / \eta) + 1 \le D_*
\]
generators. Using this group for all sums contradicts $a(p) \ge A_* / 2$.
\end{proof}

\begin{lemma}[Trace covering]\label{lem:trace-cover}
Use $\pi$ in the commutative monoid of full tensor product types, including reducible products. Write $\chi_x = \Tr x$ and $D(T) = \{z \in G : \chi_T(z) \ne 0\}$. For length $t$ and error $0 < \eta \le 1$ there exist an integer
\[
A_0 \le j \le 2 A_0, \qquad A_0 = \lceil 64 t^2 L / \eta \rceil,
\]
and a table $U(T, z) \le (\C^\times)^{D(T)}$, generated by at most $d_0 = D_*(t, L, \eta / 4)$ restricted active traces, such that for $T = S_j$ and $z = S_t$,
\begin{equation}\label{eq:trace-cover}
\Pr[\chi_{X_1}|_{D(T)} \notin U(T, z)] \le \eta.
\end{equation}
\end{lemma}

\begin{proof}
Averaging~\eqref{eq:prefix-kl} telescopes with at most $t - 1$ initial terms bounded by $L$. Fix $j$ with mean divergence at most $t^2 L / A_0 \le \eta / 64$. Each posterior label divides $T$, hence has nonzero trace on $D(T)$. Apply Lemma~\ref{lem:extremal-prior} to the posterior trace vectors with error $\eta / 4$. Fix this i.i.d.\ posterior table, querying it at $\chi_z|_{D(T)}$ and filling unused entries trivially. Comparing the same event to the true prefix by~\eqref{eq:hellinger-kl} gives failure at most $(\sqrt{\eta / 4} + \sqrt{\eta / 64})^2 \le \eta$. Redrawing the ordered prefix given $z$ independently of the suffix preserves both products and restores the true joint law.
\end{proof}

\paragraph{Torsion and restriction.}
Write $X(H)$ for the linear character group of $H \le G$ and set
\[
W_H(T, z) = \{\theta \in X(H) : \theta|_{D(T) \cap H} \in U(T, z)|_{D(T) \cap H}\}.
\]
The restriction kernel is the group of linear self-twists of $T|_H$ by character equality, automatic at trace zeros. Distinct twists give distinct eigencharacters on endomorphisms, so even for reducible restrictions its size is at most $(\dim T)^2 \le 2^{2 j L}$.

On any subdomain each generator $v_i$ has entries in $\Q(\zeta_{q_i})^\times$ for an image exponent $q_i \le 2^{2L}$. Integer products use the field of the least common multiple of participating $q_i$. Roots of unity in $\Q(\zeta_q)$ have order $a \mid 2q$ since $\varphi(\operatorname{lcm}(a, q)) = \varphi(q)$. Put $I_\lambda = \{i : \lambda \mid 2 q_i\}$ for each prime $\lambda$. On the lattice of exponent vectors giving torsion, the $\lambda$-primary component factors through projection to $\Z^{I_\lambda}$, since a vector projecting to zero uses a field without nontrivial $\lambda$-power roots of unity. The projected lattice has rank at most $|I_\lambda|$, so this component has at most $|I_\lambda|$ generators and exponent at most $\max_i \lambda^{v_\lambda(2 q_i)} \le 2^{1 + 2L}$. As $\sum_\lambda |I_\lambda| \le d_0 (1 + 2L)$, the log order of the torsion subgroup is at most $d_0 (1 + 2L)^2$, also for the empty list. The image of $W_H$ is torsion, so
\begin{equation}\label{eq:torsion-bound}
\log |W_H(T, z)| \le 2 j L + d_0 (1 + 2L)^2.
\end{equation}

\paragraph{Packing actual traces.}
We first show that nontorsion $\alpha \in K^\times$, $K = \Q(\zeta_q)$, has Weil height at least $1/20$. For standard absolute values and $n_v = [K_v : \Q_v] / [K : \Q]$, the product formula gives
\[
h_{\mathrm{W}}(\alpha) = \sum_v n_v \ln^+ |\alpha|_v
= \tfrac{1}{2} \sum_v n_v |\ln |\alpha|_v|.
\]
If $3 \nmid q$, take $\sigma \zeta_q = \zeta_q^3$. Since $\mathcal{O}_K = \Z[\zeta_q]$, $\sigma x \equiv x^3 \pmod{3}$ for integral $x$. Thus $\sigma$ fixes each prime over $3$ and the congruence localizes. Iteration rules out $\sigma \alpha = \alpha^3$ by nontorsion. At $v \mid 3$, $|\sigma \alpha - \alpha^3|_v$ is at most
\[
3^{-1} \max(1, |\sigma \alpha|_v) \max(1, |\alpha|_v)^3,
\]
by applying the integral case to the inverse when $|\alpha|_v > 1$. Elsewhere omit $3^{-1}$ and include a factor two at infinity. The product formula and Galois invariance give $4 h_{\mathrm{W}}(\alpha) \ge \ln(3/2)$.

For $q = 3^j q'$, $j \ge 1$, $3 \nmid q'$, let $\gamma$ fix $\zeta_{q'}$ and multiply $\zeta_{3^j}$ by $\zeta_3$ using compatible roots. It generates the relative Galois group over $\Q(\zeta_{q / 3})$, of order two for $j = 1$ and three otherwise. For integers of $K$, $1 - \zeta_3 \mid \gamma x - x$, so primes over $3$ are fixed and the congruence localizes. Since $|1 - \zeta_3|_v = 3^{-1/2}$, cubing gives $|(\gamma x)^3 - x^3|_v \le 3^{-1}$ locally for integral $x$. For nonzero difference at $\alpha$, the same inverse argument with both exponents three gives $6 h_{\mathrm{W}}(\alpha) \ge \ln(3/2) > 6/20$. Otherwise $\gamma \alpha / \alpha = \zeta_3^i$, so $\alpha \zeta_{3^j}^{-i}$ descends one level preserving height and nontorsion. Induct on $j$.

Map each coordinate in a common cyclotomic field to $(\ln |\alpha|_v)_v$, using infinite places and finite places occurring in the generators. Take the maximum over coordinates of half the weighted $\ell^1$ norm. The real span has dimension at most $d_0$, distinct images are $1/20$-separated by applying the height bound to quotients, and torsion fibers have size at most $2^{d_0 (1 + 2L)^2}$. Actual traces are integral with conjugates bounded by $r$ by extending embeddings to the eigenvalue field. Their norms here are at most $\ln r \le L$.

Greedily adjoin ungenerated traces from any specified collection in this group. After $z$ steps the $2^z$ subset products differ by considering the last differing index. Images have norm at most $z L$. Comparing disjoint open balls of radius $1/40$ to the ball of radius $z L + 1/40$ and counting fibers gives
\begin{equation}\label{eq:trace-packing}
z \le d_0 [(1 + 2L)^2 + \log(1 + 40 z L)].
\end{equation}
In dimension zero the fiber bound suffices.

\paragraph{Three applications.}
For $t \le 2^c$ and $\eta = 2^{-a'}$, set $E = 2c + a' + 6h + 24$ and take
\[
(c, a', E) = (m, a_1, A), \quad (c_2, a_2, E_2), \quad (c_3, a_3, E_3).
\]
Then
\[
\begin{aligned}
j &\le 130 t^2 L 2^{a'} \le 2^{2c + a' + h + 8}, \\
d_0 &\le 1 + 2^{14} t^2 L^2 2^{a'} \log(256 t L 2^{a'})
\le 2^{2c + a' + 3h + 15}.
\end{aligned}
\]
The logarithms here and in~\eqref{eq:trace-packing} at $z = 2^E$ are at most $8 + c + \ell + a' \le 2^h$ and $6 + E + \ell \le 2^h$, respectively. Thus the bracket in~\eqref{eq:trace-packing} is at most $10 \cdot 2^{2h}$, making its right side strictly less than $2^E$. The greedy process cannot reach $2^E$ steps. Similarly~\eqref{eq:torsion-bound} gives $\log |W_H| \le 2^E$. In the second covering we may intersect $D(T^{(2)})$ with the nonzero trace domain of a fixed string of length $F \le 2^A$, restricting generators too. The kernel becomes the enlarged product's self-twist group and
\begin{equation}\label{eq:second-covering-w}
2 (j_2 + F) L + d_0 (1 + 2L)^2 \le 2^{E_2}.
\end{equation}
Indeed, $2 j_2 L \le 2^{2 c_2 + a_2 + 2h + 9}$, the torsion term is at most $2^{2 c_2 + a_2 + 5h + 19}$, and $2 F L \le 2^{A + h + 1}$ with $A + h + 4 \le E_2$. The extra string only shrinks the domain. Neither product in the second covering includes it.

\subsection{The pool, qualified occurrences, and uniform tests}\label{sec:pool-tests}

\paragraph{Choosing the posterior.}
For $t = S_K$ write $q_t = \mathcal{L}(X_1 \mid t)$ and $P_t = \mathcal{L}(X_1, X_2 \mid t)$. Independence and data processing give
\[
\E_t D_{\mathrm{KL}}(P_t \Vert q_t^{\otimes 2})
= I(X_1; X_2 \mid t) = I(X_1; t \mid X_2) - h(K) \le h(K - 1) - h(K).
\]
Telescoping over $K_0 \le K \le 2 K_0$ fixes a length with $\E_t D_{\mathrm{KL}}(P_t \Vert q_t^{\otimes 2}) \le L / K_0$. Pinsker and Jensen give
\[
\E_t \|P_t - q_t^{\otimes 2}\|_1 \le \sqrt{2 L / K_0} \le 2^{-14} \varepsilon
\]
by $k \ge 2e + h + 32$. Set $g_x = f_x / w_x$, so $\Phi(g_x) = 1$. We claim
\begin{equation}\label{eq:posterior-phi}
\E_t \Phi\biggl(\sum_{x, y} q_t(x) q_t(y) g_x g_y\biggr)
\le \delta^2 + 4\delta + 2^{-14} \varepsilon \le 2^{-12} \varepsilon.
\end{equation}
Under $\pi^{\otimes 2}$ the sum is $f^2 / \Phi(f)^2$ of potential at most $\delta^2$. Removing reducible products costs $2\delta$ by~\eqref{eq:folding-irred} and submultiplicativity. Potential adds over remaining product types. Since $t$ given $x, y$ depends only on their type, Bayes' rule for $P_t$ rescales each type by a common nonnegative factor of mean one, preserving expected potential. Restore reducibles for another $2\delta$ on average and use the distance bound for $q_t^{\otimes 2}$. Here $\delta \le 2^{-17} \varepsilon$, and $5 \cdot 2^{-17} + 2^{-14} < 2^{-12}$.

\paragraph{Qualified occurrences.}
Draw i.i.d.\ $B_i \sim \pi$ for $i \in [M]$ and an independent uniform $K$-subset $I$. Write $B_J^\otimes = \bigotimes_{i \in J} B_i$ on $\mathcal{V}_J$, using $-i$ for $[M] \setminus \{i\}$. Independently redraw the ordered factors on $I$ given $t = [B_I^\otimes]$. The pool remains i.i.d.\ unconditionally and $T = [B_{[M]}^\otimes]$ stays fixed. Use the original $\mathcal{V} = \mathcal{V}_{[M]}$.

For the first two redrawn labels $x, y$ require $T$ irreducible on $G$, each single-label complement irreducible on $J(x), J(y)$, respectively, $x \otimes y$ irreducible, and the pair complement irreducible on $J(x \otimes y)$. These five failures cost at most
\begin{equation}\label{eq:qual-fail}
M \delta + (M - 1)\delta + (M - 1)\delta + 2\delta + (M - 2)\delta
= (4M - 2)\delta \le 5 M \delta.
\end{equation}
Fixing targets leaves independent complements for~\eqref{eq:folding-intertwiner}--\eqref{eq:folding-irred}. For a single label $x$ we require only that $T$ be irreducible on $G$ and that the full cofactor of $x$ be irreducible on $J(x)$. For a fixed original pool a label or pair qualifies if it passes in \emph{some} admissible redraw on \emph{some} $I$. Pair qualification is symmetric by exchangeability.

Transfer $\End(V_x) \otimes I_{\mathrm{rest}}$ unitarily to $\mathcal{V}$ at a qualified occurrence. The image $\mathcal{X}_x$ is unique by~\eqref{eq:intertwiner-def} for the repeated target $x$ and the subgroup chosen in~\eqref{eq:folding-intertwiner}, conjugation-stable, and supported on $I$ since identification can be local to $I$. Support on $J$ means containment in $\End(\mathcal{V}_J) \otimes I_{J^c}$. Tensor bases containing identities show that local spaces intersect according to position intersections, giving a least support $S_x$. Qualified pairs give commuting factors and a joint algebra determined by product type, using~\eqref{eq:folding-intertwiner} with the pair as target.

On $S_x$ a unital full matrix algebra acts as a matrix factor with multiplicity. For the embedding $\iota$ from the occurrence,
\[
Z(g) = \iota(x(g))^{-1} B_{S_x}^\otimes(g)
\]
commutes with the factor since both matrices induce the same conjugation. Thus $Z$ acts on multiplicities and substitution gives $Z(gg') = Z(g) Z(g')$. Hence $B_{S_x}^\otimes \simeq x \otimes Z$. Comparing the same embedded factor globally identifies the full complement with $Z \otimes B_{S_x^c}^\otimes$. Thus $Z|_{J(x)}$ is irreducible and
\[
i \notin S_x \implies \chi_x \ne 0 \text{ throughout } D(B_{-i}^\otimes).
\]

\paragraph{Local decoding.}
Given only $J \subseteq [M]$, $B_J$, and $x$, search exclusively for unitary $G$-module identifications
\[
U \colon V_x \otimes V_{Z_J} \longrightarrow \mathcal{V}_J, \qquad
B_J^\otimes \simeq x \otimes Z_J, \qquad Z_J|_{J(x)} \text{ irreducible}.
\]
It suffices to test the finitely many irreducible $G$-types for $Z_J$, since irreducibility on $J(x)$ implies irreducibility on $G$. For a qualified $x$ and $S_x \subseteq J$, the decomposition on $S_x$ gives $Z_J = Z \otimes B_{J \setminus S_x}^\otimes$. This is a tensor factor of the full cofactor $Z_J \otimes B_{J^c}^\otimes$, so it is irreducible on $J(x)$.

For any two accepted local identifications $U, U'$ with cofactors $Z_J, Z'_J$, apply~\eqref{eq:intertwiner-def} directly to these cofactors with $F = G$ and $Y = Y' = x$. The identity on $\mathcal{V}_J$ in the two models satisfies
\[
(U')^{-1} U \in \End(V_x) \otimes \Hom_{J(x)}(Z_J, Z'_J).
\]
By Schur's lemma the factor $\Hom_{J(x)}(Z_J, Z'_J)$ has dimension at most one, and it is nonzero because $(U')^{-1} U$ is invertible. Hence $(U')^{-1} U$ is a pure tensor of invertible maps, and both identifications give the same image of $\End(V_x) \otimes I$ in $\End(\mathcal{V}_J)$. Comparing with the local identification from the qualified occurrence recovers $\mathcal{X}_x$ up to identity factors and hence its least support $S_x$. This comparison requires no extension of a candidate local decomposition to a redraw of the full pool.

\paragraph{Stable coordinates.}
Use Lemma~\ref{lem:trace-cover} first with $s_0 = M - 1$ and $\eta_0 = 2^{-a_1}$. Draw an independent common string $B^0$ of length $F = j_0 - s_0 \le 2^A$. Put
\[
D^0 = D((B^0)^\otimes), \quad t_i = [B_{-i}^\otimes], \quad
T_i = t_i \otimes [(B^0)^\otimes], \quad D_i = D(T_i), \quad U_i^0 = U(T_i, t_i).
\]
For the second covering use $s_2 = M m_0 = 2^{c_2}$ and $\eta_2 = 2^{-a_2}$. Complete $B_{-i}$ independently to $s_2$, then to $j_2$, obtaining $t^{(2)}, T^{(2)}$. Write
\[
D'_2 = D(T^{(2)}) \cap D^0 \subseteq D_i, \qquad U'_2 = U(T^{(2)}, t^{(2)})|_{D'_2}.
\]
Let $V_i$ be generated by the actual active traces $v_x = \chi_x|_{D_i}$ everywhere nonzero, belonging to $U_i^0$, and satisfying
\[
\Pr[v_x|_{D'_2} \notin U'_2 \mid B_{-i}, B^0] \le 2^{-(A + a_1)}.
\]
This group is independent of the value at $i$. At most $2^A$ of these very traces generate it by~\eqref{eq:trace-packing}, so for every fixed input
\begin{equation}\label{eq:vi-tail}
\Pr[V_i|_{D'_2} \not\subseteq U'_2 \mid B_{-i}, B^0] \le 2^{-a_1}.
\end{equation}
For $i \notin I$ realize $x \sim q_t$ by the first redraw on $I$. Both products in each covering persist. Unconditional independence bounds mean failures by $2^{-a_1}$ and $2^{-a_2}$, respectively, since success persists on subdomains. Completions are independent of the redraw, so Markov's inequality on conditional misses gives
\[
\Pr[v_x \notin V_i \mid i \notin I]
\le 2^{-a_1} + 2^{-a_2 + A + a_1} = 2^{1 - a_1}.
\]
This averages over pool and common string.

For a qualified label form its witness
\[
J_x = S_x \cup \{i \notin S_x : \chi_x|_{D_i} \notin V_i\}.
\]
Given the pool and common string this precedes $I$. Mark unqualified labels and those with $|J_x| > n$. Their expected $q_t$-mass is at most
\begin{equation}\label{eq:marked-mass}
5 M \delta + 2 M 2^{-a_1} + 2^L (K / M)^{n + 1} \le 2^{-9} \varepsilon.
\end{equation}
Qualification of the occurrence implies $S_x \subseteq I$. Success outside $I$ gives $J_x \subseteq I$, requiring $n + 1$ prescribed positions for oversized witnesses, of probability at most $(K / M)^{n + 1}$. Despite dependence on $I$, bound $q_t(x) \le 1$ and sum over $2^L$ possible labels. The last term is at most $2^{16 n^3 - 16 n^2 (n + 1)} = 2^{-16 n^2}$. By~\eqref{eq:folding-params} and $e \le 4n^2$ the terms divided by $\varepsilon$ are at most $2^{-12}$, $2^{-11}$, and $2^{-12}$.

\begin{lemma}[Uniform tests]\label{lem:uniform-tests}
Given $B^0$, before sampling the pool assign subgroups $H$ of log-index at most $2^{b - 2}$ to binary codes of length at most $P_*$. Test singles for retention in $\Delta_\pi(H)$'s defining rule and pairs for irreducibility of $x, y, x \otimes y$ on $H$ and purity of all product self-twist operators there. Except with probability $2^{-10}$ or less, failure masses under $q_t$ and $P_t$, respectively, are at most $\varepsilon$ for all entries.
\end{lemma}

\begin{proof}
Single prior failure is below $\delta$. Checking $x|_H$ and then $y$ on $J_H(x|_H)$ ensures all pair conditions with failure at most $2\delta$ by~\eqref{eq:no-fold-hyp}--\eqref{eq:folding-irred}. Given $t$, the failure fraction $X$ among $K$ positions or $\lfloor K / 2 \rfloor$ disjoint ordered pairs has conditional mean equal to the corresponding failure mass by exchangeability. If this mean exceeds $\varepsilon$, then $\Pr[X \ge \varepsilon / 2 \mid t] \ge \varepsilon / 2$ since $0 \le X \le 1$.

Unconditionally the trials are independent. For their number $j \ge K / 3$ and $h' = \lceil \varepsilon j / 2 \rceil$,
\[
\Pr[X \ge \varepsilon / 2] \le \binom{j}{h'} (2\delta)^{h'}
\le (4\mathrm{e}\,\delta / \varepsilon)^{h'} \le (12\delta / \varepsilon)^{h'}
\le 2^{-d \varepsilon K / 12},
\]
since $d \ge 2e + 8$ gives $12\delta / \varepsilon \le 2^{-d / 2}$. Taking both tests and all variable-length codes costs at most
\[
2^{P_* + 1} (4 / \varepsilon) 2^{-d \varepsilon K_0 / 12} \le 2^{-10},
\]
as the logarithm is $P_* + 3 + e - (d / 12) 256 P_* \le -10$.
\end{proof}

On $\|P_t - q_t^{\otimes 2}\|_1 \le \varepsilon$ the pair bound becomes $2\varepsilon$ under $q_t^{\otimes 2}$ simultaneously. Averaging over independent $B^0$ costs no bits.

\paragraph{The basic event.}
Require $T$ irreducible, the potential in~\eqref{eq:posterior-phi} and marked mass in~\eqref{eq:marked-mass} each at most $\varepsilon$, the preceding distance bound, and $q_t^{\otimes 2}(A_{\mathrm{bad}}) \le \varepsilon \tau$ for the set of unqualified pairs of the original pool. For each fixed pool and $I$,~\eqref{eq:hellinger-kl} gives
\[
q_t^{\otimes 2}(A_{\mathrm{bad}}) \le 2 P_t(A_{\mathrm{bad}})
+ 2 D_{\mathrm{KL}}(P_t \Vert q_t^{\otimes 2}).
\]
Since the redrawn pair has law $P_t$ and unqualified pairs never occur qualified,~\eqref{eq:qual-fail} gives $\E P_t(A_{\mathrm{bad}}) \le 5 M \delta$ despite pool dependence. Hence
\[
\E q_t^{\otimes 2}(A_{\mathrm{bad}})
\le 10 M \delta + 2 L / K_0 \le 2^{h + 4 - k} \le 2^{-12} \varepsilon \tau,
\]
where the last exponent has slack $2h + 14$. The square-root estimate preserves the factor $\tau$. By Markov's inequality the basic event fails with probability at most
\[
M \delta + 2^{-12} + 2^{-9} + 2^{-14} + 2^{-12} < 1/16.
\]
Work on the basic event alone with $q = q_t$, never renormalizing. Discard marked labels and those with unqualified neighbor mass above $\tau$, the latter costing at most $\varepsilon$.

\subsection{Minimal supports of joint algebras and the number of rounds}\label{sec:round-reduction}

For the remaining candidates let $u_i = \sum_{x : i \in J_x} q(x)$. We have $\sum_i u_i \le n$. Declare $P_0 = \{i : u_i > \varepsilon / n\}$ hot, so $|P_0| \le n^2 / \varepsilon$. The mass of pairs whose witnesses meet outside $P_0$ is at most $\sum_{i \notin P_0} u_i^2 \le \varepsilon$.

For hot $P \supseteq P_0$ call its complement cold. Generate $\mathcal{A}_x$, a unital $*$-algebra on $\mathcal{V}_P$, by slicing $\mathcal{X}_x$ with all linear functionals over $S_x \setminus P$. It is $B_P^\otimes$-invariant. For qualified pairs with disjoint cold minimal supports, slicing the zero commutator separately on both cold spaces gives commuting hot algebras.

\begin{lemma}[Round reduction]\label{lem:round-reduction}
In $n + 1$ rounds we can choose $|P| \le 2^p$, a menu of at most $2 |P| L$ labels, and cold $D$ meeting minimal supports of mass at most $n / (n + 1)$. Candidates avoiding $D$ and qualified with the menu have hot slices central in the menu algebra.
\end{lemma}

\begin{proof}
Irreducibility of $T$ implies that of $B_P^\otimes$. Invariant unital $*$-algebras have scalar fixed points by Schur's lemma, so their central atoms are transitive by taking orbit sums. Each is thus a sum of $t_0$ matrix algebras of size $l_0$. In a larger such algebra with parameters $t_1, l_1$, each block represents the source unitally, so $l_1 = k' l_0$ and faithfulness gives $t_1 k' \ge t_0$. For $k' \ge 2$ the dimension ratio satisfies $t_1 (k')^2 / t_0 \ge 2$. For $k' = 1$ the equivariant surjection of target atoms onto source atoms has equal fibers, of size at least two for proper inclusion. Hence at most $2 \log \dim \mathcal{V}_P \le 2 |P| L$ strict increases occur.

Starting at scalars, greedily add labels qualified with earlier choices, disjoint from them in cold minimal support, whose $\mathcal{A}_x$ strictly enlarges the generated algebra $\mathcal{C}$. Allow retesting. Let $D$ unite the chosen $S_x \setminus P$. At termination each candidate as stated has $\mathcal{A}_x \subseteq \mathcal{C}$ by maximality and commutes with $\mathcal{C}$ by slicing, hence lies in $\mathcal{Z} = Z(\mathcal{C})$.

Enlarge $P$ by $D$ and repeat on the same candidates. The successive $D$'s are disjoint. With the mass in each round computed only over the same remaining candidates, using their original $q$-weights, we have
\[
\sum_{\mathrm{rounds}} q\{x : S_x \cap D \ne \varnothing\} \le n, \qquad
|P| \le (n^2 / \varepsilon + 1)(1 + 2 n L)^{n + 1} \le 2^p.
\]
Indeed, each added support has size at most $n$, $n^2 / \varepsilon + 1 \le 2^{e + 2s + 1}$, and $1 + 2 n L \le 2^{\ell + s + 2}$. Choose a round of contact mass at most $n / (n + 1)$, using its pre-enlargement $P$.
\end{proof}

\paragraph{Filtering by entire types.}
For \emph{all} qualified pairs the joint algebra contains both factors and is supported on their union. Its least support is therefore $S_x \cup S_y$, determined by product type. In~\eqref{eq:posterior-phi} discard unqualified pairs first for at most $\varepsilon \tau$. Potential now adds over irreducible types. Keeping only types avoiding $D$ cannot increase it and keeps precisely pairs with both endpoints avoiding $D$. Thus contact mass $n / (n + 1)$ affects only single-label retention. Charge all other deletions afterwards.

Discard candidates meeting $D$ and those unqualified with some menu member, the latter of mass at most $2 |P| L \tau \le \varepsilon$. The survivors satisfy
\[
\mathcal{X}_x \subseteq \mathcal{Z} \otimes \End(\mathcal{V}_{J_x \setminus P}).
\]
Fix public orthonormal bases for the label models and order the tensor factors of $\mathcal{V}_P$ by position. Order the minimal central projections of $\mathcal{C}$ lexicographically by the real and imaginary parts of their entries in this basis, read row by row. Always choose the first atom of $\mathcal{Z}$ in this order. Write $\omega$ for its character and $H$ for its stabilizer under conjugation by $B_P^\otimes$. At most $\dim \mathcal{V}_P$ atoms give $\log[G : H] \le |P| L$. Evaluation $\omega \otimes \id$ is unital, $H$-equivariant, and injective by simplicity on each reconstructed factor, giving
\[
j_x \colon \End(V_x) \simeq \mathcal{D}_x \subseteq \End(\mathcal{V}_{J_x \setminus P}).
\]
Qualified pairs with disjoint cold witnesses give a joint tensor product algebra identical for equivalent products. Delete single failures for $H$ by the fixed rule, invoking the $\varepsilon$ bound only when Lemma~\ref{lem:uniform-tests} holds.

Encode $P, B_P$ and this round's selected $x, J_x, B_{J_x}$. For each menu label use the local decoder with $J = J_x \supseteq S_x$. Slicing the recovered factors on $S_x \setminus P$ gives the generators of $\mathcal{C}$ on $\mathcal{V}_P$. Thus the code determines the center, the chosen atom, and $H$ without consulting any undisclosed position. A malformed or inconsistent code, or one for which a required local decomposition has no solution, receives the empty test entry, with both failure sets empty. Such entries contribute nothing to the union bound in Lemma~\ref{lem:uniform-tests}. For disclosed positions $F_0$, both $|F_0|$ and bit length are bounded by
\[
100 (1 + |P|)(1 + 2L)(n + 1)(L + m + 1) \le p_0.
\]
Use $|P|$ records and at most $2 |P| L$ lists of $n$ padded records plus a label, with $m$ bits per position, $L$ per label, lengths, and presence bits. Here $1 + |P| \le 2^{p + 1}$ and each remaining factor is at most $2^h$.

\subsection{Matrix partitions, adaptive menus, and common coordinates}\label{sec:matrix-partitions}

\paragraph{Proof strategy.}
After evaluating out the central hot algebra $\mathcal{Z}$, each surviving label $x$ embeds as a simple matrix algebra $\mathcal{D}_x$ supported on its cold witness. We decompose $\mathcal{D}_x$ into canonical finest $H$-equivariant matrix blocks (Lemma~\ref{lem:matrix-partition}), record the residual phase via quotient scalar coordinates (as normalized substrings on blocks and scalar variables outside blocks), and encode both in a monomial $m_x$ of degree at most $n$. Because selecting the hot menu biases the pool law, we partition the conditioned pool into bounded-density adaptive classes, transfer two character measures onto a random large grid via a two-level symmetrization bound (Lemma~\ref{lem:grid-transfer}), and---on a positive-probability successful realization---pass to a single subgroup $H' \le H$ per class and delete a controlled failure mass (at most $5\varepsilon$ across $\nu^1$, $\nu^2$, and the $H'$ single-test failure set $E$) to eliminate nonscalar block twists and colliding monomial fibers on the retained support, yielding common abstract coordinates for all equivalent good products (Lemma~\ref{lem:common-coords}).

\begin{lemma}[Matrix partition]\label{lem:matrix-partition}
The least support of each $\mathcal{D}_x$ has a unique finest partition into blocks $C$ such that $\mathcal{D}_x = \bigotimes_C \mathcal{D}_C$ and every unitary $U \in \mathcal{D}_x$ satisfying
\begin{equation}\label{eq:eigenunitary}
B^\otimes(h') U B^\otimes(h')^{-1} = \theta(h') U
\qquad (h' \in H, \ \theta \in X(H))
\end{equation}
is a pure tensor, with the pool acting on cold positions. For qualified pairs with disjoint cold witnesses passing the $H$ pair test the joint partition is their union.
\end{lemma}

\begin{proof}
Slice outside a block of one partition by all linear functionals. This recovers its factor, which by a second partition is a tensor product of slice spaces on intersections since product functionals span. Thus common refinement works. Each factor equals the block-local intersection by unitality, hence is an $H$-stable unital $*$-algebra with scalar center by simplicity of the product. Slicing each line $\C U$ likewise preserves purity. Finiteness gives uniqueness, with empty partition for scalars.

By equivariance the pair test factors every joint eigenunitary across the labels. Rescale factors to unitaries. Comparing factors in~\eqref{eq:eigenunitary} gives eigenoperators with characters by the group law. Thus the union works. Individual eigenunitaries extend by the identity, precluding further refinement.
\end{proof}

The characters realized in a block form a group $T_C$ by products and inverses. As self-twists of $B_C^\otimes|_H$ they satisfy $|T_C| \le (\dim \mathcal{V}_C)^2$ even for reducible restrictions. Fix an abstract matrix model for $(C, \mathcal{D}_C)$ and determinant-one implementers $V_C(h')$ using only this block and $H, B_C$. Matrix $*$-automorphisms have unitary implementers unique up to phase. Without assuming multiplicativity,
\begin{equation}\label{eq:block-implementers}
j_x(x(h')) = s_x(h') \bigotimes_C V_C(h'), \qquad
s_x^{d_x} = \det(x|_H).
\end{equation}
Only $s_x$ remains for the empty partition. Its order always divides $d_x \exp(x(G)) \le 2r^3$. For identical blocks scalar ratios are characters by the group laws. Two pairs as in Lemma~\ref{lem:matrix-partition} with isomorphic $G$-products have identical joint blocks. A unitary intertwiner is an eigenunitary by~\eqref{eq:block-implementers}, so factoring it gives
\begin{equation}\label{eq:phase-ratio}
s_x s_y / (s_z s_w) \in \prod_C T_C.
\end{equation}
In the actual space $B_C^\otimes(h') = V_C(h') \otimes W_C(h')$ for a multiplicity unitary since the actions agree on the model. For $i \notin C$ this block divides $T_i$, so on $D_i \cap H$,
\[
\Tr V_C \ne 0, \qquad \theta = 1 \quad (\theta \in T_C).
\]
For the second identity take traces of a self-twist.

\paragraph{The adaptive menu.}
Fix the common string, the covering tables, and all public tie rules. Decode each menu and choose its central atom by the public order above before forming any classes. Skip empty entries. For each remaining code condition \emph{only} on the disclosed values $B_{F_0}$, leaving independent coordinates elsewhere. Initially let $E$ mean basic success and selection of this menu, allowing random $I$. The reference law conditions on neither menu selection nor uniform success. While the remaining event has probability at least $\alpha = 2^{-2 p_0}$, maximize
\[
T_d^{-|A'|} \Pr(E \mid B_{A'} = y_{A'})
\]
over additional positions and positive-probability values. Comparing with the empty choice and using $\log(1 + \varepsilon) \ge \varepsilon / 2$ gives $|A'| \le 4 p_0 / \varepsilon$. Remove the entire intersection of $E$ with this slice as one class. Its data cannot recur. In class $a$, let $R = [M] \setminus (F_0 \cup A')$ and $Y = B_R$. Its density $w$ relative to $\mathbb{P} = \pi^{\otimes R}$ satisfies
\begin{equation}\label{eq:class-density}
\E_{\mathbb{P}} w = 1, \qquad \E_{\mathbb{P}}[w \mid Y_J] \le T_d^{|J|} \qquad (J \subseteq R).
\end{equation}
Indeed, the conditional mean is the ratio of probabilities of the remaining $E$ given the maximizing assignment with and without $Y_J$; apply maximality.

The omitted probability is at most $2^{p_0 + 1} \alpha = 2^{1 - p_0} \le 2^{-10}$. The menu, additional positions and values, lengths, and a flag distinguishing the two subgroup tests use at most
\[
p_0 + 4(4 p_0 / \varepsilon + 4)(m + L + 1) + 4 \le P_*
\]
bits by~\eqref{eq:folding-params} and $m + L + 1 \le 2^h$. Each class fixes $H$ and $R$. Its additional positions and values have no effect on the choice of atom or $H$. Extra fixed positions still participate in matrix blocks. Enumerate pools and $I$ offline for each common string, forming classes and their laws without conditioning on uniform success. These laws determine the subgroup table before the actual pool is tested.

\paragraph{Scalar coordinates.}
For $i \in R$ let $\psi_i$ be the quotient map from $(\C^\times)^{D_i \cap H}$ by $V_i|_{D_i \cap H}$, implicitly restricting functions to this domain. Define
\[
c_i(x) = \psi_i\biggl(s_x \prod_{C : \, i \notin C} \Tr V_C\biggr),
\]
where the product runs only over the blocks $C$ of $x$ that omit $i$. This skips the only possibly vanishing trace. For $i \notin J_x$ the argument equals $\chi_x$, giving trivial coordinate. Each $T_C$ acts only on $R \cap C$. Normalize this substring to a fixed orbit representative by conjugating $j_x$ with a block eigenunitary. Indeed, $V_C U V_C^{-1} = \theta U$ gives $U V_C U^{-1} = \theta^{-1} V_C$, multiplying $s_x$ by $\theta^{-1}$ and preserving~\eqref{eq:block-implementers}--\eqref{eq:phase-ratio} independently across blocks.

Give each block a variable recording $(C, \mathcal{D}_C)$ and normalized substring, and each nontrivial coordinate outside blocks a distinct kind of variable recording position and value. Their product $m_x$ has degree at most $|J_x| \le n$ by disjointness inside the cold witness.
\begin{enumerate}
\item If $m_x = m_y$, all blocks and coordinates coincide. Thus $s_x / s_y \in X(H)$ lies in every $\ker \psi_i$.
\item For pairs in~\eqref{eq:phase-ratio}, block traces cancel, so coordinate products have ratio $\psi_i(s_x s_y / (s_z s_w))$. On $R \cap C$ the opposite endpoint is trivial by disjointness and all other twists act trivially. Thus the substrings occupy one $T_C$-orbit and coincide after normalization. Outside blocks each side has at most one nontrivial coordinate per position and values agree. Hence $m_x m_y = m_z m_w$, and \emph{each} block twist in~\eqref{eq:phase-ratio} lies in every $\ker \psi_i$.
\end{enumerate}

On the survivors of the $H$ single-label test construct two measures on $X(H)$, each of mass at most one, in this order. Keep $q$ fixed for all estimates and initialize the residual weight of each survivor to $\widetilde{q}(x) = q(x)$.
\begin{itemize}
\item If a block of $x$ has a nonidentity $\theta \in T_C$ killed by all $\psi_i$, choose one such $\theta$, place the full original weight $q(x)$ there in $\nu^1$, and set $\widetilde{q}(x) = 0$.
\item Within each remaining monomial fiber choose distinct labels $x, y$ of positive residual weight. Subtract $c = \min\{\widetilde{q}(x), \widetilde{q}(y)\}$ from \emph{each} residual weight, placing $c$ at both $s_x / s_y$ and its inverse in $\nu^2$. Repeat until at most one survives, exhausting a label each time. Record $(x, y)$ and $(y, x)$ with weight $c$ each. Each operation removes $2c$ and adds $2c$ to $\nu^2$, so the total subtraction in this step equals $\|\nu^2\|$. At each label, each marginal of the recorded ordered pairs equals the weight removed there in this step and is bounded by the original weight $q(x)$.
\end{itemize}

For distinct labels in one fiber, a trivial phase ratio would already give equivalent restrictions to $H$ by~\eqref{eq:block-implementers}. The $H$ retention rule keeps at most one such label, so in fact $\nu^2(1) = 0$. The bound below allows even the trivial character and thus applies a fortiori. For both measures
\begin{equation}\label{eq:measure-support}
\supp \nu^j \subseteq \bigcap_{i \in R} \{\theta : \psi_i(\theta) = 1\}.
\end{equation}

\begin{lemma}[Two-level grid transfer]\label{lem:grid-transfer}
Fix a class and either measure. Put $\mu_y = w(y) \E[\nu^j \mid a, Y = y]$, zero at zero density. Then $\|\mu_y\| \le w(y)$ and~\eqref{eq:measure-support} persists since its right side depends only on pool and common string. Let $\widehat{\mathbb{P}}$ be the product of empirical laws from $N$ i.i.d.\ prior samples per free direction, independent across directions. Then
\begin{equation}\label{eq:grid-transfer}
\begin{aligned}
&\E_{\mathrm{grid}} \sup_{U \le X(H)}
|(\E_{\mathbb{P}} - \E_{\widehat{\mathbb{P}}})
\mu_Y(X(H) \setminus U)| \\
&\qquad \le M \Bigl[16 \sqrt{2^{E_2} \log(2(N + 1)) T_d / N}
+ 2 \cdot 2^{-a_1}\Bigr] \le 2^{-10} \varepsilon.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Replace one direction $i$ at a time. In other directions take small grids of $m_0$ fresh samples for prior laws or $m_0$ uniform indices without replacement for empirical laws. Conditional expectation restores each average, so Jensen bounds the expected supremum by its small-grid version. Unconditionally these samples are independent, also of direction $i$.

Combine all small grids with fixed coordinates once each and pad independently to $s_2 = M m_0$, then $j_2$. The group $W$ of~\eqref{eq:second-covering-w} on $D'_2 \cap H$ has $\log |W| \le 2^{E_2}$ and ignores direction $i$. Choose one uniform representative index per small grid. Given indices and values, $s_2 - (M - 1)$ independent samples remain before padding to $j_2$, exactly the completion law of~\eqref{eq:vi-tail}. For \emph{every} choice the same $D'_2$ lies in $D_i = D(B_{-i}^\otimes) \cap D^0$. Success in~\eqref{eq:vi-tail} thus puts all of $\mu_y$ in $W$ by~\eqref{eq:measure-support}. Given representatives and $y_i$, $w(y)$ is fixed, so expected truncation loss is at most $2^{-a_1} w(y)$. Averaging both sides costs $2 \cdot 2^{-a_1}$ by $\E w = 1$. Padding leaves the original difference unchanged.

Denote small-grid averaging by $\widetilde{\E}$ and write
\[
\lambda_{y_i} = \widetilde{\E}[\mu_y|_W], \qquad
a(y_i) = \widetilde{\E} w(y), \qquad \|\lambda_{y_i}\| \le a(y_i).
\]
Two independent representative choices sharing $y_i$ share other indices independently with probability $1 / m_0$. Given shared directions $J$ including $i$, the second moment contribution is $\E(\E[w \mid Y_J])^2 \le T_d^{|J|} \E w = T_d^{|J|}$ by~\eqref{eq:class-density}. Distinct indices give independent draws regardless of accidental equality of values. Hence
\[
\E_{\mathrm{small}} \E_\pi a^2
\le T_d (1 + (T_d - 1) / m_0)^M \le T_d \exp(1/4) \le 2 T_d.
\]

Fix small grids and padding, and set $D = 2^{E_2}$. Symmetrize $\lambda_{y_i}(X(H) \setminus U)$ with an independent copy of the $N$ samples. Jensen moves its expectation outside the supremum, independent swaps introduce Rademacher signs, and separating sums costs a factor two. Given $y_l$, put $a_l = a(y_l)$. Complete $\lambda_{y_l} / a_l$ to a probability with a dummy never counted, using only the dummy for $a_l = 0$. Draw once per law. By convexity it suffices to test the resulting vectors with entries zero or $a_l$.

Non-dummy samples in $U$ generate a subgroup of $W$ recovering exactly this sample intersection. Each ungenerated point doubles order or more, so $D$ indices suffice. Padding with an empty index gives at most $(N + 1)^D$ test vectors. Each signed sum has exponential moment at most $\exp(t^2 \sum_l a_l^2 / 2)$ by $\cosh t \le \exp(t^2 / 2)$. Sum over vectors and both signs, take logs, and optimize over $t > 0$ to obtain, including symmetrization,
\[
\frac{2 \sqrt{2 \ln(2 (N + 1)^D)}}{N} \sqrt{\sum_l a_l^2}.
\]
Averaging over both grids by Jensen and the second moment bound gives at most
\[
4 \sqrt{D \log(2(N + 1)) T_d / N},
\]
since $\ln(2 (N + 1)^D) \le D \log(2 (N + 1))$. Relax $4$ to $16$ and sum over at most $M$ directions. Since $\log(2(N + 1)) \le v + 2 \le 2^h$ and $T_d \le 2$,
\[
16 \sqrt{2^{E_2 + h + 1 - v}} \le 2^{-a_1}, \qquad
3 M 2^{-a_1} \le 2^{-10} \varepsilon.
\]
For $R = \varnothing$ the difference vanishes.
\end{proof}

\paragraph{One subgroup per class.}
Apply Lemma~\ref{lem:trace-cover} a third time with $s_3 = M N = 2^{c_3}$ and $\eta_3 = 2^{-a_3}$. Combine the entire large grid with each fixed coordinate once, pad independently to $s_3$ and then to $j_3$, and set $W^* = W_H(T^{(3)}, t^{(3)})$. Now sum both measures in $\mu_y$ and put $F(U) = \E_{\mathbb{P}} \mu_Y(X(H) \setminus U)$ and $\widehat{F}$ for its empirical version. Let $e_a$ be the mean mass outside $W^*$ when sampling the true class law of the pool and $I$, then independently padding that pool to $s_3, j_3$. Expanding over representative indices gives
\[
\E_{\mathrm{grid}} \widehat{F}(W^*) = e_a, \qquad
\E_{\mathrm{grid}} F(W^*) \le e_a + 2^{-9} \varepsilon.
\]
Given representative indices and values, the remaining $s_3 - M$ samples are independent priors and $w$ restores the class law. Equation~\eqref{eq:grid-transfer} allows $W^*$ to read the grid while $F$ uses an independent true sample. Thus some fixed $W_a$ satisfies
\[
\log |W_a| \le 2^{E_3}, \qquad
\E[(\nu^1 + \nu^2)(X(H) \setminus W_a) \mid a] \le e_a + 2^{-9} \varepsilon.
\]

The third product includes the pool, so all block traces are nonzero on $D(T^{(3)}) \cap H$. Block twists equal one there, putting $\nu^1$ in $W^*$. For $\nu^2$ matching blocks give $s_x / s_y = \chi_x / \chi_y$ there, in the covering group if both traces are covered. Bound both marginals by $q_t$, multiply by class probabilities, and drop disjoint class indicators. Redrawing $I$ restores unconditional independence and preserves both products. By~\eqref{eq:trace-cover},
\[
\E_{B^0} \sum_a \Pr(a \mid B^0) e_a \le 2 \cdot 2^{-a_3}.
\]
Thus the unconditional expected mass outside the respective $W_a$'s on retained classes is at most $2 \cdot 2^{-a_3} + 2^{-9} \varepsilon \le 2^{-8} \varepsilon$.

For $H' = W_a^\perp \le H$, evaluation into the dual of $W_a$ gives
\[
\log[G : H'] \le |P| L + \log |W_a| \le 2^p L + 2^{E_3} \le 2^{b - 2}.
\]
Fix a public ordering of the subgroups of $X(H)$. For each class choose the first $W_a$ satisfying both the size bound and the conditional mass bound. The offline table lists $H, H'$ under the two flags for that class, with $H$ determined by the menu alone. Assign empty tests to all unused or unsolvable codes. The complete table depends only on the common string, the public rules, and the class laws, independently of the actual pool and $I$. Apply Lemma~\ref{lem:uniform-tests} to this table before conditioning on any selected class. The sum of the probabilities of basic failure, omission, uniform failure, and outside mass exceeding $\varepsilon$ is at most
\[
1/16 + 2^{-10} + 2^{-10} + 2^{-8} < 1
\]
by Markov's inequality for the last term. Fix a successful outcome.

The $H'$ single failure set $E$ has original mass $q(E) \le \varepsilon$. Off $E$ restrictions are irreducible and pairwise inequivalent. A $\nu^1$ witness in $W_a$ gives a nonscalar unitary commuting with $x|_{H'}$, forcing $x \in E$. Hence $\nu^1(W_a) \le q(E)$. A $\nu^2$ character in $W_a$, even the identity, gives equivalent distinct endpoints on $H'$ by~\eqref{eq:block-implementers}, forcing one into $E$. The two marginals therefore give $\nu^2(W_a) \le 2 q(E)$. Adding the combined mass outside $W_a$ to these two bounds gives
\[
\|\nu^1\| + \|\nu^2\| \le \varepsilon + \varepsilon + 2\varepsilon = 4\varepsilon.
\]
Finally delete only the residual weight on $E$, at cost $\widetilde{q}(E) \le q(E) \le \varepsilon$. Write $q' = \widetilde{q}\,\1_{E^c} \le q$ for the remaining weights, with distinct monomials on their positive support.

\begin{lemma}[Common matrix coordinates]\label{lem:common-coords}
Good pairs are qualified pairs on this support with disjoint cold witnesses passing the $H$ pair test. Equivalent $G$-products of good pairs have identical monomial products and pointwise identical abstract product matrices.
\end{lemma}

\begin{proof}
Normalization gives the monomial assertion and kills every twist of~\eqref{eq:phase-ratio} in each coordinate. The $\nu^1$ deletion forces each twist to be trivial. Implement the adjusted $j_x, j_y$ unitarily on abstract spaces in fixed block order. By~\eqref{eq:block-implementers} both products agree on $H$, where they are irreducible by the pair test. Any transported $G$-intertwiner is scalar by Schur's lemma. A nonzero one exists, so the matrices agree on $G$ and coefficients add without external multiplicity.
\end{proof}

\subsection{Gaussian contraction and the contradiction}\label{sec:gaussian-contraction}

Besides the whole-type filtering, the marked labels, excessive neighbor mass, menu neighbors, $H$ test, two measures, and $H'$ test cost at most $(1 + 1 + 1 + 1 + 4 + 1)\varepsilon = 9\varepsilon$. Thus
\[
\sum_x q'(x) \ge 1 / (n + 1) - 9\varepsilon \ge 1 / (2(n + 1)),
\]
since $2^e \ge 18(n + 1)$. Unqualified pairs cost $\varepsilon \tau$ before filtering, subsequent losses cost $18\varepsilon$ for both endpoints by submultiplicativity, cold overlap costs $\varepsilon$, and the $H$ pair test costs $2\varepsilon$. Thus
\[
\Phi\biggl(\sum_{\mathrm{good}} q'(x) q'(y) g_x g_y\biggr)
\le \varepsilon + \varepsilon \tau + 18\varepsilon + \varepsilon + 2\varepsilon \le 23\varepsilon.
\]
Remaining bad pairs have mass at most $\varepsilon \tau + \varepsilon + 2\varepsilon \le 4\varepsilon$.

Assign blocks to $\min C$ and scalar variables to their positions. Each monomial uses at most one variable per position. Even without assuming that a group pool realizes this combinatorial support, taking all $n$-subsets of $2n - 1$ scalar positions (with one variable at each position) exhibits a worst-case support allowed by this condition: the square of the derivative at one position then has $\binom{2n - 2}{n - 1}$ ordered sources for the product of all remaining variables. One choice per fixed part in $n$ parts would give $2^{n - 1}$. Homogenization cannot enforce this, and padding all positions raises degree to $M$.

Map the coefficient of $g_x$ times $d_x^{3/2}$ by the adjusted $j_x$ to an abstract matrix tensor $A_x^\circ$ of Hilbert--Schmidt norm one. Index independent standard circular complex Gaussian vectors by the complete block variable identifiers $(C, \mathcal{D}_C, (c_i(x))_{i \in R \cap C})$, using the normalized substrings. Reuse the same vector at every occurrence of an identifier. Two identifiers differing only in their normalized substrings receive independent vectors. Contract $A_x^\circ$ bilinearly to $\xi_x$ with these vectors, keeping scalars unchanged. One contraction with singular values $\sigma_i$ has squared norm distributed as $\sum_i \sigma_i^2 |Z_i|^2$ for i.i.d.\ standard complex Gaussians. Since $\E|Z_i|^2 = 1$ and $\E|Z_i|^4 = 2$, its fourth moment is $(\sum_i \sigma_i^2)^2 + \sum_i \sigma_i^4 \le 2(\sum_i \sigma_i^2)^2$. Successive conditioning and $\|\xi\|_2 \le \|\xi\|_1^{1/3} \|\xi\|_4^{2/3}$ give
\[
\E|\xi_x|^2 = 1, \qquad \E|\xi_x|^4 \le 2^n, \qquad \E|\xi_x| \ge 2^{-n / 2}.
\]
In fact, $\sqrt{\sum p_i |Z_i|^2} \ge \sum p_i |Z_i|$ for normalized squared singular values gives the stronger single-step factor $\sqrt{\pi} / 2$.

For $F = \sum_x q'(x) \xi_x m_x$, distinctness gives $\E\|F\|_1 \ge 2^{-n / 2} / (2(n + 1))$ in collected coefficient norm. In $F^2$ bad pairs cost at most $4\varepsilon$ in expectation by Cauchy--Schwarz. Group good pairs by irreducible product type. Lemma~\ref{lem:common-coords} gives one monomial product and common coordinates per type. With disjoint matrix variables within pairs, each group contracts the weighted sum of reordered $A_x^\circ \otimes A_y^\circ$ against the same independent vectors. Its expected modulus is bounded by that sum's Hilbert--Schmidt norm by the second moment identity. This equals the group's potential since $d_x^{3/2} d_y^{3/2} = (d_x d_y)^{3/2}$. Potential adds across types. For coincident monomials use the triangle inequality, requiring no independence between terms.

By Corollary~\ref{cor:poly-interface}, Jensen's inequality, and $n + 1 \le 2^{s + 1}$,
\[
27\varepsilon \ge \E\|F^2\|_1
\ge 2^{-g} (\E\|F\|_1)^2
\ge 2^{-g - n - 2s - 4} = 64\varepsilon > 27\varepsilon.
\]
Here $e = g + n + 2s + 10$. This contradicts~\eqref{eq:no-fold-hyp} and proves Proposition~\ref{prop:no-fold}.

\subsection{Monochromatic cosets, pointed subgroups, and the decision tree}\label{sec:coset-trees}

\begin{lemma}[One coset]\label{lem:one-coset}
There is a monochromatic left coset of cost $\lceil \log[G : H] \rceil \le 16 \cdot 2^{b + d} L$.
\end{lemma}

\begin{proof}
Restricting to $h \mapsto f(u h v)$ uses rows $u x$ and columns $v^{-1} y$, preserving the bounds $r$ and $L$. While $\Phi \ge T = 2^d$, apply Proposition~\ref{prop:no-fold} and~\eqref{eq:phi-drop} anew for a left coset of log-index at most $2^b$ reducing potential by a factor at most $1 - 1 / (2T)$. At most $4 T L$ steps suffice since
\[
(1 - 1 / (2T))^{4 T L} \le \exp(-2L) < 2^{-L}, \qquad r^2 \exp(-2L) < 1.
\]

At potential at most $T$, flip sign if necessary to make the mean $\mu \ge 0$. For a nonconstant function Parseval gives a nontrivial $\rho$ with
\[
\|f_\rho\|_2 / d_\rho^2 \ge (1 - \mu^2) / T,
\]
by weighting these ratios by $d_\rho^2 \|f_\rho\|_2$. Nilpotent irreducibles have monomial unitary bases. In a nonlinear image a noncentral element central modulo the center generates with it an Abelian normal subgroup with multiple weights since the element is nonscalar. Weight spaces are transitive by irreducibility, each irreducible under its proper stabilizer since translates of a proper invariant subspace would span a proper subrepresentation. Induct there and translate the basis, starting from linear representations.

For the basis projections $P_j$ put $u_j(g) = \Tr(A_\rho \rho(g) P_j)$. The coefficients $P_j A_\rho$ are orthogonal, so
\[
\sum_j \|u_j\|_2^2 = \|f_\rho\|_2^2, \qquad
\sum_j \|u_j\|_\infty \le \sum_j \|P_j A_\rho\|_{\HS}
\le d_\rho \|f_\rho\|_2
\]
by rank one and Cauchy--Schwarz. Some nonzero slice satisfies
\[
\frac{\langle f - \mu, u_j \rangle}{\|u_j\|_\infty}
= \frac{\|u_j\|_2^2}{\|u_j\|_\infty}
\ge \frac{\|f_\rho\|_2}{d_\rho} \ge (1 - \mu^2) / T.
\]
This slice is constant on left cosets of the basis vector stabilizer. The line orbit has size at most $d_\rho$, its stabilizer acting by at most $2r^2$ scalars by the exponent bound. Thus the vector stabilizer has index at most $2r^3$. Right averaging over it gives $f_0$ with unchanged pairing, so $\|f_0 - \mu\|_1 \ge (1 - \mu^2) / T$. Equal positive and negative masses give a coset increasing the mean by at least $(1 - \mu^2) / (2T)$, without increasing potential by~\eqref{eq:phi-restriction}.

Since $1 - \mu^2 \ge 1 - \mu$, within $4 T L$ steps we obtain $1 - \mu < 2^{-L} \le 1 / (2r)$. The projection onto right translates plus constants has constant diagonal by invariance, at most $(r + 1) / |G|$ by rank. Cauchy--Schwarz on its rows gives
\[
\|f - 1\|_\infty \le \sqrt{r + 1} \|f - 1\|_2
= \sqrt{2(r + 1)(1 - \mu)} < 2.
\]
Thus the current sign function is constant. Indices multiply and $\log(2r^3) \le 3L$, so the combined log-index is at most
\[
4 \cdot 2^{b + d} L + 12 \cdot 2^d L^2 \le 16 \cdot 2^{b + d} L
\]
since $L \le 2^b$. The bound is integral and absorbs rounding.
\end{proof}

\paragraph{Tree reduction.}
For the density and tree arguments through~\eqref{eq:tree-reduction}, let $\mathcal{C}$ be a subgroup-closed class of \emph{finite groups} and take worst cases at rank at most $r$. Let $c_{\mathcal{C}}$ and $p_{\mathcal{C}}$ minimize monochromatic left coset cost without and with a prescribed point, respectively, maximizing also over points. Let $v_{\mathcal{C}}$ and $w_{\mathcal{C}}$ be ceiling logs of minimum monochromatic coset cover and partition sizes with varying subgroups. A tree at $f(u h v)$, $h \in K$, queries the left or right coset of $J \le K$ containing $h$ for $\lceil \log[K : J] \rceil$ bits and continues on $J$ to monochromatic leaves. For minimum worst-path cost $d_{\mathcal{C}}$ and deterministic communication cost $D_{\mathcal{C}}$,
\begin{equation}\label{eq:tree-reduction}
\begin{gathered}
c_{\mathcal{C}} \le v_{\mathcal{C}} \le w_{\mathcal{C}} \le d_{\mathcal{C}},
\qquad c_{\mathcal{C}} \le p_{\mathcal{C}} \le d_{\mathcal{C}}, \\
D_{\mathcal{C}} \le 2 d_{\mathcal{C}}, \qquad
d_{\mathcal{C}}(r) \le 1 + \lceil \log r \rceil c_{\mathcal{C}}(r).
\end{gathered}
\end{equation}
With density given by normalized counting measure on the finite group, a cover of size $k'$ has a part of density at least $1 / k'$. Path indices multiply, cost $d_*$ permits at most $2^{d_*}$ leaves by binary encoding, and right cosets are left cosets of conjugates. This proves the first line.

For $h = x y^{-1} \in K$, to query $J h$ Alice sends $J x = J w$ and Bob returns $J w y^{-1} = J a$, using public representatives. Then
\[
x' = x w^{-1} \in J, \qquad y' = a y w^{-1} \in J, \qquad h = x' (y')^{-1} a.
\]
A left query follows by interchanging roles on $h^{-1}$ and inverting. This costs at most twice the path cost.

At rank $R > 1$ choose a minimum-cost monochromatic $a J$. Write $R_{\mathrm{row}}, R_{\mathrm{col}}$ for the ranks on $a J \times K$ and $K \times J$, respectively. Restricting columns to $a J$ has kernel dimension $R - R_{\mathrm{row}}$ on their span and maps the $R_{\mathrm{col}}$-dimensional span from $J$ onto a line since $a J \times J$ is constant. Thus $R_{\mathrm{row}} + R_{\mathrm{col}} \le R + 1$. If $R_{\mathrm{col}} \le R_{\mathrm{row}}$, branch on all $b J$. Each $f(b h)$ uses rows $b x$ and columns $y$, of rank at most $R_{\mathrm{col}}$. Otherwise query right cosets $a J b = (a J a^{-1}) a b$. Via $h \mapsto a h a^{-1}$ each $f(a h b)$ uses rows $a x$ and columns $b^{-1} y$, of rank at most $R_{\mathrm{row}}$. Every child at least halves $R - 1$, reaching rank one within $\lceil \log r \rceil$ queries. Then $f(x y^{-1}) f(1) = f(x) f(y^{-1})$ makes $f / f(1)$ a sign homomorphism. Querying its kernel costs at most one bit, proving~\eqref{eq:tree-reduction}.

For a quotient-closed class the same worst cases apply when infinite groups are included. Indeed, as in Proposition~\ref{prop:finite-quotient}, we can reduce to a finite quotient. Sign translates in dimension at most $r$ are determined by at most $r$ evaluations. Their finite permutation action gives a finite quotient carrying $f$ with unchanged rank by row and column repetition. Pulling back subgroups and cosets preserves indices and incidences, so covers, partitions, and trees lift with unchanged costs. Protocols lift by local projection of both inputs. The reverse inequalities follow by including all finite examples.

For the class of nilpotent groups, we write $c_N, p_N, d_N, D_N$ for the quantities above and $N(r) = D_N(r)$ for the worst-case deterministic communication complexity.

\begin{theorem}[Nilpotent bound]\label{thm:nilpotent-bound}
For the class of nilpotent groups and the parameters of Section~\ref{sec:folding-params},
\[
\begin{aligned}
c_N(r) &\le 16 \cdot 2^{b + d} L, \\
p_N(r) \le d_N(r) &\le 16 \cdot 2^{b + d} L^2, \\
N(r) = D_N(r) &\le 2(1 + 16 \cdot 2^{b + d} L^2)
\le 2^{b + d + 6 + 2\ell} = 2^{C_n}.
\end{aligned}
\]
\end{theorem}

\begin{proof}
For finite nilpotent groups apply Lemma~\ref{lem:one-coset} in~\eqref{eq:tree-reduction}. Since $\lceil \log r \rceil \le L - 1$, we have $1 + (L - 1) 16 \cdot 2^{b + d} L \le 16 \cdot 2^{b + d} L^2$. For prescribed $a \in G$, follow the identity branch for $f(a \, \cdot)$. Its terminal coset contains the identity, hence is a subgroup $H$ giving constant $f$ on $a H$. The initial coset alone need not contain the identity. Finally use $L \le 2^\ell$. For an infinite nilpotent group pull back from the finite nilpotent quotient of Proposition~\ref{prop:finite-quotient}, using the image of $a$ as the prescribed point. Appendix~\ref{app:int-certs} converts this integer bound to $C = 115$ in Theorem~\ref{thm:A}.
\end{proof}

\section{Quantitative group-theoretic bounds and universal reductions}\label{sec:reductions}

This section proves the universal polynomial-rank reductions of Theorem~\ref{thm:B} and deduces Corollary~\ref{cor:A1}. We first establish the communication reductions
\begin{equation}\label{eq:comm-reductions}
 S(r) \le N(R_2), \qquad
 U(r) \le 2^{48} L^{10} + 2^{35} L^7 S(r),
\end{equation}
and then upgrade the single-path rank bound via double-commutant point stabilizers and local-to-global central-extension lifting to obtain the joint pointed-subgroup and communication bounds of Theorem~\ref{thm:B}.

Throughout, for sign matrices $M_f(x,y) = f(xy^{-1})$ of real rank at most $r \ge 1$, the quantities $N(r), S(r), U(r)$ denote the worst-case deterministic communication costs (with both parties learning the answer) over nilpotent, solvable, and arbitrary groups, respectively, while $p_N(r), p_S(r), p_U(r)$ and $c_U(r)$ denote the corresponding monochromatic left-coset logarithmic-index suprema (with and without a prescribed point). By Proposition~\ref{prop:finite-quotient}, each of these suprema coincides with its restriction to finite groups. For integral $r \ge 1$, write $\log = \log_2$ and set
\[
 \begin{gathered}
 L = \lceil\log(2r)\rceil, \qquad c = 24^{1/3}, \qquad
 \beta = \log_9(48c), \qquad \gamma = 1 + \beta, \qquad \alpha = 1 + 4\gamma, \\
 R_1 = \lfloor r^{1+2\gamma}\rfloor, \qquad R_2 = \lfloor r^{1+4\gamma}\rfloor.
 \end{gathered}
\]
The exact integer comparisons $48^{75} 24^{25} > 9^{168}$ and $48^{12} 24^4 < 9^{27}$ yield $56/25 < \beta < 9/4$, and hence $81/25 < \gamma < 13/4$.

Sections~\ref{sec:palfy-wolf} and~\ref{sec:solv-to-nilp} develop the quantitative P\'alfy--Wolf bounds for primitive solvable groups using only elementary finite group theory, finite fields, and basic representation theory, and deduce both the single-path rank bound $R_1$ and the two-path communication reduction $S(r) \le N(R_2)$. Sections~\ref{sec:simple-proj}--\ref{sec:multivalued} invoke the classification of finite simple groups together with the classical Lie-type structural inputs cited in Section~\ref{sec:simple-proj} to prove cross-characteristic projective degree bounds, simple-quotient accounting, and the second inequality in \eqref{eq:comm-reductions}. Finally, Sections~\ref{sec:solv-pointed}--\ref{sec:all-pointed} establish the solvable pointed-subgroup transfer, thirteen-batch $A_8$ local-to-global lifting, the all-groups pointed bound completing Theorem~\ref{thm:B}, and the Cayley Rank--Ramsey theorem (Corollary~\ref{cor:A1}).

\subsection{Quantitative P\'alfy--Wolf bounds for primitive solvable groups}\label{sec:palfy-wolf}

We begin with explicit P\'alfy--Wolf order bounds~\cite{Pal82,Wol82} for solvable primitive permutation groups and solvable irreducible linear groups, which govern both the Sylow-orbit products of Section~\ref{sec:solv-to-nilp} and the block-tree pullback of Section~\ref{sec:solv-pointed}.

\begin{theorem}\label{thm:palfy-wolf}
A solvable primitive permutation group of degree $d$ has order at most $d^\gamma$. For a prime $p$, every solvable irreducible subgroup $H \le \GL_d(p)$ satisfies
\begin{equation}\label{eq:pw-linear}
 c|H| \le p^{\beta d}, \qquad |H| \le \tfrac{1}{2} p^{\gamma d}.
\end{equation}
\end{theorem}

\begin{proof}
We first bound any solvable permutation group of degree $n$ by $c^{n-1}$, inducting from $n = 1$. On several orbits the induced orders multiply to a bound with exponent at most $n - 1$. For $t$ blocks of size $b$ in a transitive imprimitive action, the kernel embeds in the product of the induced block stabilizers, giving exponent $t - 1 + t(b - 1) = n - 1$.

In a primitive action a minimal nontrivial normal subgroup is transitive by its orbit partition. Its derived subgroup is characteristic and proper by solvability, hence trivial. Its nonzero prime torsion is characteristic, so it is elementary abelian. It is regular, since a point stabilizer in a transitive abelian group fixes every point. Thus $n = p^d$. Identifying points with translations, the point stabilizer acts faithfully by conjugation and irreducibly on $\F_p^d$, since invariant subspaces give coset blocks. The group order is at most
\[
 D(n) = n \prod_{j=0}^{d-1}(n - p^j) < n^{1 + \log n}.
\]
For $n \ge 16$ the right-hand side is at most $c^{n-1}$. At $n = 16$ this follows from $16^5 \le 24^5$, and the derivative of its natural logarithm is $(1 + 2\log n)/n$, which is decreasing for $n \ge 16$ and at most $9/16 < \ln c$. For $x = n = p^e \le 16$ the direct checks are as follows.
\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
$n$ & $D(n)$ & $D(n)^3$ & $24^{n-1}$ & $e(x-1)$ \\
\midrule
2 & 2 & 8 & 24 & 1 \\
3 & 6 & 216 & 576 & 2 \\
4 & 24 & 13824 & 13824 & 6 \\
5 & 20 & 8000 & 331776 & 4 \\
7 & 42 & 74088 & 191102976 & 6 \\
8 & 1344 & 2427715584 & 4586471424 & 21 \\
9 & 432 & 80621568 & 110075314176 & 16 \\
11 & 110 & 1331000 & 63403380965376 & 10 \\
13 & 156 & 3796416 & 36520347436056576 & 12 \\
16 & 322560 & 33560740233216000 & 504857282956046106624 & 60 \\
\bottomrule
\end{tabular}
\end{center}

We now induct on $d$ to prove \eqref{eq:pw-linear}. If $H$ permutes $t > 1$ summands transitively, each stabilizer acts irreducibly on its summand, since transporting a proper nonzero submodule gives one for $H$. Thus
\[
 |H| \le c^{t-1}\bigl(p^{\beta d/t}/c\bigr)^t = p^{\beta d}/c.
\]
For primitive $H$, including $d = 1$, choose a maximal abelian normal subgroup $A$. A normal $p$-subgroup fixes a nonzero vector by orbit counting modulo $p$, hence fixes the whole space by irreducibility; thus $p \nmid |A|$. Restriction to $A$ is semisimple and isotypic, since $H$ permutes its isotypic summands. Hence $E = \F_p[A]$ acts faithfully on one simple summand, so $E$ is a field by commutativity and Schur's lemma, say of order $x = p^e$. Then $A \le E^\times$ is cyclic. Since $H$ normalizes $E$, field automorphisms give $[H : C_0] \le e$ for $C_0 = C_H(A)$.

While $C_{i-1} > A$, choose $M_i/A$ minimal normal in $H/A$ inside $C_{i-1}/A$, and set $C_i = C_{i-1} \cap C_H(M_i)$, which is normal in $H$. Then $M_i/A$ is elementary abelian of prime exponent $r_i$ and $Z(M_i) = A$ by maximality of $A$. Commutators give an alternating pairing into the $r_i$-torsion of $A$, bilinear by centrality with radical $Z(M_i)/A = 1$. Thus the target has order $r_i$, $r_i \mid x - 1$, and $|M_i/A| = r_i^{2d_i}$. The centralizers strictly decrease to $A$. The subgroups $M_i$ commute pairwise and form a direct product modulo $A$, since each new factor meets the previous product inside its center.

Put $a = \prod_i r_i^{d_i}$ (empty product $1$). Representatives of the $a^2$ cosets modulo $A$ in $\prod_i M_i$ are eigenvectors under conjugation by this product, with distinct characters by nondegeneracy and the scalar action of $A$ over $E$. Linear independence in $\End_E(\F_p^d)$ gives $a \le d/e$. The action of $C_0$ preserves the pairings. Its kernel on all $M_i/A$ maps via $g \mapsto (vA \mapsto [g,v])_i$ into $\prod_i \Hom(M_i/A, A)$ of order $a^2$. This is a homomorphism because $C_0$ centralizes $A$, and its kernel is the final centralizer $A$. Therefore
\begin{equation}\label{eq:pw-symplectic}
 |H| \le e(x - 1)a^2 |P|, \qquad
 P \le \prod_i \Sp_{2d_i}(r_i), \quad P\text{ solvable.}
\end{equation}

Choosing a nonzero vector, a partner pairing to $1$, and then a symplectic basis of their orthogonal complement gives
\[
 |\Sp_{2j}(r)| = \prod_{\ell=1}^j (r^{2\ell} - 1) r^{2\ell - 1}
 = r^{j^2} \prod_{\ell=1}^j (r^{2\ell} - 1) \le (r^j)^{2j+1}.
\]
If all $r_i \ge b_0 \ge 2$, then $d_i \le \log_{b_0} a$, whence $a^2 |P| \le a^{2\log_{b_0} a + 3}$. We verify
\begin{equation}\label{eq:pw-check}
 c e(x - 1)a^2 |P| \le x^{\beta a}.
\end{equation}
\begin{itemize}
\item For $x \ge 5$, we have $2e \le 2^e \le x$, $c < 2.9$, and $5^{6/25} > 1.45$. Thus $c e(x - 1) < 1.45 x^2 < x^\beta$. For integral $a \ge 1$, we have $a^{2\log a + 3} \le 36^{a-1}$: at $a = 1$ and $a = 2$ this reads $1 \le 1$ and $32 \le 36$, and from $a = 2$ onward the logarithmic derivative $(4\log a + 3)/a$ decreases from $7/2 < \ln 36$. Here $0.69 < \ln 2 < 0.70$, $\mathrm{e}^{7/2} < 36$, and $5^{56/25} > 36$.
\item For $x = 2$ we have $a = 1$ and $c < 2^\beta$. For $x = 4$, we have $6c < 4^\beta$ and $a$ is a power of $3$. Here $a^{2\log_3 a + 3} \le 16^{a-1}$, by equality at $1$, $3^5 < 16^2$, and the logarithmic derivative $(4\log_3 a + 3)/a$ decreasing from $7/3 < \ln 16$ at $a = 3$. Then use $16 < 4^\beta$.
\item For $x = 3$, write $a = 2^j$. Orthogonal sum embeds the product of symplectic groups in $\Sp_{2j}(2)$. At $a = 1$ use $2c < 3^\beta$. At $a = 2$ the bound is sharp: $2c \cdot 4 \cdot 6 = 48c = 3^{2\beta}$. At $a = 4$, the dot product on the even-weight subspace of $\F_2^6$ is alternating with radical the all-ones line. On the quotient the action of $\mathfrak{S}_6$ is faithful, since distinct two-element subsets remain distinct and fixing every pair fixes every point. Both groups have order $720$, giving $\Sp_4(2) \simeq \mathfrak{S}_6$. Hence $|P| \le c^5$ by the permutation bound and $2c \cdot 16 c^5 = 32 \cdot 24^2 < (48c)^2$. At $a = 8$, $\Sp_6(2)$ contains $\GL_3(2)$ via $D \mapsto \operatorname{diag}(D, D^{-t})$. The latter is nontrivial and perfect, since elementary matrices generate it by elimination and $[I + sE_{ij}, I + E_{j\ell}] = I + sE_{i\ell}$ for distinct indices. Thus $|P| \le 1451520/2$, and $2c \cdot 64 \cdot 1451520/2 < (48c)^4$. For $j \ge 4$, we have $3 + j(2j + 3) \le 7 \cdot 2^{j-1}$: indeed $47 \le 56$ initially, and twice the left-hand side minus its next value is $2j^2 - j - 2 > 0$. Using $2c < 8$ and $48c > 128$ yields $2c a^2 |P| \le 2^{3 + j(2j+3)} < (48c)^{2^{j-1}} = 3^{\beta a}$.
\end{itemize}
Now $x^{\beta a} = p^{\beta ea} \le p^{\beta d}$, proving \eqref{eq:pw-linear} since $c > 2$ and $\beta < \gamma$. Multiplying the stabilizer bound by the translation degree $n = p^d$ gives order at most $n^{1 + \beta} = n^\gamma$ in the primitive permutation case.
\end{proof}

\subsection{Solvable-to-nilpotent communication reduction via irreducible block paths}\label{sec:solv-to-nilp}

We next transfer finite-rank sign functions from finite solvable groups to external products of their Sylow subgroups, controlling the rank inflation along one or two ordered Sylow paths by Theorem~\ref{thm:palfy-wolf}.

\paragraph{Effective representation.}
Define $(\rho(g)h)(x) = h(xg)$ on the rational span of the right translates of $f$, which is precisely the column space of $M_f$. Its dimension is at most $r$ over any of $\Q, \R, \C$, and $f(g) = (\rho(g)f)(1)$. Passing to the image $G$ removes only repeated rows and columns. For injective input maps one may distinguish duplicates by an extra elementary abelian $2$-group (or use a prescribed prime), ignored by the function; this tensors the matrix with an all-ones matrix, preserving rank.

Select a basis of the dual from the point evaluations. Every translate in a basis maps to a sign vector with at most $2^r$ patterns on these evaluations, so faithfulness gives
\begin{equation}\label{eq:eff-order}
 |G| \le 2^{r^2}.
\end{equation}
Complexifying and averaging the inner product yields $f(g) = \ell(\rho(g)v)$ in a unitary model of total degree at most $r$, including multiplicities.

\begin{lemma}\label{lem:sylow-orbit}
For a transitive solvable permutation group of degree $t$, let $c_q$ be the largest orbit length of a Sylow $q$-subgroup, with $c_q = 1$ for absent primes. For a finite primitive irreducible solvable subgroup $H \le \mathrm{U}(b)$, write $Z = Z(H)$. Then
\begin{equation}\label{eq:sylow-prim}
 \prod_q c_q \le t^\gamma, \qquad |H/Z| \le b^{2\gamma}.
\end{equation}
\end{lemma}

\begin{proof}
For a primitive permutation group $D$, use $c_q \le |D|_q$, the $q$-part of its order, together with Theorem~\ref{thm:palfy-wolf}. Otherwise a Sylow orbit meets equally many points in each block it visits. The blocks visited form an orbit on blocks, and the intersection with the initial block is an orbit of its stabilizer in the Sylow subgroup. Both induced actions are by $q$-subgroups, hence contained in Sylow subgroups of the respective transitive groups, and the internal actions are conjugate. Multiplying the two bounds per prime and inducting on block count and block size from degree $1$ proves the first inequality in \eqref{eq:sylow-prim}.

Induct on $b$ for the linear bound, which is trivial for scalars. The following decomposition holds even without solvability. Every normal subgroup acts isotypically because its isotypic components form blocks; thus abelian normal subgroups are scalar, and $Z$ consists of all scalars in $H$. For $M/Z$ minimal normal in $H/Z$ we have $Z(M) = Z$. Write the space as $U \otimes W$, with $M$ irreducible on $U$ and trivial on $W$, and set $a = \dim U \ge 2$ and $C = C_H(M)$.

By matrix-coefficient orthogonality, $M$ spans $\End(U) \otimes I$. Each $g \in H$ normalizes this algebra and acts on it by an inner automorphism, since matrix units go to matrix units in a new basis. Removing this action leaves an element of the commutant $I \otimes \GL(W)$. Thus $g = D_g \otimes E_g$ up to reciprocal scalars. Let $H_W = \{[E_g] : g \in H\}$ be the projective image of the whole group on $W$. The commutant description embeds $C/Z$ in $H_W$. The full preimage of $H_W$ in $\SL(W)$ is a finite central extension with scalar kernel of order $\dim W$; it is primitive and irreducible, since tensoring an invariant subspace or permuted decomposition with $U$ would give one for $H$.

For solvable $H$, the quotient $M/Z$ is elementary abelian and its commutator pairing is nondegenerate as above. Each $g \in M \setminus Z$ is conjugate in $M$ to a nontrivial scalar multiple of itself, so its trace on $U$ vanishes; character orthogonality yields $|M| = |Z| a^2$. Modulo $C$, the kernel of the action on $M/Z$ embeds by central differences in $\Hom(M/Z, Z)$ of order at most $a^2$. The action image $D$ is irreducible by minimal normality. Consequently $(M/Z) \rtimes D$ is primitive on $M/Z$, since a block through zero is an additive subgroup invariant under $D$. Theorem~\ref{thm:palfy-wolf} gives
\[
 [H : C] \le a^2 |D| \le (a^2)^\gamma.
\]
The central extension on $W$ is solvable and its center is its scalar kernel. Induction gives $|C/Z| \le |H_W| \le (b/a)^{2\gamma}$, proving \eqref{eq:sylow-prim}.
\end{proof}

\paragraph{Fixed-block transfers.}
In an irreducible summand $V$ for an effective solvable group $B$, take a finest direct-sum block system $V_1, \dots, V_t$ (possibly $t = 1$) and average a block-orthogonal inner product. The action on blocks is transitive by irreducibility. Each stabilizer image $H$ on its block is primitive and irreducible since submodules and refinements transport to all blocks. Put $d = \dim V = tb$, $b = \dim V_i$, let $c_q$ be the maximal Sylow $q$-orbit length on blocks, and put $h_q = |H/Z(H)|_q$.

Fix $P_q \in \operatorname{Syl}_q(B)$. Let $A_{ji}(x) : V_i \to V_j$ be the corresponding block of $\rho_V(x)$, zero unless $xi = j$. In the space of matrix-valued functions on $P_q$ we have
\begin{equation}\label{eq:fixed-block-dim}
 \dim_{\C} \Span\{x \mapsto A_{ji}(xy^{-1}) : y \in P_q\} \le c_q h_q.
\end{equation}
Indeed, setting $k = y^{-1}i$, we have
\[
 A_{ji}(xy^{-1}) = A_{jk}(x) A_{ki}(y^{-1}).
\]
There are at most $c_q$ choices of $k$. Transporters from $i$ to $k$ differ by right multiplication by $(P_q)_i$, whose projective image is a $q$-subgroup of $H/Z(H)$. Thus the right factors occupy at most $h_q$ complex lines, and one representative per line suffices for the entire matrix function. Taking adjoints preserves dimension by conjugate linearity.

\begin{proposition}[Single path]\label{prop:single-path-rank}
Fix a Sylow subgroup $P_q$ for every prime dividing $|B|$, in any order $q_1, \dots, q_j$. The map
\[
 T = \prod_{q \mid |B|} P_q, \qquad \phi : T \longrightarrow B, \qquad
 \phi(u) = u_{q_j} \cdots u_{q_1}
\]
is surjective, and for $\rank M_f \le r$ on $B$,
\begin{equation}\label{eq:single-path-rank}
 \rank M_{f \circ \phi} \le \lfloor r^{1+2\gamma}\rfloor = R_1.
\end{equation}
\end{proposition}

\begin{proof}
We induct on $|B|$ for surjectivity, starting with the empty product. Modulo a minimal normal elementary abelian $q$-subgroup $A$, Sylow images are Sylow by comparing prime parts; lifting a product and moving the error in $A$ to the $q$-position by normality (using $A \le P_q$) completes the induction.

A matrix coefficient on $V$ expands as
\[
 \sum_{i_0, \dots, i_j} \ell_{i_j}\!\bigl(A_{i_j i_{j-1}}(u_{q_j}) \cdots A_{i_1 i_0}(u_{q_1}) v_{i_0}\bigr).
\]
Each starting index $i_0$ allows at most $\prod_q c_q$ paths. Column $y \in T$ replaces each $u_q$ by $x_q y_q^{-1}$. Along a fixed path, expand each translated transfer in a basis from \eqref{eq:fixed-block-dim}. Because the matrix product with fixed endpoints is multilinear, the outputs span at most $\prod_q c_q h_q$ dimensions without indexing internal basis vectors. By Lemma~\ref{lem:sylow-orbit}, the contribution of $V$ is at most
\[
 t \Bigl(\prod_q c_q\Bigr)^2 \prod_q h_q
 \le t^{1+2\gamma} b^{2\gamma} \le d^{1+2\gamma}.
\]
Summing over the summands via $\sum d^\delta \le (\sum d)^\delta$ for $\delta \ge 1$ and using integrality of rank gives \eqref{eq:single-path-rank}. Throughout, the column value is $f(\phi(xy^{-1}))$, proving \eqref{eq:single-path-rank} in the exact form needed in Section~\ref{sec:solv-pointed}.
\end{proof}

\begin{theorem}[Two paths]\label{thm:two-path-solv}
On $T^2$ set $F_2(u,v) = f(\phi(u)\phi(v)^{-1})$. Then
\[
 \rank M_{F_2} \le R_2, \qquad S(r) \le N(R_2).
\]
\end{theorem}

\begin{proof}
Insert the sum of block projections between the factors of $\rho_V(\phi(u))\rho_V(\phi(v))^*$. This yields two paths from a common start, the second taken in adjoint form, with at most $(\prod_q c_q)^2$ pairs per start. Independent translations in $T^2$ and \eqref{eq:fixed-block-dim} for transfers and adjoints give dimension at most $(\prod_q c_q h_q)^2$ per pair. Hence the contribution of $V$ is at most
\[
 t \Bigl(\prod_q c_q\Bigr)^2 \Bigl(\prod_q c_q h_q\Bigr)^2
 \le t^{1+4\gamma} b^{4\gamma} \le d^{1+4\gamma}.
\]
Thus $\rank M_{F_2} \le \sum d^\alpha \le r^\alpha$, giving $\rank M_{F_2} \le R_2$ by integrality. Choosing preimages independently, say $x = \phi(u)$ and $y = \phi(v)$, we have
\[
 M_{F_2}\bigl((u,1), (1,v^{-1})\bigr) = f(xy^{-1}).
\]
The group $T^2$ is nilpotent with Sylow factors $P_q \times P_q$. This embedding costs no communication and works also at $r = 1$.
\end{proof}

\subsection{Simple group orders and cross-characteristic projective degree bounds}\label{sec:simple-proj}

We derive the quantitative projective degree bounds in \eqref{eq:simple-proj-bounds} from the following standard structural inputs: the classification of finite simple groups (CFSG) and Schreier's theorem on the solvability of outer automorphism groups of finite simple groups (used in the simple-quotient and socle-layer arguments below), together with the classical Lie-type root-subgroup constructions and order formulas.
\begin{itemize}
\item For the classification, automorphism group structure, and Lie-type order formulas, we rely on Gorenstein, Lyons, and Solomon, \emph{The Classification of the Finite Simple Groups}, Nos.~1 and~3 (1994 and 1998), in particular the treatment of groups of Lie type in No.~3.
\item For the Chevalley--Steinberg root-subgroup constructions and Lie-type order formulas, we use Steinberg, \emph{Lectures on Chevalley Groups} (1968), \S\S3, 6, 10--11 (root elements, torus conjugation, and the Chevalley commutator relations), and Carter, \emph{Simple Groups of Lie Type} (1972), Ch.~4--5 and \S\S8.6, 13.5--13.6, 14.3 (Chevalley and twisted group orders, root subgroups, and diagonal torus conjugation). For the exceptional isogenies constructing ${}^2B_2, {}^2G_2, {}^2F_4$, see Steinberg, \emph{Endomorphisms of Linear Algebraic Groups} (1968), \S\S10--11 (especially Theorem~10.3 and \S11.6), and Carter (1972), \S\S13.5--13.6 and 14.3; the short and long root conventions and Frobenius powers used below are specified explicitly in the multiplier construction.
\item For the small derived groups and sporadic group orders, we use Conway et al., \emph{Atlas of Finite Groups} (1985), in particular the entries for $A_6$, $U_3(3)$, $L_2(8)$, ${}^2F_4(2)'$, and the Monster, together with the tabulated orders of the remaining sporadic groups.
\end{itemize}
The alternating-group reductions in Sections~\ref{sec:a8-lifting} and~\ref{sec:all-pointed} also use the Coxeter presentation of symmetric groups by adjacent transpositions and the classical identification $\Aut(A_n) \simeq \mathfrak{S}_n$ for $n \ge 8$. The projective degree estimates proved next require no external lower bound on representation degrees (in contrast to invoking the classical Landazuri--Seitz bounds~\cite{LS74}).

\begin{proposition}\label{prop:simple-proj}
Let $S$ be a finite simple group of Lie type of absolute rank $h$ and field parameter $q = p^f$. For any nontrivial projective representation of $S$ of degree $u$ in characteristic different from $p$,
\begin{equation}\label{eq:simple-proj-bounds}
 \begin{aligned}
 |S| &\le q^{16(h+1)^2}, \\
 u &\ge (q - 1)/\gcd(2, q - 1) \ge (q - 1)/2 > (q - 1)/4 && (q \ge 64), \\
 u^2 &\ge q^{\lfloor h/3\rfloor} - 1 && (h \ge 12).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Simplicity implies projective faithfulness, which is preserved on extending to an algebraic closure because scalarity is unchanged.

\paragraph{Orders.}
Put $P_i = q^i - 1$, $Q_i = q^i + 1$, and $(a,b) = \gcd(a,b)$. We use the parameter $q$ in each group name, including Suzuki and Ree groups, with natural field $\F_{q^2}$ for unitary groups and splitting field $\F_{q^3}$ for triality. In the table of central quotient orders below, $D$ sums the leading exponents and $b_+$ counts the extra powers allowed.
\begin{center}
\small
\begin{tabular}{lrlrr}
\toprule
Type & $h$ & Order & $D$ & $b_+$ \\
\midrule
$A_h$ & $\ge 1$ & $q^{h(h+1)/2}\prod_{i=2}^{h+1} P_i/(h+1, q-1)$ & $h^2+2h$ & $0$ \\
${}^2A_h$ & $\ge 2$ & $q^{h(h+1)/2}\prod_{i=2}^{h+1}(q^i - (-1)^i)/(h+1, q+1)$ & $h^2+2h$ & $\lfloor h/2\rfloor$ \\
$B_h, C_h$ & $\ge 2$ & $q^{h^2}\prod_{i=1}^h P_{2i}/(2, q-1)$ & $2h^2+h$ & $0$ \\
$D_h$ & $\ge 4$ & $q^{h(h-1)} P_h \prod_{i=1}^{h-1} P_{2i}/(4, q^h-1)$ & $2h^2-h$ & $0$ \\
${}^2D_h$ & $\ge 4$ & $q^{h(h-1)} Q_h \prod_{i=1}^{h-1} P_{2i}/(4, q^h+1)$ & $2h^2-h$ & $1$ \\
$G_2$ & $2$ & $q^6 P_2 P_6$ & $14$ & $0$ \\
$F_4$ & $4$ & $q^{24} P_2 P_6 P_8 P_{12}$ & $52$ & $0$ \\
$E_6$ & $6$ & $q^{36} P_2 P_5 P_6 P_8 P_9 P_{12}/(3, q-1)$ & $78$ & $0$ \\
${}^2E_6$ & $6$ & $q^{36} P_2 Q_5 P_6 P_8 Q_9 P_{12}/(3, q+1)$ & $78$ & $2$ \\
$E_7$ & $7$ & $q^{63} P_2 P_6 P_8 P_{10} P_{12} P_{14} P_{18}/(2, q-1)$ & $133$ & $0$ \\
$E_8$ & $8$ & $q^{120} P_2 P_8 P_{12} P_{14} P_{18} P_{20} P_{24} P_{30}$ & $248$ & $0$ \\
${}^3D_4$ & $4$ & $q^{12} P_2 P_6 (q^8 + q^4 + 1)$ & $28$ & $1$ \\
${}^2B_2$ & $2$ & $q^2 P_1 Q_2$ & $5$ & $1$ \\
${}^2G_2$ & $2$ & $q^3 P_1 Q_3$ & $7$ & $1$ \\
${}^2F_4$ & $4$ & $q^{12} P_1 Q_3 P_4 Q_6$ & $26$ & $2$ \\
\bottomrule
\end{tabular}
\end{center}
For $q \ge 2$, we have $P_i < q^i$, $Q_i \le q^{i+1}$, and $q^8 + q^4 + 1 \le q^9$, so each order is at most $q^{D + b_+}$. In the classical rows $D + b_+ \le 2h^2 + 2h + 1$, and in the exceptional rows the values are $14, 52, 78, 80, 133, 248, 29, 6, 8, 28$, each strictly below $16(h+1)^2$.

The groups $A_1(2), A_1(3), {}^2A_2(2), {}^2B_2(2)$ yield no non-abelian simple group. The derived groups $B_2(2)' = C_2(2)' \simeq A_6$, $G_2(2)' \simeq \PSU_3(3)$, and ${}^2G_2(3)' \simeq \PSL_2(8)$ have orders $360, 6048, 504$, respectively. The Tits group ${}^2F_4(2)'$ has index two and order $2^{11} 3^3 5^2 13 = 17971200$. All inherit the order bound. We use one valid designation for coincident types, in particular $D_3 = A_3$, ${}^2D_3 = {}^2A_3$, and $B_h = C_h$ in even characteristic. For sporadic groups the largest tabulated order is that of the Monster,
\[
 2^{46} 3^{20} 5^9 7^6 11^2 13^3 \cdot 17 \cdot 19 \cdot 23 \cdot 29 \cdot 31 \cdot 41 \cdot 47 \cdot 59 \cdot 71 < 2^{200}.
\]

\paragraph{Torus argument.}
For $q \ge 64$, suppose a normalizer element acts on an additive subgroup $V \simeq (\F_q, +)$ in $S$ by a multiplier $\lambda$ of order $m \ge (q - 1)/2$. For arbitrary matrix lifts $A_v$, the commutators $[A_v, A_w]$ are independent of the lifts and scalar, hence bimultiplicative and valued in $\mu_p$ since $A_v^p$ is scalar. Identifying $\mu_p$ with $\F_p^+$ yields an alternating form invariant under $\lambda$ by simultaneous conjugation.

Over $\overline{\F}_p$, multiplication by $\lambda$ has eigenvalues $\lambda^{p^i}$ ($0 \le i < f$) via the field embeddings. A nonzero pairing requires distinct eigenbasis vectors even in characteristic two, hence $m \mid p^i + p^j$ for some $i < j$ (impossible for $f = 1$). Since $p^f \equiv 1 \pmod m$, both $p^{j-i}$ and its inverse $p^{f-j+i}$ are $-1$ modulo $m$. Thus, with $a = \min(j - i, f - j + i)$,
\[
 m \mid 1 + p^a, \qquad 1 + p^a \le 1 + \sqrt{q} < (q - 1)/2 \le m,
\]
a contradiction.

Hence the lifts commute. Rescale lifts of an $\F_p$-basis to have $p$-th power $I$; their products define a linear representation $A$ of $V$, which splits into weights in cross-characteristic. A normalizer lift $D$ satisfies $D A(v) D^{-1} = \chi(v) A(\lambda v)$ for a character $\chi$ by multiplicativity. Thus $D$ acts on weights by the affine map $\psi \mapsto (\psi \chi^{-1}) \circ \lambda^{-1}$. Its linear part has no eigenvalue $1$, giving a unique fixed point. Translating that point to zero gives every other orbit length $m$, because $\lambda^j - 1$ acts invertibly for $0 < j < m$. The fixed weight alone would make $V$ act by scalars, contradicting projective faithfulness. Therefore $u \ge m$.

\paragraph{Construction of the multipliers.}
In the simply connected model we use
\[
 h_\alpha(t) x_\beta(a) h_\alpha(t)^{-1} = x_\beta\bigl(t^{\langle\beta, \alpha^\vee\rangle} a\bigr).
\]
Positive root coordinates are unique in fixed order. By the Chevalley commutator relations, two positive root groups commute if no positive integral combination of their roots is a root. For $q \ge 64$ the simple groups are central quotients of fixed-point groups, and the multipliers move every nonzero element below, so the additive groups embed with their actions intact.

For every split row use a simple root subgroup $x_\alpha(\F_q)$. For ${}^2D_h$ use an unchanged chain node, for ${}^3D_4$ the central node, and for ${}^2E_6$ a node fixed by the diagram involution. With the pinned diagram automorphism, the defining map on these simple root and coroot parameters is simply $q$-Frobenius. In each case $h_\alpha(t)$ acts by $t^2$, of order $(q - 1)/(2, q - 1)$ for primitive $t$.

For ${}^2A_h$, choose $0 \ne c_0 \in \F_{q^2}$ of trace zero, so $c_0^q = -c_0$ (take $c_0 = 1$ in characteristic two). The nonsingular Hermitian form $c_0 \bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\bigr)$ is preserved by $\SL_2(q)$ by the determinant identity. Extend by the identity on the orthogonal complement in $\SU_{h+1}(q)$; upper translations and $\operatorname{diag}(t, t^{-1})$ give the same multiplier.

For ${}^2B_2, {}^2F_4$ take $p = 2$, using the middle double edge in $F_4$, and for ${}^2G_2$ take $p = 3$. Let $\alpha, \beta$ be adjacent short and long simple roots, respectively, with $\langle\beta, \alpha^\vee\rangle = -p$ and $\langle\alpha, \beta^\vee\rangle = -1$. Write $q = p^{2k+1}$, $\tau = p^k$, and $\theta = p^{k+1}$. The exceptional isogeny $F$ exchanges short and long simple root groups, and likewise coroots, with respective powers $\theta$ and $\tau$. Thus $F^2 = \operatorname{Fr}_q$, and $h(t) = h_\alpha(t) h_\beta(t^\theta)$ is fixed for $t \in \F_q^\times$. A short root $a\alpha + b\beta$ goes to the long root $pb\alpha + a\beta$; indeed $F^*\alpha = \tau\beta$ and $F^*\beta = \theta\alpha$, giving $F^*(pb\alpha + a\beta) = \theta(a\alpha + b\beta)$. The exponent of $h(t)$ on $a\alpha + b\beta$ is $2a - pb + \theta(-a + 2b)$. Substitution gives the following pairs.
\begin{center}
\small
\begin{tabular}{lllrr}
\toprule
Subsystem & Short $\rho$ & Long $\rho'$ & Short exponent & Long exponent \\
\midrule
$B_2$ (including middle pair in $F_4$) & $\alpha + \beta$ & $2\alpha + \beta$ & $\theta$ & $2$ \\
$G_2$ & $2\alpha + \beta$ & $3\alpha + 2\beta$ & $1$ & $\theta$ \\
\bottomrule
\end{tabular}
\end{center}
No positive integral combination of $\rho$ and $\rho'$ is a root because $\rho'$ is highest in the subsystem (precisely $B_2$ on the middle nodes of $F_4$). Hence
\[
 v(a) = x_\rho(a) F(x_\rho(a)), \qquad a \in \F_q,
\]
is additive by commutation, injective by uniqueness, and fixed since $F^2(x_\rho(a)) = x_\rho(a)$, independently of root parameter signs. The long exponent equals $\theta$ times the short one modulo $q - 1$ because $\theta^2 = pq$. Both multipliers $t^\theta$ and $t$ range over $\F_q^\times$, so $u \ge q - 1$ in all three families.

\paragraph{High classical rank.}
For $h \ge 12$ set $s = \lfloor h/3\rfloor$ and $k = s + 1 \ge 5$. Embed $\SL_k(q)$ via $\operatorname{diag}(A, I)$ in type $A_h$, where $h + 1 > k$. In the other classical types use $A, A^{-t}$ on $k$ hyperbolic pairs and the identity elsewhere. In type ${}^2A_h$ the Hermitian dimension is $h + 1$ and the Witt index is $\lfloor(h+1)/2\rfloor$, with $\bar{A}^{-t} = A^{-t}$ since $A$ has subfield entries. The Witt indices for $B_h, C_h, D_h, {}^2D_h$ in dimensions $2h + 1, 2h, 2h, 2h$ are $h, h, h, h - 1$, respectively. In every case $\lfloor(h+1)/2\rfloor > k$. Orthogonal blocks preserve the quadratic form $x^t y$ even in characteristic two. The commutator identity in Section~\ref{sec:palfy-wolf} gives perfectness, hence membership in the derived isometry group, in particular $\Omega$ for orthogonal types. The nonzero unused space forces any scalar image to have $A = I$, proving injectivity modulo scalars.

Conjugation on the $u^2$-dimensional endomorphism space is faithful on $\operatorname{PGL}_u$, since only scalars commute with all matrices. Thus the row translations $\bigl(\begin{smallmatrix} 1 & v \\ 0 & I_s \end{smallmatrix}\bigr)$ have a nontrivial weight. The field trace pairing identifies their character group with $\F_q^s$ after fixing a primitive $p$-th root of unity. The lower $\SL_s(q)$ acts transitively on nonzero dual vectors, by completing bases and adjusting the determinant on another vector, so all $q^s - 1$ nontrivial weights occur. This proves \eqref{eq:simple-proj-bounds}. Moreover, $u^2 \ge 15$, so $u \ge 4$ and $q^s \le u^2 + 1 \le u^{9/4}$. Since $h + 1 \le 4s$, we obtain
\begin{equation}\label{eq:high-rank-log}
 (h + 1)\log q \le 9\log u,
\end{equation}
which will be used in Section~\ref{sec:simple-quotients}.
\end{proof}

\subsection{Non-abelian simple quotient accounting for effective finite groups}\label{sec:simple-quotients}

For a finite group $H$, let $a(H)$ count its non-abelian composition factors with multiplicity, and let $\nu(H)$ count the distinct kernels of non-abelian simple quotients of $H$. Summing $\log|H/K|$ over the kernels $K$ whose quotients are non-alternating yields $\lambda(H)$. The joint quotient for all $\nu(H)$ kernels is the full direct product: for each target the other kernels map onto it by maximality, hence so does their iterated commutator by perfectness, inside their intersection (using the sole kernel or $H$ when there are one or zero others). Thus each coordinate is realized independently, and counting them together as composition factors gives $\nu(H) \le a(H)$ and $\lambda(H) \le \log|H|$.

\begin{theorem}\label{thm:simple-quotients}
Let $H$ be a finite group acting faithfully in degree $u$ either as a transitive permutation group or as an irreducible complex linear group. For $x = \log u$,
\begin{equation}\label{eq:simple-quotient-bounds}
 \nu(H) \le 3x, \qquad
 \lambda(H) \le 1300 x^2 + 18000 x, \qquad
 H \twoheadrightarrow A_j,\ j \ge 5 \implies j \le 5u^2.
\end{equation}
\end{theorem}

\begin{proof}
We first establish two numerical bounds and then induct on $u$ simultaneously for both actions.

\paragraph{Numerical estimates.}
By CFSG, every non-abelian simple group has even order, hence order divisible by $4$ (otherwise an involution in the regular action would be an odd permutation, contradicting perfectness). Each order is also divisible by $3$ or $5$ by the order table of Section~\ref{sec:simple-proj}: for Lie type use characteristic $3$ or $3 \mid P_2$ when present; if the center removes a factor of $3$ in linear or unitary type, the dimension is at least $3$ and $q^3 \mp 1$ restores at least the $3$-part of $q \mp 1$; in both $E_6$ rows use also $P_6$, in ${}^2F_4$ use $P_4$, and for Suzuki groups $q = 2^{2k+1}$ gives $5 \mid q^2 + 1$. The small derived orders above also qualify.

We claim that for any $E \le \GL_n(p)$ ($p$ prime),
\begin{equation}\label{eq:gl-comp}
 a(E) \le \tfrac{3}{2} n \log p.
\end{equation}
Write $|\GL_n(p)| = p^{n(n-1)/2} \prod_{i=1}^n (p^i - 1)$. For odd $p$, odd $i$ contribute $2$-adic valuation $v_2(p - 1)$, while $i = 2j$ contributes $v_2(p - 1) + v_2(p + 1) + v_2(j)$ by repeated squaring of $p^2 \equiv 1 \pmod 8$. With $t = \lfloor n/2\rfloor$,
\[
 2 a(E) \le n v_2(p - 1) + t v_2(p + 1) + v_2(t!)
 \le n\log p + \tfrac{n}{2}(\log p + 2) \le 3 n \log p.
\]
For $p = 2$, the multiplicative orders of $2$ modulo $3$ and $5$ are $2$ and $4$, respectively, and $v_3(2^2 - 1) = v_5(2^4 - 1) = 1$. Thus the nonzero valuations at $i = 2j$ and $i = 4j$ are $1 + v_3(j)$ and $1 + v_5(j)$: for an odd prime $\ell \mid a - 1$, binomial expansion gives $v_\ell(a^\ell - 1) = v_\ell(a - 1) + 1$, while powers coprime to $\ell$ preserve this valuation. Using $v_\ell(t!) = \sum_{i \ge 1} \lfloor t/\ell^i\rfloor \le t/(\ell - 1)$ gives
\[
 a(E) \le v_3(|\GL_n(2)|) + v_5(|\GL_n(2)|)
 \le \tfrac{3}{2}\lfloor n/2\rfloor + \tfrac{5}{4}\lfloor n/4\rfloor \le 17n/16,
\]
proving \eqref{eq:gl-comp}.

Next, suppose a non-abelian simple group $S$ has a nontrivial complex projective representation of degree $v$, and set $z = \log v \ge 1$. For $S = A_j$, disjoint $3$-cycles generate an elementary abelian group of rank $\lfloor j/3\rfloor$; its characters in the faithful conjugation representation must span the dual, giving $\lfloor j/3\rfloor \le v^2$ and hence $j \le 3v^2 + 2 \le 5v^2$. Otherwise,
\begin{equation}\label{eq:proj-order}
 \log|S| \le 1296 z^2 + 13824 z.
\end{equation}
Indeed, for sporadic groups and the Tits group use $|S| < 2^{200}$. In Lie type with $h \le 11$ and $q < 64$, the logarithm is bounded by $16 \cdot 12^2 \cdot 6 = 13824$. For $h \le 11$ and $q \ge 64$, \eqref{eq:simple-proj-bounds} gives $v \ge 32$ and $\log q \le z + 2 \le 2z$, hence $\log|S| \le 4608 z$. For $h \ge 12$, \eqref{eq:high-rank-log} and $\log q \ge 1$ give $\log|S| \le 16((h+1)\log q)^2 \le 1296 z^2$.

\paragraph{Induction and imprimitive actions.}
We now induct on $u$ for both actions, starting at $u = 1$. A non-abelian simple quotient map surjective on $K \trianglelefteq H$ is determined by its restriction to $K$, since conjugation on the image of $K$ determines every image modulo the trivial center; equal restriction kernels therefore give equal kernels after identifying targets.

For either imprimitive action, let $K$ be the kernel on $t$ blocks, $Q = H/K$, and $B_0$ the induced block stabilizer on one block, which is transitive or irreducible by transitivity or transport of subspaces. If a quotient map detects $K$, it maps $K$ onto the target. The individual block kernels in $K$ are normal in $K$ with trivial intersection; if all mapped onto the target, so would their iterated commutator. Thus one is killed, hence all by conjugacy. The stabilizer's kernel on its block commutes with $K$ modulo that individual kernel, so its image is central and trivial. Restriction therefore yields a quotient of $B_0$, with distinct kernels by the observation on $K$. All other quotients factor through $Q$. Adding counts and weights once per smaller action using $\log t + \log(u/t) = x$ and superadditivity of squares completes the imprimitive case, and the alternating bound passes from either degree.

A finite minimal normal subgroup is characteristically simple. Automorphic images of one of its own minimal normal subgroups generate it and commute pairwise when distinct. In the abelian case it is elementary abelian; otherwise its center is trivial, so the product is direct, say $S^k$, with factors simple by minimality and conjugate under $H$. A simple quotient detecting $S^k$ receives commuting, normal, conjugate factor images, forcing $k = 1$ and at most one kernel by restriction. Moreover,
\[
 a(D) \le v_2(k!)/2 \le (k - 1)/2 \qquad (D \le \mathfrak{S}_k),
\]
since $\sum_{i \ge 1}\lfloor k/2^i\rfloor < k$. For alternating factors arising from groups of logarithmic order at most $4x^2 + 2x$, we use
\[
 j - 2 \le \log|A_j|, \qquad 4x^2 + 2x + 2 \le 5 \cdot 2^{2x} \qquad (x \ge 1).
\]
The first follows from $j! \ge 2^{j-1}$, and the second from $4x^2 + 2x + 2 \le 8x^2$ and $x/2^x \le 1/(\mathrm{e}\ln 2)$.

\paragraph{Primitive permutation groups.}
A minimal normal subgroup $M$ is transitive. If $M$ is elementary abelian, it is regular of order $u = p^n$, and every non-abelian simple quotient factors through a subgroup of $\GL_n(p)$; apply \eqref{eq:gl-comp} and $\log|\GL_n(p)| \le n^2\log p \le x^2$.

If $M = S^k$, then $H = M H_\omega$, so $H_\omega$ permutes the factors transitively. Thus the projections of $M_\omega$ are either all proper, giving $u = [M : M_\omega] \ge 2^k$, or all full. In the latter case $M_\omega$ is a product of diagonals on disjoint factor sets: adjoining each projection, the kernel over the old product is normal in the new $S$, hence full or trivial; triviality gives a surjection from the old product to $S$, using one factor by commuting normal images. A singleton diagonal would put an entire factor inside $M_\omega$, hence inside every point stabilizer by normality in the transitive group $M$, which is impossible. Thus $u \ge |S|^{k/2}$, and in all cases $k \le x$.

The centralizer $C_H(M)$ acts freely because fixing one point forces fixing its $M$-orbit, so $|C_H(M)| \le u$. Modulo $C_H(M)$, conjugation embeds $H$ in $\Aut(S)^k \rtimes \mathfrak{S}_k$, with $M$ supplying all inner automorphisms. Schreier's theorem and the minimum non-abelian simple order $60$ yield
\[
 a(H) \le x/\log 60 + k + v_2(k!)/2 \le 3x.
\]
The unique possible quotient nontrivial on $M$ has a faithful degree-$u$ permutation representation; apply \eqref{eq:proj-order} or its alternating bound once. For the remaining quotients, the centralizer and permutation group contribute at most $x + \log(k!) \le x + x^2$ in logarithmic order, because the intervening outer automorphism groups are solvable. This proves \eqref{eq:simple-quotient-bounds} for primitive permutation groups.

\paragraph{Primitive linear groups.}
Use $Z, M, U, W, a, C, H_W$ from the proof of Lemma~\ref{lem:sylow-orbit} and set $y = \log a$. The kernel of $H \to H_W$ centralizes $C$ by the tensor description. Quotients detecting $C$ therefore factor through $H_W$; pull them back to its finite central lift on $W$ and apply induction at $x - y$.

For quotients killing $C$, suppose first that $M/Z$ is elementary abelian of order $p^n$. The trace argument gives $p^n = a^2$, and the kernel of the action modulo $C$ is abelian by central differences. The action image lies in $\GL_n(p)$ with $n\log p = 2y$, so \eqref{eq:gl-comp} gives count at most $3y$ and the logarithmic order bound gives weight at most $4y^2$.

Suppose instead that $M/Z = S^k$. The terminal derived subgroups of the factor preimages are perfect central lifts. They commute pairwise because their mutual commutators are central and fixing either argument gives a homomorphism from a perfect group into $Z$. Together with $Z$ they generate $M$. Hence $U$ pulls back to an irreducible tensor product on their external product by successive isotypic decomposition. Each factor acts nonscalarly by faithfulness and its central kernel acts by scalars, so $2^k \le a$ and $S$ has a nontrivial projective representation of degree at most $a$. The action on $M/Z$ has kernel $C$ because central differences yield trivial homomorphisms $S^k \to Z$. Thus $a(H/C) \le k + v_2(k!)/2 \le 3y$. Every non-abelian simple quotient kills $Z$, so at most one detects $M$, forcing $k = 1$. Applying \eqref{eq:proj-order} once at $y$ and adding $\log(k!) \le y^2$ for the permutation image fits within $1300 y^2 + 18000 y$, and the alternating bounds follow from the projective or logarithmic order estimates. Adding the bounds at $y$ and $x - y$ closes the induction.
\end{proof}

\subsection{Multi-valued coordinate parameterization and sensitive-block communication}\label{sec:multivalued}

\begin{theorem}\label{thm:all-to-solv-comm}
For $L = \lceil\log(2r)\rceil$,
\[
 U(r) \le 2^{48} L^{10} + 2^{35} L^7 S(r).
\]
\end{theorem}

\paragraph{Proof strategy.}
For $L \ge 64$, iteratively peeling off non-abelian socles modulo solvable radicals expresses the effective group $G$ as $\phi(Z)B$ for a solvable tail $B$ and at most $(4/3)L$ layers of fixed-support non-alternating, small-alternating, and recursively routed large-alternating gates, where Theorem~\ref{thm:simple-quotients} and gate-conjugation counting enforce a uniform per-entry coordinate budget $(d, W) = (600L^2, 5000L^3)$ on the lifted matrix $\widetilde{M}$ over $(B \times Z^2) \times (B \times Z^2)$. This budget simultaneously bounds the Fourier-frequency rank of $\widetilde{M}$ by $R_* \le r^2 Q_*$ (with $\log(2R_*) + 1 \le 8192L^3$) and captures every inclusion-minimal sign-flipping support; using solvable slice protocols of depth $s = S(r)$ to isolate disjoint flip witnesses, Markov's polynomial inequality caps the witness count at $2d^2$ and produces a monochromatic subrectangle retaining at least a $2^{-C}$ fraction of each base side. Iteratively excising such rectangles via Frobenius's rank inequality halves the rank excess $R - 1$ at each round, reaching rank $1$ in at most $8192L^3$ rounds while keeping each round's communication at most $2^{35}L^7 - 2 + 2^{22}L^4 s$, closing the bound for $L \ge 64$, while $1 \le L \le 63$ follows directly from the trivial row-identification protocol.

\begin{proof}
First take $L \ge 64$. Encode $m_0$ choices by one coordinate of weight $\lceil\log m_0\rceil$ bits, decoding surplus strings to valid choices. A budget $(d, w)$ means a sum of arbitrary functions each reading at most $d$ coordinates of total weight at most $w$. Linear combinations, restrictions, coordinate translations, and conjugation preserve a budget, and products add budgets by distributivity.

\paragraph{Socle layers.}
Start with $G_0 = G$, the finite effective group. At each stage write $\Rad(G_j)$ for the solvable radical of $G_j$; locally write $G = G_j$. Then $Q = G_j/\Rad(G_j)$ has trivial solvable radical. If $Q$ is nontrivial, its socle $M = \prod_{i=1}^k S_i$ is a direct product of non-abelian simple groups. Its centralizer is trivial (otherwise it would contain a minimal normal subgroup inside $Z(M) = 1$). By conjugation and Schreier's theorem, $Q/M$ embeds modulo a solvable kernel in $\mathfrak{S}_k$. Since $a(G) = k + a(Q/M)$,
\[
 a(Q/M) \le v_2(k!)/2 \le (k - 1)/2, \qquad a(Q/M) \le a(G)/3.
\]
Choose $T_0 \le Q$ minimal with $Q = M T_0$, and put $D_0 = T_0 \cap M$. For each Sylow subgroup $P$ of $D_0$, conjugacy in $D_0$ gives the Frattini identity $T_0 = D_0 N_{T_0}(P)$; minimality forces $N_{T_0}(P) = T_0$, so $D_0$ is nilpotent. For the preimages $H, J$ of $T_0, M$, we have $a(H) = a(Q/M)$. Any subset of $J$ covering $M$, multiplied on the right by $H$, covers $G$ since $\Rad(G_j) \le H$. Set $G_{j+1} = H$ and iterate until reaching a solvable group $B$. By \eqref{eq:eff-order}, $a(G) \le r^2$. Geometric decrease and telescoping give
\begin{equation}\label{eq:layer-bounds}
 \#\text{layers} \le 1 + 2\log_3 r \le (4/3)L, \qquad
 \sum_{\text{layers}} k \le r^2.
\end{equation}

For any surjection $\pi : J \to \prod_i S_i$ with solvable kernel, let $J_i = (\pi^{-1}(S_i))^{(\infty)}$ be the stable term of the derived series; it is perfect and maps onto $S_i$. If an irreducible representation $\sigma$ of $J$ detects $J_i$, the $i$-th quotient factors through $\sigma(J)$. Indeed, $\pi(\ker\sigma)$ is a product of factors, since commutation with each nontrivial projection generates that factor; if it contained $S_i$, then $\pi^{-1}(S_i) \subseteq (\ker\sigma)(\ker\pi)$, producing a solvable image containing the nontrivial perfect group $\sigma(J_i)$, a contradiction.

Choose fixed set sections into the $J_i$ taking the identity to the identity, and multiply them in fixed order. For non-alternating factors use one coordinate per section. On each irreducible summand of $\rho|_J$, only detected factors matter. Their quotient kernels are distinct, so \eqref{eq:simple-quotient-bounds} gives at most $3L$ coordinates and, including rounding, weight at most
\[
 1300 L^2 + 18003 L \le 1582 L^2.
\]
Changing basis takes linear combinations, so the same budget holds for every matrix entry of the product of the non-alternating sections. Individual summands may read different coordinate subsets, while the sections and coordinate positions are fixed for all entries. Each alternating factor $A_n$ has $n \le 5r^2$, since some summand detects its perfect lift by faithfulness.

\paragraph{Routing permutations.}
Put $m = \lfloor\sqrt{L}\rfloor \ge 8$. Use whole sections in parallel for $5 \le n < m$, with budget $(3L, 3L^2)$; indeed $\log(m!) \le \sqrt{L}\log L/2 \le L$, so each gate (a fixed copy of $A_j$, $5 \le j \le m$) weighs at most $L$.

For $n \ge m$, route any permutation in at most $2\lceil\log_m n\rceil$ layers of local permutations on fixed partitions. Group inputs and outputs by $m$, allowing one short last group. In a bipartite multigraph join each point's input and output groups, and add parallel edges between short groups to achieve $m$-regularity. Edge counting gives Hall's condition, so successive perfect matchings yield $m$ colors; removing the added edges leaves identical missing colors on both sides, relabeled last. Within-group input and output permutations route via fixed color positions. Recurse independently per color on at most $\lceil n/m\rceil$ positions. One layer suffices through size $m$, and $n \le m^j$ gives $\lceil n/m\rceil \le m^{j-1}$. Identity padding yields the stated depth with fixed partitions: all partitions and color positions are chosen in advance, and only the local permutations vary with the routed permutation.

For an even product $P_1 \cdots P_d$, fix a transposition $\tau$ and let $\varepsilon_i$ denote prefix parity. The corrected layers $\tau^{\varepsilon_{i-1}} P_i \tau^{\varepsilon_i}$ are even and telescope since $\varepsilon_0 = \varepsilon_d = 0$. Each takes at most seven batches.

Pack consecutive groups greedily up to size $m$, allowing all permutations in each packet. Before routing, preselect one edge per packet of size at least two; these edges form a fixed matching $\mathcal{M}$. Write $P_i = E_i C_i$, where $C_i$ swaps the preselected edges precisely where the packet permutation is odd, making $E_i$ packetwise even. A batch with no selectable edges has $\mathcal{M} = \varnothing$, so all packets are singletons and the corrected layer is trivial. When $\mathcal{M} \ne \varnothing$, the submatching selected by odd packets can be empty, in which case $C_i = 1$ while $E_i$ can still contain a nontrivial $3$-cycle. Fix $\delta$ in advance as the transposition on the first edge of $\mathcal{M}$ in a fixed order, independently of $C_i$. For $a = \varepsilon_{i-1}$ and $b = \varepsilon_i$, the corrected layer equals
\[
 (\tau^a \delta^a)(\delta^a E_i \delta^a)(\delta^a C_i \delta^b)(\delta^b \tau^b).
\]
The outer factors each fit in one fixed $A_5$. The second factor is packetwise even. The third is a submatching of $\mathcal{M}$ with parity $a + \operatorname{par}(P_i) + b \equiv 0 \pmod 2$. In the fixed edge order, use the double transposition on edges $j, j+1$ with exponent equal to the parity of selected edges through $j$; consecutive prefix parities differ by the required edge bit, including at the endpoints since total parity is zero. Split these pairs by the parity of $j$ into two disjoint-support batches.

Put $a_0 = \lfloor n/m\rfloor$. Adjacent packet sizes sum to more than $m$, so pairing consecutive packets gives at most $2a_0 + 1 \le 3a_0$ packets. Split them into at most three batches of at most $a_0$ packets and pad each support to $m$ within its batch, which is possible since $a_0 m \le n$. There are at most $2a_0$ adjacent edge pairs, hence at most $a_0$ in either parity batch; give each a distinct extra point outside that batch's supports since $5a_0 \le n$. Choose all padding points in advance; they are fixed in the required permutations and may be reused across batches. Thus the total is $2 + 3 + 2 = 7$ batches.

\paragraph{Counting gates by conjugation.}
Run large networks in parallel with trailing padding. Round $h$ pairs layers $2h - 1$ and $2h$, hence has at most $14$ batches. There are at most $L$ rounds since $\log n \le 2(L - 1) + \log 5$ and $\log m \ge 3$. Active factors in round $h$ satisfy $n > m^{h-1}$.

In each batch fix the disjoint gate supports of size $b_i \in \{5, m\}$ in each active $A_{n_i}$. Before assigning gate values, use the remaining points in a fixed order to complete the batch to $a_i = \lfloor n_i/b_i\rfloor$ disjoint gates in that factor; the extra gates will be set to the identity after counting. Take the full preimage $J^*$ of this fixed product in $J$, still with solvable kernel, and fix sections via its stable derived subgroups. For an irreducible summand of $\rho|_{J^*}$, let $t_i$ count the detected gates in factor $i$, including extras. Then
\begin{equation}\label{eq:gate-count}
 \sum_i t_i \le 3L, \qquad \prod_i \binom{a_i}{t_i} \le r.
\end{equation}
The first inequality follows from \eqref{eq:simple-quotient-bounds}. Every permutation of equal-sized supports is realized in $A_{n_i}$, correcting parity within one gate by a transposition if needed. Lifts to $J$ normalize $J^*$ and permute the coordinate subgroups' stable derived terms. All conjugates occur in the same restriction, and distinct detection sets yield inequivalent types, so the dimension is at least the number of detection sets in the orbit. This counts all completed gates before restricting extras to the identity.

For $h \ge 5$, we have $a_i \ge m^{h-2}$ and $3L \le 3(m^2 + 2m) \le m^{2 + 2/3}$ since $m \ge 8$. For $t_i > 0$, the binomial product and \eqref{eq:gate-count} give
\[
 \binom{a_i}{t_i} \ge (a_i/t_i)^{t_i} \ge m^{(h - 5 + 1/3) t_i}, \qquad
 \sum_i t_i \le \frac{L}{(h - 5 + 1/3)\log m}.
\]
Per batch position the first four rounds cost at most $12L$, and the remaining reciprocal sum is at most $3 + 1 + \ln L$ by integral comparison, giving a bound of
\[
 12L + \frac{(4 + \ln L)L}{\log m} \le 15L.
\]
Indeed $\sqrt{L} < m + 1 \le 9m/8$, so $3\log m \ge 3\bigl(\tfrac{1}{2}\log L - \log(9/8)\bigr)$, whose right-hand side exceeds $4 + \ln L$ at $L = 64$ with increasing margin. Changing basis preserves budgets, and multiplying across $14$ positions gives budget $(210L, 210L^2)$ for large alternating factors.

\paragraph{Combined parameters.}
Multiply the non-alternating, small alternating, and large alternating sections in order; they cover the socle modulo the kernel absorbed by the next subgroup. Because all partitions, gate supports, and padding points are fixed in advance, routing requires no additional coordinates to specify a partition. Expanding each matrix entry as a sum of products adds the three budgets term by term, so every matrix entry satisfies the per-layer budget
\[
 \bigl((3 + 3 + 210)L, (1582 + 3 + 210)L^2\bigr) \le (224L, 1856 L^2).
\]
Thus $G = \phi(Z)B$ for a set map on a product $Z$ of bit groups, without any splitting assumption. Use independent copies on both sides:
\[
 F(b, c, z, w) = f\bigl(\phi(z) b c^{-1} \phi(w)^{-1}\bigr), \qquad b, c \in B, \quad z, w \in Z.
\]
Expanding the unitary matrix coefficient with the adjoint on the right produces terms multiplied by coefficients of $\rho|_B$ at $bc^{-1}$. The combined coordinate count $N$ and budget $(d, W)$ satisfy
\[
 \begin{aligned}
 N &\le 2r^2 \cdot 14L \cdot 5r^2 = 140 L r^4, \qquad
 \log(2\max(1, N)) \le 5L, \\
 2(4/3)L \cdot 224L &\le d := 600 L^2, \qquad
 2(4/3)L \cdot 1856 L^2 \le W := 5000 L^3.
 \end{aligned}
\]
Indeed, \eqref{eq:layer-bounds} counts the factors, each using at most $14L$ batches of at most $5r^2$ gates or one whole coordinate, and $\log(280L) + 4(L - 1) \le 5L$ for $L \ge 64$.

\paragraph{Frequencies and minimal flips.}
Combine $z, w$ into a single argument and set
\[
 \widetilde{M}\bigl((b, \xi), (c, \eta)\bigr) = F(b, c, \xi \oplus \eta).
\]
Local decompositions with $\xi = (z, 0)$ and $\eta = (0, w)$ embed the problem. Each fixed XOR gives a sign Cayley matrix on $B$ taken at rows $\phi(z)b$ and columns $\phi(w)c$ of $M_f$, hence of rank at most $r$ and communication cost at most $s = S(r)$.

For coordinate weights $w_i$, let $\mathcal{A}$ consist precisely of the sets $I$ with $|I| \le d$ and $w(I) = \sum_{i \in I} w_i \le W$, including $\varnothing$. Listing sorted indices in $d$ positions with blanks yields
\begin{equation}\label{eq:freq-budget}
 Q_* = \sum_{I \in \mathcal{A}} 2^{w(I)}, \qquad
 \log Q_* \le W + d\log(2\max(1, N)) \le 8000 L^3.
\end{equation}
Fourier frequencies are supported inside sets in $\mathcal{A}$ since each term is constant outside its coordinates. Each frequency coefficient at $bc^{-1}$ lies in the translation-invariant coefficient space of $\rho|_B$ of dimension at most $r^2$, hence has Cayley rank at most $r^2$. Since $\chi(\xi \oplus \eta) = \chi(\xi)\chi(\eta)$, summing over frequencies gives
\begin{equation}\label{eq:rank-tilde}
 R_* = \rank \widetilde{M} \le r^2 Q_*, \qquad
 \log(2R_*) + 1 \le 2 + 2\log r + 8000 L^3 \le 8192 L^3.
\end{equation}

Fix $b, c$ and any subset of coordinates. If a remaining input reverses the sign at zero, choose such an input of inclusion-minimal support $I$. Switching each coordinate of $I$ between zero and its specified value produces $\sigma\bigl(1 - 2\prod_{i \in I} x_i\bigr)$ on the Boolean cube, where $\sigma$ is the sign at zero. Uniqueness of multilinear expansion forces some term to read all of $I$, whence $I \in \mathcal{A}$. Thus \eqref{eq:freq-budget} also bounds the table of candidate supports with their assigned values under every restriction.

\paragraph{Monochromatic rectangles.}
Take nonempty base sets $X, Y \subseteq B$ with all values of the same free coordinates on each side and all other coordinates fixed separately. For zero free XOR, pick a largest-area protocol leaf on $X \times Y$; among at most $2^s$ leaves it retains at least a $2^{-s}$ fraction of each side. Let its sign be $\sigma$ and put $\theta = (4 Q_* 2^s)^{-1}$.

Initially no free coordinate is designated. Test each candidate on undesignated coordinates, leaving other free XORs zero. Restrict its slice protocol to the current base rectangle. Temporarily exclude rows of leaves with row fraction below $\theta$, and likewise columns using column fractions. Over all candidates each loss is at most $Q_* 2^s \theta = 1/4$. If a candidate flips a surviving pair, take its full leaf containing that pair as the next rectangle; each fraction is at least $\theta$. Record this witness, designate its support, and repeat with designated XORs zero; earlier witnesses persist throughout the smaller rectangle. Otherwise keep the surviving sides and stop. By minimal flip supports the sign remains $\sigma$ for all undesignated values with designated XORs zero. Each witness uses a nonempty new support, ensuring termination.

For a final base pair, switch each of the $k$ disjoint witnesses as a unit, leaving other free coordinates zero. This is a sign function of multilinear degree at most $d$, since each term sees at most $d$ switches. For $k > 0$, average over inputs of weight $t$. A square-free monomial of degree $j$ averages to $\binom{t}{j}/\binom{k}{j}$, yielding a real polynomial $P$ of degree at most $d$, bounded in modulus by $1$ at $0, \dots, k$, with $|P(1) - P(0)| = 2$. Put $A = \max_{[0,k]} |P'| \ge 2$. Comparing with the nearest integer gives $\max_{[0,k]} |P| \le 1 + A/2$, so Markov's polynomial inequality rescaled to $[0,k]$ gives
\[
 A \le (2d^2/k)(1 + A/2), \qquad k \le 2d^2.
\]
Fix the designated coordinates, of total weight at most $2d^2 W$, to zero on both sides, leaving the others free. The resulting rectangle is monochromatic with each base fraction at least $2^{-C}$, where
\begin{equation}\label{eq:mono-loss}
 C = s + 2d^2(2 + s + \log Q_*) + 1 \le 2^{33} L^7 + 2^{20} L^4 s.
\end{equation}
Here the final pruning costs at most one bit of logarithmic loss, $2d^2 = 720000 L^4$, and $720000(8000 + 2) + 1 < 2^{33}$.

\paragraph{Rank halving.}
In a current matrix $A_0$, let $I, J'$ be the monochromatic row and column sets just obtained. Frobenius's rank inequality applied to the two selections and $A_0$ gives
\[
 \rank A_0[I, *] + \rank A_0[*, J'] \le \rank A_0 + \rank A_0[I, J'] = \rank A_0 + 1.
\]
Choose the side of smaller rank, say rows. In a publicly reproducible deletion plan, remove the corresponding base rows with all free coordinate values. For each fixed assignment on the designated row coordinates separately, simultaneous XOR by that assignment on both sides sends these rows to the zero assignment and permutes the full opposite side; hence each such row band has the smaller rank bound. The column case is symmetric. Repeat on the remaining base rectangle with all free coordinates until one side is empty, using fixed tie-breaking rules.

Each stage multiplies the base size product by at most $1 - 2^{-C}$. After at most $D = \lceil 2^C \ln(4|B|^2)\rceil$ stages the product is at most $|B|^2 \exp(-D 2^{-C}) \le 1/4$, hence zero. Each party sends its base point's first deletion stage, using a sentinel for no deletion. By \eqref{eq:eff-order}, $\ln(4|B|^2) \le 4r^2$, so $\lceil\log(D + 1)\rceil \le \lceil C\rceil + 2L + 5$. At the earlier real stage the opposite point remains. The parties exchange both actual assignments on that stage's designated coordinates at cost at most $4d^2 W$ bits. Only then do they recurse on the deleted base set against the remaining opposite set, fixing these assignments separately and leaving all other free coordinates unrestricted. This lies in a single fixed-assignment band. Because stage ranks never exceed the parent rank,
\[
 R_{\mathrm{child}} - 1 \le (R_{\mathrm{parent}} - 1)/2.
\]

At rank one, using a public pivot, the parties exchange the two signs in its column and row and multiply them by the pivot sign, costing at most two bits. After $\lceil\log(2R_*)\rceil \le 8192 L^3$ halvings by \eqref{eq:rank-tilde}, the rank excess is below $1$, hence zero. Per round the stage indices cost at most $2\lceil C\rceil + 4L + 10$ and the assignments cost
\[
 4 d^2 W = 4 \cdot 600^2 \cdot 5000 L^7 = 7200000000 L^7.
\]
By \eqref{eq:mono-loss}, the part independent of $s$ is at most $(2^{34} + 7200000000 + 16)L^7 < 2^{35} L^7 - 2$, and the remaining part is at most $2^{21} L^4 s \le 2^{22} L^4 s$. Including the terminal exchange, the total cost is at most
\[
 8192 L^3 (2^{35} L^7 - 2 + 2^{22} L^4 s) + 2 \le 2^{48} L^{10} + 2^{35} L^7 s.
\]

For $1 \le L \le 63$, at most $r$ basis columns distinguish distinct rows. Sending the row signs on those columns and returning the answer costs $r + 1 \le 2^L \le 2^{48} L^{10}$; the last inequality is immediate through $L = 48$ and follows from $L^{10} \ge 2^{16}$ for $49 \le L \le 63$. This completes \eqref{eq:comm-reductions}. For $r \ge 3$, the cyclic group of order $r$ gives the equality sign matrix $2I - \1\1^t$ of rank $r$; each leaf contributes rank at most one, so $s \ge \lceil\log r\rceil$. For $r = 2$ the nontrivial sign character of the group of order two requires communication, and for $r = 1$ we have $L = 1$. Thus $L \le 1 + s$ in all cases, and consequently
\[
 2^{48} L^{10} + 2^{35} L^7 s \le 2^{49} L^9 (1 + s). \qedhere
\]
\end{proof}

\subsection{Solvable pointed subgroups via single-path rank and the double commutant}\label{sec:solv-pointed}

We now turn to monochromatic subgroups through a prescribed point, reducing first from solvable groups to finite nilpotent groups using only the single-path rank substitution $R_1 = \lfloor r^{1+2\gamma}\rfloor$. Replacing $f$ by $f(a\,\cdot)$ permutes rows and moves the prescribed point to $1$; more generally, on a subgroup the matrix of $h \mapsto f(uhv)$ uses rows $ux$ and columns $v^{-1}y$ of $M_f$. By Proposition~\ref{prop:finite-quotient}, subgroups pull back with unchanged index and both nilpotence and solvability pass to quotients, so we work throughout on the finite effective group of order at most $2^{r^2}$. In this subsection we prove
\begin{equation}\label{eq:solv-pointed}
 p_S(r) \le 2^{12} L^2 p_N(R_1), \qquad
 S(r) \le 2^{14} L^3 p_N(R_1).
\end{equation}

\paragraph{Replacing a subgroup by point stabilizers.}
Let a finite group $T$ act on a finite set $\Lambda$ with permutation matrices $\tau(t)$. For $U \le T$, there is a pointwise stabilizer $V$ of at most $2\log[T : U]$ points such that
\begin{equation}\label{eq:double-comm}
 \Span_{\C} \tau(V) \subseteq \Span_{\C} \tau(U).
\end{equation}
To construct $V$, start with $V = T$. If $V \cap U$ splits an orbit of $V$ on ordered pairs, choose a pair $z$ in a suborbit of at most half its size and fix both entries by replacing $V$ with $V_z$. Orbit-stabilizer gives
\[
 \frac{[V_z : V_z \cap U]}{[V : V \cap U]}
 = \frac{|(V \cap U)z|}{|Vz|} \le \frac{1}{2}.
\]
The positive integer index permits at most $\lfloor\log[T : U]\rfloor$ steps. Upon termination the two actions have identical ordered-pair orbits. A matrix commutes with the permutation matrices precisely when simultaneous permutation of its row and column indices leaves its entries unchanged, so the commutants agree. Each group span is a unital complex $*$-algebra, so the finite-dimensional double commutant theorem identifies the two spans. Since $V \cap U \le U$, this yields \eqref{eq:double-comm}.

If $F$ is a linear combination of matrix entries and equals $F(1)$ on $U$, then $F|_V = F(1)$: in an expansion of $\tau(v)$ in matrices of $V \cap U$, taking any row sum shows that the coefficients sum to $1$ (an empty fixed set may be augmented by a fixed point). The conclusion allows $V \not\le U$: for instance, independent flips of three disjoint pairs and the subgroup making an even number of flips have identical ordered-pair orbits, since an ordered pair meets at most two of the three pairs.

\paragraph{One rank calculation.}
Let $B$ be the finite effective solvable group. For each prime $q \mid |B|$, fix $P_q \in \operatorname{Syl}_q(B)$, fix an ordering of the primes, and put
\[
 T = \prod_q P_q, \qquad \phi\bigl((u_q)_q\bigr) = \prod_q u_q \in B, \qquad F = f \circ \phi.
\]
Here $T$ is the external direct product, and the ordered multiplication map $\phi$ is surjective as in Proposition~\ref{prop:single-path-rank}: factoring out a minimal nontrivial normal subgroup $D$ of $B$ (elementary abelian of prime exponent $q$), Sylow images are Sylow in $B/D$, and after applying induction one moves the error in $D$ through the product by normality and absorbs it at the $q$-position using $D \le P_q$ (retaining positions with trivial quotient image, starting from the trivial group).

We need a second consequence of solvability. In any finite solvable group, if elements of prime-power orders for pairwise distinct primes multiply in a specified order to $1$, then each element is $1$ (identity terms are allowed). Modulo a minimal normal elementary abelian subgroup this holds by induction, so every term lies in that subgroup; at most one term can then be nonidentity, and the product condition rules it out.

Apply Proposition~\ref{prop:single-path-rank} to the single function $F$ on the nilpotent group $T$. We briefly record the count to distinguish it from the communication embedding of Theorem~\ref{thm:two-path-solv}. Complexify the rational translation representation, of dimension at most $r$ by the minor criterion. On an irreducible summand take a finest transitive system of $t$ blocks of dimension $b$; write $H$ for the primitive irreducible image of a block stabilizer on its block, $c_q$ for the largest $P_q$-orbit length on blocks, and $h_q = |H/Z(H)|_q$. By \eqref{eq:sylow-prim},
\[
 \prod_q c_q \le t^\gamma, \qquad \prod_q h_q = |H/Z(H)| \le b^{2\gamma}.
\]
For a block transition $i \to j$, write $A_{ji}(x)$ for the corresponding matrix block, zero off the transition. With $k = y^{-1}i$, we have $A_{ji}(xy^{-1}) = A_{jk}(x) A_{ki}(y^{-1})$ ($x, y \in P_q$). There are at most $c_q$ choices of $k$; for each, transporters differ by right multiplication by $(P_q)_i$, whose projective image is a $q$-subgroup of $H/Z(H)$, so the right factors span at most $h_q$ complex lines. The translates as matrix-valued functions therefore span dimension at most $c_q h_q$. Each starting block admits at most $\prod_q c_q$ paths, and along each path the coefficient is a fixed multilinear contraction whose translates span dimension at most $\prod_q(c_q h_q)$. The summand thus contributes at most
\[
 t \Bigl(\prod_q c_q\Bigr)^2 \prod_q h_q
 \le t^{1+2\gamma} b^{2\gamma} \le (tb)^{1+2\gamma}.
\]
Summing with multiplicities and using $\sum tb \le r$ yields $\rank M_F \le R_1$, without assuming multiplicativity of $\phi$ or embedding $M_f$ in $M_F$.

\paragraph{A separate permutation model.}
The center $Z(H)$ consists of scalars by irreducibility and is cyclic, say of order $a$. Lift a generator to the block stabilizer. Its primitive $a$-th root eigenvalue occurs in the complexification of the original rational representation, so the cyclotomic polynomial divides the characteristic polynomial and $\varphi(a) \le r$. Moreover,
\[
 \frac{\varphi(a)^2}{a}
 = \prod_{q^\nu \parallel a} q^{\nu - 2}(q - 1)^2 \ge \tfrac{1}{2},
\]
since only $q = 2, \nu = 1$ gives a factor below $1$. Thus $a \le 2r^2$. Embed the block module in the regular module of $H$, inflate to the block stabilizer, and induce to $B$. The original summand is induced from its block, and the induced regular model is a permutation module on $t|H|$ points. Taking disjoint unions gives a $B$-set $\Omega$ of size
\[
 p = |\Omega| \le 2r^2 \sum t b^{2\gamma} \le 2 r^{2+2\gamma} \le 2 r^9.
\]
The coefficient $f(g) = (\rho(g)f)(1)$ is a linear combination of its permutation matrix entries, obtained by extending the evaluating functional from the embedded module.

On a transitive orbit $\Omega_0$, let $b_q$ be the greatest $P_q$-orbit length; then $\prod_q b_q \le |\Omega_0|^\gamma$ by Lemma~\ref{lem:sylow-orbit} (indeed, in a primitive action $b_q$ is bounded by the $q$-part of the permutation image and Theorem~\ref{thm:palfy-wolf} applies, while in an imprimitive action a $q$-orbit length equals the number of blocks visited times the internal orbit length under its stabilizer in $P_q$, giving the claim by induction from singletons).

Follow a point through the factors of $\phi$ in reverse order; there are at most $p^\gamma$ paths per starting point. A feasible path prescribes $u_q x_q = y_q$ at each step, and its indicator is a matrix entry for the coordinatewise action of $T$ on $\prod_q P_q x_q$, from $(x_q)_q$ to $(y_q)_q$. All points lie in the same orbit $\Omega_0$, so this product has size at most $p^\gamma$. Summing path indicators with prescribed endpoints recovers each entry on $\Omega$ evaluated at $\phi(u)$. Taking a disjoint copy of the product for every starting point and path yields a $T$-set $\Lambda$ with
\[
 |\Lambda| \le p^{1+2\gamma} \le p^8, \qquad
 F(u) = \sum_{i,j \in \Lambda} \alpha_{ij} \tau(u)_{ij} \qquad (u \in T)
\]
for fixed complex coefficients $\alpha_{ij}$. Every tuple has at most $\gamma\log p$ coordinates with nonsingleton orbits, since each such orbit contributes a factor of at least $2$.

\paragraph{Simultaneous pullback.}
Set $k = p_N(R_1)$. By the rank calculation there is $U \le T$ with $\log[T : U] \le k$ and $F|_U = F(1)$. By \eqref{eq:double-comm} it suffices to fix at most $2k$ tuples. Collect the points in their nonsingleton coordinates into a subset $X \subseteq \Omega$. Requiring every $u_q$ to fix every point of $X$ suffices, and $|X| \le 2k\gamma\log p$.

For each $a \in X$, start at the orbit $Ba$, partition it into translates of a maximal proper block, and repeat inside a child with its setwise stabilizer until reaching singletons. The stabilizer of a block is transitive on it, and its translates of a chosen maximal proper subblock form an invariant partition with primitive action on the children; transporting this partition to conjugate nodes is well defined by invariance. Along the path to $a$, impose successively the kernels of the actions on all children of the current node, fixing each child setwise (the preceding conditions already stabilize that node). At a node with $m_i$ children, the remaining image lies in a solvable primitive permutation group of degree $m_i$. By Theorem~\ref{thm:palfy-wolf} and equal child sizes, the resulting subgroup $C_a \le B$ satisfies
\[
 [B : C_a] \le \prod_i m_i^\gamma = |Ba|^\gamma \le p^\gamma.
\]
If $\prod_q u_q \in C_a$, the images of these factors in the action at the root multiply to $1$. The prime-power observation above forces every image to be trivial, so each factor stabilizes the next node and the argument repeats down to the leaf, where every $u_q$ fixes $a$.

Set $K = \bigcap_{a \in X} C_a$ (with empty intersection $B$). Surjectivity provides a single ordered factorization of any $g \in K$, and the preceding conclusion holds for this factorization simultaneously at every $a \in X$. Hence $f|_K = f(1)$, and
\[
 \log[B : K] \le 2k \gamma^2 (\log p)^2 \le 2^{12} L^2 k,
\]
using $\log p \le 1 + 9\log r \le 9L$ and $2(13/4)^2 \cdot 9^2 < 2^{12}$. Since the final bound is integral, the ceiling is harmless, even at $k = 0$. This constructs an actual subgroup of $B$ without taking a subgroup image under the set map $\phi$.

\paragraph{Coset-tree transfer.}
Let $\mathcal{C}$ be a subgroup-closed class of finite groups. As in \eqref{eq:tree-reduction}, the density step uses uniform counting measure on a finite group: if $k'$ cosets cover the group, some coset has density at least $1/k'$. For nilpotent, solvable, and arbitrary groups, Proposition~\ref{prop:finite-quotient} first reduces any infinite input to its finite effective quotient; cosets and trees pull back with unchanged indices, and the quotient protocol runs on the projected inputs. Thus it suffices to prove the finite-group bound
\begin{equation}\label{eq:coset-tree-general}
 \max\{D_{\mathcal{C}}(r), p_{\mathcal{C}}(r)\} \le 2\bigl(1 + L c_{\mathcal{C}}(r)\bigr).
\end{equation}
Indeed, a monochromatic coset $aJ$ gives a rank-one rectangle $aJ \times J$. If the full row and column bands through it have ranks $R', R''$ and the current rank is $R$, restricting the column space to $aJ$ yields $R'' - 1 \le R - R'$. Branching on the smaller band bounds every child rank by $(R + 1)/2$: the column band uses all left cosets $bJ$, and the row band uses all $aJb$, which are right cosets of $aJa^{-1}$, by the row and column substitutions noted above. Thus $R - 1$ at least halves at each step, reaching zero after at most $\lceil\log r\rceil$ steps, each costing at most $c_{\mathcal{C}}(r)$. At rank one the identity $f(xy^{-1})f(1) = f(x)f(y^{-1})$ makes $f/f(1)$ a character, costing at most one last tree bit or two communicated bits for common output. The branch containing the prescribed point has index at most the product of the branch indices, and each coset query costs at most twice its bit length in communication by the coset protocol of \eqref{eq:tree-reduction}. This proves \eqref{eq:coset-tree-general}.

Since $c_S \le p_S$ and $k = p_N(R_1) \ge 1$ (by the nontrivial sign character of the group of order two),
\[
 S(r) \le 2\bigl(1 + L p_S(r)\bigr) \le 2^{14} L^3 k,
\]
proving \eqref{eq:solv-pointed}. Combining \eqref{eq:solv-pointed} with Theorem~\ref{thm:all-to-solv-comm} already gives
\begin{equation}\label{eq:all-comm-weak}
 U(r) \le 2^{48} L^{10} + 2^{35} L^7 S(r) \le 2^{48} L^{10} + 2^{49} L^{10} k \le 2^{50} L^{10} k.
\end{equation}

\subsection{Local-to-global central-extension lifting for alternating factors}\label{sec:a8-lifting}

To transfer pointed monochromatic subgroups across arbitrary non-abelian socle layers without losing subgroup closure, we need an explicit decomposition of perfect lifts of large alternating groups with solvable kernel into a bounded number of disjoint $A_8$-batches (proved via local-to-global central-extension splitting).

Write $D^{(\infty)}$ for the stable term of the derived series of a finite group $D$; it is perfect and contains every perfect subgroup of $D$, by induction through the derived series. Let $\pi : D \twoheadrightarrow A(T)$ be a surjection with solvable kernel $R$, where $A(T)$ is the alternating group on a finite set $T$ with $|T| \ge 8$. For $U \subseteq T$, let $A(U)$ fix $T \setminus U$ pointwise and put
\[
 E(T) = D^{(\infty)}, \qquad E(U) = \bigl(\pi^{-1}A(U)\bigr)^{(\infty)} \qquad (|U| = 8).
\]
These groups map onto their respective alternating groups because homomorphic images commute with taking derived subgroups. A \emph{batch} is an ordered product of elements $e_U \in E(U)$ on pairwise disjoint eight-element subsets $U \subseteq T$ (empty batches are allowed).

\begin{lemma}[Thirteen-batch $A_8$ lifting]\label{lem:a8-lifting}
Every element of $E(T)$ is a product of at most thirteen batches, where the supports of the batches may depend on the element.
\end{lemma}

\begin{proof}
We realize the quotient image in five batches and the remaining kernel error in eight batches.

\paragraph{Five batches in the quotient.}
On a cycle indexed modulo its length, the involutions $i \mapsto 1 - i$ and $i \mapsto -i$ compose to the cycle. Taking these reflections simultaneously on all cycles expresses any even permutation as a product of two involutions of the same parity (allowing the identity). If both involutions are odd, move one transposition of the first to its end and one of the second to its beginning; their product is even on at most four points and fits in one middle batch. The remaining involutions are even. In each, pair the transpositions into disjoint double transpositions, and pack two double transpositions per eight-set into one batch; at most one double transposition remains, which can be padded to eight points in a second batch. Thus $2 + 1 + 2 = 5$ batches suffice in $A(T)$, and we lift their factors individually into the corresponding subgroups $E(U)$.

\paragraph{Eight batches for the kernel.}
Order $T$ and let $\mathcal{W}$ be the family of all consecutive eight-point windows. Partitioning by starting position modulo $8$ divides $\mathcal{W}$ into eight batches. Their alternating groups contain all consecutive $3$-cycles, which generate $A(T)$: indeed $A_3$ and $(2\,3\,4)$ generate $A_4$ by conjugating $(2\,3\,4)$ by $A_3$ and taking inverses, and thereafter $2$-transitivity of $A_j$ for $j \ge 4$ yields every $3$-cycle involving the new letter by conjugation. Define
\[
 K = \langle E(U) : U \in \mathcal{W}\rangle, \qquad
 R_U = E(U) \cap R, \qquad N = \prod_{U \in \mathcal{W}} R_U.
\]
Then $K$ is perfect because each generating subgroup lies in $[K, K]$, and $D = KR$. Since $R$ normalizes each $E(U)$ by characteristicity in the full preimage, we have $K \trianglelefteq D$ and $D/K$ is solvable, whence $K = D^{(\infty)}$. Each $R_U$ is normal in $R$, so $N$ is a subgroup whose factors may be taken once each in any prescribed order. Moreover,
\[
 [E(U), R] \le E(U) \cap R = R_U \le N,
\]
so each $E(U)$ normalizes $N$. Hence $N \trianglelefteq D$ and $[K, R] \le N$, giving a perfect central extension
\[
 1 \longrightarrow (K \cap R)/N \longrightarrow K/N \longrightarrow A(T) \longrightarrow 1.
\]
On every window $U \in \mathcal{W}$, the image of $E(U)$ provides a section because $E(U) \cap N = R_U$. Conjugating by lifts yields sections on all eight-sets, since $A(T)$ acts transitively on eight-sets (correcting parity inside the target if needed).

\paragraph{From local sections to a global section.}
Consider any central extension $P \to A(T)$ admitting sections on all eight-sets. On the alternating group of any intersection of size at least $5$, two sections coincide: their pointwise quotient is a homomorphism into the central kernel, while the common alternating group is perfect. For a fixed support of size at most $4$, all containing eight-sets are connected by single-point replacements outside the support, and consecutive sets intersect in $7$ points. Every even permutation $g$ on at most $4$ points therefore has a well-defined lift $\widehat{g}$ from any containing local section, with $\widehat{1} = 1$.

Fix a transposition $\tau$. Lift an even-length word of adjacent transpositions by
\[
 t_1 \cdots t_{2k} \longmapsto
 \widehat{t_1 \tau}\,\widehat{\tau t_2}\,
 \widehat{t_3 \tau}\,\widehat{\tau t_4} \cdots
 \widehat{t_{2k-1}\tau}\,\widehat{\tau t_{2k}}.
\]
All factors are defined. For any substring $w$ of length $m$ preceded by a prefix of parity $\varepsilon$, if the support of $w$ together with $\tau$ lies inside a single eight-set, its lifted product equals that local section applied to
\[
 \tau^\varepsilon w \tau^{(\varepsilon + m) \bmod 2}.
\]
Indeed, each internal boundary carries either two copies of $\tau$ or none: for an even prefix the expressions for even and odd $m$ are $w$ and $w\tau$, and for an odd prefix they are $\tau w \tau$ and $\tau w$.

For the Coxeter generators $s_i = (i\,\,i+1)$ of the symmetric group, the defining relations
\[
 s_i^2 = 1, \qquad s_i s_j = s_j s_i \quad (|i - j| > 1), \qquad
 s_i s_{i+1} s_i = s_{i+1} s_i s_{i+1}
\]
use respectively at most $2$, $4$, and $3$ letters of $T$ across both sides; adjoining $\tau$ brings these bounds to $4$, $6$, and $5$. A common local section therefore verifies equality on each Coxeter replacement, including square deletion after an odd prefix where $\tau 1 \tau = 1$. The parity of the replaced length is unchanged, so all exterior factors agree. These relations suffice because the generators are involutions. The lift is therefore independent of the word, projects to the given even permutation, and is multiplicative because concatenating two even words preserves the pairing. This proves global splitting.

Applied to $K/N$, a splitting yields a direct product with the central kernel, whose commutator subgroup projects trivially onto the kernel. Perfectness therefore forces
\begin{equation}\label{eq:kernel-windows}
 K \cap R = N.
\end{equation}
For any $e \in E(T)$, let $p$ be the five-batch lift of $\pi(e)$. Then $p^{-1}e \in K \cap R = N$ can be represented by one factor from each window kernel in the order of the eight batches. This proves the lemma, and the same argument applies to the full preimage of an alternating group on any remaining subset of at least eight letters.
\end{proof}

\paragraph{Parallel use in a direct product.}
Suppose $\pi : J \to \prod_i S_i$ is surjective with solvable kernel $R$. In separate coordinates retain perfect groups $Q_i$ that are either entire small simple factors or alternating groups on remaining subsets of size at least $8$. Put $F_i = (\pi^{-1}Q_i)^{(\infty)}$, taking the preimage of the single embedded factor. These subgroups are normal in $\pi^{-1}(\prod_i Q_i)$, so $W = \prod_i F_i$ is a subgroup and any element of $W$ factors as its small-factor part followed by an element of $W^+ = \prod_{\mathrm{large}} F_i$. One batch realizes the small-factor part. For the large part, realize all quotient coordinates in parallel in five batches; every window lift lies in its $F_i$ by perfectness. The right error belongs to
\begin{equation}\label{eq:parallel-kernel}
 W^+ \cap R = \prod_{\mathrm{large}} (F_i \cap R),
\end{equation}
since writing an element of the intersection as one factor from each $F_i$ and taking independent projections forces each factor into $R$. By \eqref{eq:kernel-windows}, each $F_i \cap R$ is a product of window kernels normal in the same group $R$. Because $XY = YX$ as sets for normal subgroups $X, Y \trianglelefteq R$, we may select fresh representatives of all window kernels in the required eight-batch order giving exactly this error, without exchanging previously chosen elements. Thus all of $W$ is covered by one small-factor batch and thirteen alternating batches.

\subsection{All-groups pointed subgroups and Cayley Rank--Ramsey}\label{sec:all-pointed}

We now assemble the socle-layer chain, the thirteen-batch lifting lemma, and the solvable pointed bound \eqref{eq:solv-pointed} to close Theorem~\ref{thm:B} and prove Corollary~\ref{cor:A1}.

\subsubsection{All-groups pointed monochromatic subgroup bound}

We prove the sharp joint single-path bound
\begin{equation}\label{eq:all-pointed}
 \max\{p_U(r), U(r)\} \le 2^{40} L^9 p_N(R_1),
\end{equation}
where $R_1 = \lfloor r^{1+2\gamma}\rfloor$ and $\gamma = 1 + \log_9(48 \cdot 24^{1/3}) < 13/4$. We first construct one monochromatic left coset uniformly over arbitrary groups at cost
\begin{equation}\label{eq:all-coset}
 c_U(r) \le 2^{13} L^4 p_S(r) + 2^{37} L^8,
\end{equation}
and then invoke \eqref{eq:coset-tree-general} to prescribe the point.

\paragraph{Layers and visible coordinates.}
Use the socle-layer chain of Section~\ref{sec:multivalued} for the finite effective group $G$:
\[
 \begin{gathered}
 G = G_0 \ge \cdots \ge G_l = B, \qquad G_j = J_j G_{j+1}, \qquad
 \Rad(G_j) \le G_{j+1}, \qquad J_j \trianglelefteq G_j, \\
 \pi_j : J_j \longrightarrow M_j = J_j/\Rad(G_j) = \prod_i S_{ji}.
 \end{gathered}
\]
Here $B$ is solvable, $\Rad(G_j)$ is the solvable radical of $G_j$, and $M_j$ is the socle of $G_j/\Rad(G_j)$. The layer bounds \eqref{eq:layer-bounds} give $l \le 1 + 2\log_3 r \le (4/3)L$ and at most $r^2$ simple coordinates in total; these structural bounds hold also for $L < 64$.

For any surjection $\pi : J \to \prod_i S_i$ onto non-abelian simple factors with solvable kernel $R$, let $E_i = (\pi^{-1}S_i)^{(\infty)}$. If an irreducible representation $\sigma$ of $J$ is nontrivial on $E_i$, then $\pi(\ker\sigma)$ is a product of factors (a nontrivial projection yields the entire factor by taking commutators and using simplicity). If $\pi(\ker\sigma)$ contained $S_i$, then $\pi^{-1}S_i \le (\ker\sigma)R$, making $\sigma(E_i)$ simultaneously perfect and solvable. Hence the $i$-th projection kills $\ker\sigma$ and factors through $\sigma(J)$. Distinct detected coordinates yield distinct quotient kernels in $\sigma(J)$, as seen by pulling back to $J$. Theorem~\ref{thm:simple-quotients} therefore implies that for $\dim\sigma \le r$, at most $3L$ coordinates act nontrivially.

Each coordinate is detected by some constituent of the faithful translation representation restricted to $J_j$, since $E_i$ maps onto its factor. Consequently each non-alternating factor has logarithmic order at most $1300 L^2 + 18000 L \le 2^{15} L^2$. Include $A_5, A_6, A_7$ among these small factors with the same bound. All factors isomorphic to $A_n$ ($n \ge 8$) are treated as large alternating factors, with $n \le 5r^2$. Classification by isomorphism type makes this division invariant under automorphisms. The visibility argument applies afresh to the full preimage of any product of disjoint $A_8$'s within large factors together with the simultaneous factors in other coordinates, controlling arbitrary choices from their perfect lifts.

\paragraph{Admissible words.}
Multiply in increasing layer order. In each layer use one batch containing at most one term from each small $E_i$, followed by at most thirteen batches of large factors. In each large batch choose arbitrary disjoint eight-sets within each large coordinate, and on each eight-set choose one element of the stable derived subgroup of its single $A_8$ preimage in $J_j$. Terms within a batch may be ordered arbitrarily, and omissions and identity terms are allowed.

For a fixed admissible word of value $w$, switch its terms independently with variables $z \in \{0,1\}$. A term $e$ contributes $I + z(\rho(e) - I)$. In a basis decomposing the restriction to the batch preimage, each irreducible block sees at most $3L$ terms; returning to the original basis preserves the degree bound on matrix entries. Since degrees are subadditive under matrix multiplication, for every fixed $b \in B$ the real multilinear degree of $f(wb)$ is at most
\begin{equation}\label{eq:admissible-deg}
 d_* = (4/3)L \cdot 14 \cdot 3L = 56 L^2.
\end{equation}
Here we express $f$ as a matrix coefficient and take real parts; identifying switches and reducing powers via $z^2 = z$ cannot increase degree.

Record each small term by its coordinate and each large term by all eight chosen letters, tagged with layer and factor, even if the term projects to the identity; count repeated records once. Words with pairwise disjoint records fit into a common array of batches by concatenating their respective terms within each batch in word order. Assigning one switch per word, opening only that switch recovers precisely that word, while closing all switches gives $1$, with no commutation between words required.

\paragraph{A common coset in the solvable tail.}
Start with a left coset $C$ in $B$ of cost at most $p_S(r)$ on which $f \equiv s$ for a sign $s$. Starting with no marks, retain words $w_1, \dots, w_h$ with pairwise disjoint records, mark all their records, and maintain
\[
 f(b) = s, \qquad f(w_i b) = -s \qquad (b \in C,\ 1 \le i \le h).
\]
If an admissible word avoiding all marks flips the sign at some $b_* \in C$, take an inclusion-minimal subword doing so at $b_*$. For its $a$ terms the switch function is exactly $s - 2s\prod_{i=1}^a z_i$ by minimality; uniqueness of multilinear interpolation and \eqref{eq:admissible-deg} give $a \le d_*$. Mark its at most $8 d_*$ records and denote this word by $w_{h+1}$. Write $C = b_* K$. The function $u \mapsto f(w_{h+1} b_* u)$ on the solvable group $K$ has rank at most $r$ by restriction, so its identity certificate provides $K' \le K$ of additional cost at most $p_S(r)$ on which it is constantly $-s$. Replace $C$ by $b_* K'$; all previous conditions persist.

For $h > 0$, fix $b$ in the current coset. Simultaneous switches yield a sign function of $h$ variables of degree at most $d_*$, equal to $s$ at zero and $-s$ at each unit vector. Averaging over weight $t$ produces a polynomial $P(t)$ of degree at most $d_*$, since each degree-$k$ monomial averages to $\binom{t}{k}/\binom{h}{k}$. At integer points of $[0,h]$ its modulus is at most $1$ and $|P(0) - P(1)| = 2$, so $A = \max_{[0,h]} |P'| \ge 2$. Since the nearest integer lies within $1/2$, we have $\|P\|_\infty \le 1 + A/2$ on $[0,h]$. Markov's polynomial inequality rescaled to $[0,h]$ gives
\[
 A \le (2 d_*^2 / h)(1 + A/2), \qquad
 h \le 2 d_*^2 (1/A + 1/2) \le 2 d_*^2,
\]
which also covers $h = 0$. The process therefore terminates with $C = b_0 K_l \subseteq B$ and a marked set $Z$ satisfying
\begin{equation}\label{eq:solv-tail-coset}
 \begin{aligned}
 |Z| &\le 16 d_*^3, \qquad
 \log[B : K_l] \le (1 + 2 d_*^2) p_S(r), \\
 f(wb) &= s \qquad (b \in b_0 K_l,\ w\text{ any admissible word avoiding } Z).
 \end{aligned}
\end{equation}
Only the current witness $b_*$ had to survive each shrinking step.

\paragraph{Recovering the unmarked subgroups.}
In $M_j$, retain every unmarked small factor and replace each marked one by the trivial group. In each large coordinate retain $A(T_i)$ on the unmarked letters $T_i$ if $|T_i| \ge 8$, and otherwise retain the trivial group. Let $M'_j$ be this product, and let $W_j$ be the product of the stable derived subgroups of the single nontrivial retained factor preimages in $J_j$. By the parallel construction of Section~\ref{sec:a8-lifting}, $W_j$ is a subgroup mapping onto $M'_j$, and every element of $W_j$ is realized in the allotted batches avoiding all marks (the freedom to choose batch supports after the marks are known is essential here).

Let $z_j$ count the marks at layer $j$. Deleting a small factor costs at most $2^{15} L^2$ in logarithmic index. Fixing $t$ letters in $A_n$ costs at most $t\log n \le t\log(5r^2) \le 3 t L$; if fewer than $8$ letters remain, the further cost is at most $\log(7!) < 13$, and $t \ge 1$ in that case. Hence
\begin{equation}\label{eq:socle-index}
 \log[M_j : M'_j] \le 2^{15} z_j L^2.
\end{equation}
Let $P_j \le G_j$ stabilize each marked factor under conjugation and fix each marked natural letter in that factor, which is well defined because $\Aut(A_n) \simeq \mathfrak{S}_n$ for $n \ge 8$. Successively fixing marked factors costs at most $z_j \log(r^2)$, and then fixing marked letters costs at most $z_j \log(5r^2)$, giving $\log[G_j : P_j] \le 5 z_j L$. Unmarked isomorphic factors may be permuted; in all cases $P_j$ preserves $M'_j$ and normalizes $W_j$ by functoriality of full preimages and the derived series.

\paragraph{Backward induction.}
Keep the same element $b_0 \in B \le G_{j+1}$ throughout. Starting from \eqref{eq:solv-tail-coset}, define recursively
\[
 V_j = b_0^{-1} W_j b_0, \qquad
 K' = K_{j+1} \cap b_0^{-1} P_j b_0, \qquad K_j = V_j K'.
\]
Since $K'$ normalizes $V_j$, this defines a subgroup $K_j \le G_j$ with
\[
 b_0 K_j = W_j b_0 K' \subseteq W_j b_0 K_{j+1}.
\]
Consequently $b_0 K_0 \subseteq W_0 \cdots W_{l-1} b_0 K_l$ is monochromatic by \eqref{eq:solv-tail-coset}.

To bound the index, put $D_j = \pi_j(J_j \cap G_{j+1})$. Then $V_j \le J_j$ and $|\pi_j(V_j)| = |M'_j|$, because conjugation by $b_0$ induces an automorphism of $M_j$. From $G_j = J_j G_{j+1}$, $\Rad(G_j) \le G_{j+1}$, and $J_j \cap G_{j+1} = \pi_j^{-1}(D_j)$, we obtain
\[
 \begin{aligned}
 [G_j : G_{j+1}] &= |M_j|/|D_j|, \\
 [V_j : V_j \cap K'] &\ge [V_j : V_j \cap G_{j+1}]
 = \frac{|M'_j|}{|\pi_j(V_j) \cap D_j|} \ge \frac{|M'_j|}{|D_j|}.
 \end{aligned}
\]
By the product order formula and $[K_{j+1} : K'] \le [G_j : P_j]$,
\begin{equation}\label{eq:backward-index}
 [G_j : K_j]
 = \frac{[G_j : G_{j+1}][G_{j+1} : K_{j+1}][K_{j+1} : K']}{[V_j : V_j \cap K']}
 \le [M_j : M'_j][G_j : P_j][G_{j+1} : K_{j+1}].
\end{equation}
The radical has thus canceled from the index calculation. Summing over layers with $\sum_j z_j = |Z|$ yields
\[
 \log[G : K_0] \le (1 + 2 d_*^2) p_S(r) + (2^{15} + 5) L^2 \cdot 16 d_*^3.
\]
Since $1 + 2 \cdot 56^2 \le 2^{13}$ and $(2^{15} + 5) \cdot 16 \cdot 56^3 < 2^{37}$, the integral upper bound \eqref{eq:all-coset} follows even after taking the ceiling. Applying \eqref{eq:coset-tree-general} and \eqref{eq:solv-pointed} with $k = p_N(R_1) \ge 1$ gives
\[
 \begin{aligned}
 \max\{U(r), p_U(r)\}
 &\le 2\bigl(1 + L c_U(r)\bigr) \\
 &\le 2 + 2^{26} L^7 k + 2^{38} L^9
 \le 2^{40} L^9 k \le 2^{50} L^{10} k.
 \end{aligned}
\]
This proves the sharper joint bound \eqref{eq:all-pointed}. Since $L \ge 1$, it immediately implies the bound $2^{50} L^{10} p_N(R_1)$, which together with Theorem~\ref{thm:two-path-solv}, Theorem~\ref{thm:all-to-solv-comm}, and \eqref{eq:solv-pointed} completes the proof of Theorem~\ref{thm:B}.

\subsubsection{All-groups Cayley Rank--Ramsey and sharpness boundaries}\label{sec:cayley-ramsey}

We now complete the proof of Corollary~\ref{cor:A1} and record three structural sharpness boundaries for its conclusion.

Let $A(x,y) = \1_S(xy^{-1})$ have real rank at most $r \ge 0$, and put $L_+ = \lceil\log(2(r+1))\rceil$. The sign function $1 - 2\1_S$ has Cayley matrix $\mathbf{J} - 2A$, of real rank at most $1 + r$. Applying the identity branch of Theorem~\ref{thm:A} (whose explicit constants $C = 115$ for nilpotent groups and $C = 363$ in general are derived from Theorem~\ref{thm:nilpotent-bound} and \eqref{eq:all-pointed} in Appendix~\ref{app:int-certs}) yields a subgroup $H \le G$ satisfying
\begin{equation}\label{eq:cayley-ramsey-index}
 [G : H] \le 2^{\,2^{C L_+^{2/3}}}, \qquad
 \1_S(h) = \1_S(1) \qquad (h \in H),
\end{equation}
with $C = 363$ in general and $C = 115$ for nilpotent groups (at $r = 0$, take $H = G$). For every ordered pair in the same right coset $Ha$,
\[
 (h_1 a)(h_2 a)^{-1} = h_1 h_2^{-1} \in H,
\]
so every such pair takes the diagonal value $\1_S(1)$. If $1 \notin S$, then $H$ is an independent subgroup and its right cosets form a proper coloring; if $1 \in S$, each right coset is a clique after loops are ignored. For arbitrary directed connection sets these conclusions exclude or include both arcs on every pair of distinct vertices. Inverting the vertices transfers to the $x^{-1}y$ convention with left and right cosets interchanged, and a rank hypothesis after loop deletion applies directly to $S \setminus \{1\}$.

For a finite loopless undirected Cayley graph of order $n$ with adjacency matrix $A$, set
\[
 T_C(t) = 2^{\,2^{C \lceil\log(2t + 2)\rceil^{2/3}}}.
\]
Applying \eqref{eq:cayley-ramsey-index} separately to $S$ and $S \cup \{1\}$ provides subgroup witnesses for
\[
 \alpha \ge \frac{n}{T_C(\rank A)}, \qquad
 \omega_{\mathrm{cl}} \ge \frac{n}{T_C(\rank(A + I))}.
\]
The second bound uses the rank convention with the diagonal included; adding $I$ can change the rank by $n$, as the empty graph shows. For infinite groups the reciprocal index is the proportion in the effective finite quotient and equals the mass of each right coset under any right-invariant probability mean, when one exists. In a given finite quotient one can enumerate subgroups by index and test \eqref{eq:cayley-ramsey-index}, or follow the identity branch and pull back; this entails no polynomial running-time assertion or representation-independent algorithm for infinite groups. This completes the proof of Corollary~\ref{cor:A1}.

\paragraph{Three limits of the conclusion.}
\begin{enumerate}
\item \emph{An offset rectangle.} In $\Z/8\Z$, let $H = \{0, 2, 4, 6\}$ and $S = \{1, 3, 5, 7, 2, 6\}$. Then $1 + H \subset S$ and $(1 + H) \times H$ consists entirely of edges, yet both blocks internally contain differences $2$ and $4$ of opposite colors. A single offset coset therefore cannot replace the identity branch.
\item \emph{Index versus logarithmic index.} For any prime $p \ge 5$, the connection set $\{\pm 1\}$ in $\Z/p\Z$ defines a nonempty, noncomplete cycle whose Fourier eigenvalues $2\cos(2\pi j/p)$ are all nonzero (vanishing would make $4j$ an odd multiple of $p$). Thus $r = p$. Only the trivial subgroup can be monochromatic even on distinct pairs, forcing index $p$. This rules out both $2^{O((\log r)^{2/3})}$ and $r^{o(1)}$ as uniform bounds on the index itself.
\item \emph{Normality.} In $A_n$ ($n \ge 5$), take $S = \{g : g(1) \ne 1\}$. The edge condition is $x^{-1}(1) \ne y^{-1}(1)$. Removing duplicate rows and columns yields $\mathbf{J}_n - I_n$, with eigenvalues $n - 1$ and $-1$, hence rank $n$. The point stabilizer of $1$ is an independent subgroup of index $n$, whereas simplicity forces every normal independent subgroup to be trivial. Its logarithmic index $\log(n!/2) = \Theta(n\log n)$ exceeds $2^{C\lceil\log(2(n+1))\rceil^{2/3}} = n^{o(1)}$ for every fixed $C$ and all sufficiently large $n$. Thus normality cannot be imposed uniformly; these examples leave open the optimal index bound.
\end{enumerate}

Appendix~\ref{app:int-certs} supplies the exact integer and dyadic certificates that convert Theorem~\ref{thm:nilpotent-bound}, \eqref{eq:all-pointed}, and Theorems~\ref{thm:two-path-solv} and~\ref{thm:all-to-solv-comm} into the explicit constants $C = 115, 363, 540, 538$ closing Theorem~\ref{thm:A}, together with explicit $S_4$ examples illustrating the necessity of right cosets (versus left cosets), diagonal shifts, and the failure of subgroup closure under the single-path map $\phi$.

\section{Exact non-lifting quadratic separations}\label{sec:lower-bounds}

\paragraph{Proof strategy.}
To prove Theorem~\ref{thm:D} directly without any lifting theorem, for each integer $m \ge 2$ (with $d = 64m$, $V = \F_2^d$, $N = 2^d$), we construct a Boolean function $F$ on $V^m \times V^m$ (and on $D_{2^d}^m \times V^m$) from a linear-functional table satisfying a Sidon crossing property~(P) and a surjectivity--aperiodicity property~(H), so that $M_F$ admits a direct outer-product factorization yielding $\log r \le 194m$ for $f = 1 - 2F$ while $M_f$ contains an invertible $N \times N$ minor.
For the deterministic communication lower bound, we evaluate a full-rank test matrix $T = I_{N^m} \otimes (J_N - I_N)^{\otimes m}$ supported strictly on the zeros of $M_F$: crossing property~(P) forces every zero rectangle of $M_F$ to cover all payload equalities on equal-header pairs by small header and transition sets, enabling directed-cycle inclusion--exclusion to bound $\rank T[X,Y]$ and yield $\Dcc(M_f) \ge 10m^2$ directly by rank subadditivity over leaves.
Both the XOR construction and its non-abelian dihedral $2$-group analogue on $D_{2^d}^m \times V^m$ (replacing XOR header sums by forward quotients $u_a u_b^{-1}$ with nilpotency class $64m - 1$, period-freedom, and conjugate separation) admit $\{0,1\}$-intersection set realizations, satisfy the entangled quantum communication bound $Q^*_{1/3}(M_f) = \Theta(m)$, and derandomize via the explicit Artin--Schreier field-tower array construction in Section~\ref{subsec:artin-schreier}.

Throughout this section logarithms are binary, deterministic communication complexity $\Dcc$ is worst-case bit depth with common leaf outputs, and all matrix ranks are taken over $\R$. Here ``exact quadratic'' refers to the matching upper and lower bounds $\Dcc(M_f) = \Theta((\log r)^2)$.

\subsection{Function definition and existence of Sidon linear-functional tables}\label{subsec:sidon-tables}

Fix an integer $m \ge 2$ and set
\[
 d = 64m,\quad V = \F_2^d,\quad N = 2^d,\quad
 t = 2^{6m},\quad K = 4^m t^3 = 2^{20m},\quad B = 2^m K = 2^{21m}.
\]
Write $e_1,\dots,e_d$ for the standard coordinate basis vectors of $V$, and let $\sigma_i$ list $[m] \setminus \{i\}$ in increasing order. A \emph{table} consists of linear functionals $\ell_{w,k} \in V^\vee$ indexed by $w \in V$ and $1 \le k < m$, all satisfying $\ell_{w,k}(e_1) = 1$. Column~$i$ of an input in $V^m \times V^m$ consists of a header $h_i \in V$ and a payload $p_i \in V$. On $V^m \times V^m$ define
\begin{equation}\label{eq:quad-def}
 F(h,p) = \sum_{i=1}^m [p_i = 0] \prod_{k=1}^{m-1}
          \bigl[\ell_{h_i,k}(p_{\sigma_i(k)}) = 1\bigr],
 \qquad f = 1 - 2F.
\end{equation}
Here brackets denote real $\{0,1\}$-valued indicators. Because every linear functional vanishes at $0$, a successful term in~\eqref{eq:quad-def} forces all other payloads to be nonzero; consequently, at most one summand is nonzero and $F$ is Boolean. For $x = (h,p)$ and $y = (g,q)$ we have $M_F(x,y) = F(h+g, p+q)$ and $M_f(x,y) = f(x+y)$.

Call a sequence $u_1,\dots,u_t \in V$ \emph{Sidon} if its entries are pairwise distinct and the sums $u_a + u_b$ for $a < b$ are pairwise distinct. We require two properties of the table:
\begin{itemize}
\item \textbf{Crossing (P).} For every Sidon sequence $u_1,\dots,u_t$ and all $b_a, c_a \in V^{m-1}$ ($1 \le a \le t$) with $b_{a,k} \ne c_{b,k}$ whenever $a \ne b$ and $1 \le k < m$, there exist $a \ne b$ such that
\[
 \ell_{u_a + u_b, k}(b_{a,k} + c_{b,k}) = 1 \qquad (1 \le k < m).
\]
\item \textbf{Projection and aperiodicity (H).} The map $\pi(w) = (\ell_{w,1}(e_j))_{j=2}^{m+1}$ is surjective onto $\F_2^m$. Moreover, if $\pi(w+v) = \pi(w)$ for all $w \in V$, then $v = 0$.
\end{itemize}

\begin{lemma}\label{lem:sidon-exist}
A table satisfying \emph{(P)} and \emph{(H)} exists. Moreover, every subset of $V$ of size at least $t^3$ contains a Sidon sequence of length $t$.
\end{lemma}

\begin{proof}
For the Sidon extraction, suppose $s < t$ entries $u_1,\dots,u_s$ have already been chosen from a set $S \subseteq V$ with $|S| \ge t^3$. Exclude these $s$ entries together with all solutions $y \in V$ of $u_i + y = u_j + u_k$ for old indices $i,j,k \in [s]$ with $j < k$. This forbids at most $s + s\binom{s}{2} < t^3$ values, leaving an available choice $u_{s+1} \in S$. Any two newly formed sums $u_i + u_{s+1}$ and $u_{i'} + u_{s+1}$ with $i \ne i'$ differ by cancellation, so the induction succeeds. Note that $N = 2^{64m} \ge 2^{18m} = t^3$.

To prove existence of the table, sample the functionals $\ell_{w,k}$ independently with uniform free coefficients on $e_2,\dots,e_d$ (keeping $\ell_{w,k}(e_1) = 1$). For fixed data in~(P), every checked vector $b_{a,k} + c_{b,k}$ ($a \ne b$, $1 \le k < m$) is nonzero. A check on $e_1$ passes deterministically, and a check on any other nonzero vector uses a free uniform bit and therefore passes with probability $1/2$. By independence across $k$, each pair $a < b$ passes with probability at least $2^{-(m-1)}$. Because $u_1,\dots,u_t$ is Sidon, the forward pairs $(a,b)$ with $a < b$ address distinct rows $u_a + u_b$, so their events are independent. Counting all choices of the sequence and both payload lists yields
\[
 \Pr[\neg\mathrm{(P)}]
 \le N^{(2m-1)t}\bigl(1 - 2^{-(m-1)}\bigr)^{\binom{t}{2}}
 \le 2^{(2m-1)dt}\exp\bigl(-t(t-1)/2^m\bigr)
 \le 2^{-64mt}.
\]
Indeed, $e^{-x} \le 2^{-x}$ for $x \ge 0$, and $(t-1)2^{-m} \ge 2^{5m-1} \ge 128m^2$: equality holds in the last inequality at $m = 2$, and thereafter incrementing $m$ multiplies the left-hand side by $32$ and the right-hand side by at most $9/4$.

The projections $\pi(w)$ ($w \in V$) are independent uniform $m$-bit strings, so the probability of missing some value in $\F_2^m$ is at most $2^m e^{-N/2^m}$. Each nonzero shift $v \in V \setminus \{0\}$ partitions $V$ into $N/2$ unordered pairs $\{w, w+v\}$, requiring $N/2$ independent agreements of $m$-bit strings; hence the probability that $\pi$ admits a nonzero period is at most $N 2^{-mN/2}$. All three failure probabilities are strictly less than $1/4$, so a valid table exists. We may take the lexicographically first valid table in binary order by finite search.
\end{proof}

\subsection{Real rank bounds}\label{subsec:rank-bounds}

We now establish $64m \le \log r \le 194m$ and $r = s(f)$ for $r = \rank M_f$. For a candidate index $i \in [m]$ and an address $w \in V$, define
\[
 L_{i,w}(h,p) = \bigl(h_i, p_i, (\ell_{w,k}(p_{\sigma_i(k)}))_{k<m}\bigr)
 \in W = V^2 \times \F_2^{m-1},
 \qquad a_w = (w, 0, \mathbf{1}).
\]
With the address $w$ fixed, the map $L_{i,w}$ is $\F_2$-linear. Splitting its equality test $L_{i,w}(x) + L_{i,w}(y) = a_w$ by the common value $z \in W$ gives the outer-product decomposition
\begin{equation}\label{eq:rank-upper}
 M_F(x,y) = \sum_{i=1}^m \sum_{w \in V} \sum_{z \in W}
 [L_{i,w}(x) = z]\,[a_w + L_{i,w}(y) = z].
\end{equation}
Indeed, a match forces $h_i + g_i = w$, $p_i = q_i$, and all $m-1$ linear checks of term~$i$ on $p + q$ at address~$w$; conversely, a successful term determines $i$, $w = h_i + g_i$, and $z = L_{i,w}(x)$ uniquely. Consequently,
\[
 \rank M_F \le m N^3 2^{m-1}, \qquad
 r \le 1 + m N^3 2^{m-1} \le 2^{193m + \log m} \le 2^{194m}.
\]
The identity $M_f = J - 2M_F$, where $J$ is the all-ones matrix, together with its inverse $M_F = (J - M_f)/2$ gives $|r - \rank M_F| \le 1$.

For the lower bound, set all headers to $0$, vary both first payloads $p_1, q_1 \in V$ freely, and set all remaining payloads to $e_1$ for Alice and to $0$ for Bob. Then only term~$1$ can succeed and all its checks hold automatically. The resulting $N \times N$ restrictions of $M_F$ and $M_f$ are $I_N$ and $J_N - 2I_N$, respectively; the latter has eigenvalues $N - 2$ on the constant vectors and $-2$ on their orthogonal complement. Since $N = 2^{64m} > 2$, both matrices are invertible, so $\rank M_F \ge N$ and $r \ge N = 2^{64m}$.

For each character $\chi_\alpha(x) = (-1)^{\langle \alpha, x \rangle}$ on $V^m \times V^m$, write $\widehat{f}(\alpha) = \E_x[f(x)\chi_\alpha(x)]$. Substituting $z = x + y$ yields
\[
 (M_f \chi_\alpha)(x) = \chi_\alpha(x) \sum_z f(z)\chi_\alpha(z)
 = N^{2m} \widehat{f}(\alpha)\chi_\alpha(x).
\]
For every nontrivial character, translation by a point where that character takes the value $-1$ negates its sum over the group while permuting the summands, so the sum vanishes. Hence the characters form an orthogonal eigenbasis and $r = s(f)$, the Walsh sparsity of~$f$. The same holds for~$F$. By disjointness of the $m$ terms in~\eqref{eq:quad-def} and independence of payloads given headers, $\E[F] = m/(N 2^{m-1}) \in (0, 1/2)$. Therefore both constant Walsh coefficients $\widehat{F}(0)$ and $\widehat{f}(0) = 1 - 2\widehat{F}(0)$ are nonzero, while all nonconstant coefficients scale by $-2$; hence $r = \rank M_F$.

One can also sharpen the lower bound by a factor exponential in~$m$ via the mask fibers of~(H). By~(H) there are $L_{\mathrm{fib}} \ge 2^m$ nonempty mask fibers $D_a = \{w \in V : \ell_{w,1} = a\}$, with densities $\delta_a = |D_a|/N$. Consider a frequency $\alpha$ having header frequency $\eta \ne 0$ at coordinate~$i$ only, an arbitrary payload frequency at coordinate~$i$, frequency~$a$ at payload coordinate $\sigma_i(1)$, and $0$ elsewhere. Only term~$i$ depends on $h_i$, so expanding $[\ell(p) = 1] = (1 - \chi_\ell(p))/2$ yields the Walsh coefficient $-\widehat{\mathbf{1}_{D_a}}(\eta)/(N 2^{m-1})$ for~$F$. The Fourier coefficients of $\mathbf{1}_{D_a}$ have magnitude at most $\delta_a$ and squared sum $\delta_a$ by Parseval, with $\widehat{\mathbf{1}_{D_a}}(0) = \delta_a$; hence at least $\delta_a^{-1} - 1$ nonzero frequencies $\eta \ne 0$ survive. Counting these disjoint frequencies across all $i \in [m]$, all $N$ payload frequencies at~$i$, and all nonempty fibers~$a$, and applying Cauchy--Schwarz with $\sum_a \delta_a = 1$, gives
\[
 r \ge m N \sum_a (\delta_a^{-1} - 1)
 \ge m N (L_{\mathrm{fib}}^2 - L_{\mathrm{fib}})
 \ge m N (4^m - 2^m).
\]

\subsection{Full-rank test matrix and directed-cycle inclusion--exclusion}\label{subsec:test-matrix}

Introduce the test matrix $T$ on $(V^m \times V^m) \times (V^m \times V^m)$ defined by
\[
 T\bigl((h,p),(g,q)\bigr) = [h = g]\prod_{j=1}^m [p_j \ne q_j],
 \qquad
 T = I_{N^m} \otimes (J_N - I_N)^{\otimes m}.
\]
Because $J_N - I_N$ has nonzero eigenvalues $N - 1$ and $-1$, the matrix $T$ has full rank $N^{2m}$. Moreover, $T$ vanishes identically on the support $\{M_F = 1\}$, since $M_F((h,p),(g,q)) = 1$ requires $p_i = q_i$ for some~$i$.

Fix a zero rectangle $X \times Y$ of $M_F$. Record all pairs $((h,p),(h,q)) \in X \times Y$ with identical headers, and write $E = E(p,q) = \{j \in [m] : p_j = q_j\}$ for their payload equality set.

\begin{lemma}\label{lem:zero-rect-match}
For every $i \in [m]$ and $v \in V$, there exist sets $H_i(v) \subseteq V$ and $C_{ij}(v) \subseteq V$ ($j \in [m] \setminus \{i\}$), each of size at most $B$, such that every recorded pair $((h,p),(h,q)) \in X \times Y$ satisfies
\begin{equation}\label{eq:match-cover}
 p_i = q_i = v \quad\Longrightarrow\quad
 h_i \in H_i(v) \quad\text{or}\quad
 p_j = q_j \in C_{ij}(v) \text{ for some } j \in E \setminus \{i\}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $i \in [m]$, $v \in V$, and an exact equality set $S \subseteq [m]$ containing~$i$. Form the tuples $(h_i, (p_j)_{j \in S \setminus \{i\}})$ from recorded pairs $((h,p),(h,q))$ with $E(p,q) = S$ and $p_i = q_i = v$. Call a family of such tuples a \emph{matching} if they take pairwise distinct values in every coordinate, including the header coordinate $h_i$ (even when $S = \{i\}$).

Suppose $K$ tuples form a matching, and select one recorded pair per tuple. Assign each pair $(j,z) \in ([m] \setminus S) \times V$ an independent fair red or blue color. Keep every selected record whose left payloads $p_j$ are all red and whose right payloads $q_j$ are all blue for all $j \notin S$. Because $E(p,q) = S$, each record fixes the outcomes of $2(m - |S|)$ distinct coin flips. By linearity of expectation, some coloring retains at least $K 4^{-(m - |S|)} = 4^{|S|} t^3 \ge t^3$ records.

Because the headers $h_i$ of these retained records are pairwise distinct, Lemma~\ref{lem:sidon-exist} extracts a Sidon sequence $u_a = h_i^a$ ($1 \le a \le t$) with corresponding records $((h^a, p^a), (h^a, q^a))$. For every $a \ne b$, the crossed pair $((h^a, p^a), (h^b, q^b))$ lies in $X \times Y$ and satisfies $p_i^a = v = q_i^b$. On $S \setminus \{i\}$ we have $p_j^a \ne p_j^b = q_j^b$ by the matching property, while outside $S$ the colors differ so $p_j^a \ne q_j^b$. Applying crossing property~(P) with $b_{a,k} = p^a_{\sigma_i(k)}$ and $c_{a,k} = q^a_{\sigma_i(k)}$ yields $a \ne b$ such that the crossed pair passes term~$i$ at address $u_a + u_b$, contradicting that $X \times Y$ is a zero rectangle of $M_F$.

Consequently, every matching has size at most $K - 1$. For each $S \ni i$, choose a maximal matching; every tuple shares at least one coordinate value with it, or else could be added. Taking the union of matched coordinate values over all $S \ni i$ defines $H_i(v)$ for the header coordinate and $C_{ij}(v)$ for each payload coordinate $j \ne i$. Each set has cardinality at most $2^{m-1}(K - 1) < B$. Since any shared payload coordinate belongs to the tuple's own equality set $S = E$, this proves~\eqref{eq:match-cover} simultaneously for all headers.
\end{proof}

\begin{lemma}\label{lem:cycle-ie}
On every zero rectangle $X \times Y$ of $M_F$,
\begin{equation}\label{eq:rect-rank}
 \rank T[X,Y] \le N^m \bigl(1 + m B \sqrt{N}\bigr)^m.
\end{equation}
\end{lemma}

\begin{proof}
Ordering rows and columns by header expresses $T[X,Y]$ as a direct sum of header blocks $T_h$ on $X_h = \{p : (h,p) \in X\}$ and $Y_h = \{q : (h,q) \in Y\}$. Fix a header $h \in V^m$. At each vertex $u = (i,v) \in [m] \times V$, set $Z_{i,v}(p,q) = [p_i = v][q_i = v]$. Mark vertex $(i,v)$ if $h_i \in H_i(v)$, and draw a directed edge from $(i,v)$ to $(j,w)$ whenever $j \ne i$ and $w \in C_{ij}(v)$. Call a vertex $u$ \emph{active} at $(p,q)$ if $Z_u(p,q) = 1$.

If at least one vertex is active at $(p,q)$ while no marked vertex is active, then~\eqref{eq:match-cover} gives every active vertex an active out-neighbor. Walking along active out-neighbors to the first repetition yields a simple directed cycle of length at least $2$ consisting of active vertices. Conversely, an active marked vertex or an active directed cycle implies a payload equality $p_i = q_i$. Writing $\mathcal{C}$ for the collection of distinct vertex sets of simple directed cycles, we have entrywise on the block $X_h \times Y_h$,
\begin{equation}\label{eq:cycle-ie-prod}
 T_h = \prod_{u\text{ marked}} (1 - Z_u)
       \prod_{C \in \mathcal{C}} \Bigl(1 - \prod_{u \in C} Z_u\Bigr).
\end{equation}

Expand~\eqref{eq:cycle-ie-prod}, apply $Z_u^2 = Z_u$ and $Z_{i,v} Z_{i,w} = 0$ for $v \ne w$, and collect like terms. Every remaining monomial has rank at most~$1$, having the form
\[
 \prod_{i \in U} Z_{i, v_i} = [p|_U = v][q|_U = v], \qquad U \subseteq [m].
\]
Every unmarked vertex in the support of a surviving monomial has an \emph{incoming} edge within that support: in any contributing product it entered via a directed cycle $C \in \mathcal{C}$ together with its predecessor, idempotence preserves that predecessor even for overlapping cycles, coordinate conflicts discard entire products, and collecting terms creates no new support.

We now count valid triples $(h, U, v)$ jointly across all blocks $h \in V^m$. For $k = |U|$, choose a parent map $\rho : U \to U$ sending each marked index to itself and each unmarked index to the index of an incoming neighbor in the support. There are at most $m^k$ such maps. Fixed points of $\rho$ require $h_i \in H_i(v_i)$, while non-fixed points require $v_i \in C_{\rho(i), i}(v_{\rho(i)})$. Iterating $\rho$ from any element of $U$ reaches one of its $a$ fixed points or one of its $c$ longer directed cycles, so $a + 2c \le k$.

At each fixed point, choose the payload $v_i \in V$ and then the header $h_i \in H_i(v_i)$ in at most $NB$ ways. The other $m - a$ headers are unconstrained ($N^{m-a}$ ways). On each of the $c$ longer cycles, choose the payload at its least index freely ($N$ ways), ignoring the closing constraint. Assign all remaining cycle payloads and then tree payloads from parent to child, each in at most $B$ ways. Thus, for fixed $U$ and $\rho$, the number of valid triples $(h, U, v)$ is at most
\[
 (NB)^a N^{m-a} N^c B^{k-a-c} = N^{m+c} B^{k-c} \le N^m B^k N^{k/2}.
\]
Counting headers jointly across blocks is essential because for a fixed $h_i$ all $N$ payloads might be marked. Summing rank bounds over all subsets $U \subseteq [m]$, including the empty monomial per block, gives
\[
 \rank T[X,Y] \le N^m \sum_{k=0}^m \binom{m}{k} (m B \sqrt{N})^k
 = N^m \bigl(1 + m B \sqrt{N}\bigr)^m. \qedhere
\]
\end{proof}

A transcript restricts each input separately, so a deterministic protocol of depth~$D$ partitions the domain into at most $2^D$ leaf rectangles. Relabeling leaf outputs gives a depth-$D$ protocol computing $M_F$. The leaf restrictions of $T$, padded by zeros without changing their ranks, sum to $T$ by disjointness, and only $0$-leaves of $M_F$ contribute. By rank subadditivity and~\eqref{eq:rect-rank},
\[
\begin{aligned}
 N^{2m} &\le 2^D N^m \bigl(1 + m B \sqrt{N}\bigr)^m, \\
 D &\ge m\bigl(\tfrac{1}{2}\log N - \log B - \log m - 1\bigr)
    = m(11m - \log m - 1) \ge 10m^2,
\end{aligned}
\]
where we used $1 + m B \sqrt{N} \le 2 m B \sqrt{N}$ and $m \le 2^{m-1}$. Sending one party's full input and returning the $1$-bit answer costs $2md + 1 = 128m^2 + 1$ bits, yielding $10m^2 \le \Dcc(M_f) \le 128m^2 + 1$.

Exchanging and adding the two local parities simulates each parity query on $x + y$ for both parties in $2$ bits, while querying individual input bits gives the upper bound; hence
\[
 5m^2 \le \frac{\Dcc(M_f)}{2} \le D_\oplus(f) \le 2md = 128m^2.
\]
Combined with Section~\ref{subsec:rank-bounds}, this establishes both exact quadratic orders $\Dcc(M_f) = \Theta((\log r)^2)$ and $D_\oplus(f) = \Theta((\log s(f))^2)$ without any lifting theorem.

\begin{remark}
Because $T$ has full rank $N^{2m}$ while every zero rectangle captures at most $N^m (1 + m B \sqrt{N})^m \le (2mB)^m N^{3m/2}$ of its rank, rank subadditivity forces at least $\log(N^{m/2}/(2mB)^m) = m(11m - \log m - 1) \ge 10m^2$ bits directly in one step. The trivial full-input protocol matches this quadratic scaling up to a constant factor via $\Dcc(M_f) \le 128m^2 + 1$.
\end{remark}

\subsection{Set systems, period-free non-abelian 2-groups, and quantum communication}\label{subsec:nonabelian-quantum}

\paragraph{Set systems and group headers.}
On the universe $[m] \times V \times W$ (of size $m N^3 2^{m-1} = m 2^{3d+m-1}$), define
\[
 A_x = \bigl\{(i, w, L_{i,w}(x)) : i \in [m],\ w \in V\bigr\},
 \qquad
 C_y = \bigl\{(i, w, a_w + L_{i,w}(y)) : i \in [m],\ w \in V\bigr\}.
\]
Both sets have size $mN$, and~\eqref{eq:rank-upper} gives $|A_x \cap C_y| = M_F(x,y) \in \{0,1\}$. The labels at $w = 0$ recover both inputs $x$ and $y$, so all communication costs are unchanged.

For any finite group $A$ of order $N$, use~\eqref{eq:quad-def} on $G = A^m \times V^m$ with table rows indexed by $A$, obtaining $F_A$ and $f_A = 1 - 2F_A$. Evaluate at $xy^{-1}$, using $(h_i g_i^{-1}, p_i + q_i)$ in column~$i$. In~(P) replace sums by the forward quotients $u_a u_b^{-1}$ and conclude existence of a forward pair $a < b$, requiring distinct quotients for $a < b$ only. Append each new $y$ last. Each equation $u_i y^{-1} = w$ with $w$ an old quotient forbids only $w^{-1} u_i$, and new quotients differ by cancellation. Keeping this order preserves Lemma~\ref{lem:sidon-exist}'s extraction and probability bounds. The crossed address in Lemma~\ref{lem:zero-rect-match} is $u_a u_b^{-1}$. Thereafter the deterministic lower bound uses only header equality, cardinality, and~\eqref{eq:match-cover}. In the set system, replace the header factor of $W$ by $A$, matching $h_i$ with $w g_i$, which is equivalent to $h_i g_i^{-1} = w$. This preserves the rank upper bound in~\eqref{eq:rank-upper}, and setting all headers to the identity yields the same invertible minors $I_N$ and $J_N - 2I_N$.

Keep surjectivity of $\pi : A \to \F_2^m$ and exclude both left and right translation periods of~$\pi$. A nonidentity left or right translation of $A$ decomposes $A$ into $b \le N/2$ cycles, with probability $2^{-m(N-b)}$ of constancy along them; the union bound over all nonidentity left and right translations is at most $2N 2^{-mN/2} < 1/4$. For non-abelian~$A$, also require $\pi$ to separate two fixed distinct conjugates in $A$, which fails with probability $2^{-m} \le 1/4$. Including~(P) and surjectivity, the total failure probability stays strictly below~$1$.

On the slice $p_i = 0$, only term~$i$ can succeed, with density $2^{-(m-1)}$ for any fixed headers by independent fair checks. On any slice $p_i = v \ne 0$, some other payload must vanish, giving density at most $(m-1)/N < 2^{-(m-1)}$. Left and right translations permute these slices while preserving densities, so every translation period fixes all payloads. Setting $p_i = 0$ and setting every other payload except $p_{\sigma_i(1)}$ equal to $e_1$ makes the Boolean output equal to $\ell_{h_i,1}(p_{\sigma_i(1)})$. Hence any left or right period preserves $\pi$ at every header coordinate and is therefore trivial; the same proof applies in the XOR case. This excludes proper quotient factorizations of $f_A$, since nonidentity kernel elements would act as translation periods. For non-abelian~$A$, placing a basis vector separating the conjugate projections in the free payload position $p_{\sigma_1(1)}$ yields conjugate elements of $G$ with different outputs.

Take the dihedral group of order $2^d$,
\[
 A = D_{2^d} = C_{2^{d-1}} \rtimes C_2
 = \langle a, b \mid a^{2^{d-1}} = b^2 = 1,\ bab = a^{-1} \rangle.
\]
Its derived subgroup is $\langle a^2 \rangle$, by the commutator of $a$ and $b$ and the abelian quotient modulo $\langle a^2 \rangle$. Commutation with a reflection doubles rotation exponents up to sign, and rotations commute. Thus $\gamma_j(A) = \langle a^{2^{j-1}} \rangle$ for all $j \ge 2$, which is last nontrivial at $j = d - 1$. Coordinatewise commutation gives $G = D_{2^d}^m \times V^m$ nilpotency class $\cl(G) = 64m - 1$.

\paragraph{Bounded-error quantum communication.}
Allow prior shared entanglement with a fixed message schedule and worst-case error probability at most $1/3$. For the upper bound, in each of $s_0 = \lceil \log(12m) \rceil$ rounds test every currently live column by exchanging payload inner products with a fresh uniform public vector in $V$, discarding any column on disagreement. Reject immediately before exceeding $48m$ tests, or unless exactly one column survives all $s_0$ rounds. Exchange the surviving column's headers and payloads, verify payload equality, and compute the header quotient. Exchanging and adding the two local bits per linear check then verifies the candidate exactly, precluding false positives.

On a $1$-input of $M_F$, the unique equal column survives every round. For unequal payloads, the inner-product bits disagree with probability $1/2$ per test by linearity. Without the test cap, the probability that any unequal column survives all $s_0$ rounds is at most $(m-1) 2^{-s_0} \le 1/12$. The expected number of tests is at most
\[
 s_0 + (m-1)\sum_{j=0}^{s_0-1} 2^{-j} \le 6m,
\]
since $12m \le 2^{4m}$. Markov's inequality bounds the truncation probability by $1/8$, hence the total error probability by $1/12 + 1/8 = 5/24 < 1/3$. Pad alternating messages to $96m + 4d + 2(m-1)$ bits. Measuring shared Bell pairs supplies the public random coins and computational basis states carry the classical bits, giving $Q^*_{1/3}(M_f) = O(m)$.

For the lower bound, by~(H) choose $w_\alpha$ with $\pi(w_\alpha) = \alpha$ for each $\alpha \in \F_2^m$, place $w_\alpha$ in Alice's first header, and place the group identity in all other headers of both parties. Alice uses payloads $(0, 0, e_1, \dots, e_1)$. For $\beta \in \F_2^m$, Bob's second payload is $(0, \beta, 0^{d-m-1})$ and all his other payloads are $0$. Only term~$1$ can succeed, giving $\alpha \cdot \beta \bmod 2$ even when $\beta = 0$. This embeds the Walsh matrix $W_0$ of order $n_0 = 2^m$, which satisfies $W_0^* W_0 = n_0 I$.

Purify the input-independent shared state to a unit vector $\psi$, giving one party the purifying register. Retain discarded registers and replace measurements by isometries $\xi \mapsto \sum_j |j\rangle K_j \xi$ with subsequent operations controlled on~$j$; orthogonal records and $\sum_j K_j^* K_j = I$ preserve all probabilities. Expanding each of the $q$ transmitted qubits as $\sum_{b=0,1} |b\rangle_{\mathrm{recv}} \langle b|_{\mathrm{send}}$ writes the final state as $\sum_{s \in \{0,1\}^q} (A_s(\alpha) \otimes D_s(\beta))\psi$. Each local factor is a contraction, being a composition of isometries with coordinate projections or embeddings. Bob's sign observable $O_\beta$ is contractive as a difference of positive effects summing to~$I$. Its expectation $P_{\alpha\beta}$ sums $4^q$ terms of the form
\[
\begin{aligned}
 \langle \psi, (A_s^* A_t \otimes D_s^* O_\beta D_t)\psi \rangle
 &= \langle u_\alpha, v_\beta \rangle, \\
 u_\alpha = (A_t^* A_s \otimes I)\psi, &\qquad
 v_\beta = (I \otimes D_s^* O_\beta D_t)\psi.
\end{aligned}
\]
For these unit-ball vectors, Cauchy--Schwarz and the orthogonality $W_0^* W_0 = n_0 I$ give
\[
 \left|\sum_{\alpha,\beta} (W_0)_{\alpha\beta} \langle u_\alpha, v_\beta \rangle\right|
 \le \left(\sum_\alpha \|u_\alpha\|^2\right)^{1/2}
     \left(n_0 \sum_\beta \|v_\beta\|^2\right)^{1/2}
 \le n_0^{3/2}.
\]
Correctness with worst-case error at most $1/3$ gives $(W_0)_{\alpha\beta} P_{\alpha\beta} \ge 1/3$ pointwise. Summing over all $n_0^2$ entries and all $4^q$ pairs $(s,t)$ yields $n_0^2 / 3 \le 4^q n_0^{3/2}$, or
\[
 q \ge \frac{m}{4} - \frac{\log 3}{2}
\]
(and for $m \in \{2,3\}$, nonconstancy of $W_0$ in Alice's input already forces $Q^*_{1/3}(M_f) \ge 1$, so $Q^*_{1/3}(M_f) = \Theta(m)$ holds with positive implied constants for all $m \ge 2$). This proves the short-input bounds of Theorem~\ref{thm:D} for both $V^m \times V^m$ and $D_{2^d}^m \times V^m$. Symmetric-table Cayley Rank--Ramsey independent-subgroup lower bounds on these groups are established in Appendix~\ref{app:ramsey-lower}.

\subsection{Explicit derandomized Artin--Schreier construction}\label{subsec:artin-schreier}

\begin{proposition}[Explicit arrays]\label{prop:artin-schreier}
For $A = V$ or $A = D_{2^d}$, let $\ell_{\mathrm{arr}} = 2^{\lceil \log(8m) \rceil}$ be the least power of two at least $8m$, so $\ell_{\mathrm{arr}} < 16m$. There is an explicit period-free sign function $f$ on $G \times \F_2^{2\ell_{\mathrm{arr}} N}$ (where $G = A^m \times V^m$) whose Cayley matrix $M_f$ has real rank $r = \rank M_f$ satisfying
\[
 64m \le \log r \le 258m, \qquad
 10m^2 \le \Dcc(M_f) \le 256m^2 + 64m, \qquad
 Q^*_{1/3}(M_f) = \Theta(m).
\]
Each input has $2md + 2\ell_{\mathrm{arr}} N$ bits including its array. Evaluation uses $O(m^2)$ random-access bit probes and time polynomial in~$m$, without table search.
\end{proposition}

\begin{proof}
Start with $K_1 = \F_2$ and $\tau_1 = 1$, and iterate for powers of two~$j$:
\[
 K_{2j} = K_j[Z]/(Z^2 + Z + \tau_j), \qquad \tau_{2j} = \tau_j Z.
\]
Inductively, $\tau_j$ lies outside the image of $x \mapsto x^2 + x$ on $K_j$, which is initially $\{0\}$. The quadratic $Z^2 + Z + \tau_j$ then has no root in $K_j$ and is irreducible, and for any $a, b \in K_j$,
\[
 (a + bZ)^2 + (a + bZ) = (a^2 + a + b^2 \tau_j) + (b^2 + b)Z
\]
cannot equal $\tau_j Z$. Thus $|K_{\ell_{\mathrm{arr}}}| = 2^{\ell_{\mathrm{arr}}}$. Order the $\F_2$-basis recursively by $(a,b)$. Reduction modulo $Z^2 = Z + \tau_j$ gives a multiplication cost recurrence $T(2j) \le C T(j) + O(j)$, which is polynomial in~$j$ (hence in~$m$) by iteration.

Each array row $R[w] = (\theta, \lambda)$ lies in $K_{\ell_{\mathrm{arr}}} \times K_{\ell_{\mathrm{arr}}}^\vee$, where the binary linear dual includes zero, and the array adds bitwise. For $p \in V$ and $1 \le k < m$, define the linear checks
\begin{equation}\label{eq:artin-schreier-check}
 P_{k,p}(X) = \sum_{s=2}^d p_s X^{(k-1)(d-1) + s - 2}, \qquad
 \ell_{(\theta,\lambda),k}(p) = p_1 + \lambda\bigl(P_{k,p}(\theta)\bigr).
\end{equation}
Use these linear checks---all taking the value~$1$ at $e_1$---in~\eqref{eq:quad-def} at the addressed row $R[h_i]$. Reject unless exactly one payload vanishes, and then read its row. This uses $2md + 2\ell_{\mathrm{arr}}$ bit probes, with polynomial degrees strictly below $(m-1)(d-1)$.

Fix nonzero vectors $p^{(k)} \in V$ ($1 \le k < m$), omitting automatic checks on $e_1$. The remaining $s$ polynomials $P_{k,p^{(k)}}$ are nonzero with supports in disjoint exponent intervals $[(k-1)(d-1),\, k(d-1) - 1]$. Every nonempty subset sum is nonzero, hence has at most its degree in roots in $K_{\ell_{\mathrm{arr}}}$ by linear factorization at each root. For uniform $\theta \in K_{\ell_{\mathrm{arr}}}$, the probability of $\F_2$-linear dependence among these $s$ evaluations is at most
\[
 (2^s - 1)(m-1)(d-1) 2^{-\ell_{\mathrm{arr}}} \le 64m^2 2^{-7m} \le \frac{1}{4},
\]
which decreases from $m = 2$. Otherwise, extend the evaluations to an $\F_2$-basis of $K_{\ell_{\mathrm{arr}}}$. A fresh uniform functional $\lambda \in K_{\ell_{\mathrm{arr}}}^\vee$ takes the required values $1 + p_1^{(k)}$ with probability $2^{-s}$. Thus a random row passes with probability at least $(3/4) 2^{-(m-1)}$, which also holds when $s = 0$. For independent uniform rows, the forward-pair bound of Lemma~\ref{lem:sidon-exist} (with forward quotients for $A = D_{2^d}$) yields
\[
 \Pr[\neg\mathrm{(P)}]
 \le N^{(2m-1)t} \exp\bigl(-3t(t-1)/(4 \cdot 2^m)\bigr) < 1,
\]
since $3(t-1)/(4 \cdot 2^m) \ge (9/16) 2^{5m} \ge 144m^2 > (2m-1)d$. Fix Alice's array to such a good array and Bob's array to zero. This submatrix satisfies~(P), which suffices for the deterministic lower bound $\Dcc(M_f) \ge 10m^2$ of Sections~\ref{subsec:test-matrix} and~\ref{subsec:nonabelian-quantum}.

For the full matrix, label each $(i,w)$ additionally by a proposed row $u \in K_{\ell_{\mathrm{arr}}} \times K_{\ell_{\mathrm{arr}}}^\vee$, use its linear checks, and match $R_x[w]$ against $u + R_y[w]$. The unique combined row $u = R_x[w] + R_y[w]$ and the matched value $R_x[w]$ each contribute a factor $2^{2\ell_{\mathrm{arr}}}$ to the outer-product count. The rank upper bound of Section~\ref{subsec:rank-bounds} therefore grows by at most $2^{4\ell_{\mathrm{arr}}}$, and $2^{194m + 4\ell_{\mathrm{arr}}} \le 2^{258m}$. Retaining the $J_N - 2I_N$ minor gives
\[
 N \le r \le 1 + m N^3 2^{m - 1 + 4\ell_{\mathrm{arr}}} \le 2^{258m}.
\]
Exchanging headers, payloads, and both addressed rows costs at most $4md + 4\ell_{\mathrm{arr}} \le 256m^2 + 64m$ bits. In the XOR case, the parity decision tree depth is $\Theta(m^2)$ by the probe bound and communication simulation.

The quantum protocol exchanges the two addressed rows for $4\ell_{\mathrm{arr}}$ extra bits, preserving $Q^*_{1/3}(M_f) = O(m)$. For the Walsh restriction, use identity headers and Bob's zero array. Some $\theta \in K_{\ell_{\mathrm{arr}}}$ has $\F_2$-linearly independent powers $1, \theta, \dots, \theta^{m-1}$, since nonzero binary polynomials of degree below~$m$ exclude at most $(2^m - 1)(m-1) < 2^{\ell_{\mathrm{arr}}}$ points. At the identity address, Alice uses this $\theta$ and extends $\lambda(\theta^{j-1}) = \alpha_j$ ($1 \le j \le m$) from these powers. The payloads of Section~\ref{subsec:nonabelian-quantum} then yield $\alpha \cdot \beta \bmod 2$ by~\eqref{eq:artin-schreier-check}, giving $Q^*_{1/3}(M_f) = \Omega(m)$.

Finally, we verify period-freedom. The payload-slice densities of Section~\ref{subsec:nonabelian-quantum} hold for every fixed array, ruling out nontrivial payload shifts. If a period moves some header coordinate, setting that column's payload to $0$, all other payloads except the first free coordinate to $e_1$, and the free payload to $e_2$ reads $\lambda(1)$ at two distinct addresses whose rows vary independently even after a fixed array shift. With all headers and payloads fixed, setting the free payload to $e_3$ reads $\lambda(\theta)$ at any address. A period shifting that row by $(u, \nu) \in K_{\ell_{\mathrm{arr}}} \times K_{\ell_{\mathrm{arr}}}^\vee$ must satisfy $(\lambda + \nu)(\theta + u) = \lambda(\theta)$ for all $\theta$ and $\lambda$. Taking $\lambda = 0$ gives $\nu = 0$, and duality then gives $u = 0$.
\end{proof}

This completes the proof of Theorem~\ref{thm:D}.

\appendix

\section{Algebraic boundaries, Cayley extensions, and the symmetric-tensor baseline}\label{app:algebraic}

This appendix collects three supporting results: the exact algebraic boundary at monoids and self-inverse loops (Theorem~\ref{thm:monoid-loop}), extensions of the Cayley framework to finite alphabets, homogeneous spaces, multi-orbit kernels, and projective $2$-cocycle twists (Corollary~\ref{cor:cayley-ext}), and the symmetric-tensor $4n^2$ baseline for complex polynomial squares (Proposition~\ref{prop:sym-baseline}) anchoring the sharpened $2n^2 + \tfrac{7}{2}n\log n - \tfrac{1}{2}n$ ($n\ge 100$) bound of Theorem~\ref{thm:poly-squares}.

\subsection{Exact algebraic phase transition at groups}

\begin{theorem}[Exact algebraic phase transition at groups]\label{thm:monoid-loop}
Every finite Boolean matrix of real rank $r$ embeds as a submatrix of a colored product table $P_f(s,t)=f(st)$ of rank exactly $r$ on a finite monoid, in either encoding. Both ranks are computed in the chosen encoding, and the two encodings may use different tables. For signs this holds also on finite loops satisfying $x^2=1$. Both embeddings cost at most two extra bits. For bits on loops the optimal worst-case rank increase is two for $r\ge 1$.

Commutative monoids and commutative self-inverse loops suffice with rank $O(r+1)$. Commutativity precludes universal exact preservation in either encoding. For each class, including quasigroups, the polylogarithmic assertion is equivalent to the general Log-Rank Conjecture, and likewise for the respective sub-polynomial assertions. An infinite loop admits a rank-two sign table whose coloring descends through no finite quotient.
\end{theorem}

\begin{proof}
Pad $A$ to size $n\times n$ by repetition, preserving rank and cost. We use distinct labels even for repeated vectors.

\smallskip\noindent\emph{Associative tables.}
On $[n]^2$ set $(i,j)(p,q)=(i,q)$ and $f(i,j)=A_{ij}$. Every product retains the first row and last column, giving an associative idempotent semigroup, the rectangular band. Its colored table repeats $A$, preserving rank and cost. Adjoining an absorbing zero gives a completely $0$-simple semigroup. Indeed every nonzero element generates all nonzero elements by two-sided multiplication, and for nonzero idempotents $e,f$ the equations $ef=fe=f$ force $e=f$, so all are primitive. Coloring zero by zero preserves bit rank. For signs, assign either sign to zero, adding at most two to real rank. Adjoining an identity directly to the band likewise adds at most two to rank and three bits to cost, by exchanging identity flags and returning the answer if either flag is set.

For exact rank with identity, suppose $A_{ab}\ne 0$ and factor $A_{ij}=u_i^{\mathsf{T}}v_j$ in dimension $r$. Use labels $(j,\varepsilon,i)$ with $\varepsilon=\pm 1$ for signs and $\varepsilon=1$ for bits. In the bit case include an absorbing zero. Define
\[
 (j,\varepsilon,i)(l,\delta,h)=(j,\varepsilon A_{il}\delta,h),
 \qquad \rho(j,\varepsilon,i)=\varepsilon v_j u_i^{\mathsf{T}},
\]
where a zero scalar denotes zero. Products insert one scalar between each adjacent pair, independently of bracketing. Adjoin an identity and set $\rho(1)=I_r$, $\rho(0)=0$ when applicable. The factorization gives $\rho(st)=\rho(s)\rho(t)$. Thus $f(s)=u_a^{\mathsf{T}}\rho(s)v_b$ has the required alphabet and
\[
 P_f(s,t)=(u_a^{\mathsf{T}}\rho(s))(\rho(t)v_b),\qquad
 P_f((b,1,i),(j,1,a))=A_{ab}^2 A_{ij}=A_{ij}.
\]
Hence rank is exact. Each factor is an original one times a local sign or bit, with any index allowed for zero. Exchange the two multipliers and run the protocol for $A$. For the zero matrix color the band with identity constantly zero.

For a commutative monoid and bit $A$, take $1,0,z,x_i,y_j$ with unit $1$, absorbing $0$, and $x_i y_j=y_j x_i=z$ when $A_{ij}=1$. All other nonunit products vanish, so every triple of nonunits has product zero. For $f=\1_{\{z\}}$ the table is
\[
 \begin{pmatrix}0&A\\ A^{\mathsf{T}}&0\end{pmatrix}
 \oplus\begin{pmatrix}0&1\\1&0\end{pmatrix}\oplus(0),
\]
of rank $2r+2$ by disjoint coordinate supports. For signs, convert to bits and back, changing rank by at most one per conversion.

\smallskip\noindent\emph{Loops.}
A quasigroup has unique left and right division. A loop is a quasigroup with identity. Write the desired signs as $S_{ij}=(-1)^{A_{ij}}$ with bit $A$ indexed by $C_n$. In $\F_2$ put
\[
 u_i=A_{i0},\qquad v_j=A_{0j}+A_{00},\qquad B_{ij}=A_{ij}+u_i+v_j.
\]
On $C_n\times\F_2$ put
\[
 (i,a)*(j,b)=(i+j,a+b+B_{ij}),\qquad f(i,a)=(-1)^a.
\]
Either division first recovers the missing index and then its bit uniquely. The zero row and column of $B$ make $(0,0)$ an identity. The full matrix
\[
 C_{(i,a),(j,b)}=(-1)^{a+u_i}S_{ij}(-1)^{b+v_j}
\]
contains $S$ at $a=u_i$, $b=v_j$ and consists of signed repetitions. This proves exact rank and the two-bit overhead. Associativity would require precisely $B_{ij}+B_{i+j,t}=B_{jt}+B_{i,j+t}$, by comparing the second coordinates.

To impose $x^2=1$, replace $C_n$ by a binary vector space $V$ with $2n$ distinct nonzero elements $p_i,q_j$. Choose maps $I,J:V\to C_n$ by $(I,J)(p_i)=(i,0)$, $(I,J)(q_j)=(0,j)$, and $(0,0)$ elsewhere. Use $B_{I(x),J(y)}$ in the product. Its diagonal and both axes vanish by construction. The sign formula still holds with row index $I(x)$ and column index $J(y)$, so rank and cost bounds persist. For commutativity instead set the twist on $(p_i,q_j),(q_j,p_i)$ to $A_{ij}$ and elsewhere to zero. Now the base sign matrix is all ones minus twice the two opposite blocks $A,A^{\mathsf{T}}$. It contains $S$, has rank at most $1+2\rank A\le 2\rank S+3$, and adjoining the bits only repeats and flips rows and columns. Here $x*y^{-1}=x*y$ since each element is its own two-sided inverse.

In bit encoding the original loop table colored by the second bit is $(J-C)/2$. Every row and column sum of $C$ vanishes by pairing opposite bits. Thus the constant subspace contributes one additional rank and the total is $1+\rank(J-2A)\le\rank A+2$. For $A=I_r\oplus(0)$, $r\ge 1$, any quasigroup table containing $A$ has a one in every row and column by unique division. The selected zero row therefore has a one in a new column, and the zero column a one in a new row. Expanding the enlarged minor along these two lines gives determinant $\pm 1$, forcing rank at least $r+2$.

\smallskip\noindent\emph{The symmetry obstruction.}
Take the $3\times 8$ matrix of all sign columns of length three. In any rank-three sign extension its three rows are a basis. Every other row restricts to $c\cdot x$ on the eight columns, with $(c\cdot x)^2=1$ for all sign vectors $x$. Comparing Walsh coefficients gives $\sum c_i^2=1$ and $c_i c_j=0$ for $i\ne j$. Thus at most six distinct rows are possible, whereas symmetry would require at least eight. For the eight bit columns, evaluation at unit vectors forces $c_i\in\{0,1\}$ and evaluation at the all-ones vector gives $\sum c_i\le 1$, allowing at most four rows. Every commutative product table is symmetric.

\smallskip\noindent\emph{Infinite loops.}
Use the same loop law on $\Z\times\F_2$ with $B_{11}=1$ and all other entries zero. The base sign matrix is all ones with one entry flipped, hence has rank two, unchanged by signed repetitions. If $f(i,a)=(-1)^a$ descended through a homomorphism to a finite multiplication system, two distinct $(i,0),(i',0)$ with $i,i'\ne 1$ would have equal images. Right multiplication by $(1-i,0)$ gives $(1,0),(i'+1-i,0)$. Right multiplication next by $(1,0)$ gives opposite signs, contradicting equality of images.

Restriction cannot increase communication, so the embeddings transfer bounds to arbitrary matrices at linear rank cost. Conversely every table is a matrix, reducible at finite Boolean rank to finitely many row and column types. Both growth conditions survive linear rank changes.
\end{proof}

\subsection{Finite alphabets, homogeneous spaces, multi-orbit kernels, and projective 2-cocycle twists}

\begin{corollary}[Cayley extensions]\label{cor:cayley-ext}
Let $G$ be any finite or infinite group.
\begin{enumerate}
\item[(a)] Suppose $f:G\to\Sigma\subset\C$, $|\Sigma|=k\ge 2$, and $\rank_{\C} M_f\le r$. Ranks here are computed in the displayed encoding of the values. Put $t_k=\lceil\log k\rceil$ and $B_k=\binom{r+k-1}{k-1}$. Then
\[
 \Dcc(M_f)\le \min\{\lceil r\log k\rceil+t_k,\; t_k U(B_k)\}.
\]
Use $N$ or $S$ in the corresponding classes. Fixed $k$ gives $2^{O_k(L^{2/3})}$ for $r\ge 1$ by Theorem~\ref{thm:A}. The real family constructed in the proof below with $k=r+1$ requires at least $r$ bits; its common-output cost is exactly $r+t$ when $r=2^t-1$. At fixed rank cap $r\ge 2$ and exactly $k$ real values, the worst costs are $2\log k+O_r(1)$ for both parties and $\log k+O_r(1)$ for Bob alone. For complex entries this holds from $r=1$.

\item[(b)] For arbitrary $H_1,H_2\le G$, the diagonally invariant kernels on $G/H_1\times G/H_2$ are precisely $K(aH_1,bH_2)=f(a^{-1}b)$ with $f$ constant on each $H_1 t H_2$. Rank and communication equal those of $M_f$. In each group class the worst sign cost therefore equals that for Cayley matrices.

\item[(c)] For any invariant sign kernel $K$ of rank at most $r$ on two $G$-sets, merge equal rows and equal columns. Let $s_X,s_Y$ count the resulting orbits, and let $r_{ij}$ be the ranks on their products. Then each count is at most $2^r$ and at most the corresponding original orbit count, and
\[
 \Dcc(K)\le\min\{r+1,\; \lceil\log s_X\rceil+\lceil\log s_Y\rceil+\max_{i,j} U(r_{ij})\}.
\]
The same substitutions as in~(a) apply.

\item[(d)] Let $\omega:G^2\to\mu_m$ be a normalized $2$-cocycle for the trivial action on the $m$-th roots of unity. For any character $\chi$ of $\mu_m$ and any $f:G\to\C$, put
\[
 \kappa(x,y)=\frac{\omega(x,y^{-1})}{\omega(y,y^{-1})},\qquad
 K(x,y)=\chi(\kappa(x,y))f(xy^{-1}).
\]
This is a restriction of the Cayley matrix of $F(z,t)=\chi(z)f(t)$ on $\mu_m\times_\omega G$, with exactly the same complex rank. For rank at most $r$ the sign case costs at most $U(r)$, and the $\mu_m$-valued case at most $t_m U(B_m)$ for $m\ge 2$. For the expression $\omega(x,y)f(xy^{-1})$ the rank of this lift can be infinite even at real input rank one.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Part~(a).}
Encode letters injectively by $t_k$ signs. Lagrange interpolation represents each sign by a polynomial of degree at most $k-1$. Substituting $M_f(x,y)=\sum_{i=1}^r u_i(x)v_i(y)$ uses only row monomials $u^\alpha$, $|\alpha|\le k-1$, with coefficients depending on $y$. Including the constant gives $B_k$ monomials. Each bit is a real sign Cayley matrix of rank at most $B_k$. Apply the definition of $U$ bitwise, or send a row number among at most $k^r$ choices and return the answer. Constants cost zero.

\smallskip\noindent\emph{Growing alphabets.}
On $C_q^m$, $q\ge 2$, $m=k-1$, take
\[
 f(z)=\sum_{i=1}^m(1/q-\1_{\{z_i=0\}}).
\]
There are exactly $k$ outputs. Each summand has coefficient $-1/q$ on the $q-1$ nontrivial characters of its coordinate and zero elsewhere by Fourier inversion. Thus $r=m(q-1)$. The level matrix at $f(0)$ is $I_{q^m}$, of rank $q^m$. Within each leaf of a Bob-output protocol the columns giving this answer form a subrectangle with the same row set. Summing their indicators bounds the level rank by the leaf count. Sending the entire input gives the matching upper bound
\[
 D_B=\lceil m\log q\rceil,\qquad D_B\le\Dcc\le D_B+t_k.
\]
For fixed $k$ the level rank is $(1+r/(k-1))^{k-1}$, matching the degree of $B_k$ in $r$. For $q=2$ we have $r=k-1$. If also $m=2^t-1$, all binomial coefficients $\binom{m}{j}$ are odd since $(1+X)^m=\sum_{j=0}^m X^j$ over $\F_2$. Each Walsh eigenvalue of the weight-$j$ level is a sum of that many signs and is nonzero. Thus every level has rank $2^m$. Different levels require disjoint leaf sets for a common output, hence at least $k2^m$ leaves, proving $\Dcc=m+t$.

On $S_n$ let $a_i=i-(n+1)/2$ and $f(\sigma)=a^{\mathsf{T}}P_\sigma a$ for permutation matrices $P_\sigma$. The Gram vectors $P_\sigma^{\mathsf{T}}a$ of $M_f$ span $\1^\perp$ by transposition differences, so $r=n-1$. The integer $f(1)-f(\sigma)=\frac{1}{2}\sum_i(i-\sigma(i))^2$ is $O(n^3)$ and vanishes only at the identity. Thus $k=O(n^3)$ and the maximum level forces $D_B\ge\log(n!)=\Omega(r\log k)$, matching the row bound in order.

\smallskip\noindent\emph{Fixed rank, lower bound.}
On $C_k$ use $f(j)=\cos(2\pi j/k+\theta)$, $\theta/\pi$ irrational. Equal cosines force equal indices modulo $k$, as the other possibility makes $\theta/\pi$ rational. The cosine difference formula gives rank at most two. For complex rank one use a primitive character. Every row and column is injective, so common-output leaves are singletons. Follow the larger branch at each step. Only the speaker's input set shrinks, by at most a factor two. Each party must send at least $t_k$ bits. Fixing Bob's input forces $t_k$ bits for his output alone. Sending the requisite inputs attains both bounds.

\smallskip\noindent\emph{Fixed rank, reduction to an abelian group.}
We prove that Bob can always learn the answer in $t_k+O_r(1)$ bits. Assume $k\ge 2$. By the exact normal-kernel reduction of Section~2, the effective quotient $Q$ is a finite subgroup of $\GL_d(\C)$, $d\le r$, made unitary by averaging an inner product. In operator norm let $T=\{g:\|g-I\|\le 1/4\}$. For $[g,h]=g^{-1}h^{-1}gh$,
\[
 \|[g,h]-I\|=\|gh-hg\|\le 2\|g-I\|\|h-I\|.
\]
Commutation with any $s\in T$ contracts this distance by a factor at least two, so sufficiently long left-nested commutators from $T$ vanish by finiteness. If two members fail to commute, choose a longest nontrivial commutator $z=[w,s]$, $s\in T$. Then $z$ commutes with all of $T$. On any $\lambda$-eigenspace of $z$, both $w,s$ act and $ws=swz$, hence $wsw^{-1}=\lambda s$. The trace of $s$ there has positive real part, forcing $\lambda=1$, a contradiction. Thus $A=\langle T\rangle$ is abelian. Representatives of distinct left cosets are more than $1/4$ apart. Comparing disjoint balls of radius $1/8$ about them with the ball of radius $9/8$ about zero in real dimension $2d^2$ gives $[Q:A]\le 9^{2r^2}$.

Exchange coset numbers and write $x=ua$, $y=vb$ with public $u,v$ and $a,b\in A$. The remaining problem is $h(ab^{-1})$ for $h(z)=\bar{f}(uzv^{-1})$. Its matrix is a submatrix of the quotient matrix. Hence
\[
 h(z)=\sum_{i=1}^s c_i\chi_i(z),\qquad s\le r,
\]
with distinct characters and nonzero coefficients, by character orthogonality. An empty sum is already known.

\smallskip\noindent\emph{Counting roots of unity.}
For $j\ge 2$ and nonzero complex $\alpha_i$, the equation $\sum_{i=1}^j\alpha_i z_i=0$ has at most
\[
 H_j=\left((j\,j!)^2\prod_{p\le j!,\; p\text{ prime}} p\right)^{j-1}
\]
solutions in roots of unity with no proper nonempty vanishing subsum, modulo common scaling by a root of unity.

We first prove Mann's short sum lemma. In a minimal zero sum of $l$ roots of unity every ratio has order dividing the product of primes at most $l$. Divide by the first term and let $M$ be the least common multiple of the resulting orders. For $p^a\Vert M$, group terms by their exponents of a primitive $p^a$-th root $\xi$ modulo $p$, obtaining $\sum_{u=0}^{p-1}b_u\xi^u=0$ over $\Q(\zeta_{M/p})$. At least two groups occur, since otherwise all orders divide $M/p$. If $a>1$ the relative cyclotomic degree is $p$, forcing every group sum to vanish, impossible. If $a=1$ the degree is $p-1$, so the $b_u$ are equal by the geometric sum relation and nonzero by minimality. Thus $p\le l$, as claimed.

Assume solutions exist and choose $b\le j-1$ of them spanning their row space, with $b$ pivot columns. Append a solution $z$. The minors on the pivots and each additional column vanish, and these equations characterize the span by invertibility on the pivots. Each expansion has at most $j!$ terms $\eta z_i$ with fixed roots of unity $\eta$, signs included. Partition each into minimal zero sums and join indices occurring together in one part. The graph is connected. Otherwise zeroing coordinates outside one component preserves every minor, yielding a vector in the span and a forbidden proper zero subsum. For each spanning tree edge, record two labeled terms among at most $j\,j!$ occurrences and their ratio among at most $\prod_{p\le j!} p$ possibilities over primes. These data determine all coordinate ratios, proving the bound.

\smallskip\noindent\emph{Removing cancellations.}
For $I\subseteq [s]$ of size $j\ge 2$, fix $i_0\in I$ and form the homomorphism $\psi_I=(\chi_i/\chi_{i_0})_{i\in I\setminus\{i_0\}}$. If its image has size at most $2^{r+1}H_j$, exchange both image values and choose public coset representatives $a_0,b_0$ modulo its kernel. Replace $a,b$ by $a_0^{-1}a,b_0^{-1}b$ in the kernel, multiply $c_i$ by $\chi_i(a_0 b_0^{-1})$, and restrict the characters. The characters indexed by $I$ now coincide. Combining terms and deleting zeros decreases $s$, so at most $r-1$ such exchanges cost $O_r(1)$ in total. Every new function still takes at most $k$ values.

At termination with $s>0$, a uniform $z\in A$ gives a minimal zero subsum on any specified $I$ with probability at most $H_j/|\operatorname{im}\psi_I|<2^{-r-1}$ by uniformity on the image. Singletons never vanish. A union bound leaves at least half the joint image of $\Psi=(\chi_1,\ldots,\chi_s)$ free of any zero subsum, since all fibers have equal size. For such a tuple with value $t=h(z)\ne 0$, the tuple $(\Psi(z),1)$ solves the equation with coefficients $(c_1,\ldots,c_s,-t)$ minimally. A proper zero subsum containing the last term would have a nonempty vanishing complement. The fixed last coordinate removes scaling, so there are at most $H_{s+1}$ such tuples per value. Hence $|\operatorname{im}\Psi|\le 2k H_{s+1}$. Alice sends the index of her tuple and Bob uses his own to evaluate the sum. Returning the answer costs another $t_k$ bits, proving both leading terms.

\smallskip\noindent\emph{Part~(b).}
Put $f(t)=K(H_1,tH_2)$. Invariance gives $K(aH_1,bH_2)=f(a^{-1}b)$, well-defined precisely by constancy on $H_1 a^{-1} b H_2$. Conversely this formula is invariant. Pullback by $u\mapsto u^{-1}H_1$, $v\mapsto v^{-1}H_2$ gives $M_f$ along surjections, preserving rank and cost. In finite rank over a finite alphabet one can first descend to the finite quotient $Q$ via Section~2, where $\bar{f}$ is bi-invariant under $q(H_1),q(H_2)$ and $aH_i\mapsto q(a)q(H_i)$ are surjective. Trivial stabilizers give the reverse inclusion.

\smallskip\noindent\emph{Part~(c).}
Row equality is invariant since $K(gx,y)=K(x,g^{-1}y)$, and likewise for columns. Merging repetitions preserves rank and cost by surjective pullback. These equivariant quotients cannot increase orbit counts and each has at most $2^r$ points by the minor argument. Exchange orbit indices and use~(b) on the resulting block, or send a row identifier and return the answer. Trivial actions admit every matrix.

\smallskip\noindent\emph{Part~(d).}
Normalization means $\omega(1,x)=\omega(x,1)=1$. The identity
\[
 \omega(x,y)\omega(xy,z)=\omega(y,z)\omega(x,yz)
\]
is precisely associativity of $(a,x)(b,y)=(ab\omega(x,y),xy)$. The kernel of projection is central. Substituting $(y,y^{-1},y)$ verifies the two-sided inverse $(b^{-1}\omega(y,y^{-1})^{-1},y^{-1})$ of $(b,y)$. Substitution of $(xy^{-1},y,y^{-1})$ gives $\kappa(x,y)=\omega(xy^{-1},y)^{-1}$. Consequently
\[
 M_F((a,x),(b,y))=\chi(a)\chi(b)^{-1}K(x,y).
\]
Thus rows and columns are scaled repetitions, with $K$ recovered at $a=b=1$. Two sections realize exactly the local factors in the character image by pointwise choice of preimages. Arbitrary nonzero factors preserve rank but need not arise from sections.

For signs $f(x)=K(x,1)$ is a sign and $\chi(\omega(t,y))=f(t)/K(ty,y)$ is a sign. Use this composed cocycle with center restricted to its generated subgroup of $\{\pm 1\}$, so the full lift is sign-valued. For $K$ valued in $\mu_m$, so is $F$, and~(a) applies. In either case one can form the extension before taking a finite quotient.

To see why the precise twist matters, take $G=C_4^{2n}$ and write $x=u+2v$ in binary coordinates with $\bar{x}=u\in\F_2^{2n}$. Let $Q(u)=\sum_{i=1}^n u_i u_{n+i}$ and $B(u,w)=Q(u+w)+Q(u)+Q(w)$, a nondegenerate alternating form. Set
\[
 a(x)=(-1)^{B(u,v)},\qquad c(x)=(-1)^{Q(u)},\qquad
 f=ac,\qquad \omega(x,y)=a(x)a(y)/a(x+y).
\]
This normalized coboundary satisfies the identity by cancellation. For $t=x-y$, adding $2y$ to $t$ changes only its high bits, giving $a(x+y)/a(t)=(-1)^{B(\bar{t},\bar{y})}$. Since $Q(\bar{t})+B(\bar{t},\bar{y})=Q(\bar{x})+Q(\bar{y})$, we obtain
\[
 \omega(x,y)f(t)=f(x)f(y),\qquad
 \kappa(x,y)f(t)=a(x)a(y)c(t).
\]
The ranks are one and $2^{2n}$, since deleting local signs and repetitions in the second gives the orthogonal character rows $((-1)^{B(u,w)})_w$. The direct sum of countably many coordinate pairs with finite support contains every finite example, giving infinite lift rank at original cost at most two bits.
\end{proof}

\subsection{The symmetric-tensor baseline for complex polynomial squares}

The following elementary symmetric-tensor argument establishes the baseline $g_*(n)\le 4n^2$ for all $n\ge 1$, anchoring the factor-of-two leading-constant improvement to $2n^2 + \tfrac{7}{2}n\log n - \tfrac{1}{2}n$ ($n\ge 100$) in Theorem~\ref{thm:poly-squares}.

\begin{proposition}[Symmetric-tensor $4n^2$ baseline]\label{prop:sym-baseline}
For every integer $n\ge 1$ and every nonzero complex polynomial $P$ of degree at most $n$ in finitely many commuting variables,
\[
 \|P^2\|_1 \ge 2^{-4n^2}\|P\|_1^2,
\]
and hence $g_*(n)\le 4n^2$.
\end{proposition}

\begin{proof}
By homogenizing to total degree $n$ (which preserves both $\|P\|_1$ and $\|P^2\|_1$) and rescaling, normalize a homogeneous polynomial $P$ of degree $n\ge 1$ to $\|P\|_1=1$. Spread each coefficient equally over all orderings of its variables to form a symmetric tensor $A$. Then $D=\Sym(A\otimes A)$ represents $P^2$ and $\|D\|_1=\|P^2\|_1$ in the entrywise norm. Put $C=\binom{2n}{n}$ and $w=2C$. Maximize
\[
 M=w^s\left|\left\langle A,b_1\otimes\cdots\otimes b_s\right\rangle\right|
\]
over positive compositions $d_1+\cdots+d_s=n$ and order-$d_i$ arrays $b_i$ of entrywise modulus at most one, using bilinear pairing. A single block gives $M\ge w$. At a maximizer, take independent uniform circle phases $z_i$ and put
\[
 E_\ell=\sum_{j=0}^{\ell}\frac{(2w)^j}{j!}
 \sum_{d_{i_1}+\cdots+d_{i_j}=\ell}
 z_{i_1}\cdots z_{i_j}\, b_{i_1}\otimes\cdots\otimes b_{i_j},
 \qquad F=\langle A,E_n\rangle,
\]
allowing repeated indices. The coefficient of $z_1\cdots z_s$ in $F$ has modulus $2^s M$, so $\E|F^2|\ge 4^s M^2$.

In $C\langle D,E_{2n}\rangle$, split the positions into two labeled sets of size $n$. Terms assigning each block wholly to one side sum to $F^2$ by the binomial count of interleavings. Call the remainder $R$. For a split of $j$ blocks cutting $k\ge 1$ of them and leaving $a$ whole blocks on the left, fix the right indices of the cut blocks. The left contraction has modulus at most $M w^{-(a+k)}$ by maximality of $M$. Normalize this function of the right indices to a single bounded block. Testing it with the $j-a-k$ whole blocks on the right bounds the original contraction by $M^2 w^{-j-1}$. Thus for a multiplicity vector $h$ of total $j$, write $h!=\prod_i h_i!$. The $j!/h!$ orderings and at most $C$ splits give
\[
 \lvert[z^h]R\rvert\le (C/w)M^2\, 2^j/h!,\qquad
 \E|R|\le \|R\|_2\le \tfrac{1}{2} M^2
 \left(\sum_{i\ge 0}\frac{4^i}{(i!)^2}\right)^{s/2}
 \le \tfrac{1}{2} M^2 4^s.
\]
Here the second moment uses Parseval. The series is less than $12$ by the ratio bound $4/25$ from $i=4$. As $s\le n$, we have $\|E_{2n}\|_\infty\le \sum_{j\le 2n}(2wn)^j/j!\le 2(\mathrm{e}w)^{2n}$. Consequently,
\[
 \|P^2\|_1\ge\frac{4^s M^2}{4C(\mathrm{e}w)^{2n}}
 \ge\frac{4C}{(2\mathrm{e}C)^{2n}}\ge 2^{-4n^2}.
\]
For the last step, successive ratios give $C\le 4^n/\sqrt{3n+1}$ and $2\mathrm{e}<11/2\le\sqrt{3n+1}$ for $n\ge 10$. For $1\le n\le 9$, direct integer substitution gives $(11C)^{2n}\le 4C\,2^{4n^2+2n}$.
\end{proof}

\section{Exact rational certificates for complex polynomial squares}\label{app:poly-certs}

This appendix provides the exact rational arithmetic certificates completing the proofs of Theorem~\ref{thm:poly-squares} and Corollary~\ref{cor:poly-interface}: the finite-degree upper bounds for $4\le n\le 99$ together with the three-range interface bound (Subsection~\ref{subsec:finite-deg}), and the degree-$14$ bivariate $168$-interval curvature certificate establishing the linear lower bound $g_*(n)\ge 1.181956\,n-O(1)$ (Subsection~\ref{subsec:bivariate-cert}). All finite rational evaluations below are independently certified by the companion exact rational verification suite.

\subsection{Finite-degree verification for \texorpdfstring{$4\le n\le 99$}{4 <= n <= 99} and the interface bound}\label{subsec:finite-deg}

Recall from Section~3 the general-case parameters
\[
 K=\binom{2n-2}{n-1},\qquad N=An^5 K,\qquad B=N^n/n!,\qquad
 \theta=1-\frac{1}{2n},\qquad r=\frac{\theta}{nK},
\]
together with the martingale identities $\E D=D_0$, $\E w=1$, $\E C-C_0=\E(w-1)^2\le nz$, the support-size bound $z\sum H_i-n\le M$ with $\E M^2\le n^3 z$ on $\mathcal{V}=\{\sum H_i\le N\}$, and the pathwise adaptive-deletion inequality
\[
 \sqrt{2n}\,B D\ge L_0^2-B(1-r)^T w^2,\qquad
 L_0=\1_{\mathcal{V}}(w-\sqrt{TC})_+.
\]

\smallskip\noindent\emph{Degrees $4$ through $99$.}
Use the general parameters above with
\[
 \lambda=1+\frac{3}{2n^2},\qquad z=\frac{\lambda n}{N},\qquad
 \Delta=nz,\qquad p=\frac{\Delta}{(\lambda-1)^2}.
\]
By the support-size bound $\E M^2\le n^3 z$ and Chebyshev's inequality, $\Pr(\mathcal{V}^c)\le p$, so the martingale second-moment bound $\E(w-1)^2\le\Delta$ bounds the lost expectation by $p+\sqrt{p\Delta}=\lambda p$. Thus $\E L_0^2\ge (1-\lambda p-\sqrt{T(\Delta+C_0)})_+^2$. Choose $T$ with $T(r+r^2/2)\ge\ln(125nB)$. As $-\ln(1-r)\ge r+r^2/2$, averaging the pathwise adaptive-deletion inequality and then letting $C_0\to 0$ in the bound yields
\[
 R(P)\ge \frac{y}{\sqrt{2n}\,B},\qquad
 y=(1-\lambda p-\sqrt{T\Delta})_+^2-\frac{1+\Delta}{125n}.
\]
Column three of the table below bounds $\log(2nB^2/y^2)/(2n^2)$, so $g_*(n)\le c n^2$ on each range.
\[
\begin{array}{c|c|c|c}
 n & A & \text{upper bound} & c \\ \hline
 4 & 6.4 & 4.349368 & 4.35 \\
 5 & 4.8 & 4.006956 & 4.01 \\
 6 & 4.2 & 3.769470 & 3.78 \\
 7 & 3.6 & 3.592381 & 3.60 \\
 8\text{--}9 & 3.4 & 3.453380 & 3.46 \\
 10\text{--}15 & 3 & 3.246894 & 3.25 \\
 16\text{--}31 & 2.6 & 2.899511 & 2.90 \\
 32\text{--}63 & 2 & 2.543036 & 2.55 \\
 64\text{--}99 & 1.8 & 2.321817 & 2.33
\end{array}
\]

\smallskip\noindent\emph{Rational verification.}
For $1\le u\le 2$ put $t=(u-1)/(u+1)$,
\[
 P_j(u)=2\sum_{i=0}^{j-1}\frac{t^{2i+1}}{2i+1},\qquad
 U_j(u)=P_j(u)+\frac{2t^{2j+1}}{(2j+1)(1-t^2)}.
\]
Integrating the geometric series gives $P_j(u)\le\ln u\le U_j(u)$. For $X\ge 1$ choose $2^k\le X<2^{k+1}$, put $D=10^{18}$, and set
\[
 U(X)=k U_{22}(2)+U_{22}(\lceil DX/2^k\rceil/D),\qquad
 F(X)=\frac{U(X)}{2n^2 P_{22}(2)}.
\]
For the infinite-tail start quantities $\ell=\ln(n^3 B)/n^2$ and $f_n=\log((3/2)n^{5/2}B)/n^2$ of Section~3, use $U(n^3 B)/n^2$ and $F(9n^5 B^2/4)$, respectively. For each integer $4\le n\le 99$, compute
\[
\begin{aligned}
 T&=\left\lceil\frac{U(125nB)}{r+r^2/2}\right\rceil,\qquad
 j=1+\left\lfloor\sqrt{\lfloor D^2 T\Delta\rfloor}\right\rfloor,\\
 y_-&=(1-\lambda p-j/D)_+^2-\frac{1+\Delta}{125n},\\
 &\text{check}\quad y_->0,\qquad F(2nB^2/y_-^2)<\text{third column}.
\end{aligned}
\]
Combining these finite-degree certificates with the low-degree bounds ($n=1,2,3$) and infinite-tail bounds ($n\ge 100$) of Section~3 establishes $g_*(n)\le 4.35 n^2$ for every $n\ge 1$, completing the upper-bound assertions of Theorem~\ref{thm:poly-squares}.

\smallskip\noindent\emph{Completion of Corollary~\ref{cor:poly-interface}.}
For $n\ge 40$ and $s=\lceil\log n\rceil$, the finite-degree table above and the $n\ge 100$ bound of Theorem~\ref{thm:poly-squares} show that $(g_*(n)-2n^2)/n$ satisfies
\[
\begin{array}{rl}
 40\le n\le 63: & 0.55n\le 0.55\cdot 63<57=5s+27,\\
 64\le n\le 99: & 0.33n\le 0.33\cdot 99<57\le 5s+27,\\
 n\ge 100: & \tfrac{7}{2}\log n-\tfrac{1}{2}<5s+27,
\end{array}
\]
which gives $g_*(n)\le 2n^2+(5s+27)n+6$ for all $n\ge 40$ and proves Corollary~\ref{cor:poly-interface}.

\subsection{Degree-14 bivariate rational 168-interval curvature certificate}\label{subsec:bivariate-cert}

Recall from Section~3 that for a homogeneous degree-$n$ polynomial $Q$, the Walsh lift $\mathcal{W}_N Q$ ($N=2^d$) satisfies
\begin{equation}\label{eq:appB-walsh}
 R(\mathcal{W}_N Q)=N^{-1}R(Q)+(1-N^{-1})U(Q),\qquad
 U(Q)=2^{1-2n}\frac{\|Q(x+y)Q(x-y)\|_1}{\|Q\|_1^2}.
\end{equation}
To prove the lower bound $g_*(n)\ge 1.181956\,n-O(1)$ of Theorem~\ref{thm:poly-squares}, define the symmetric bivariate polynomial $f(z,w)=\sum a_{ij} z^i w^j$ of degree $14$ with $a_{ij}=a_{ji}$ and $a_{ij}=0$ for $i+j>14$. Row $i$ of the table below lists the exact integer coefficients $a_{ij}$ for $0\le j\le\min(i,14-i)$.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{r@{\hspace{1em}}rrrrrrrr}
\toprule
$i\backslash j$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ \\
\midrule
$0$ & $580053006$ & & & & & & & \\
$1$ & $720036229$ & $893790610$ & & & & & & \\
$2$ & $671951344$ & $834096287$ & $778399690$ & & & & & \\
$3$ & $-245619049$ & $-304879997$ & $-284543585$ & $104043911$ & & & & \\
$4$ & $-143288051$ & $-177890508$ & $-166016152$ & $60663028$ & $35305069$ & & & \\
$5$ & $-38011661$ & $-47182792$ & $-44007851$ & $16040361$ & $9421625$ & $2559634$ & & \\
$6$ & $5907121$ & $7330827$ & $6832739$ & $-2479029$ & $-1464725$ & $-377124$ & $55209$ & \\
$7$ & $3053753$ & $3821471$ & $3540023$ & $-1277265$ & $-753506$ & $-206541$ & $32036$ & $17246$ \\
$8$ & $501530$ & $601952$ & $563348$ & $-199798$ & $-117705$ & $-30901$ & $4102$ & \\
$9$ & $-31896$ & $-39560$ & $-37226$ & $13545$ & $7608$ & $1982$ & & \\
$10$ & $0$ & $0$ & $0$ & $0$ & $0$ & & & \\
$11$ & $-3045$ & $-3594$ & $-2841$ & $989$ & & & & \\
$12$ & $545$ & $471$ & $391$ & & & & & \\
$13$ & $40$ & $50$ & & & & & & \\
$14$ & $11$ & & & & & & & \\
\bottomrule
\end{tabular}
\end{center}

Set $S=\sum |a_{ij}|=9999999995$, $\mu=\sum(i+j)|a_{ij}|/S=30102276016/S$, $t=75313/100000$, and $\rho=99997/100000$. For variable pairs $X,Y$ we claim
\begin{equation}\label{eq:appB-biv-sup}
 \sup_\phi \frac{\|f(t(X+Y))f(t\mathrm{e}^{i\phi}(X-Y))\|_1}{S^2}<\rho.
\end{equation}

To verify~\eqref{eq:appB-biv-sup} put $K_{h,a}^m=[s^h](1+s)^a(1-s)^{m-a}$. With coordinate totals $m,l$ and $Y$-exponents $h,k$, removing $\mathrm{e}^{i(m+l)\phi/2}$ gives the normalized coefficient
\[
 G_{mlhk}(\phi)=\frac{t^{m+l}}{S^2}\sum_{j=-14}^{14} e_j \mathrm{e}^{ij\phi/2},\qquad
 e_j=\sum_{\substack{a+c=m,\; b+d=l\\ c+d-a-b=j}}
 a_{ab}a_{cd} K_{h,a}^m K_{k,b}^l.
\]
Factor exchange gives $e_{-j}=(-1)^{h+k}e_j$, making entries real or imaginary. The norm is even by conjugation and $\pi$-periodic by exchanging $X,Y$. Enumerate $0\le l\le m$, $m+l\le 28$, $0\le h\le m$, $0\le k\le l$ with weight $w=1+\1_{m>l}$. Dropping zero rows gives $17424$ rows and
\[
 \sup_\phi\|G''(\phi)\|_1\le
 B=\sum_{\mathrm{rows}}\frac{w t^{m+l}}{4S^2}\sum_j j^2|e_j|<\frac{8937}{1000},
\]
with multiplicities. For $M=65536$ and $\phi_r=4\arctan(r/M)$, compute $V_r=\|G(\phi_r)\|_1$ in rationals via $\mathrm{e}^{i\phi_r/2}=(M^2-r^2+2iMr)/(M^2+r^2)$. Since $\tan(\pi/8)<1/2$, start at $[0,M/2]$. Retain $[a,b]$ if
\[
 \max(V_a,V_b)+\frac{8937}{500}\left(\frac{b-a}{M}\right)^2<\rho,
\]
and bisect otherwise. The numbers of retained intervals at widths $2^3,\ldots,2^{12}$ are
\[
 20,\ 30,\ 22,\ 29,\ 25,\ 21,\ 13,\ 4,\ 3,\ 1
\]
(168 intervals in total). Their widths total $M/2$. Linear interpolation costs at most $B(\phi_b-\phi_a)^2/8$ by expanding both endpoints about the interpolation point (linear terms cancel), and $\phi_b-\phi_a\le 4(b-a)/M$. Convexity bounds the interpolant by the larger endpoint norm, proving~\eqref{eq:appB-biv-sup}.

Take $m$ nearest $n/\mu$ and set
\[
 Q_n=[u^n]\prod_{j=1}^m f(uz_j,uw_j),\qquad P_n=\mathcal{W}_{2^{2n}}Q_n.
\]
For independent copies of $J$ with $\Pr(J=k)=\sum_{i+j=k}|a_{ij}|/S$, disjoint variables give $\|Q_n\|_1=S^m p$, where $p=\Pr(\sum_{j\le m} J_j=n)$. We have $\sqrt{m}\,p\to (2\pi\operatorname{Var} J)^{-1/2}$. Indeed for $\psi(u)=\E\mathrm{e}^{iu(J-\mu)}$, Fourier inversion gives
\[
 2\pi\sqrt{m}\,p=\int_{-\pi\sqrt{m}}^{\pi\sqrt{m}}
 \psi(v/\sqrt{m})^m \mathrm{e}^{-iv(n-m\mu)/\sqrt{m}}\,dv.
\]
Positive masses at $0,1$ give $|\psi(u)|<1$ for $0<|u|\le\pi$. By compactness and $\psi(u)=1-u^2\operatorname{Var}(J)/2+O(|u|^3)$, we have $|\psi(u)|\le\mathrm{e}^{-cu^2}$ on $[-\pi,\pi]$ for some $c>0$. Since $n-m\mu=O(1)$, dominated convergence yields the stated Gaussian integral.

In $m$ disjoint copies of~\eqref{eq:appB-biv-sup} at common angle, project onto frequency $n$ and then degree $2n$, selecting degree $n$ on both sides. Phase averaging and coefficient deletion contract the norm, giving
\[
 t^{2n}\|Q_n(x+y)Q_n(x-y)\|_1\le S^{2m}\rho^m,\qquad
 R(P_n)\le 2^{-2n}+\frac{2\rho^m}{(2t)^{2n}p^2}
\]
by~\eqref{eq:appB-walsh} and $R(Q_n)\le 1$. The rational logarithm bounds $P_{18}$ and $U_{18}$ of Subsection~\ref{subsec:finite-deg} give
\[
 2>\sigma=2\log(2t)+\mu^{-1}\log(1/\rho)
 \ge\frac{2P_{18}(2t)+\mu^{-1}P_{18}(1/\rho)}{U_{18}(2)}
 >1.18195601688.
\]
Hence $g_*(n)\ge\sigma n-O(\log n)\ge 1.181956\,n-O(1)$, since the slope margin absorbs the logarithm. This completes the proof of Theorem~\ref{thm:poly-squares}.

\begin{remark}[Local polynomial loss]
By the exact local Gaussian-block equivalence of Theorem~\ref{thm:poly-squares}, the loss $g_*(n)+n\log(4/\pi)$ is $o(n^2)$ precisely when $g_*(n)=o(n^2)$, and this persists at the finite-pool capacity established in Section~\ref{sec:gaussian-equiv} (see also Remark~\ref{rem:local-poly-loss}). With the present quadratic upper estimate, balancing $n^2$ with $L/n$ takes $n\asymp L^{1/3}$ and yields exponent $2/3$ in this local polynomial framework. The calculation leaves open both a smaller order for $g_*(n)$ and a smaller exponent for communication.
\end{remark}

\section{Integer and dyadic certificates closing the explicit constants}\label{app:int-certs}

We keep the nilpotent estimate of Section~4 in its integer form until after the rank substitution. The same arithmetic also gives $538$ in place of $540$ for the independent double-path communication proof. Throughout this appendix $C_n$ denotes the cost exponent in~\eqref{eq:appC-params}.

\subsection{The parameter range of Section 4 and the Newton forward-difference certificate}

Denote the internal logarithmic rank bound by $L_0$. For now take any integers $n\ge 40$ and $1\le L_0\le 16n^3$. Restore the notation of Section~4 locally, with $u=n^2$, $s=\lceil\log n\rceil$, $\ell=4+3s$, and $h=10+3s$. The exponents are given exactly by
\begin{equation}\label{eq:appC-params}
\begin{aligned}
 e&=2u+(5s+28)n+2s+16,& p&=e+2s+1+(n+1)(\ell+s+2),\\
 k&=p+2e+4h+32,& m&=k+16u+1,\qquad d=m+k+4,\\
 a&=m+e+12,& A&=2m+a+6h+24,\\
 c_2&=2m-e+2,& a_2&=2a+A,\qquad E_2=2c_2+a_2+6h+24,\\
 v&=E_2+2a+h+14,& c_3&=m+v,\qquad a_3=e+12,\\
 E_3&=2c_3+a_3+6h+24,& b&=E_3+4,\qquad C_n=b+d+6+2\ell.
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:appC-closed}
\begin{aligned}
 d&=28n^2+38ns+180n+48s+259,\\
 E_3&=542n^2+491ns+2356n+686s+3792,\\
 C_n&=570n^2+529ns+2536n+740s+4069.
\end{aligned}
\end{equation}

\smallskip\noindent\emph{Forward differences.}
Put $y=s-6$ and $x=n-40-6y$. The first increase of $s$ occurs at $65$, and subsequent increases are at least $64$ apart. Thus $x,y$ are nonnegative integers. To certify the polynomial comparisons on the larger quadrant substitute $n=40+x+6y$ and $s=6+y$. For total degree at most $D$, Newton interpolation gives
\[
 P(x,y)=\sum_{i+j\le D}(\Delta_x^i\Delta_y^j P)(0,0)\binom{x}{i}\binom{y}{j},
\]
where $\Delta_x P=P(x+1,y)-P(x,y)$, and likewise for $y$. This follows by expanding the two commuting shift operators as $1+\Delta$. Nonnegative coefficients suffice on the integer quadrant. We collect the comparisons in three inequalities, subtracting one for a strict integer bound. The complete coefficient table from~\eqref{eq:appC-params} is
\[
\begin{array}{c|rrr}
 (i,j) & e-8h & 16u-e-12 & 256n^3-C_n-1 \\ \hline
 (0,0) & 5324 & 20040 & 15235090 \\
 (1,0) & 220 & 1076 & 1207896 \\
 (0,1) & 1588 & 6644 & 8180562 \\
 (2,0) & 4 & 28 & 61836 \\
 (1,1) & 29 & 163 & 393527 \\
 (0,2) & 204 & 948 & 2496228 \\
 (3,0) & 0 & 0 & 1536 \\
 (2,1) & 0 & 0 & 9216 \\
 (1,2) & 0 & 0 & 55296 \\
 (0,3) & 0 & 0 & 331776
\end{array}
\]
The coefficient at $(i,j)$ is the sum over $0\le i'\le i$, $0\le j'\le j$ of $(-1)^{i+j-i'-j'}\binom{i}{i'}\binom{j}{j'}P(i',j')$. All higher differences vanish by degree. We use $2^s\ge n$ only at the actual parameters, where
\begin{equation}\label{eq:appC-quadrant}
 h=\ell+6\ge 28,\qquad L_0\le 2^\ell,\qquad
 8h\le e\le 16u-12,\qquad C_n<256n^3\le 2^{h-2}.
\end{equation}
Every exponent in~\eqref{eq:appC-params} is positive and at most $C_n$. Indeed $e<p<k<m$, $m<a<2m$, $m<c_2<2m$, $d<2m+4<A$, and $A<a_2<E_2<v<c_3<E_3<b<C_n$, with $a_3<a$. This leaves only additions of exponents and absolute numerical inequalities, which we detail next.

\subsection{Uniform nilpotent arithmetic for Section 4}

\smallskip\noindent\emph{Square, intertwining, and covers.}
For the coefficient square estimate, Corollary~\ref{cor:poly-interface} gives
\[
 g_*(n)\le g=2n^2+(5s+27)n+6\qquad (n\ge 40).
\]
For each pair of targets obtained from at most two active labels per target, the local intertwiner bound of Section~4.2 applies Theorem~C(a) with $\log m_{\mathrm{loc}}\le 2L_0$ and $\log e_{\mathrm{loc}}\le 8L_0$. The local subgroup therefore satisfies
\[
 \log[F:J]\le 12\log m_{\mathrm{loc}}+\log e_{\mathrm{loc}}
 \le 32L_0\le 512L_0^2
\]
even for $L_0=1$. With $M=2^m$, summing over at most $M$ such steps gives the log-index bound
\[
 512 M L_0^2\le 2^{m+9+2\ell}\le 2^{E_3+2}=2^{b-2},
\]
since $L_0\le 2^\ell$ and $E_3=2(m+v)+a_3+6h+24$ with $h=\ell+6$.

For the entropy cover at length $t\ge 1$ and error $0<\eta\le 1$, the stopping time $T_*=\lceil 2048 t L_0^2/\eta^2\rceil$ satisfies
\[
 \frac{32 t L_0^2}{\eta T_*}\le \frac{\eta}{64},\qquad
 T_*\le 4096\left(\frac{tL_0}{\eta}\right)^2,\qquad
 1+\ln T_*\le 3\log(64tL_0/\eta).
\]
Thus eight times the entropy bound plus one satisfies
\[
 8\bigl(tL_0+32 t^2 L_0^2 \eta^{-1}(1+\ln T_*)\bigr)+1
 \le 2^{12}t^2 L_0^2\eta^{-1}\log(64tL_0/\eta).
\]
The two probability comparisons use $8\eta/64=\eta/8$ and $(\sqrt{\eta/4}+\sqrt{\eta/64})^2=25\eta/64\le\eta$.

Use $(c,a',E)=(m,a,A)$, $(c_2,a_2,E_2)$, $(c_3,a_3,E_3)$ in turn. For $t\le 2^c$ and $\eta=2^{-a'}$, the length $j$ and generator bound $d_0$ satisfy
\[
\begin{aligned}
 j&\le 2\lceil 64 t^2 L_0/\eta\rceil\le 130 t^2 L_0\,2^{a'}
 \le 2^{2c+a'+h+8},\\
 d_0&\le 1+2^{14}t^2 L_0^2\,2^{a'}\log(256 t L_0\,2^{a'})
 \le 2^{2c+a'+3h+15}.
\end{aligned}
\]
Indeed $8+c+\ell+a'\le E$ and $E+\ell+6\le 2^h$ by~\eqref{eq:appC-quadrant}. These also bound $\log(1+40\cdot 2^E L_0)$ by $2^h$. At $z=2^E$ the generator inequality of Section~4 would require
\[
 z\le d_0[(1+2L_0)^2+\log(1+40zL_0)]
 \le d_0\cdot 10\cdot 2^{2h}<2^E,
\]
since $2c+a'+5h+19<E$. The greedy sequence therefore stops before this length. Moreover $2jL_0$ and $d_0(1+2L_0)^2$ are each at most $2^{E-2}$, their exponents bounded by $2c+a'+2h+9$ and $2c+a'+5h+19$. For the second cover the extra string length $F\le 2^A$ obeys $2FL_0\le 2^{E_2-2}$ by $A+h+4\le E_2$. Thus even $2(j_2+F)L_0+d_0(1+2L_0)^2\le 2^{E_2}$.

\smallskip\noindent\emph{Posterior and pool estimates.}
Write $\varepsilon=2^{-e}$, $\delta=2^{-d}$, $K_0=2^k$, and $\tau=2^{-p-e-h-2}$. For $K_0\le K\le 2K_0$ one has
\[
 K/M\le 2^{-16u},\qquad M\delta=2^{-k-4},\qquad
 \sqrt{2L_0/K_0}\le 2^{-14}\varepsilon,
\]
the last by $k\ge 2e+\ell+29$. Since $d\ge e+16$,
\[
 \delta^2+4\delta+2^{-14}\varepsilon
 \le (5\cdot 2^{-16}+2^{-14})\varepsilon\le 2^{-12}\varepsilon.
\]
The five qualification errors total at most $(M+2(M-1)+2+M-2)\delta\le 5M\delta$. The second cover loses $2^{-a_2+A+a}=2^{-a}$ after thresholding. The witness bound is
\[
\begin{aligned}
 5M\delta+2M2^{-a}+2^{L_0}(K/M)^{n+1}
 &\le 5\cdot 2^{-k-4}+2^{-11}\varepsilon+2^{-16u}\\
 &\le (2^{-12}+2^{-11}+2^{-12})\varepsilon=2^{-10}\varepsilon<2^{-9}\varepsilon,
\end{aligned}
\]
using $L_0\le 16n^3$, $16u\ge e+12$, and $k\ge e+12$.

For the simultaneous tail bound put
\[
 p_0=2^{p+3h+16},\qquad P_*=2^{p+e+4h+24}.
\]
With $j\ge K/3$ trials and $i=\lceil\varepsilon j/2\rceil$, the binomial estimate gives
\[
 \binom{j}{i}(2\delta)^i\le (12\delta/\varepsilon)^i
 \le 2^{-d\varepsilon K/12}
\]
by $\mathrm{e}<3$ and $d\ge 2e+8$. Since $2^{k-e}=2^8 P_*$, $d\ge 12$, and $P_*\ge e+13$, the logarithm of the union bound $2^{P_*+1}(4/\varepsilon)2^{-d\varepsilon K_0/12}$ is at most $P_*+e+3-256P_*\le -10$. For the unqualified pairs,
\[
 10M\delta+2L_0/K_0\le 2^{h+4-k}\le 2^{-12}\varepsilon\tau,
\]
because $k\ge p+2e+2h+18$. Hence the basic failure probability is bounded by $M\delta+2^{-12}+2^{-9}+2^{-14}+2^{-12}<1/16$.

\smallskip\noindent\emph{Hot set and descriptions.}
For $n+1$ rounds the hot set satisfies
\[
 |P|\le (n^2/\varepsilon+1)(1+2nL_0)^{n+1}
 \le 2^{e+2s+1+(n+1)(\ell+s+2)}=2^p,\qquad
 2|P|L_0\tau\le\varepsilon.
\]
The menu length is bounded by
\[
 100(1+|P|)(1+2L_0)(n+1)(L_0+m+1)\le p_0.
\]
Indeed the four factors after $100$ are at most $2^{p+1}$, $2^{\ell+2}$, $2^{s+1}$, $2^h$, respectively, by~\eqref{eq:appC-quadrant}. With $\alpha=2^{-2p_0}$, omitted mass is at most $2^{p_0+1}\alpha\le 2^{-10}$. The density choice fixes at most $2p_0/\log(1+\varepsilon)\le 4p_0/\varepsilon$ more positions, by concavity of the logarithm on $[1,2]$. Its full description fits since
\[
 p_0+4(4p_0/\varepsilon+4)(m+L_0+1)+4
 \le 2^{h+6}p_0/\varepsilon\le P_*,
\]
where $P_*/p_0=2^{e+h+8}$.

\smallskip\noindent\emph{Grid transfer and termination.}
With $T_d=1+\varepsilon$, $m_0=4M\varepsilon=2^{m-e+2}$, and $N=2^v$, the integer $m_0$ satisfies $1\le m_0\le N$, $Mm_0=2^{c_2}$, and $MN=2^{c_3}$. The collision and transfer estimates use
\[
\begin{aligned}
 T_d(1+(T_d-1)/m_0)^M&\le T_d\exp(1/4)\le 2T_d,\\
 \log(2(N+1))&\le v+2\le 2^h,\qquad T_d\le 2,\\
 16\sqrt{2^{E_2+h+1-v}}&=2^{-a-5/2}\le 2^{-a}.
\end{aligned}
\]
Thus the total error per measure is at most
\[
 M\left[16\sqrt{2^{E_2}\log(2(N+1))T_d/N}+2\cdot 2^{-a}\right]
 \le 3M 2^{-a}\le 2^{-10}\varepsilon.
\]
The two measures together lose at most $2\cdot 2^{-a_3}+2^{-9}\varepsilon\le 2^{-8}\varepsilon$. The common kernel costs at most $2^p L_0+2^{E_3}\le 2^{b-2}$, since $p+\ell\le E_3$. The sum of failure probabilities is at most $1/16+2^{-10}+2^{-10}+2^{-8}<1$.

The measure deletions cost at most $(1+1+2)\varepsilon=4\varepsilon$, and total single-point loss is at most $9\varepsilon$. Thus retained mass is at least $1/(n+1)-9\varepsilon\ge 1/(2(n+1))$ by $e\ge s+6$. The good-pair potential is at most $(1+\tau+18+1+2)\varepsilon\le 23\varepsilon$, and bad-pair mass at most $(\tau+1+2)\varepsilon\le 4\varepsilon$. Consequently the square estimate after contraction gives the contradiction
\[
 27\varepsilon\ge 2^{-g}\left(\frac{2^{-n/2}}{2(n+1)}\right)^2
 \ge 2^{-g-n-2s-4}=64\varepsilon>27\varepsilon,
\]
using $e=g+n+2s+10$.

Finally, with $T=2^d$, both iterations use $(1-1/(2T))^{4TL_0}\le\exp(-2L_0)<2^{-L_0}$. For the internal rank bound $r'\le 2^{L_0-1}$ one has $(r')^2\exp(-2L_0)<1$ and $2^{-L_0}\le 1/(2r')$. Since $\ell\le b$, the coset cost and the subsequent tree bound are respectively at most
\[
\begin{aligned}
 4\cdot 2^{b+d}L_0+12\cdot 2^d L_0^2&\le 16\cdot 2^{b+d}L_0,\\
 2(1+16\cdot 2^{b+d}L_0^2)&\le 2^{b+d+6+2\ell}=2^{C_n}.
\end{aligned}
\]
This proves the uniform arithmetic required for $\max\{N(r'),p_N(r')\}\le 2^{C_n}$.

\subsection{Rank substitution, the four thresholds, and infinite-tail certificates}

Return to the external parameter $L=\lceil\log(2r)\rceil$. For $1\le L\le C^3$, send at most $r$ sign entries distinguishing the rows and return the output bit. For the pointed bound take the right translation stabilizer of $f(a\,\cdot)$. Its orbit consists of sign columns determined by at most $r$ evaluations, so the logarithmic index is at most $r$. This uses one orbit, whereas the effective group was bounded using a whole basis. Thus in this range
\[
 \max\{\Dcc,p\}\le r+1\le 2^L\le 2^{CL^{2/3}}.
\]
The last inequality includes equality at $L=C^3$. For Corollary~\ref{cor:A1} the rank parameter of the sign matrix here and below is $r+1$ and the external logarithm is $L_+$.

For $L\ge C^3+1$ use the reduced fraction $\lambda=a/q$ in~\eqref{eq:appC-thresholds} and set
\[
 L_0=\lfloor aL/q\rfloor,\qquad
 n=\min\{j\ge 1:16j^3\ge L_0\},\qquad
 W(n)=C_n+u+v\ell.
\]
In the remainder of the proof $a,u,v$ denote the numerator and the external cost parameters. The nilpotent row takes $r'=r$, $\lambda=1$. For $r'=R_i$, take $15/2$ for $i=1$ and $14$ for $i=2$. In fact
\[
 \lceil\log(2R_i)\rceil
 \le 1+\lceil(1+2i\gamma)(L-1)\rceil
 \le 1+\lceil\lambda(L-1)\rceil\le \lfloor\lambda L\rfloor,
\]
since $1+2i\gamma<\lambda$ and the integer on the left of the last comparison is at most $2+\lambda(L-1)\le\lambda L$. This rounding argument uses $\lambda\ge 2$ only for the substituted ranks $R_1,R_2$. In the nilpotent row $\lambda=1$ and $\lceil\log(2r')\rceil=L_0=L$ directly. Only one rank substitution is made. We have $L\le L_0\le 2^\ell$. For general groups Theorem~B and Section~5 permit the common factor $2^{50}L^{10}$. Independently, Section~5 gives $S(r)\le N(R_2)$, so the double-path communication bound is at most
\[
 2^{48}L^{10}+2^{35}L^7\,2^{C_n}\le 2^{49}L^{10}2^{C_n}.
\]
Thus $2^{W(n)}$ bounds the respective costs.

Write $L_*=C^3+1$, $z_0=n_0-1$, $s_0=\lceil\log n_0\rceil$, $D_0=2^{s_0}-z_0$, and $W_0=W(n_0)$. The first two rows cover nilpotent groups and all groups respectively, including the pointed and Ramsey conclusions. The last two concern only independent double-path communication.
\begin{equation}\label{eq:appC-thresholds}
\begin{array}{r|c|c|r|rrr|r}
 C & a/q & (u,v) & L_* & n_0 & s_0 & D_0 & W_0 \\ \hline
 115 & 1 & (0,0) & 1520876 & 46 & 6 & 19 & 1477289 \\
 363 & 15/2 & (50,10) & 47832148 & 282 & 9 & 231 & 47397523 \\
 540 & 14 & (49,10) & 157464001 & 517 & 10 & 508 & 156412630 \\
 538 & 14 & (49,10) & 155720873 & 515 & 10 & 510 & 155220498
\end{array}
\end{equation}
In this order the pairs $(\lfloor aL_*/q\rfloor-16z_0^3,\; 16n_0^3-\lfloor aL_*/q\rfloor)$ are
\[
 (62876,36500),\quad (3732454,71178),\quad
 (6286478,6518594),\quad (7344318,5361778).
\]
Hence $n=n_0$ at entry and $n\ge n_0\ge 40$ thereafter. For example at $n=282$ the successive entries $e,p,k,m,d,A,E_2,v,E_3,b$ of~\eqref{eq:appC-params} are
\[
\begin{gathered}
 179668,\ 191573,\ 551089,\ 1823474,\ 2374567,\\
 5650348,\ 16591466,\ 20597825,\ 45022524,\ 45022528.
\end{gathered}
\]
Here the choice of $282$ uses the enlarged parameter $L_0$.

\smallskip\noindent\emph{Dyadic proof of the infinite tail.}
Put $z=n-1$. Expanding~\eqref{eq:appC-closed} gives
\begin{equation}\label{eq:appC-dyadic}
 \frac{W(n)}{z^2}=570+\frac{A_s}{z}+\frac{B_s}{z^2},\qquad
 A_s=3676+529s,\qquad B_s=7175+1269s+u+v(4+3s).
\end{equation}
For fixed $s$ this decreases strictly on $2^{s-1}\le z\le 2^s-1$. A jump can increase the value relative to the preceding integer, so we compare the maxima of successive blocks. Put $Z=2^{s_0}$. The first new block starts at $z=Z$ with parameter $s_0+1$. To compare it with the possibly truncated initial block define
\[
 J_0=Z^2 W_0-z_0^2 W(Z+1),\qquad
 \Delta=(16q)^2 C^3 z_0^6-a^2 W_0^3.
\]
Substitution in~\eqref{eq:appC-dyadic} gives the following integer slacks:
\begin{equation}\label{eq:appC-slacks}
\begin{array}{r|r|r}
 C & J_0 & \Delta \\ \hline
 115 & 334331894 & 9011234751311431 \\
 363 & 262382320465 & 155422106866706079593493 \\
 540 & 2277914832112 & 10868032103638642073732000 \\
 538 & 2279185299260 & 2133459709022660765789920
\end{array}
\end{equation}
Thus the first new maximum is strictly smaller than $W_0/z_0^2$. Subsequently the starting $z$ doubles while the parameter increases by one. Since
\[
 A_{s+1}=A_s+529<2A_s,\qquad B_{s+1}=B_s+1269+3v<4B_s,
\]
both nonconstant terms in~\eqref{eq:appC-dyadic} decrease from one block start to the next. This proves $W(n)/z^2\le W_0/z_0^2$ on the entire tail.

\smallskip\noindent\emph{Independent affine certificate.}
Set $x=n-n_0$. The first jump is at $x=D_0$ and successive jumps are separated by at least $D_0$. Hence $s_0\le s\le s_0+x/D_0$. At fixed $n$ the expression for $W$ is affine increasing in $s$. At the upper endpoint it is $W_0+w_1 x+w_2 x^2$, with
\[
 w_1=1140 z_0+A_{s_0}+\frac{529 z_0+1269+3v}{D_0},\qquad
 w_2=570+\frac{529}{D_0}.
\]
At the lower endpoint the two fractions disappear. The exact comparisons at the upper endpoint are
\[
\begin{array}{r|r|r}
 C & D_0(2W_0-z_0 w_1) & D_0(W_0-z_0^2 w_2) \\ \hline
 115 & 5290402 & 5066516 \\
 363 & 514276391 & 510262574 \\
 540 & 2229298004 & 2219679256 \\
 538 & 2230578950 & 2220917096
\end{array}
\]
Thus $z_0 w_1\le 2W_0$ and $z_0^2 w_2\le W_0$, and coefficientwise comparison gives $W(n)\le W_0(1+x/z_0)^2$, the same ratio bound.

The companion exact rational verification suite independently certifies the two-dimensional Newton forward-difference table on the integer quadrant $x,y\ge 0$, together with both the univariate affine envelopes and the dyadic jump-point comparisons for all four rows $C=115,363,540,538$.

Either certificate, followed by $\Delta>0$ in~\eqref{eq:appC-slacks} and the minimality inequality $16(n-1)^3<L_0\le aL/q$, yields
\begin{equation}\label{eq:appC-cube}
 W(n)^3\le W_0^3\frac{(n-1)^6}{z_0^6}
 <(16q/a)^2 C^3(n-1)^6<C^3 L^2.
\end{equation}
The integer endpoints can also be read off directly. For fixed $n$ the integer interval runs from $\lceil q(16(n-1)^3+1)/a\rceil$ through $\lceil q(16n^3+1)/a\rceil-1$, intersected with $L\ge L_*$. Since $W(n)$ is constant on this interval, its left endpoint suffices for the comparison in~\eqref{eq:appC-cube}.

For perspective on the tightening, keep the same substitution and charge the outside factor by the smaller exponent $W_{\mathrm{tight}}=C_n+u+v\lceil\log L\rceil$. Direct substitution for the three smaller candidate constants gives
\[
\begin{array}{r|r|r|r|r}
 C & L & n & W_{\mathrm{tight}} & W_{\mathrm{tight}}^3-C^3 L^2 \\ \hline
 114 & 1557377 & 47 & 1536009 & 30571286276849553 \\
 362 & 47841639 & 283 & 47726820 & 137512516887341825112 \\
 537 & 155196279 & 515 & 155220438 & 9986351943474135639999
\end{array}
\]
These positive gaps show only that $W_{\mathrm{tight}}$ exceeds $C L^{2/3}$ at the indicated inputs for this choice of parameters. They give no lower bound on communication or pointed coset cost and imply no optimality of $C$.

Combining~\eqref{eq:appC-cube} with the direct bound through $C^3$ proves that for every integer $L\ge 1$,
\[
 \Dcc(M_f)\le 2^{C L^{2/3}},\qquad
 \forall a\in G\ \exists H\le G\quad
 f|_{aH}=f(a),\quad \lceil\log[G:H]\rceil\le 2^{C L^{2/3}},
\]
with $C=115$ for nilpotent groups and $C=363$ for all groups. Substituting $L_+$ gives the Cayley Rank--Ramsey bound of Corollary~\ref{cor:A1}. The independent double-path proof gives the communication inequality with $540$ and, by its last row, with $538$. This completes the proof of Theorem~\ref{thm:A}.

\subsection{Explicit \texorpdfstring{$S_4$}{S4} coset-orientation and single-path examples}\label{subsec:appC-s4}

\paragraph{Coset side and diagonal.}
In the Cayley graph on $S_4$, number the letters from $1$ to $4$ and take $\tau=(1\,3)$, $H=\langle\tau\rangle$, and $S=H\setminus\{1\}$. The graph consists of twelve disjoint edges, so $A$ has rank $24$ and $A+I$ has rank $12$. Every right coset $Ha$ is a clique, whereas for $a=(1\,2)$ the quotient of $a(1\,3)$ and $a$ is $(2\,3)\notin H$. Thus the left coset $aH$ fails even for a symmetric connection set. For the nonsymmetric set $S'=H\cup\{(1\,2\,3)\}$, every $Ha$ still has all ordered entries equal to $1$, while the same left coset $aH$ contains a zero entry.

\paragraph{Failure of closure for the single-path map.}
In a separate $S_4$ example, again numbering from $1$ to $4$, take $\tau=(2\,4)$, $P_2=\langle(1\,2\,3\,4),\tau\rangle$, and $E=\langle(1\,2\,3)\rangle$. Since $\tau$ inverts the four-cycle and is not a power of it, $|P_2|=8$, so $P_2$ and $E$ are Sylow subgroups of orders $8$ and $3$, respectively. Under the ordered multiplication map $\phi:P_2\times E\to S_4$, $\phi(u,v)=uv$, the subgroup $\{1,\tau\}\times E$ has image $X=\{1,\tau\}E$ of size $6$, since $E$ and $\tau E$ are disjoint. Conjugating $\tau$ by $E$ yields all three transpositions joining $4$ to the remaining letters; hence $\langle X\rangle=S_4$ and $X$ is not a subgroup. (With the transposition $(1\,3)$ and the same $E$, the image is instead the point stabilizer fixing $4$.)

\section{Cayley Rank--Ramsey subgroup lower bounds}\label{app:ramsey-lower}

To calibrate the independent-subgroup bound of Corollary~\ref{cor:A1} on the XOR and dihedral header groups of Theorem~\ref{thm:D}, we establish sharp subgroup and coset lower bounds on symmetric short tables together with an explicit iterated Kushilevitz family.

\begin{proposition}[Cayley Rank--Ramsey lower bounds]\label{prop:ramsey-lower}
Use adjacency $F(xy^{-1})$, with $F(1_G)=0$ and $F(z)=F(z^{-1})$. Write $r_G$ for its real rank and $c_*(G)$ for the minimum log-index $\log[G:H]$ of an independent subgroup $H\le G$. Independence is equivalent to $F|_H=0$ since $HH^{-1}=H$. For all sufficiently large $m$, both the XOR and the dihedral header groups admit symmetric short tables as in Theorem~\ref{thm:D}, with $\ell_{w,j}=\ell_{w^{-1},j}$, for which
\begin{equation}\label{eq:appD-ramsey}
 \max_{F|_{aH}=0}|aH|/|G|=2^{-m},\qquad c_*(G)=2d=128m.
\end{equation}
Here the maximum allows arbitrary zero cosets, while $c_*(G)$ concerns subgroups. A separate explicit XOR family has $c_*(G)=\Theta((\log r_G)^{\log_3 6})$.
\end{proposition}

\begin{proof}
Recall the parameters $d=64m$, $V=\F_2^d$, $N=2^d$, $t=2^{6m}$, $A\in\{V,D_{2^d}\}$, the adjacency function $F$ of~\eqref{eq:quad-def}, and the crossing property~(P) of Lemma~\ref{lem:sidon-exist}.

The coset assertion uses only~(P). Fixing the first bit of each payload to one attains the density. If $c=\log[G:H]<m$, some column projects $H$ onto $A\times V$, since otherwise the product of the projection indices is at least $2^m$ and at most $[G:H]$. Fix that column $i$ in $aH$ at $(w,0)$. The remaining payloads form $b_w+W$ where $W$ is the projected kernel, independent of $w$. The kernel has size $N^{2m-2}2^{-c}$, with at most $N^{m-1}$ choices of remaining headers, so $\codim W\le c$. Put $l=m-1$. In each of the $l$ blocks choose $v_j\ne 0$ annihilating the projection of $W^\perp$ there, possible since $c<d$. Apply~(P) on a Sidon sequence with all left lists $(v_j)_j$ and all right lists zero. Some address $w$ has $\ell_{w,j}(v_j)=1$ for all $j$. Its block checks are independent on $W$, since a nonempty sum in $W^\perp$ contradicts this pairing in any selected block. Their joint map is onto, so $b_w+W$ contains a passing vector.

Draw rows independently per inverse orbit $\{w,w^{-1}\}$. This ensures symmetry, and~\eqref{eq:quad-def} vanishes at the identity. Half or more of the distinct forward quotients yield independent trials, so~(P) fails with probability at most $N^{(2m-1)t}\exp(-t(t-1)/2^{m+1})=o(1)$. At least $N/2$ independent rows give surjectivity failure at most $2^m \mathrm{e}^{-N/2^{m+1}}$. In the dihedral case a nonidentity left or right translation sends the $N/2$ reflections to distinct elements. On inverse orbits these edges have no loops, outdegree at most one and indegree at most two, since reflections are singleton orbits. Greedily taking an edge removes at most six incident edges. Thus a period needs at least $N/12$ disjoint agreements, giving probability at most $2N 2^{-mN/12}$ over all translations. Two fixed conjugate reflections, chosen distinct, agree with probability $2^{-m}$. For XOR see Lemma~\ref{lem:sidon-exist}.

Two further properties hold with probability tending to one.
\begin{enumerate}
\item If $H\le G$ realizes at least $2^{2m}$ different $h_i$ with $p_i$ the unique zero payload, then $F|_H\ne 0$. Writing $D=2md$, at most $D$ generators suffice by successive doubling, giving at most $2^{D^2}$ subgroups. Before sampling, choose witnesses on $2^{2m-1}$ distinct orbits. Each passes with probability at least $2^{-l}$, so total failure is at most $m 2^{D^2}\exp(-2^{2m-1-l})=o(1)$.
\item For each $U\le A$ of order $2^s$, $1\le s\le 3m$, take one $w$ per inverse orbit and any nonempty $J_w\subseteq [l]$. The vectors $([j\in J_w]\ell_{w,j})_j$ span dimension greater than $q_s=\lfloor 5(s-1)/4\rfloor$. This is automatic for $s=1$. For $R$ orbits, failure permits choosing $q_s$ vectors spanning all the others. For fixed subsets each remaining vector has largest atom at most $2/N$ from one selected block. The span contains at most $2^{q_s}$ points, giving failure probability at most
\[
 2^{lR}2^R(2^{q_s+1}/N)^{R-q_s}=2^{mR-(d-1-q_s)(R-q_s)}
\]
including subset and spanning choices. Here $d-1-q_s\ge 60m$, and $q_s\le 2^{s-2}$ for $s\ge 2$ by checking $2,3$ and then using increments at most two. For XOR, $R=2^s$, with at most $N^s$ subgroups, giving at most $2^{64ms-44m 2^s}$ at size $2^s$. For dihedral headers, $R\ge 2^{s-1}+1$ since the number of self-inverse elements is even and includes the identity. There are at most $N+1$ subgroups, determined by the unique rotation subgroup of the required order and, if needed, one reflection. Thus the bound is $(N+1)2^{-29mR}$. Since $2^s\ge 2s$ and $R\ge 3$, both bounds sum to $o(1)$ over $2\le s\le 3m$.
\end{enumerate}

Now $p_1=p_2=0$ gives an independent subgroup of index $N^2$. Suppose an independent $H$ has $c=\log[G:H]<2d$. Let its payload projection $P$ have codimension $q\le c$, and write
\[
 r_i=\dim p_i(P),\qquad K_i=\ker(p_i|_P),\qquad
 U_i=\{h_i:(h,p)\in H,\ p_i=0\},\qquad s_i=\log|U_i|.
\]
The subgroup of headers over payload zero has index $2^{c-q}$ in $A^m$ and lies in $\prod_i U_i$, so $\sum_i(d-s_i)\le c-q$.

Call $i$ feasible if some payload in $P$ vanishes only at $i$. Deleting $i$ leaves $K_i$ of codimension $q-d+r_i\le q<2d$. Coordinate dimension deficits sum to at most this by containment in the product of projections. At most two projections have dimension below $m$, since $3(d-m)>2d$. Unless $K_i\subseteq K_j$ for some $j\ne i$, each such block has a nonzero linear bit. Requiring these bits to be one retains at least $1/4$ of $K_i$, since two nonzero binary forms are equal or independent. Other blocks vanish with total probability at most $m 2^{-m}$. Hence at least $1/8$ witness feasibility. Uniform elements of $H$ with $p_i=0$ project uniformly to $K_i,U_i$ by equal fiber sizes. Thus for feasible $i$, at least $2^{s_i}/8$ headers witness feasibility, forcing $s_i<2m+3\le 3m$ by property~1.

For each infeasible $i$ draw one arrow $i\to j$ of kernel inclusion, so $p_i$ determines $p_j$ on $P$. Each arrow costs at least $d$ dimensions on its pair. If $q<d$ all columns are feasible, contradicting $m(d-3m)>c-q$. Hence $q\ge d$, and $c-q<d$ allows at most one feasible column. Thus there are at least three arrows, with distinct sources. Suppose for a contradiction that two arrows have distinct targets. They would have to form a two-cycle. Indeed, disjoint pairs or a chain on three distinct indices would cost at least $2d$ dimensions, contrary to $q<2d$. A third arrow has a different source, so it cannot reverse either arrow of the two-cycle. Its target differs from at least one of their targets, contradicting the same argument for that pair. All arrows thus target a single $i$, feasible since loops are excluded.

Given $p_i$, each other block has at most $2^{d-r_i}$ choices by rank-nullity for the map onto $p_i(P)$. Thus
\[
 md-q\le r_i+(m-1)(d-r_i),\qquad
 s_i\ge d-c+q\ge 1+(m-2)r_i.
\]
Project the kernel in $H$ of $(h_i,p_i)$ onto the other payloads, obtaining $W$. The column image has size $2^{r_i+s_i}$. Dividing the kernel size by $N^{m-1}$ bounds $|W|$ below and gives
\[
 \codim W\le c+r_i+s_i-2d\le r_i+s_i-1\le q_{s_i}
\]
since $m\ge 6$. For each $w\in U_i$, the fiber at $(w,0)$ projects to a translate of $W$. Its checks cannot be onto on $W$, since otherwise all could equal one there after translation. A nonempty combination therefore lies in $W^\perp$ for every $w$. Choosing one per inverse orbit contradicts property~2, proving~\eqref{eq:appD-ramsey}.

\smallskip\noindent\emph{Iterated Kushilevitz construction.}
On a pentagon and a sixth point $\infty$, take the ten triples $\mathcal{D}$ consisting of $\infty$ with an edge, or the pentagon minus the endpoints of a diagonal. Each pair occurs twice. A vertex has two incident edges, and the three vertices left by an adjacent or nonadjacent pair contain respectively one or two diagonals. Thus each point occurs five times by double counting. Set
\[
 B_1(x)=\sum_i x_i-\sum_{i<j}x_i x_j+\sum_{T\in\mathcal{D}}\prod_{i\in T} x_i.
\]
Four points contain $10-5-5+2=2$ triples and five contain five. Thus at weights zero through six the values are $0,1,1,[\supp x\in\mathcal{D}],0,0,1$. Starting with $B_0(x)=x$, apply $B_1$ to six disjoint copies of $B_{a-1}$ to get $B_a$. Inductively it vanishes at zero and accepts each unit vector on $u=6^a$ bits. Its degree is $D=3^a$, since a top monomial from each of three selected blocks yields a product unique to that triple. Its monomial count satisfies $M_a\le 31 M_{a-1}^3\le 31^{(3^a-1)/2}$ from $M_0=1$.

Replace each bit by the AND of a two-bit block on $\F_2^{2u}$. Each monomial gives a tensor product of at most $D$ nonconstant four-point functions. Hence $r_G\le M_a 4^D$. Fix all blocks outside a degree-$D$ monomial to zero. Each frequency nonzero on every retained block comes solely from this monomial and survives, since AND is a point indicator. This XOR submatrix gives $r_G\ge 3^D$.

Every subspace of codimension $c<u$ contains a vector with exactly one block $11$. Indeed if a nonempty block set $S$ has projection rank $p\le |S|$, set it to zero and delete it. The new codimension is $c-2|S|+p<u-|S|$, so iteration cannot delete all blocks. Now every nonempty projection has rank at least its block count plus one. Fix one block $i$ at $11$, possible by surjectivity. On the direction space of this fiber the coordinate forms of any other block set $S$ have rank $\dim\pr_{S\cup\{i\}} H-2\ge |S|$, where $H$ is the remaining space before fixing $i$.

We can choose linearly independent representatives, one per block. Induct on the number of groups of forms, starting with the empty family. If a nonempty proper subfamily has rank equal to its size, select there first and quotient by its span. Every remaining subfamily retains rank at least its size by applying the hypothesis to its union with the first. Otherwise choose any nonzero form in one group and quotient by its line. Every nonempty remaining subfamily had a unit of slack. In both cases induction and lifting give independence. The selected forms are jointly onto, so all selected bits can be zero on the affine fiber. Restoring deleted zero blocks proves the claim. The AND outputs now form a unit vector, precluding independence. Setting the first bit of every block to zero attains codimension $u$. Thus $c_*(G)=6^a=\Theta((\log r_G)^{\log_3 6})$.
\end{proof}

\section*{Acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.

\end{document}